\documentclass[11pt]{article}
\usepackage[a4paper,left=19.5mm,right=19.5mm,top=21.5mm,bottom=20.5mm,headheight=16pt,headsep=11pt,footskip=25pt]{geometry}
\usepackage{cmap}
\usepackage[LGR,T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{textcomp}
\usepackage{textalpha}
\usepackage[german,english]{babel}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{graphicx}
\usepackage{needspace}
\usepackage{tikz}
\usepackage[protrusion=true,expansion=false]{microtype}
\microtypesetup{letterspace=150}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor={blue!50!black},urlcolor={blue!50!black},bookmarksnumbered=false,bookmarksopen=true,bookmarksopenlevel=0,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage[user,abspage,lastpage]{zref}
\input{glyphtounicode}\pdfgentounicode=1
\usepackage{bookmark}
\usepackage{etoolbox}
\definecolor{Ink}{HTML}{182D3E}
\definecolor{Sea}{HTML}{185966}
\definecolor{Ochre}{HTML}{88471F}
\definecolor{Hairline}{HTML}{A8BCC0}
\hypersetup{pdflinkmargin=0pt,pdftitle={Richard Dedekind, Stetigkeit und irrationale Zahlen (1872), Was sind und was sollen die Zahlen? (1888), with a lecture, posthumous pieces and letters, and two papers on elliptic modular functions. Original text with an AI translation into English},
pdfsubject={Dedekind on the real numbers, on the natural numbers, on the finite and the infinite and on modular functions, in German with a translation into English. Generated under the coordination of Floris Alderliefste.},
pdfauthor={Richard Dedekind},pdfdisplaydoctitle=true,pdfstartview=FitH,linkcolor=Sea,urlcolor=Sea}
\pdftrailerid{}
\makeatletter
\newcommand{\AtKey}[1]{\Hy@raisedlink{\hypertarget{#1}{}}\zref@labelbyprops{#1}{abspage}}
\newcommand{\PageFor}[1]{\zref@extractdefault{#1}{abspage}{--}}
\makeatother
\newcommand{\Go}[2]{\hyperlink{#1}{\textcolor{Sea}{#2}}}
\newcommand{\Drop}[3]{\AtKey{#1}\bookmark[dest=Dedekind-Zahlen-#1,level=#2]{#3}}
\newcommand{\Rule}{{\color{Hairline}\hrule height .48pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Ochre}\textls[97]{#1}}}
\newcommand{\Banner}[2]{\par\noindent\Series{#1}\par\vspace{7pt}{\huge\color{Ink}\noindent #2\par}\vspace{9pt}\Rule\vspace{12pt}}
\newcommand{\Subhead}[1]{\par\addvspace{12pt}\Needspace{5\baselineskip}\noindent{\large\bfseries\color{Ink}#1}\par\nobreak\smallskip}
\newmarks\PaperMarks
\newcommand{\TopID}{\firstmarks\PaperMarks}
\newcommand{\Here}{de}
\newcommand{\Other}{en}
\newcommand{\HereName}{German}
\newcommand{\OtherName}{English}
\newcommand{\Languages}{de,en}
\csdef{L@de@code}{DE}\csdef{L@en@code}{EN}
\newcommand{\EnterLanguage}[4]{\renewcommand{\Here}{#1}\renewcommand{\Other}{#2}\renewcommand{\HereName}{#3}\renewcommand{\OtherName}{#4}\setcounter{footnote}{0}}
\makeatletter
\newcommand{\LangCodes}{\@for\LC:=\Languages\do{%
 \ifnum\pdfstrcmp{\LC}{\Here}=0 {\bfseries\csname L@\LC @code\endcsname}\else\Go{\LC-\Current}{\csname L@\LC @code\endcsname}\fi\hskip.5em\relax}\unskip}
\newcommand{\ReadHeader}{%
 \begingroup\normalfont\sffamily\footnotesize\color{Ink}\edef\Current{\TopID}%
 \vbox{\hbox to\textwidth{\Go{cover}{\bfseries Richard Dedekind}\quad\ifx\Current\@empty\else\UName{\Current}\fi
 \hfil\Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\qquad\LangCodes}\kern4pt\Rule}\endgroup}
\newcommand{\GuideHeader}{\vbox{\hbox to\textwidth{\normalfont\sffamily\footnotesize\color{Ink}\Go{cover}{\bfseries Richard Dedekind}\quad Editorial appendix\hfil
 \Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}}\kern4pt\Rule}}
\def\ps@reading{\def\@oddhead{\ReadHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\def\ps@guide{\def\@oddhead{\GuideHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\newlength{\PageCol}\newlength{\TitleCol}
\AtBeginDocument{\setlength{\TitleCol}{\dimexpr\linewidth-17mm\relax}\@for\LC:=\Languages\do{\addtolength{\TitleCol}{-\PageCol}}}
\newcommand{\THead}{\noindent\hbox to\linewidth{\sffamily\footnotesize\bfseries\color{Ink}Print\hfil\@for\LC:=\Languages\do{\makebox[\PageCol][r]{\csname L@\LC @code\endcsname}}}\par\vskip 6pt\Rule}
\newcommand{\ContentsFoot}{\vskip 12pt\par\noindent{\sffamily\small\Go{cover}{Title}\hfill\Go{list-1}{Contents}\hfill\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}\hfill\thepage}\par}
\newcommand{\PlacePrint}[5]{\csgappto{PrintSide@#4}{\put(192mm,\dimexpr#5sp-\paperheight\relax){%
 \makebox[13mm][l]{\normalfont\sffamily\footnotesize\Go{#1-f-#2-#3}{#3}}}}}
\AddToHook{shipout/foreground}{\csname PrintSide@\number\c@page\endcsname}
\newcommand{\NFolio}[2]{\AtKey{\Here-f-#1-#2}\pdfsavepos
 \begingroup\edef\X{\endgroup\noexpand\write\noexpand\@auxout{\string\PlacePrint{\Other}{#1}{#2}{\noexpand\number\noexpand\c@page}{\noexpand\number\noexpand\pdflastypos}}}\X}
\makeatother
\newcommand{\Example}[1]{\AtKey{\Here-example-#1}}
\input{dedekind}
\UnitName{de}{1}{Stetigkeit und irrationale Zahlen, Titel}
\UnitName{de}{2}{Stetigkeit und irrationale Zahlen, Vorwort}
\UnitName{de}{3}{Stetigkeit und irrationale Zahlen, \S.~1}
\UnitName{de}{4}{Stetigkeit und irrationale Zahlen, \S.~2}
\UnitName{de}{5}{Stetigkeit und irrationale Zahlen, \S.~3}
\UnitName{de}{6}{Stetigkeit und irrationale Zahlen, \S.~4}
\UnitName{de}{7}{Stetigkeit und irrationale Zahlen, \S.~5}
\UnitName{de}{8}{Stetigkeit und irrationale Zahlen, \S.~6}
\UnitName{de}{9}{Stetigkeit und irrationale Zahlen, \S.~7}
\UnitName{de}{10}{Was sind und was sollen die Zahlen? Titel}
\UnitName{de}{11}{Was sind und was sollen die Zahlen? Vorwort 1888}
\UnitName{de}{12}{Was sind und was sollen die Zahlen? Vorwort 1893}
\UnitName{de}{13}{Was sind und was sollen die Zahlen? Vorwort 1911}
\UnitName{de}{14}{Was sind und was sollen die Zahlen? \S.~1}
\UnitName{de}{15}{Was sind und was sollen die Zahlen? \S.~2}
\UnitName{de}{16}{Was sind und was sollen die Zahlen? \S.~3}
\UnitName{de}{17}{Was sind und was sollen die Zahlen? \S.~4}
\UnitName{de}{18}{Was sind und was sollen die Zahlen? \S.~5}
\UnitName{de}{19}{Was sind und was sollen die Zahlen? \S.~6}
\UnitName{de}{20}{Was sind und was sollen die Zahlen? \S.~7}
\UnitName{de}{21}{Was sind und was sollen die Zahlen? \S.~8}
\UnitName{de}{22}{Was sind und was sollen die Zahlen? \S.~9}
\UnitName{de}{23}{Was sind und was sollen die Zahlen? \S.~10}
\UnitName{de}{24}{Was sind und was sollen die Zahlen? \S.~11}
\UnitName{de}{25}{Was sind und was sollen die Zahlen? \S.~12}
\UnitName{de}{26}{Was sind und was sollen die Zahlen? \S.~13}
\UnitName{de}{27}{Was sind und was sollen die Zahlen? \S.~14}
\UnitName{de}{31}{Habilitationsrede, 1854}
\UnitName{de}{32}{Ähnliche Abbildung, 1887}
\UnitName{de}{33}{Zweite Definition des Endlichen, 1889}
\UnitName{de}{34}{Briefe an Lipschitz, 1876}
\UnitName{de}{35}{Briefe an Weber, 1876–1888}
\UnitName{de}{41}{Schreiben an Borchardt, 1877}
\UnitName{de}{40}{Erläuterungen zu Riemann, 1892}
\UnitName{en}{1}{Continuity and Irrational Numbers, Title}
\UnitName{en}{2}{Continuity and Irrational Numbers, Preface}
\UnitName{en}{3}{Continuity and Irrational Numbers, \S~1}
\UnitName{en}{4}{Continuity and Irrational Numbers, \S~2}
\UnitName{en}{5}{Continuity and Irrational Numbers, \S~3}
\UnitName{en}{6}{Continuity and Irrational Numbers, \S~4}
\UnitName{en}{7}{Continuity and Irrational Numbers, \S~5}
\UnitName{en}{8}{Continuity and Irrational Numbers, \S~6}
\UnitName{en}{9}{Continuity and Irrational Numbers, \S~7}
\UnitName{en}{10}{What are numbers and what should they be? Title}
\UnitName{en}{11}{What are numbers and what should they be? Preface 1888}
\UnitName{en}{12}{What are numbers and what should they be? Preface 1893}
\UnitName{en}{13}{What are numbers and what should they be? Preface 1911}
\UnitName{en}{14}{What are numbers and what should they be? \S~1}
\UnitName{en}{15}{What are numbers and what should they be? \S~2}
\UnitName{en}{16}{What are numbers and what should they be? \S~3}
\UnitName{en}{17}{What are numbers and what should they be? \S~4}
\UnitName{en}{18}{What are numbers and what should they be? \S~5}
\UnitName{en}{19}{What are numbers and what should they be? \S~6}
\UnitName{en}{20}{What are numbers and what should they be? \S~7}
\UnitName{en}{21}{What are numbers and what should they be? \S~8}
\UnitName{en}{22}{What are numbers and what should they be? \S~9}
\UnitName{en}{23}{What are numbers and what should they be? \S~10}
\UnitName{en}{24}{What are numbers and what should they be? \S~11}
\UnitName{en}{25}{What are numbers and what should they be? \S~12}
\UnitName{en}{26}{What are numbers and what should they be? \S~13}
\UnitName{en}{27}{What are numbers and what should they be? \S~14}
\UnitName{en}{31}{Habilitation lecture, 1854}
\UnitName{en}{32}{Similar mapping, 1887}
\UnitName{en}{33}{Second definition of the finite, 1889}
\UnitName{en}{34}{Letters to Lipschitz, 1876}
\UnitName{en}{35}{Letters to Weber, 1876–1888}
\UnitName{en}{41}{Letter to Borchardt, 1877}
\UnitName{en}{40}{Explanations of Riemann, 1892}

\begin{document}
\Drop{cover}{0}{Richard Dedekind}
\noindent\Series{READING EDITION IN TWO LANGUAGES}\hfill{\sffamily\small\color{Sea}1854 to 1892}\par
\vspace*{7mm}
\noindent{\LARGE\color{Ink}Richard Dedekind}\par
\vskip 6mm
\noindent{\fontsize{22}{27}\selectfont\color{Ink}\raggedright Stetigkeit und irrationale Zahlen\par}
\vskip 1.2mm
\noindent{\large\itshape\color{Ink}Continuity and Irrational Numbers\par}
\vskip 4.5mm
\noindent{\fontsize{22}{27}\selectfont\color{Ink}\raggedright Was sind und was sollen die Zahlen?\par}
\vskip 1.2mm
\noindent{\large\itshape\color{Ink}What are numbers and what should they be?\par}
\vskip 4.5mm
\noindent{\fontsize{15.5}{20}\selectfont\color{Ink}\raggedright mit der Habilitationsrede, zwei Stücken aus dem Nachlaß, Briefen an Lipschitz und Weber und zwei Arbeiten über elliptische Modulfunktionen\par}
\vskip 1.2mm
\noindent{\large\itshape\color{Ink}\raggedright with the habilitation lecture, two pieces from the papers he left, letters to Lipschitz and Weber, and two papers on elliptic modular functions\par}
\vskip 6mm\Rule\vskip 5mm
\noindent{\large The two works in which Dedekind founds arithmetic, whole, with what he said and wrote about them elsewhere. The lecture of 1854 is on the extension of concepts such as product and power. The proof of 1887 is that of the equivalence theorem for sets, and the piece of 1889 defines the finite without the natural numbers. In the letters he explains his theory of ideals, defends his cuts against the claim that Euclid had them already, and says why he does not take a number to be a class. Two papers on the elliptic modular functions close the volume. The letter to Borchardt of 1877 builds their theory without elliptic functions and introduces the function \(\eta\) that bears his name. The explanations of two fragments of Riemann, of 1892, introduce what are now called Dedekind sums.\par}
\vskip 6mm
\begingroup
\newcommand{\ReadingChoice}[3]{\par\vskip 7pt\noindent
 \Go{#1}{\hbox to\linewidth{\vbox{\hbox{\fontsize{19}{23}\selectfont #2}\kern 5pt\hbox{\large\color{Ink}#3}}\hfil\raisebox{10pt}{\large\sffamily PDF p.~\PageFor{#1}\enspace{\Large\(\longrightarrow\)}}}}\par\vskip 7pt\Rule}
\noindent\Series{READ THE TEXT}\par\vskip 6pt\Rule
\ReadingChoice{de-1}{Original text, AI-transcribed}{German, after the prints of 1872 to 1932}
\ReadingChoice{en-1}{English translation}{AI translation of all pieces}
\endgroup
\vskip 7mm
\noindent\begin{minipage}[t]{.49\linewidth}
\Series{CONTENTS}\par\vskip 7pt
\large\raggedright
\Go{list-1}{All pieces in both languages}\par\smallskip
\Go{en-31}{Lecture, posthumous pieces, letters}\par\smallskip
\Go{en-41}{Papers on modular functions}\par
\end{minipage}\hfill
\begin{minipage}[t]{.49\linewidth}
\Series{EDITORIAL APPENDIX}\par\vskip 7pt
\large\raggedright
\Go{glossary}{German–English glossary}\par\smallskip
\Go{symbols}{Notation}\par\smallskip
\Go{misprints}{Misprints of the prints}\par\smallskip
\Go{edition}{Text, sources and credits}\par
\end{minipage}\par
\vfill
\noindent\begin{minipage}{.91\linewidth}
\raggedright\small The letters at the top of a page lead to the same place in the other language. The numbers in the margin are the page numbers of the prints and lead to the same page in the other language. In the second work a number such as (\Go{en-art-44}{44}) leads to the article with that number.\par
\end{minipage}
\vskip 4mm\Rule\vskip 3mm
\noindent{\sffamily\small\color{Ink}Generated under the coordination of Floris Alderliefste}\par
\clearpage

\Drop{list-1}{0}{Contents}
\Banner{CONTENTS}{Works, papers and letters in both languages}
\begingroup\let\small\footnotesize
\THead
\DRow{1}{Stetigkeit und irrationale Zahlen}{Continuity and Irrational Numbers}
\URow{1}{3–7}{Titel, Widmung, Inhalt}{Title, dedication, contents}
\URow{2}{9–11}{Vorwort}{Preface}
\URow{3}{12–14}{\S.~1. Eigenschaften der rationalen Zahlen}{\S~1. Properties of the rational numbers}
\URow{4}{14–16}{\S.~2. Vergleichung der rationalen Zahlen mit den Puncten einer geraden Linie}{\S~2. Comparison of the rational numbers with the points of a straight line}
\URow{5}{16–19}{\S.~3. Stetigkeit der geraden Linie}{\S~3. Continuity of the straight line}
\URow{6}{19–24}{\S.~4. Schöpfung der irrationalen Zahlen}{\S~4. Creation of the irrational numbers}
\URow{7}{24–26}{\S.~5. Stetigkeit des Gebietes der reellen Zahlen}{\S~5. Continuity of the domain of the real numbers}
\URow{8}{26–29}{\S.~6. Rechnungen mit reellen Zahlen}{\S~6. Calculations with real numbers}
\URow{9}{29–31}{\S.~7. Infinitesimal-Analysis}{\S~7. Infinitesimal analysis}
\DRow{10}{Was sind und was sollen die Zahlen?}{What are numbers and what should they be?}
\URow{10}{III–V}{Titel, Widmung, Inhalt}{Title, dedication, contents}
\URow{11}{VII–XV}{Vorwort zur ersten Auflage (1888)}{Preface to the first edition (1888)}
\URow{12}{XVI–XVIII}{Vorwort zur zweiten Auflage (1893)}{Preface to the second edition (1893)}
\URow{13}{XVIII}{Vorwort zur dritten Auflage (1911)}{Preface to the third edition (1911)}
\URow{14}{1–5}{\S.~1. Systeme von Elementen}{\S~1. Systems of elements}
\URow{15}{6–8}{\S.~2. Abbildung eines Systems}{\S~2. Mapping of a system}
\URow{16}{8–10}{\S.~3. Aehnlichkeit einer Abbildung. Aehnliche Systeme}{\S~3. Similarity of a mapping. Similar systems}
\URow{17}{11–16}{\S.~4. Abbildung eines Systems in sich selbst}{\S~4. Mapping of a system into itself}
\URow{18}{17–20}{\S.~5. Das Endliche und Unendliche}{\S~5. The finite and the infinite}
\URow{19}{20–22}{\S.~6. Einfach unendliche Systeme. Reihe der natürlichen Zahlen}{\S~6. Simply infinite systems. Sequence of the natural numbers}
\URow{20}{22–31}{\S.~7. Größere und kleinere Zahlen}{\S~7. Greater and lesser numbers}
\URow{21}{31–33}{\S.~8. Endliche und unendliche Theile der Zahlenreihe}{\S~8. Finite and infinite parts of the number sequence}
\URow{22}{33–40}{\S.~9. Definition einer Abbildung der Zahlenreihe durch Induction}{\S~9. Definition of a mapping of the number sequence by induction}
\URow{23}{40–43}{\S.~10. Die Classe der einfach unendlichen Systeme}{\S~10. The class of simply infinite systems}
\URow{24}{43–47}{\S.~11. Addition der Zahlen}{\S~11. Addition of numbers}
\URow{25}{47–49}{\S.~12. Multiplication der Zahlen}{\S~12. Multiplication of numbers}
\URow{26}{49–50}{\S.~13. Potenzirung der Zahlen}{\S~13. Exponentiation of numbers}
\URow{27}{51–58}{\S.~14. Anzahl der Elemente eines endlichen Systems}{\S~14. Number of the elements of a finite system}
\DRow{31}{Vortrag, Nachlaß und Briefe}{Lecture, posthumous pieces and letters}
\URow{31}{428–438}{Über die Einführung neuer Funktionen in der Mathematik. Habilitationsrede (1854)}{On the introduction of new functions in mathematics. Habilitation lecture (1854)}
\URow{32}{447–448}{Ähnliche (deutliche) Abbildung und ähnliche Systeme (1887)}{Similar (distinct) mapping and similar systems (1887)}
\URow{33}{450–460}{Zweite Definition des Endlichen und Unendlichen (1889)}{Second definition of the finite and the infinite (1889)}
\URow{34}{464–482}{Aus Briefen an R. Lipschitz (1876)}{From letters to R. Lipschitz (1876)}
\URow{35}{483–490}{Aus Briefen an H. Weber (1876–1888)}{From letters to H. Weber (1876–1888)}
\DRow{41}{Elliptische Modulfunktionen}{Elliptic modular functions}
\URow{41}{265–292}{Schreiben an Borchardt über die Theorie der elliptischen Modulfunktionen (1877)}{Letter to Borchardt on the theory of the elliptic modular functions (1877)}
\URow{40}{466–478}{Erläuterungen zu zwei Fragmenten von Riemann (1892)}{Explanations of two fragments of Riemann (1892)}
\par\endgroup
\ContentsFoot\clearpage

\pagestyle{reading}
\begingroup\EnterLanguage{de}{en}{German}{English}
\bookmark[dest=Dedekind-Zahlen-de-1,level=0]{AI-transcribed original text}
\selectlanguage{german}\frenchspacing
\clearpage\bookmark[dest=Dedekind-Zahlen-de-1,level=1]{Stetigkeit und irrationale Zahlen}\setcounter{footnote}{0}
\PaperStart{1}{2}{Titel, Widmung, Inhalt}{1}
\NFolio{S}{3}\BookTitle{Stetigkeit\\{\normalsize und}\\irrationale Zahlen.}{Von}{Richard Dedekind,}{Professor der höheren Mathematik am Collegium Carolinum zu Braunschweig.}{}{Braunschweig,\\Druck und Verlag von Friedrich Vieweg und Sohn.}{1872.}

\Verso{Die Herausgabe einer Uebersetzung in französischer und englischer Sprache, sowie in anderen modernen Sprachen wird vorbehalten.}

\NFolio{S}{5}\Dedication{\DL{Seinem geliebten Vater,}\DL{dem}\DL{Geh. Hofrath, Professor, Dr. jur.}\DN{Julius Levin Ulrich Dedekind}\DL{in}\DL{Braunschweig}\DL{bei}\DL{Gelegenheit seines funfzigjährigen Amts-Jubiläums}\DL{am 26. April 1872}\DL{gewidmet.}}

\NFolio{S}{7}\TocHead{Inhalt.\Sic{inhalt}}{Seite}
\TocEntry{2}{S-9}{Vorwort}{1}
\TocEntry{3}{S-12}{\Sec{3}{\S.~1}. Eigenschaften der rationalen Zahlen}{4}
\TocEntry{4}{S-14}{\Sec{4}{\S.~2}. Vergleichung der rationalen Zahlen mit den Puncten einer geraden Linie}{6}
\TocEntry{5}{S-16}{\Sec{5}{\S.~3}. Stetigkeit der geraden Linie}{8}
\TocEntry{6}{S-19}{\Sec{6}{\S.~4}. Schöpfung der irrationalen Zahlen}{11}
\TocEntry{7}{S-24}{\Sec{7}{\S.~5}. Stetigkeit des Gebietes der reellen Zahlen}{16}
\TocEntry{8}{S-26}{\Sec{8}{\S.~6}. Rechnungen mit reellen Zahlen}{18}
\TocEntry{9}{S-29}{\Sec{9}{\S.~7}. Infinitesimal-Analysis}{21}

\PaperStart{2}{2}{Vorwort}{1}
\NFolio{S}{9}\PTitle{Vorwort}

Die Betrachtungen, welche den Gegenstand dieser kleinen Schrift bilden, stammen aus dem Herbst des Jahres 1858. Ich befand mich damals als Professor am eidgenössischen Polytechnicum zu Zürich zum ersten Male in der Lage, die Elemente der Differentialrechnung vortragen zu müssen, und fühlte dabei empfindlicher als jemals früher den Mangel einer wirklich wissenschaftlichen Begründung der Arithmetik. Bei dem Begriffe der Annäherung einer \Example{43}veränderlichen \Example{42}Größe an einen festen Grenzwerth und namentlich bei dem Beweise des Satzes, daß jede Größe, welche beständig, aber nicht über alle Grenzen wächst, sich gewiß einem Grenzwerth nähern muß, nahm ich meine Zuflucht zu geometrischen Evidenzen. Auch jetzt halte ich ein solches Heranziehen geometrischer Anschauung bei dem ersten Unterrichte in der Differentialrechnung vom didaktischen Standpuncte aus für außerordentlich nützlich, ja unentbehrlich, wenn man nicht gar zu viel Zeit verlieren will. Aber daß diese Art der Einführung in die Differentialrechnung keinen Anspruch auf Wissenschaftlichkeit machen kann, wird wohl Niemand leugnen. Für mich war damals dies Gefühl der Unbefriedigung ein so überwältigendes, daß ich den festen \NFolio{S}{10}Entschluß faßte, so lange nachzudenken, bis ich eine rein arithmetische und völlig strenge Begründung der \Example{53}Principien der Infinitesimalanalysis gefunden haben würde. Man sagt so häufig, die Differentialrechnung beschäftige sich mit den stetigen Größen, und doch wird nirgends eine Erklärung von dieser Stetigkeit gegeben, und auch die strengsten Darstellungen der Differentialrechnung gründen ihre Beweise nicht auf die Stetigkeit, sondern sie appelliren entweder mit mehr oder weniger Bewußtsein an geometrische, oder durch die Geometrie veranlaßte Vorstellungen, oder aber sie stützen sich auf solche Sätze, welche selbst nie rein arithmetisch bewiesen sind. Zu diesen gehört z.~B. der oben erwähnte Satz, und eine genauere Untersuchung überzeugte mich, daß dieser, oder auch jeder mit ihm äquivalente Satz gewissermaßen als ein hinreichendes Fundament für die Infinitesimalanalysis angesehen werden kann. Es kam nur noch darauf an, seinen eigentlichen Ursprung in den Elementen der Arithmetik zu entdecken und hiermit zugleich eine wirkliche Definition von dem Wesen der Stetigkeit zu gewinnen. Dies gelang mir am 24. November 1858, und wenige Tage darauf theilte ich das Ergebniß meines Nachdenkens meinem theuren Freunde \Name{Durège} mit, was zu einer langen und lebhaften Unterhaltung führte. Später habe ich wohl dem einen oder andern meiner Schüler diese Gedanken über eine wissenschaftliche Begründung der Arithmetik auseinandergesetzt, auch hier in Braunschweig in dem wissenschaftlichen Verein der Professoren einen Vortrag über diesen Gegenstand gehalten, aber zu einer eigentlichen Publication konnte ich mich nicht recht entschließen, weil erstens die Darstellung nicht ganz leicht, und weil außerdem die Sache selbst so wenig fruchtbar ist. Indessen hatte ich doch schon halb und halb daran gedacht, dieses Thema zum Gegenstande dieser Gelegenheitsschrift zu wählen, als vor wenigen Tagen, am 14. März, die Abhandlung: „Die Elemente der Functionenlehre.“ Von E.~\Name{Heine}. (\Name{Crelle's} Journal, Bd.~74) durch die Güte ihres hochverehrten Verfassers in meine Hände gelangte und mich in meinem Entschlusse \NFolio{S}{11}bestärkte. Dem Wesen nach stimme ich zwar vollständig mit dem Inhalte dieser Schrift überein, wie es ja nicht anders sein kann, aber ich will freimüthig gestehen, daß meine Darstellung mir der Form nach einfacher zu sein und den eigentlichen Kernpunct präciser hervorzuheben scheint. Und während ich an diesem Vorwort schreibe (20. März 1872), erhalte ich die interessante Abhandlung: „Ueber die Ausdehnung eines Satzes aus der Theorie der trigonometrischen Reihen.“ Von G.~\Name{Cantor}. (Math. Annalen von \Name{Clebsch} und \Name{Neumann}, Bd.~5), für welche ich dem scharfsinnigen Verfasser meinen besten Dank sage. Wie ich bei raschem Durchlesen finde, so stimmt das Axiom in \S.~2 derselben, abgesehen von der äußeren Form der Einkleidung, vollständig mit Dem überein, was ich unten in \Sec{5}{\S.~3} als das Wesen der Stetigkeit bezeichne. Welchen Nutzen aber die, wenn auch nur begriffliche Unterscheidung von reellen Zahlgrößen noch höherer Art gewähren wird, vermag ich gerade nach meiner Auffassung des in sich vollkommenen reellen Zahlgebietes noch nicht zu erkennen.

\PaperStart{3}{2}{§ 1. Eigenschaften der rationalen Zahlen}{1}
\NFolio{S}{12}\ParTitle{1}{Eigenschaften der rationalen Zahlen.}

Die Entwicklung der Arithmetik der rationalen Zahlen wird hier zwar vorausgesetzt, doch halte ich es für gut, einige Hauptmomente ohne Discussion hervorzuheben, nur um den Standpunct von vornherein zu bezeichnen, den ich im Folgenden einnehme. Ich sehe die ganze Arithmetik als eine nothwendige oder wenigstens natürliche Folge des einfachsten arithmetischen Actes, des Zählens, an, und das Zählen selbst ist nichts Anderes als die successive Schöpfung der unendlichen Reihe der positiven ganzen Zahlen, in welcher jedes Individuum durch das unmittelbar vorhergehende definirt wird; der einfachste Act ist der Uebergang von einem schon erschaffenen Individuum zu dem darauf folgenden neu zu erschaffenden. Die Kette dieser Zahlen bildet an sich schon ein überaus nützliches Hülfsmittel für den menschlichen Geist, und sie bietet einen unerschöpflichen Reichthum an merkwürdigen Gesetzen dar, zu welchen man durch die Einführung der vier arithmetischen Grundoperationen gelangt. Die Addition ist die Zusammenfassung einer beliebigen Wiederholung des obigen einfachsten Actes zu einem einzigen Acte, und aus ihr entspringt auf dieselbe Weise die Multiplication. Während diese beiden Operationen stets ausführbar sind, zeigen die umgekehrten Operationen, die Subtraction und Division, nur eine beschränkte Zulässigkeit. Welches nun \NFolio{S}{13}auch die nächste Veranlassung gewesen sein mag, welche Vergleichungen oder Analogieen mit Erfahrungen, Anschauungen dazu geführt haben mögen, bleibe dahin gestellt; genug, gerade diese Beschränktheit in der Ausführbarkeit der indirecten Operationen ist jedesmal die eigentliche Ursache eines neuen Schöpfungsactes geworden; so sind die negativen und gebrochenen Zahlen durch den menschlichen Geist erschaffen, und es ist in dem System aller rationalen Zahlen ein Instrument von unendlich viel größerer Vollkommenheit gewonnen. Dieses System, welches ich mit $R$ bezeichnen will, besitzt vor allen Dingen eine Vollständigkeit und Abgeschlossenheit, welche ich an einem andern Orte\Fn{Vorlesungen über Zahlentheorie von P.~G. \Name{Lejeune Dirichlet}. Zweite Auflage. \S.~159.} als Merkmal eines \Example{101}\emph{Zahlkörpers} bezeichnet habe, und welche darin besteht, daß die vier Grundoperationen mit je zwei Individuen in $R$ stets ausführbar sind, d.~h. daß das Resultat derselben stets wieder ein bestimmtes Individuum in $R$ ist, wenn man den einzigen Fall der Division durch die Zahl Null ausnimmt.

Für unsern nächsten Zweck ist aber noch wichtiger eine andere Eigenschaft des Systems $R$, welche man dahin aussprechen kann, daß das System $R$ \Example{96}ein wohlgeordnetes, nach zwei entgegengesetzten Seiten hin \Example{33}unendliches Gebiet von einer Dimension bildet. Was damit gemeint sein soll, ist durch die Wahl der Ausdrücke, welche geometrischen Vorstellungen entlehnt sind, hinreichend angedeutet; um so nothwendiger ist es, die entsprechenden rein arithmetischen Eigenthümlichkeiten hervorzuheben, damit es auch nicht einmal den Anschein behält, als bedürfte die Arithmetik solcher ihr fremden Vorstellungen.

Soll ausgedrückt werden, daß die Zeichen $a$ und $b$ eine und dieselbe rationale Zahl bedeuten, so setzt man sowohl $a=b$ wie $b=a$. Die Verschiedenheit zweier rationalen Zahlen $a,b$ zeigt sich darin, daß die Differenz $a-b$ entweder einen positiven oder einen negativen Werth hat. Im ersten Fall heißt $a$ \emph{größer} als $b$, $b$ \emph{kleiner} als $a$, was auch durch die Zeichen $a>b$, $b<a$ \NFolio{S}{14}angedeutet wird.\Fn{Es ist also im Folgenden immer das sogenannte „algebraische“ größer und kleiner Sein gemeint, wenn nicht das Wort „absolut“ hinzugefügt wird.} Da im zweiten Fall $b-a$ einen positiven Werth hat, so ist $b>a$, $a<b$. Hinsichtlich dieser doppelten Möglichkeit in der Art der Verschiedenheit gelten nun folgende Gesetze.

I. Ist $a>b$, und $b>c$, so ist $a>c$. Wir wollen jedesmal, wenn $a,c$ zwei verschiedene (oder ungleiche) Zahlen sind, und wenn $b$ größer als die eine, kleiner als die andere ist, ohne Scheu vor dem Anklang an geometrische Vorstellungen dies kurz so ausdrücken: $b$ liegt zwischen den beiden Zahlen $a,c$.

II. Sind $a,c$ zwei verschiedene Zahlen, so giebt es immer unendlich viele verschiedene Zahlen $b$, welche zwischen $a,c$ liegen.

III. Ist $a$ eine bestimmte Zahl, so zerfallen alle Zahlen des Systems $R$ \Example{13}in zwei Classen, $A_1$ und $A_2$, deren jede unendlich viele Individuen enthält; die erste Classe $A_1$ umfaßt alle Zahlen $a_1$, welche $<a$ sind, die zweite Classe $A_2$ umfaßt alle Zahlen $a_2$, welche $>a$ sind; die Zahl $a$ selbst kann nach Belieben der ersten oder der zweiten Classe zugetheilt werden, und sie ist dann entsprechend die größte Zahl der ersten oder die kleinste Zahl der zweiten Classe. In jedem Fall \Example{102}ist die Zerlegung des Systems $R$ in die beiden Classen $A_1,A_2$ von der Art, daß jede Zahl der ersten Classe $A_1$ kleiner als jede Zahl der zweiten Classe $A_2$ ist.

\PaperStart{4}{2}{§ 2. Vergleichung der rationalen Zahlen mit den Puncten einer geraden Linie}{0}
\ParTitle{2}{Vergleichung der rationalen Zahlen mit den Puncten einer geraden Linie.}

Die soeben hervorgehobenen Eigenschaften der rationalen Zahlen erinnern an die gegenseitigen Lagenbeziehungen zwischen den \Example{72}Puncten einer geraden Linie $L$. Werden die beiden in ihr existirenden entgegengesetzten Richtungen durch „rechts“ und „links“ \NFolio{S}{15}unterschieden, und sind $p,q$ zwei verschiedene Puncte, so liegt entweder $p$ rechts von $q$, und gleichzeitig $q$ links von $p$, oder umgekehrt, es liegt $q$ rechts von $p$, und gleichzeitig $p$ links von $q$. Ein dritter Fall ist unmöglich, wenn $p,q$ wirklich verschiedene Puncte sind. Hinsichtlich dieser Lagenverschiedenheit bestehen folgende Gesetze.

I. Liegt $p$ rechts von $q$, und $q$ wieder rechts von $r$, so liegt auch $p$ rechts von $r$; und man sagt, daß $q$ zwischen den Puncten $p$ und $r$ liegt.

II. Sind $p,r$ zwei verschiedene Puncte, so giebt es immer unendlich viele Puncte $q$, welche zwischen $p$ und $r$ liegen.

III. Ist $p$ ein bestimmter Punct in $L$, so zerfallen alle Puncte in $L$ in zwei Classen, $P_1,P_2$, deren jede unendlich viele Individuen enthält; die erste Classe $P_1$ umfaßt alle die Puncte $p_1$, welche links von $p$ liegen, und die zweite Classe $P_2$ umfaßt alle die Puncte $p_2$, welche rechts von $p$ liegen; der Punct $p$ selbst kann nach Belieben der ersten oder der zweiten Classe zugetheilt werden. In jedem Fall ist die Zerlegung der Geraden $L$ in die beiden Classen oder Stücke $P_1,P_2$ von der Art, daß jeder Punct der ersten Classe $P_1$ links von jedem Puncte der zweiten Classe $P_2$ liegt.

Diese Analogie zwischen den rationalen Zahlen und den Puncten einer Geraden wird bekanntlich zu einem wirklichen Zusammenhange, wenn in der Geraden ein bestimmter Anfangspunct oder Nullpunct $o$ und eine bestimmte Längeneinheit zur Ausmessung der Strecken gewählt wird. Mit Hülfe der letztern kann für jede rationale Zahl $a$ eine entsprechende Länge construirt werden, und trägt man dieselbe von dem Puncte $o$ aus nach rechts oder links auf der Geraden ab, je nachdem $a$ positiv oder negativ ist, so gewinnt man einen bestimmten Endpunct $p$, welcher als der der Zahl $a$ entsprechende Punct bezeichnet werden kann; der rationalen Zahl Null entspricht der Punct $o$. Auf diese Weise entspricht jeder rationalen Zahl $a$, d.~h. jedem Individuum in $R$, ein und nur ein Punct $p$, d.~h. ein Indiduum\Sic{indid} in $L$. Entsprechen den beiden Zahlen $a,b$ resp. die beiden \NFolio{S}{16}Puncte $p,q$, und ist $a>b$, so liegt $p$ rechts von $q$. Den Gesetzen I, II, III des vorigen Paragraphen entsprechen vollständig die Gesetze I, II, III des jetzigen.

\PaperStart{5}{2}{§ 3. Stetigkeit der geraden Linie}{0}
\ParTitle{3}{Stetigkeit der geraden Linie.}

Von der größten Wichtigkeit ist nun aber die Thatsache, daß es in der Geraden $L$ unendlich viele Puncte giebt, welche keiner rationalen Zahl entsprechen. Entspricht nämlich der Punct $p$ der rationalen Zahl $a$, so ist bekanntlich die Länge $op$ commensurabel mit der bei der Construction benutzten unabänderlichen Längeneinheit, d.~h. es giebt eine dritte Länge, ein sogenanntes gemeinschaftliches Maß, von welcher diese beiden Längen ganze Vielfache sind. Aber schon die alten Griechen haben gewußt und bewiesen, daß es Längen giebt, welche mit einer gegebenen Längeneinheit incommensurabel sind, z.~B. die Diagonale des Quadrates, dessen Seite die Längeneinheit ist. Trägt man eine solche Länge von dem Puncte $o$ aus auf der Geraden ab, so erhält man einen Endpunct, welcher keiner rationalen Zahl entspricht. Da sich ferner leicht beweisen läßt, daß es unendlich viele Längen giebt, welche mit der Längeneinheit incommensurabel sind, so können wir behaupten: Die Gerade $L$ ist unendlich viel reicher an Punct-Individuen, als das Gebiet $R$ der rationalen Zahlen an Zahl-Individuen.

Will man nun, was doch der Wunsch ist, alle Erscheinungen in der Geraden auch arithmetisch verfolgen, so reichen dazu die rationalen Zahlen nicht aus, und es wird daher unumgänglich nothwendig, das Instrument $R$, welches durch die Schöpfung der rationalen Zahlen construirt war, wesentlich zu verfeinern durch eine Schöpfung von neuen Zahlen der Art, daß das Gebiet der Zahlen dieselbe Vollständigkeit oder, wie wir gleich sagen wollen, \Example{80}dieselbe \emph{Stetigkeit} gewinnt, wie die gerade Linie.

\NFolio{S}{17}Die bisherigen Betrachtungen sind Allen so bekannt und geläufig, daß Viele ihre Wiederholung für sehr überflüssig erachten werden. Dennoch hielt ich diese Recapitulation für nothwendig, um die Hauptfrage gehörig vorzubereiten. Die bisher übliche Einführung der irrationalen Zahlen knüpft nämlich geradezu an den Begriff der extensiven Größen an~--- welcher aber selbst nirgends streng definirt wird~--- und erklärt die Zahl als das Resultat der Messung einer solchen Größe durch eine zweite gleichartige.\Fn{Der scheinbare Vorzug der Allgemeinheit dieser Definition der Zahl schwindet sofort dahin, wenn man an die complexen Zahlen denkt. Nach meiner Auffassung kann umgekehrt der Begriff des Verhältnisses zwischen zwei \Example{39}gleichartigen Größen erst dann klar entwickelt werden, wenn die irrationalen Zahlen schon eingeführt sind.} Statt dessen fordere ich, daß die Arithmetik sich aus sich selbst heraus entwickeln soll. Daß solche Anknüpfungen an nicht arithmetische Vorstellungen die nächste Veranlassung zur Erweiterung des Zahlbegriffs gegeben haben, mag im Allgemeinen zugegeben werden (doch ist dies bei der Einführung der complexen Zahlen entschieden nicht der Fall gewesen); aber hierin liegt ganz gewiß kein Grund, diese fremdartigen Betrachtungen selbst in die Arithmetik, in die Wissenschaft von den Zahlen aufzunehmen. Sowie die negativen und gebrochenen rationalen Zahlen durch eine freie Schöpfung hergestellt, und wie die Gesetze der Rechnungen mit diesen Zahlen auf die Gesetze der Rechnungen mit ganzen positiven Zahlen zurückgeführt werden müssen und können, ebenso hat man dahin zu streben, daß auch die irrationalen Zahlen durch die rationalen Zahlen allein vollständig definirt werden. Nur das Wie? bleibt die Frage.

Die obige Vergleichung des Gebietes $R$ der rationalen Zahlen mit einer Geraden hat zu der Erkenntniß der Lückenhaftigkeit, Unvollständigkeit oder Unstetigkeit des ersteren geführt, während wir der Geraden Vollständigkeit, Lückenlosigkeit oder Stetigkeit zuschreiben. Worin besteht denn nun eigentlich diese Stetigkeit? In der Beantwortung dieser Frage muß Alles enthalten sein, und nur durch sie \NFolio{S}{18}wird man eine wissenschaftliche Grundlage für die Untersuchung \emph{aller} stetigen Gebiete gewinnen. Mit vagen Reden über den ununterbrochenen Zusammenhang in den kleinsten Theilen ist natürlich Nichts erreicht; es kommt darauf an, ein präcises Merkmal der Stetigkeit anzugeben, welches als Basis für wirkliche Deductionen gebraucht werden kann. Lange Zeit habe ich vergeblich darüber nachgedacht, aber endlich fand ich, was ich suchte. Dieser Fund wird von verschiedenen Personen vielleicht verschieden beurtheilt werden, doch glaube ich, daß die Meisten seinen Inhalt sehr trivial finden werden. Er besteht im Folgenden. Im vorigen Paragraphen ist darauf aufmerksam gemacht, daß jeder Punct $p$ der Geraden eine Zerlegung derselben in zwei Stücke von der Art hervorbringt, daß jeder Punct des einen Stückes links von jedem Puncte des andern liegt. Ich finde nun das Wesen der Stetigkeit in der Umkehrung, also in dem folgenden Principe:

„Zerfallen alle Puncte der Geraden in zwei Classen von der Art, daß jeder Punct der ersten Classe links von jedem Puncte der zweiten Classe liegt, so existirt ein und nur ein Punct, welcher diese Eintheilung aller Puncte in zwei Classen, diese Zerschneidung der Geraden in zwei Stücke hervorbringt.“

Wie schon gesagt, glaube ich nicht zu irren, wenn ich annehme, daß Jedermann die Wahrheit dieser Behauptung sofort zugeben wird; die meisten meiner Leser werden sehr enttäuscht sein zu vernehmen, daß durch diese Trivialität das Geheimniß der Stetigkeit enthüllt sein soll. Dazu bemerke ich Folgendes. Es ist mir sehr lieb, wenn Jedermann das obige Princip so einleuchtend findet und so übereinstimmend mit seinen Vorstellungen von einer Linie; denn ich bin außer Stande, irgend einen Beweis für seine Richtigkeit beizubringen, und Niemand ist dazu im Stande. Die Annahme dieser Eigenschaft der Linie ist nichts als ein Axiom, durch welches wir erst der Linie ihre Stetigkeit zuerkennen, durch welches wir die Stetigkeit in die Linie hineindenken. Hat überhaupt der Raum eine reale Existenz, \NFolio{S}{19}so braucht er doch \emph{nicht} nothwendig stetig zu sein; unzählige seiner Eigenschaften würden dieselben bleiben, wenn er auch unstetig wäre. Und wüßten wir gewiß, daß der Raum unstetig wäre, so könnte uns doch wieder Nichts hindern, falls es uns beliebte, ihn durch Ausfüllung seiner Lücken in Gedanken zu einem stetigen zu machen; diese Ausfüllung würde aber in einer Schöpfung von neuen Punct-Individuen bestehen und dem obigen Principe gemäß auszuführen sein.

\PaperStart{6}{2}{§ 4. Schöpfung der irrationalen Zahlen}{0}
\ParTitle{4}{Schöpfung der irrationalen Zahlen.}

Durch die letzten Worte ist schon hinreichend angedeutet, auf welche Art das unstetige Gebiet $R$ der rationalen Zahlen zu einem stetigen vervollständigt werden muß. In \Sec{3}{\S.~1} ist hervorgehoben (III), daß jede rationale Zahl $a$ eine Zerlegung des Systems $R$ in zwei Classen $A_1,A_2$ von der Art hervorbringt, daß jede Zahl $a_1$ der ersten Classe $A_1$ kleiner ist, als jede Zahl $a_2$ der zweiten Classe $A_2$; die Zahl $a$ ist entweder die größte Zahl der Classe $A_1$, oder die kleinste Zahl der Classe $A_2$. Ist nun irgend eine Eintheilung des Systems $R$ in zwei Classen $A_1,A_2$ gegeben, welche nur \emph{die} charakteristische Eigenschaft besitzt, daß jede Zahl $a_1$ in $A_1$ kleiner ist, als jede Zahl $a_2$ in $A_2$, so wollen wir der Kürze halber eine solche Eintheilung einen \Example{78}\emph{Schnitt} nennen und mit $(A_1,A_2)$ bezeichnen. Wir können dann sagen, daß jede rationale Zahl $a$ einen Schnitt oder eigentlich zwei Schnitte hervorbringt, welche wir aber nicht als wesentlich verschieden ansehen wollen; dieser Schnitt hat \emph{außerdem} die Eigenschaft, daß entweder unter den Zahlen der ersten Classe eine größte, oder unter den Zahlen der zweiten Classe eine kleinste existirt. Und umgekehrt, besitzt ein Schnitt auch diese Eigenschaft, so wird er durch diese größte oder kleinste rationale Zahl hervorgebracht.

\NFolio{S}{20}Aber man überzeugt sich leicht, daß auch unendlich viele Schnitte existiren, welche nicht durch rationale Zahlen hervorgebracht werden. Das nächstliegende Beispiel ist folgendes.

Es sei $D$ eine positive ganze Zahl, aber nicht das Quadrat einer ganzen Zahl, so giebt es eine positive ganze Zahl $\lambda$ von der Art, daß
\[
\lambda^2<D<(\lambda+1)^2
\]
wird.

Nimmt man in die zweite Classe $A_2$ jede positive rationale Zahl $a_2$ auf, deren Quadrat $>D$ ist, in die erste Classe $A_1$ aber alle anderen rationalen Zahlen $a_1$, so bildet diese Eintheilung einen Schnitt $(A_1,A_2)$, d.~h. jede Zahl $a_1$ ist kleiner als jede Zahl $a_2$. Ist nämlich $a_1=0$ oder negativ, so ist $a_1$ schon aus diesem Grunde kleiner als jede Zahl $a_2$, weil diese zufolge der Definition positiv ist; ist aber $a_1$ positiv, so ist ihr Quadrat $\leqq D$, und folglich ist $a_1$ kleiner als jede positive Zahl $a_2$, deren Quadrat $>D$ ist.

Dieser Schnitt wird aber durch keine rationale Zahl hervorgebracht. Um dies zu beweisen, muß vor Allem gezeigt werden, daß es keine rationale Zahl giebt, deren Quadrat $=D$ ist. Obgleich dies aus den ersten Elementen der Zahlentheorie bekannt ist, so mag doch hier der folgende indirecte Beweis Platz finden. Giebt es eine rationale Zahl, deren Quadrat $=D$ ist, so giebt es auch zwei positive ganze Zahlen $t,u$, welche der Gleichung
\[
t^2-Du^2=0
\]
genügen, und man darf annehmen, daß $u$ die \emph{kleinste} positive ganze Zahl ist, welche die Eigenschaft besitzt, daß ihr Quadrat durch Multiplication mit $D$ in das Quadrat einer ganzen Zahl $t$ verwandelt wird. Da nun offenbar
\[
\lambda u<t<(\lambda+1)u
\]
ist, so wird die Zahl
\[
u'=t-\lambda u
\]
eine positive ganze Zahl, und zwar \emph{kleiner} als $u$. Setzt man ferner \NFolio{S}{21}
\[
t'=Du-\lambda t,
\]
so wird $t'$ ebenfalls eine positive ganze Zahl, und es ergiebt sich
\[
t'^2-Du'^2=(\lambda^2-D)(t^2-Du^2)=0,
\]
was mit der Annahme über $u$ im Widerspruch steht.

Mithin ist das Quadrat einer jeden rationalen Zahl $x$ entweder $<D$ oder $>D$. Hieraus folgt nun leicht, daß es weder in der Classe $A_1$ eine größte, noch in der Classe $A_2$ eine kleinste Zahl giebt. Setzt man nämlich
\[
y=\frac{x(x^2+3D)}{3x^2+D},
\]
so ist
\[
y-x=\frac{2x(D-x^2)}{3x^2+D}
\]
und
\[
y^2-D=\frac{(x^2-D)^3}{(3x^2+D)^2}.
\]
Nimmt man hierin für $x$ eine positive Zahl aus der Classe $A_1$, so ist $x^2<D$, und folglich wird $y>x$, und $y^2<D$, also gehört $y$ ebenfalls der Classe $A_1$ an. Setzt man aber für $x$ eine Zahl aus der Classe $A_2$, so ist $x^2>D$, und folglich wird $y<x$, $y>0$, und $y^2>D$, also gehört $y$ ebenfalls der Classe $A_2$ an. Dieser Schnitt wird daher durch keine rationale Zahl hervorgebracht.

In dieser Eigenschaft, daß nicht alle Schnitte durch rationale Zahlen hervorgebracht werden, besteht die Unvollständigkeit oder Unstetigkeit des Gebietes $R$ aller rationalen Zahlen.

Jedesmal nun, wenn ein Schnitt $(A_1,A_2)$ vorliegt, welcher durch keine rationale Zahl hervorgebracht wird, so \emph{erschaffen} wir eine neue, eine \Example{55}\emph{irrationale} Zahl $\alpha$, welche wir als durch diesen Schnitt $(A_1,A_2)$ vollständig definirt ansehen; wir werden sagen, daß die Zahl $\alpha$ diesem Schnitt entspricht, oder daß sie diesen Schnitt hervorbringt. Es entspricht also von jetzt ab jedem bestimmten Schnitt eine und nur eine bestimmte rationale oder irrationale Zahl, und \NFolio{S}{22}wir sehen zwei Zahlen stets und nur dann als \emph{verschieden} oder \emph{ungleich} an, wenn sie wesentlich verschiedenen Schnitten entsprechen.

Um nun eine Grundlage für die Anordnung aller \Example{74}\emph{reellen}, d.~h. aller rationalen und irrationalen Zahlen zu gewinnen, müssen wir zunächst die Beziehungen zwischen irgend zwei Schnitten $(A_1,A_2)$ und $(B_1,B_2)$ untersuchen, welche durch irgend zwei Zahlen $\alpha$ und $\beta$ hervorgebracht werden. Offenbar ist ein Schnitt $(A_1,A_2)$ schon vollständig gegeben, wenn eine der beiden Classen, z.~B. die erste $A_1$ bekannt ist, weil die zweite $A_2$ aus allen nicht in $A_1$ enthaltenen rationalen Zahlen besteht, und die charakteristische Eigenschaft einer solchen ersten Classe $A_1$ liegt darin, daß sie, wenn die Zahl $a_1$ in ihr enthalten ist, auch alle kleineren Zahlen als $a_1$ enthält. Vergleicht man nun zwei solche erste Classen $A_1,B_1$ mit einander, so kann es 1) sein, daß sie vollständig identisch sind, d.~h., daß jede in $A_1$ enthaltene Zahl $a_1$ auch in $B_1$, und daß jede in $B_1$ enthaltene Zahl $b_1$ auch in $A_1$ enthalten ist. In diesem Falle ist dann nothwendig auch $A_2$ identisch mit $B_2$, die beiden Schnitte sind vollständig identisch, was wir in Zeichen durch $\alpha=\beta$ oder $\beta=\alpha$ andeuten.

Sind aber die beiden Classen $A_1,B_1$ nicht identisch, so giebt es in der einen, z.~B. in $A_1$ eine Zahl $a_1'=b_2'$, welche nicht in der andern $B_1$ enthalten ist, und welche sich folglich in $B_2$ vorfindet; mithin sind gewiß alle in $B_1$ enthaltenen Zahlen $b_1$ kleiner als diese Zahl $a_1'=b_2'$, und folglich sind alle Zahlen $b_1$ auch in $A_1$ enthalten.

Ist nun 2) diese Zahl $a_1'$ die einzige in $A_1$, welche nicht in $B_1$ enthalten ist, so ist jede andere in $A_1$ enthaltene Zahl $a_1$ in $B_1$ enthalten, und folglich kleiner als $a_1'$, d.~h. $a_1'$ ist die größte unter allen Zahlen $a_1$, mithin wird der Schnitt $(A_1,A_2)$ durch die rationale Zahl $\alpha=a_1'=b_2'$ hervorgebracht. Von dem anderen Schnitte $(B_1,B_2)$ wissen wir schon, daß alle Zahlen $b_1$ in $B_1$ auch in $A_1$ enthalten und kleiner als die Zahl $a_1'=b_2'$ sind, welche in $B_2$ enthalten ist; jede andere in $B_2$ enthaltene Zahl $b_2$ muß aber größer \NFolio{S}{23}als $b_2'$ sein, weil sie sonst auch kleiner als $a_1'$, also in $A_1$ und folglich auch in $B_1$ enthalten wäre; mithin ist $b_2'$ die kleinste unter allen in $B_2$ enthaltenen Zahlen, und folglich wird auch der Schnitt $(B_1,B_2)$ durch dieselbe rationale Zahl $\beta=b_2'=a_1'=\alpha$ hervorgebracht. Die beiden Schnitte sind daher nur unwesentlich verschieden.

Giebt es aber 3) in $A_1$ wenigstens zwei verschiedene Zahlen $a_1'=b_2'$ und $a_1''=b_2''$, welche nicht in $B_1$ enthalten sind, so giebt es deren auch unendlich viele, weil alle die unendlich vielen zwischen $a_1'$ und $a_1''$ liegenden Zahlen (\Sec{3}{\S.~1}. II.) offenbar in $A_1$, aber nicht in $B_1$ enthalten sind. In diesem Falle nennen wir die diesen beiden wesentlich verschiedenen Schnitten $(A_1,A_2)$ und $(B_1,B_2)$ entsprechenden Zahlen $\alpha$ und $\beta$ ebenfalls \emph{verschieden} von einander, und zwar sagen wir, daß $\alpha$ \emph{größer} als $\beta$, daß $\beta$ \emph{kleiner} als $\alpha$ ist, was wir in Zeichen sowohl durch $\alpha>\beta$, als durch $\beta<\alpha$ ausdrücken. Hierbei ist hervorzuheben, daß diese Definition vollständig mit der früheren zusammenfällt, wenn beide Zahlen $\alpha,\beta$ rational sind.

Die nun noch übrigen möglichen Fälle sind diese. Giebt es 4) in $B_1$ eine und nur eine Zahl $b_1'=a_2'$, welche nicht in $A_1$ enthalten ist, so sind die beiden Schnitte $(A_1,A_2)$ und $(B_1,B_2)$ nur unwesentlich verschieden, und sie werden durch eine und dieselbe rationale Zahl $\alpha=a_2'=b_1'=\beta$ hervorgebracht. Giebt es aber 5) in $B_1$ mindestens zwei verschiedene Zahlen, welche nicht in $A_1$ enthalten sind, so ist $\beta>\alpha$, $\alpha<\beta$.

Da hiermit alle Fälle erschöpft sind, so ergiebt sich, daß von zwei verschiedenen Zahlen nothwendig die eine die größere, die andere die kleinere sein muß, was zwei Möglichkeiten enthält. Ein dritter Fall ist unmöglich. Dies lag zwar schon in der Wahl des \emph{Comparativs} (größer, kleiner) zur Bezeichnung der Beziehung zwischen $\alpha,\beta$; aber diese Wahl ist erst jetzt nachträglich gerechtfertigt. Gerade bei solchen Untersuchungen hat man sich auf das Sorgfältigste zu hüten, daß man selbst bei dem besten Willen, \NFolio{S}{24}ehrlich zu sein, durch eine voreilige Wahl von Ausdrücken, welche anderen schon entwickelten Vorstellungen entlehnt sind, sich nicht verleiten lasse, unerlaubte Uebertragungen aus dem einen Gebiete in das andere vorzunehmen.

Betrachtet man nun noch einmal genau den Fall $\alpha>\beta$, so ergiebt sich, daß die kleinere Zahl $\beta$, wenn sie rational ist, gewiß der Classe $A_1$ angehört; da es nämlich in $A_1$ eine Zahl $a_1'=b_2'$ giebt, welche der Classe $B_2$ angehört, so ist die Zahl $\beta$, mag sie die größte Zahl in $B_1$ oder die kleinste Zahl in $B_2$ sein, gewiß $\leqq a_1'$ und folglich in $A_1$ enthalten. Ebenso ergiebt sich aus $\alpha>\beta$, daß die größere Zahl $\alpha$, wenn sie rational ist, gewiß der Classe $B_2$ angehört, weil $\alpha\geqq a_1'$ ist. Vereinigt man beide Betrachtungen, so erhält man folgendes Resultat: Wird ein Schnitt $(A_1,A_2)$ durch die Zahl $\alpha$ hervorgebracht, so gehört irgend eine rationale Zahl zu der Classe $A_1$ oder zu der Classe $A_2$, je nachdem sie kleiner oder größer ist als $\alpha$; ist die Zahl $\alpha$ selbst rational, so kann sie der einen oder der anderen Classe angehören.

Hieraus ergiebt sich endlich noch Folgendes. Ist $\alpha>\beta$, giebt es also unendlich viele Zahlen in $A_1$, welche nicht in $B_1$ enthalten sind, so giebt es auch unendlich viele solche Zahlen, welche zugleich von $\alpha$ und von $\beta$ verschieden sind; jede solche rationale Zahl $c$ ist $<\alpha$, weil sie in $A_1$ enthalten ist, und sie ist zugleich $>\beta$, weil sie in $B_2$ enthalten ist.

\PaperStart{7}{2}{§ 5. Stetigkeit des Gebietes der reellen Zahlen}{0}
\ParTitle{5}{Stetigkeit des Gebietes der reellen Zahlen.}

Zufolge der eben festgesetzten Unterscheidungen bildet nun das System $\mathfrak{R}$ aller reellen Zahlen ein wohlgeordnetes Gebiet von einer Dimension; hiermit soll weiter Nichts gesagt sein, als daß folgende Gesetze herrschen.

\NFolio{S}{25}I. Ist $\alpha>\beta$, und $\beta>\gamma$, so ist auch $\alpha>\gamma$. Wir wollen sagen, daß die Zahl $\beta$ zwischen den Zahlen $\alpha,\gamma$ liegt.

II. Sind $\alpha,\gamma$ zwei verschiedene Zahlen, so giebt es immer unendlich viele verschiedene Zahlen $\beta$, welche zwischen $\alpha,\gamma$ liegen.

III. Ist $\alpha$ eine bestimmte Zahl, so zerfallen alle Zahlen des Systems $\mathfrak{R}$ in zwei Classen $\mathfrak{A}_1$ und $\mathfrak{A}_2$, deren jede unendlich viele Individuen enthält; die erste Classe $\mathfrak{A}_1$ umfaßt alle die Zahlen $\alpha_1$, welche $<\alpha$ sind, die zweite Classe $\mathfrak{A}_2$ umfaßt alle die Zahlen $\alpha_2$, welche $>\alpha$ sind; die Zahl $\alpha$ selbst kann nach Belieben der ersten oder der zweiten Classe zugetheilt werden, und sie ist dann entsprechend die größte Zahl der ersten oder die kleinste Zahl der zweiten Classe. In jedem Fall ist die Zerlegung des Systems $\mathfrak{R}$ in die beiden Classen $\mathfrak{A}_1,\mathfrak{A}_2$ von der Art, daß jede Zahl der ersten Classe $\mathfrak{A}_1$ kleiner als jede Zahl der zweiten Classe $\mathfrak{A}_2$ ist, und wir sagen, daß diese Zerlegung durch die Zahl $\alpha$ hervorgebracht wird.

Der Kürze halber, und um den Leser nicht zu ermüden, unterdrücke ich die Beweise dieser Sätze, welche unmittelbar aus den Definitionen des vorhergehenden Paragraphen folgen.

Außer diesen Eigenschaften besitzt aber das Gebiet $\mathfrak{R}$ auch \emph{Stetigkeit}, d.~h. es gilt folgender Satz:

IV. Zerfällt das System $\mathfrak{R}$ aller reellen Zahlen in zwei Classen $\mathfrak{A}_1,\mathfrak{A}_2$ von der Art, daß jede Zahl $\alpha_1$ der Classe $\mathfrak{A}_1$ kleiner ist als jede Zahl $\alpha_2$ der Classe $\mathfrak{A}_2$, so existirt eine und nur eine Zahl $\alpha$, durch welche diese Zerlegung hervorgebracht wird.

\emph{Beweis.} Durch die Zerlegung oder den Schnitt von $\mathfrak{R}$ in $\mathfrak{A}_1$ und $\mathfrak{A}_2$ ist zugleich ein Schnitt $(A_1,A_2)$ des Systems $R$ aller rationalen Zahlen gegeben, welcher dadurch definirt wird, daß $A_1$ alle rationalen Zahlen der Classe $\mathfrak{A}_1$, und $A_2$ alle übrigen rationalen Zahlen, d.~h. alle rationalen Zahlen der Classe $\mathfrak{A}_2$ enthält. Es sei $\alpha$ die völlig bestimmte Zahl, welche diesen Schnitt $(A_1,A_2)$ hervorbringt. Ist nun $\beta$ irgend eine von $\alpha$ verschiedene Zahl, so giebt es immer unendlich viele rationale Zahlen $c$, welche zwischen $\alpha$ und \NFolio{S}{26}$\beta$ liegen. Ist $\beta<\alpha$, so ist $c<\alpha$; mithin gehört $c$ der Classe $A_1$ und folglich auch der Classe $\mathfrak{A}_1$ an, und da zugleich $\beta<c$ ist, so gehört auch $\beta$ derselben Classe $\mathfrak{A}_1$ an, weil jede Zahl in $\mathfrak{A}_2$ größer ist als jede Zahl $c$ in $\mathfrak{A}_1$. Ist aber $\beta>\alpha$, so ist $c>\alpha$; mithin gehört $c$ der Classe $A_2$ und folglich auch der Classe $\mathfrak{A}_2$ an, und da zugleich $\beta>c$ ist, so gehört auch $\beta$ derselben Classe $\mathfrak{A}_2$ an, weil jede Zahl in $\mathfrak{A}_1$ kleiner ist als jede Zahl $c$ in $\mathfrak{A}_2$. Mithin gehört jede von $\alpha$ verschiedene Zahl $\beta$ der Classe $\mathfrak{A}_1$ oder der Classe $\mathfrak{A}_2$ an, je nachdem $\beta<\alpha$ oder $\beta>\alpha$ ist; folglich ist $\alpha$ selbst entweder die größte Zahl in $\mathfrak{A}_1$ oder die kleinste Zahl in $\mathfrak{A}_2$, d.~h. $\alpha$ ist eine und offenbar die einzige Zahl, durch welche die Zerlegung von $\mathfrak{R}$ in die Classen $\mathfrak{A}_1,\mathfrak{A}_2$ hervorgebracht wird. Was zu beweisen war.

\PaperStart{8}{2}{§ 6. Rechnungen mit reellen Zahlen}{0}
\ParTitle{6}{Rechnungen mit reellen Zahlen.}

Um irgend eine Rechnung mit zwei reellen Zahlen $\alpha,\beta$ auf die Rechnungen mit rationalen Zahlen zurückzuführen, kommt es nur darauf\Sic{an}, aus den Schnitten $(A_1,A_2)$ und $(B_1,B_2)$, welche durch die Zahlen $\alpha$ und $\beta$ im Systeme $R$ hervorgebracht werden, den Schnitt $(C_1,C_2)$ zu definiren, welcher dem Rechnungsresultate $\gamma$ entsprechen soll. Ich beschränke mich hier auf die Durchführung des einfachsten Beispieles, der Addition.

Ist $c$ irgend eine rationale Zahl, so nehme man sie in die Classe $C_1$ auf, wenn es eine Zahl $a_1$ in $A_1$ und eine Zahl $b_1$ in $B_1$ von der Art giebt, daß ihre Summe $a_1+b_1\geqq c$ wird; alle anderen rationalen Zahlen $c$ nehme man in die Classe $C_2$ auf. Diese Eintheilung aller rationalen Zahlen in die beiden Classen $C_1,C_2$ bildet offenbar einen Schnitt, weil jede Zahl $c_1$ in $C_1$ kleiner ist als jede Zahl $c_2$ in $C_2$. Sind nun beide Zahlen $\alpha,\beta$ rational, so ist jede \NFolio{S}{27}in $C_1$ enthaltene Zahl $c_1\leqq \alpha+\beta$, weil $a_1\leqq\alpha$, $b_1\leqq\beta$, also auch $a_1+b_1\leqq\alpha+\beta$ ist; wäre ferner eine in $C_2$ enthaltene Zahl $c_2<\alpha+\beta$, also $\alpha+\beta=c_2+p$, wo $p$ eine positive rationale Zahl bedeutet, so wäre
\[
c_2=(\alpha-\tfrac12 p)+(\beta-\tfrac12 p),
\]
was im Widerspruch mit der Definition der Zahl $c_2$ steht, weil $\alpha-\tfrac12 p$ eine Zahl in $A_1$, und $\beta-\tfrac12 p$ eine Zahl in $B_1$ ist; folglich ist jede in $C_2$ enthaltene Zahl $c_2\geqq \alpha+\beta$. Mithin wird in diesem Falle der Schnitt $(C_1,C_2)$ durch die Summe $\alpha+\beta$ hervorgebracht. Man verstößt daher nicht gegen die in der Arithmetik der rationalen Zahlen geltende Definition, wenn man in allen Fällen unter der \emph{Summe} $\alpha+\beta$ von zwei beliebigen reellen Zahlen $\alpha,\beta$ diejenige Zahl $\gamma$ versteht, durch welche der Schnitt $(C_1,C_2)$ hervorgebracht wird. Ist ferner nur eine der beiden Zahlen $\alpha,\beta$, z.~B. $\alpha$ rational, so überzeugt man sich leicht, daß es keinen Einfluß auf die Summe $\gamma=\alpha+\beta$ hat, ob man die Zahl $\alpha$ in die Classe $A_1$ oder in die Classe $A_2$ aufnimmt.

Ebenso wie die Addition lassen sich auch die übrigen Operationen der sogenannten Elementar-Arithmetik definiren, nämlich die Bildung der Differenzen, Producte, Quotienten, Potenzen, Wurzeln, Logarithmen, und man gelangt auf diese Weise zu wirklichen Beweisen von Sätzen (wie z.~B. $\sqrt{2}\cdot \sqrt{3}=\sqrt{6}$), welche meines Wissens bisher nie bewiesen sind. Die Weitläufigkeiten, welche bei den Definitionen der complicirteren Operationen zu befürchten sind, liegen theils in der Natur der Sache, zum größten Theil aber lassen sie sich vermeiden. Sehr nützlich ist in dieser Beziehung der Begriff \Example{54}eines \emph{Intervalls}, d.~h. eines Systems $A$ von rationalen Zahlen, welches folgende characteristische Eigenschaft besitzt: sind $a$ und $a'$ Zahlen des Systems $A$, so sind auch alle zwischen $a$ und $a'$ liegenden rationalen Zahlen in $A$ enthalten. Das System $R$ aller rationalen Zahlen, ebenso die beiden Classen eines jeden Schnittes sind Intervalle. Giebt es aber eine rationale Zahl $a_1$, welche kleiner \NFolio{S}{28}und eine rationale Zahl $a_2$, welche größer ist, als jede Zahl des Intervalls $A$, so heiße $A$ ein endliches Intervall; es giebt dann offenbar unendlich viele Zahlen von derselben Beschaffenheit wie $a_1$, und unendlich viele Zahlen von derselben Beschaffenheit wie $a_2$; das ganze Gebiet $R$ zerfällt in drei Stücke, $A_1,A,A_2$, und es treten zwei vollständig bestimmte rationale oder irrationale Zahlen $\alpha_1,\alpha_2$ auf, welche resp. die untere und obere (oder die kleinere und größere) \Example{41}\emph{Grenze} des Intervalls $A$ genannt werden können; die untere Grenze $\alpha_1$ ist durch den Schnitt bestimmt, bei welchem die erste Classe durch das System $A_1$ gebildet wird, und die obere Grenze $\alpha_2$ durch den Schnitt, bei welchem $A_2$ die zweite Classe bildet. Von jeder rationalen oder irrationalen Zahl $\alpha$, welche zwischen $\alpha_1$ und $\alpha_2$ liegt, mag gesagt werden, sie liege \emph{innerhalb} des Intervalls $A$. Sind alle Zahlen eines Intervalls $A$ auch Zahlen eines Intervalls $B$, so heiße $A$ ein Stück von $B$.

Noch viel größere Weitläufigkeiten scheinen in Aussicht zu stehen, wenn man dazu übergehen will, die unzähligen Sätze der Arithmetik der rationalen Zahlen (wie z.~B. den Satz $(a+b)c=ac+bc$) auf beliebige reelle Zahlen zu übertragen. Dem ist jedoch nicht so; man überzeugt sich bald, daß hier Alles darauf ankommt, nachzuweisen, daß die arithmetischen Operationen selbst eine gewisse Stetigkeit besitzen. Was ich hiermit meine, will ich in die Form eines allgemeinen Satzes einkleiden:

„Ist die Zahl $\lambda$ das Resultat einer mit den Zahlen $\alpha,\beta,\gamma\ldots$ angestellten Rechnung, und liegt $\lambda$ innerhalb des Intervalls $L$, so lassen sich Intervalle $A,B,C\ldots$ angeben, innerhalb deren die Zahlen $\alpha,\beta,\gamma\ldots$ liegen, und von der Art, daß das Resultat derselben Rechnung, in welcher die Zahlen $\alpha,\beta,\gamma\ldots$ durch beliebige Zahlen der Intervalle $A,B,C\ldots$ ersetzt werden, jedesmal eine innerhalb des Intervalls $L$ liegende Zahl wird.“ Die abschreckende Schwerfälligkeit aber, welche dem Ausspruche eines solchen Satzes anklebt, überzeugt uns, daß hier etwas geschehen muß, um der \NFolio{S}{29}Sprache zu Hülfe zu kommen; dies wird in der That auf die vollkommenste Weise erreicht, wenn man die Begriffe der \emph{veränderlichen Größen}, der \Example{29}\emph{Functionen}, der \emph{Grenzwerthe} einführt, und zwar wird es das Zweckmäßigste sein, schon die Definitionen der einfachsten arithmetischen Operationen auf diese Begriffe zu gründen, was hier jedoch nicht weiter ausgeführt werden kann.

\PaperStart{9}{2}{§ 7. Infinitesimal-Analysis}{0}
\ParTitle{7}{Infinitesimal-Analysis.}

Es soll hier nur noch zum Schluß der Zusammenhang beleuchtet werden, welcher zwischen unseren bisherigen Betrachtungen und gewissen Hauptsätzen der Infinitesimal-Analysis besteht.

Man sagt, daß eine veränderliche Größe $x$, welche successive bestimmte Zahlwerthe durchläuft, sich einem festen \emph{Grenzwerth} $\alpha$ nähert, wenn $x$ im Lauf des Processes definitiv zwischen je zwei Zahlen zu liegen kommt, zwischen denen $\alpha$ selbst liegt, oder was dasselbe ist, wenn die Differenz $x-\alpha$ absolut genommen unter jeden gegebenen, von Null verschiedenen Werth definitiv herabsinkt.

Einer der wichtigsten Sätze lautet folgendermaßen: „Wächst eine Größe $x$ beständig, aber nicht über alle Grenzen, so nähert sie sich einem Grenzwerth.“

Ich beweise ihn auf folgende Art. Der Voraussetzung nach giebt es eine und folglich auch unendlich viele Zahlen $\alpha_2$ von der Art, daß stets $x<\alpha_2$ bleibt; ich bezeichne mit $\mathfrak{A}_2$ das System aller dieser Zahlen $\alpha_2$, mit $\mathfrak{A}_1$ das System aller anderen Zahlen $\alpha_1$; jede der letzteren hat die Eigenschaft, daß im Lauf des Processes definitiv $x\geqq \alpha_1$ wird, mithin ist jede Zahl $\alpha_1$ kleiner als jede Zahl $\alpha_2$, und folglich existirt eine Zahl $\alpha$, welche entweder die größte in $\mathfrak{A}_1$ oder die kleinste in $\mathfrak{A}_2$ ist (\Sec{7}{\S.~5}. IV.). Das Erstere kann nicht der Fall sein, weil $x$ nie aufhört zu wachsen, also ist $\alpha$ die kleinste Zahl in $\mathfrak{A}_2$. \NFolio{S}{30}Welche Zahl $\alpha_1$ man nun auch nehmen mag, so wird schließlich definitiv $\alpha_1<x<\alpha$ sein, d.~h. $x$ nähert sich dem Grenzwerthe $\alpha$.

Dieser Satz ist äquivalent mit dem Princip der Stetigkeit, d.~h. er verliert seine Gültigkeit, sobald man auch nur eine reelle Zahl in dem Gebiet $\mathfrak{R}$ als nicht vorhanden ansieht; oder anders ausgedrückt: ist dieser Satz richtig, so ist auch der Satz IV in \Sec{7}{\S.~5} richtig.

Ein anderer, mit diesem ebenfalls äquivalenter Satz der Infinitesimal-Analysis, welcher noch öfter zur Anwendung kommt, lautet folgendermaßen: „Läßt sich in dem Aenderungsprocesse einer Größe $x$ für jede gegebene positive Größe $\delta$ auch eine entsprechende Stelle angeben, von welcher ab $x$ sich um Weniger als $\delta$ ändert, so nähert sich $x$ einem Grenzwerth.“

Diese Umkehrung des leicht zu beweisenden Satzes, daß jede veränderliche Größe, welche sich einem Grenzwerth nähert, sich zuletzt um Weniger ändert als irgend eine gegebene positive Größe, kann ebensowohl aus dem vorhergehenden Satze wie direct aus dem Princip der Stetigkeit abgeleitet werden. Ich schlage den letzteren Weg ein. Es sei $\delta$ eine beliebige positive Größe (d.~h. $\delta>0$), so wird der Annahme zufolge ein Augenblick eintreten, von welchem ab $x$ sich um Weniger als $\delta$ ändern wird, d.~h. wenn $x$ in diesem Augenblick den Werth $a$ besitzt, so wird in der Folge stets $x>a-\delta$ und $x<a+\delta$ sein. Ich lasse nun einstweilen die ursprüngliche Annahme fallen, und halte nur die soeben bewiesene Thatsache fest, daß alle späteren Werthe der Veränderlichen $x$ zwischen zwei angebbaren, endlichen Werthen liegen. Hierauf gründe ich eine doppelte Eintheilung aller reellen Zahlen. In das System $\mathfrak{A}_2$ nehme ich eine Zahl $\alpha_2$ (z.~B. $a+\delta$) auf, wenn im Laufe des Processes definitiv $x\leqq\alpha_2$ wird; in das System $\mathfrak{A}_1$ nehme ich jede nicht in $\mathfrak{A}_2$ enthaltene Zahl auf; ist $\alpha_1$ eine solche Zahl, so wird, wie weit auch der Proceß vorgeschritten sein mag, es noch unendlich oft eintreten, daß $x>\alpha_1$ ist. Da jede Zahl $\alpha_1$ kleiner ist als jede Zahl $\alpha_2$, so giebt es eine völlig bestimmte Zahl $\alpha$, welche diesen \NFolio{S}{31}Schnitt $(\mathfrak{A}_1,\mathfrak{A}_2)$ des Systems $\mathfrak{R}$ hervorbringt, und welche ich den oberen Grenzwerth der stets endlich bleibenden Veränderlichen $x$ nennen will. Ebenso wird durch das Verhalten der Veränderlichen $x$ ein zweiter Schnitt $(\mathfrak{B}_1,\mathfrak{B}_2)$ des Systems $\mathfrak{R}$ hervorgebracht: eine Zahl $\beta_1$ (z.~B. $a-\delta$) wird in $\mathfrak{B}_1$ aufgenommen, wenn im Lauf des Processes definitiv $x\geqq\beta_1$ wird; jede andere, in $\mathfrak{B}_2$ aufzunehmende Zahl $\beta_2$ hat die Eigenschaft, daß niemals definitiv $x\geqq\beta_2$, also immer noch unendlich oft $x<\beta_2$ wird; die Zahl $\beta$, durch welche dieser Schnitt hervorgebracht wird, heiße der untere Grenzwerth der Veränderlichen $x$. Die beiden Zahlen $\alpha,\beta$ sind offenbar auch durch die folgende Eigenschaft charakterisirt: ist $\varepsilon$ eine beliebig kleine positive Größe, so wird stets definitiv $x<\alpha+\varepsilon$ und $x>\beta-\varepsilon$, aber niemals wird definitiv $x<\alpha-\varepsilon$, und niemals definitiv $x>\beta+\varepsilon$. Nun sind zwei Fälle möglich. Sind $\alpha$ und $\beta$ verschieden von einander, so ist nothwendig $\alpha>\beta$, weil stets $\alpha_2\geqq\beta_1$ ist; die Veränderliche $x$ oscillirt und erleidet, wie weit der Proceß auch vorgeschritten sein mag, immer noch Aenderungen, deren Betrag den Werth $(\alpha-\beta)-2\varepsilon$ übertrifft, wo $\varepsilon$ eine beliebig kleine positive Größe bedeutet. Die ursprüngliche Annahme, zu der ich erst jetzt zurückkehre, steht aber im Widerspruch mit dieser Consequenz; es bleibt daher nur der zweite Fall $\alpha=\beta$ übrig, und da schon bewiesen ist, daß, wie klein auch die positive Größe $\varepsilon$ sein mag, immer definitiv $x<\alpha+\varepsilon$ und $x>\beta-\varepsilon$ wird, so nähert sich $x$ dem Grenzwerth $\alpha$, was zu beweisen war.

Diese Beispiele mögen genügen, um den Zusammenhang zwischen dem Princip der Stetigkeit und der Infinitesimal-Analysis darzulegen.

\clearpage\bookmark[dest=Dedekind-Zahlen-de-10,level=1]{Was sind und was sollen die Zahlen?}\setcounter{footnote}{0}
\PaperStart{10}{2}{Titel, Widmung, Inhalt}{1}
\NFolio{W}{III}\BookTitle{Was sind und was sollen\\{\normalsize die}\\Zahlen?}{Von}{Richard Dedekind,}{Professor an der technischen Hochschule zu Braunschweig.}{Ἀεὶ ὁ ἄνθρωπος ἀριθμητίζει.}{Braunschweig,\\Druck und Verlag von Friedrich Vieweg und Sohn.}{1888.}

\Verso{Alle Rechte vorbehalten.}

\NFolio{W}{V}\Dedication{\DL{Meiner Schwester}\DN{Julie}\DL{und meinem Bruder}\DN{Adolf,}\DL{Dr. jur., Oberlandesgerichtsrath zu Braunschweig}\DL{in}\DL{herzlicher Liebe}\DL{gewidmet.}}

\TocHead{Inhalt.}{Seite}
\TocEntry{11}{W-VII}{Vorwort}{VII~--- XV}
\TocEntry{14}{W-1}{\Sec{3}{\S.~1}. Systeme von Elementen}{1}
\TocEntry{15}{W-6}{\Sec{4}{\S.~2}. Abbildung eines Systems}{6}
\TocEntry{16}{W-8}{\Sec{5}{\S.~3}. Aehnlichkeit einer Abbildung. Aehnliche Systeme}{8}
\TocEntry{17}{W-11}{\Sec{6}{\S.~4}. Abbildung eines Systems in sich selbst}{11}
\TocEntry{18}{W-17}{\Sec{7}{\S.~5}. Das Endliche und Unendliche}{17}
\TocEntry{19}{W-20}{\Sec{8}{\S.~6}. Einfach unendliche Systeme. Reihe der natürlichen Zahlen}{20}
\TocEntry{20}{W-22}{\Sec{9}{\S.~7}. Größere und kleinere Zahlen}{22}
\TocEntry{21}{W-31}{\S.~8. Endliche und unendliche Theile der Zahlenreihe}{31}
\TocEntry{22}{W-33}{\S.~9. Definition einer Abbildung der Zahlenreihe durch Induction}{33}
\TocEntry{23}{W-40}{\S.~10. Die Classe der einfach unendlichen Systeme}{40}
\TocEntry{24}{W-43}{\S.~11. Addition der Zahlen}{43}
\TocEntry{25}{W-47}{\S.~12. Multiplication der Zahlen}{47}
\TocEntry{26}{W-49}{\S.~13. Potenzirung der Zahlen}{49}
\TocEntry{27}{W-51}{\S.~14. Anzahl der Elemente eines endlichen Systems}{51}

\PaperStart{11}{2}{Vorwort zur ersten Auflage (1888)}{1}
\NFolio{W}{VII}\PTitle{Vorwort}

Was beweisbar ist, soll in der Wissenschaft nicht ohne Beweis geglaubt werden. So einleuchtend diese Forderung erscheint, so ist sie doch, wie ich glaube, selbst bei der Begründung der einfachsten Wissenschaft, nämlich desjenigen Theiles der Logik, welcher die Lehre von den Zahlen behandelt, auch nach den neuesten Darstellungen\Fn{Von den mir bekannt gewordenen Schriften erwähne ich das verdienstvolle Lehrbuch der Arithmetik und Algebra von E. Schröder (Leipzig, 1873), in welchem man auch ein Literaturverzeichniß findet, und außerdem die Abhandlungen von Kronecker und von Helmholtz über den Zahlbegriff und über Zählen und Messen (in der Sammlung der an E. Zeller gerichteten philosophischen Aufsätze, Leipzig 1887). Das Erscheinen dieser Abhandlungen ist die Veranlassung, welche mich bewogen hat, nun auch mit meiner, in mancher Beziehung ähnlichen, aber durch ihre Begründung doch wesentlich verschiedenen Auffassung hervorzutreten, die ich mir seit vielen Jahren und ohne jede Beeinflussung von irgend welcher Seite gebildet habe.} noch keineswegs als erfüllt anzusehen. Indem ich die Arithmetik (Algebra, Analysis) nur einen Theil der Logik nenne, spreche ich schon aus, daß ich den Zahlbegriff für gänzlich unabhängig von den Vorstellungen oder Anschauungen des Raumes und der Zeit, daß ich ihn vielmehr für einen unmittelbaren Ausfluß der reinen Denkgesetze halte. Meine Hauptantwort auf die im Titel dieser Schrift gestellte Frage lautet: die Zahlen sind freie Schöpfungen \NFolio{W}{VIII}des menschlichen Geistes, sie dienen als ein Mittel, um die Verschiedenheit der Dinge leichter und schärfer aufzufassen. Durch den rein logischen Aufbau der Zahlen-Wissenschaft und durch das in ihr gewonnene stetige Zahlen-Reich sind wir erst in den Stand gesetzt, unsere Vorstellungen von Raum und Zeit genau zu untersuchen, indem wir dieselben auf dieses in unserem Geiste geschaffene Zahlen-Reich beziehen\Fn{Vergl. \Sec{5}{\S.~3} meiner Schrift: Stetigkeit und irrationale Zahlen (Braunschweig, 1872).}. Verfolgt man genau, was wir bei dem Zählen der Menge oder Anzahl von Dingen thun, so wird man auf die Betrachtung der Fähigkeit des Geistes geführt, Dinge auf Dinge zu beziehen, einem Dinge ein Ding entsprechen zu lassen, oder ein Ding durch ein Ding abzubilden, ohne welche Fähigkeit überhaupt kein Denken möglich ist. Auf dieser einzigen, auch sonst ganz unentbehrlichen Grundlage muß nach meiner Ansicht, wie ich auch schon bei einer Ankündigung der vorliegenden Schrift ausgesprochen habe\Fn{Dirichlet's Vorlesungen über Zahlentheorie, dritte Auflage, 1879, \S.~163, Anmerkung auf S. 470.}, die gesammte Wissenschaft der Zahlen errichtet werden. Die Absicht einer solchen Darstellung habe ich schon vor der Herausgabe meiner Schrift über die Stetigkeit gefaßt, aber erst nach Erscheinen derselben, und mit vielen Unterbrechungen, die durch gesteigerte Amtsgeschäfte und andere nothwendige Arbeiten veranlaßt wurden, habe ich in den Jahren 1872 bis 1878 auf wenigen Blättern einen ersten Entwurf aufgeschrieben, welchen dann mehrere Mathematiker eingesehen und theilweise mit mir besprochen haben. Er trägt denselben Titel und enthält, wenn auch nicht auf das Beste geordnet, doch alle wesentlichen Grundgedanken meiner vorliegenden Schrift, die nur deren sorgfältige Ausführung giebt; als solche Hauptpuncte erwähne ich hier die scharfe Unterscheidung des Endlichen vom Unendlichen (\R{64}), den Begriff der Anzahl von Dingen (\R{161}), den Nachweis, daß die unter dem Namen der vollständigen \NFolio{W}{IX}Induction (oder des Schlusses von $n$ auf $n+1$) bekannte Beweisart wirklich beweiskräftig (\R{59}, \R{60}, \R{80}), und daß auch die Definition durch Induction (oder Recursion) bestimmt und widerspruchsfrei ist (\R{126}).

Diese Schrift kann Jeder verstehen, welcher Das besitzt, was man den gesunden Menschenverstand nennt; philosophische oder mathematische Schulkenntnisse sind dazu nicht im Geringsten erforderlich. Aber ich weiß sehr wohl, daß gar Mancher in den schattenhaften Gestalten, die ich ihm vorführe, seine Zahlen, die ihn als treue und vertraute Freunde durch das ganze Leben begleitet haben, kaum wiedererkennen mag; er wird durch die lange, der Beschaffenheit unseres Treppen-Verstandes entsprechende Reihe von einfachen Schlüssen, durch die nüchterne Zergliederung der Gedankenreihen, auf denen die Gesetze der Zahlen beruhen, abgeschreckt und ungeduldig darüber werden, Beweise für Wahrheiten verfolgen zu sollen, die ihm nach seiner vermeintlichen inneren Anschauung von vornherein einleuchtend und gewiß erscheinen. Ich erblicke dagegen gerade in der Möglichkeit, solche Wahrheiten auf andere, einfachere zurückzuführen, mag die Reihe der Schlüsse noch so lang und scheinbar künstlich sein, einen überzeugenden Beweis dafür, daß ihr Besitz oder der Glaube an sie niemals unmittelbar durch innere Anschauung gegeben, sondern immer nur durch eine mehr oder weniger vollständige Wiederholung der einzelnen Schlüsse erworben ist. Ich möchte diese, der Schnelligkeit ihrer Ausführung wegen schwer zu verfolgende Denkthätigkeit mit derjenigen vergleichen, welche ein vollkommen geübter Leser beim Lesen verrichtet; auch dieses Lesen bleibt immer eine mehr oder weniger vollständige Wiederholung der einzelnen Schritte, welche der Anfänger bei dem mühseligen Buchstabiren auszuführen hat; ein sehr kleiner Theil derselben, und deshalb eine sehr kleine Arbeit oder Anstrengung des Geistes reicht aber für den geübten Leser schon aus, um das richtige, wahre Wort zu erkennen, freilich nur mit sehr großer Wahrscheinlichkeit; denn bekanntlich \NFolio{W}{X}begegnet es auch dem geübtesten Corrector von Zeit zu Zeit, einen Druckfehler stehen zu lassen, d.~h. falsch zu lesen, was unmöglich wäre, wenn die zum Buchstabiren gehörige Gedankenkette vollständig wiederholt würde. So sind wir auch schon von unserer Geburt an beständig und in immer steigendem Maße veranlaßt, Dinge auf Dinge zu beziehen und damit diejenige Fähigkeit des Geistes zu üben, auf welcher auch die Schöpfung der Zahlen beruht; durch diese schon in unsere ersten Lebensjahre fallende unablässige, wenn auch absichtslose Uebung und die damit verbundene Bildung von Urtheilen und Schlußreihen erwerben wir uns auch einen Schatz von eigentlich arithmetischen Wahrheiten, auf welche später unsere ersten Lehrer sich wie auf etwas Einfaches, Selbstverständliches, in der inneren Anschauung Gegebenes berufen, und so kommt es, daß manche, eigentlich sehr zusammengesetzte Begriffe (wie z.~B. der der Anzahl von Dingen) fälschlich für einfach gelten. In diesem Sinne, den ich durch die, einem bekannten Spruche nachgebildeten Worte ἀεὶ ὁ ἄνθρωπος ἀριθμητίζει bezeichne, mögen die folgenden Blätter als ein Versuch, die Wissenschaft der Zahlen auf einheitlicher Grundlage zu errichten, wohlwollende Aufnahme finden, und mögen sie andere Mathematiker dazu anregen, die langen Reihen von Schlüssen auf ein bescheideneres, angenehmeres Maß zurückzuführen.

Dem Zwecke dieser Schrift gemäß beschränke ich mich auf die Betrachtung der Reihe der sogenannten natürlichen Zahlen. In welcher Art später die schrittweise Erweiterung des Zahlbegriffes, die Schöpfung der Null, der negativen, gebrochenen, irrationalen und complexen Zahlen stets durch Zurückführung auf die früheren Begriffe herzustellen ist, und zwar ohne jede Einmischung fremdartiger Vorstellungen (wie z.~B. der der meßbaren Größen), die nach meiner Auffassung erst durch die Zahlen-Wissenschaft zu vollständiger Klarheit erhoben werden können, das habe ich wenigstens an dem Beispiele der irrationalen Zahlen in meiner früheren Schrift \NFolio{W}{XI}über die Stetigkeit (1872) gezeigt; in ganz ähnlicher Weise lassen sich, wie ich daselbst (\Sec{5}{\S.~3}) auch schon ausgesprochen habe, die anderen Erweiterungen leicht behandeln, und ich behalte mir vor, diesem Gegenstande eine zusammenhängende Darstellung zu widmen. Gerade bei dieser Auffassung erscheint es als etwas Selbstverständliches und durchaus nicht Neues, daß jeder, auch noch so fern liegende Satz der Algebra und höheren Analysis sich als ein Satz über die natürlichen Zahlen aussprechen läßt, eine Behauptung, die ich auch wiederholt aus dem Munde von Dirichlet gehört habe. Aber ich erblicke keineswegs etwas Verdienstliches darin~--- und das lag auch Dirichlet gänzlich fern~---, diese mühselige Umschreibung wirklich vornehmen und keine anderen, als die natürlichen Zahlen benutzen und anerkennen zu wollen. Im Gegentheil, die größten und fruchtbarsten Fortschritte in der Mathematik und anderen Wissenschaften sind vorzugsweise durch die Schöpfung und Einführung neuer Begriffe gemacht, nachdem die häufige Wiederkehr zusammengesetzter Erscheinungen, welche von den alten Begriffen nur mühselig beherrscht werden, dazu gedrängt hat. Ueber diesen Gegenstand habe ich im Sommer 1854 bei Gelegenheit meiner Habilitation als Privatdocent zu Göttingen einen Vortrag vor der philosophischen Facultät zu halten gehabt, dessen Absicht auch von Gauß gebilligt wurde; doch ist hier nicht der Ort, näher darauf einzugehen.

Ich benutze statt dessen die Gelegenheit, noch einige Bemerkungen zu machen, die sich auf meine frühere, oben erwähnte Schrift über Stetigkeit und irrationale Zahlen beziehen. Die in ihr vorgetragene, im Herbste 1858 erdachte Theorie der irrationalen Zahlen gründet sich auf diejenige, im Gebiete der rationalen Zahlen auftretende Erscheinung (\Sec{6}{\S.~4}), die ich mit dem Namen eines Schnittes belegt und zuerst genau erforscht habe, und sie gipfelt in dem Beweise der Stetigkeit des neuen Gebietes der reellen Zahlen (\Sec{7}{\S.~5}. IV). Sie scheint mir etwas einfacher, ich möchte sagen ruhiger, zu sein, \NFolio{W}{XII}als die beiden von ihr und von einander verschiedenen Theorien, welche von den Herren Weierstraß und G. Cantor aufgestellt sind und ebenfalls vollkommene Strenge besitzen. Sie ist später ohne wesentliche Aenderung von Herrn U. Dini in die \Latin{Fondamenti per la teorica delle funzioni di variabili reali} (Pisa, 1878) aufgenommen; aber der Umstand, daß mein Name im Laufe dieser Darstellung nicht bei der Beschreibung der rein arithmetischen Erscheinung des Schnittes, sondern zufällig gerade da erwähnt wird, wo es sich um die Existenz einer dem Schnitte entsprechenden meßbaren Größe handelt, könnte leicht zu der Vermuthung führen, daß meine Theorie sich auf die Betrachtung solcher Größen stützte. Nichts könnte unrichtiger sein; vielmehr habe ich im \Sec{5}{\S.~3} meiner Schrift verschiedene Gründe angeführt, weshalb ich die Einmischung der meßbaren Größen gänzlich verwerfe, und namentlich am Schlusse hinsichtlich deren Existenz bemerkt, daß für einen großen Theil der Wissenschaft vom Raume die Stetigkeit seiner Gebilde gar nicht einmal eine nothwendige Voraussetzung ist, ganz abgesehen davon, daß sie in den Werken über Geometrie zwar wohl dem Namen nach beiläufig erwähnt, aber niemals deutlich erklärt, also auch nicht für Beweise zugänglich gemacht wird. Um dies noch näher zu erläutern, bemerke ich beispielsweise Folgendes. Wählt man drei nicht in einer Geraden liegende Puncte $A,B,C$ nach Belieben, nur mit der Beschränkung, daß die Verhältnisse ihrer Entfernungen $AB, AC, BC$ algebraische\Fn{Dirichlet's Vorlesungen über Zahlentheorie, \S.~159 der zweiten, \S.~160 der dritten Auflage.} Zahlen sind, und sieht man im Raume nur diejenigen Puncte $M$ als vorhanden an, für welche die Verhältnisse von $AM, BM, CM$ zu $AB$ ebenfalls algebraische Zahlen sind, so ist der aus diesen Puncten $M$ bestehende Raum, wie leicht zu sehen, überall unstetig; aber trotz der Unstetigkeit, Lückenhaftigkeit dieses Raumes sind in ihm, so viel ich sehe, alle \NFolio{W}{XIII}Constructionen, welche in Euklid's Elementen auftreten, genau ebenso ausführbar, wie in dem vollkommen stetigen Raume; die Unstetigkeit dieses Raumes würde daher in Euklid's Wissenschaft gar nicht bemerkt, gar nicht empfunden werden. Wenn mir aber Jemand sagt, wir könnten uns den Raum gar nicht anders als stetig denken, so möchte ich das bezweifeln und darauf aufmerksam machen, eine wie weit vorgeschrittene, feine wissenschaftliche Bildung erforderlich ist, um nur das Wesen der Stetigkeit deutlich zu erkennen und um zu begreifen, daß außer den rationalen Größen-Verhältnissen auch irrationale, außer den algebraischen auch transcendente denkbar sind. Um so schöner erscheint es mir, daß der Mensch ohne jede Vorstellung von meßbaren Größen, und zwar durch ein endliches System einfacher Denkschritte sich zur Schöpfung des reinen, stetigen Zahlenreiches aufschwingen kann; und erst mit diesem Hülfsmittel wird es ihm nach meiner Ansicht möglich, die Vorstellung vom stetigen Raume zu einer deutlichen auszubilden.

Dieselbe, auf die Erscheinung des Schnittes gegründete Theorie der irrationalen Zahlen findet man auch dargestellt in der \Latin{Introduction à la théorie des fonctions d'une variable} von J. Tannery (Paris, 1886). Wenn ich eine Stelle der Vorrede dieses Werkes richtig verstehe, so hat der Herr Verfasser diese Theorie selbständig, also zu einer Zeit erdacht, wo ihm nicht nur meine Schrift, sondern auch die in derselben Vorrede erwähnten \Latin{Fondamenti} von Dini noch unbekannt waren; diese Uebereinstimmung scheint mir ein erfreulicher Beweis dafür zu sein, daß meine Auffassung der Natur der Sache entspricht, was auch von anderen Mathematikern, z.~B. von Herrn M. Pasch in seiner Einleitung in die Differential- und Integralrechnung (Leipzig, 1883) anerkannt ist. Dagegen kann ich Herrn Tannery nicht ohne Weiteres beistimmen, wenn er diese Theorie die Entwickelung eines von Herrn J. Bertrand herrührenden Gedankens nennt, welcher in dessen \NFolio{W}{XIV}\Latin{Traité d'arithmétique} enthalten sei und darin bestehe, eine irrationale Zahl zu definiren durch Angabe aller rationalen Zahlen, die kleiner, und aller derjenigen, die größer sind als die zu definirende Zahl. Zu diesem Ausspruch, der von Herrn O. Stolz~--- wie es scheint, ohne nähere Prüfung~--- in der Vorrede zum zweiten Theile seiner Vorlesungen über allgemeine Arithmetik (Leipzig, 1886) wiederholt ist, erlaube ich mir Folgendes zu bemerken. Daß eine irrationale Zahl durch die eben beschriebene Angabe in der That als vollständig bestimmt anzusehen ist, diese Ueberzeugung ist ohne Zweifel auch vor Herrn Bertrand immer Gemeingut aller Mathematiker gewesen, die sich mit dem Begriffe des Irrationalen beschäftigt haben; jedem Rechner, der eine irrationale Wurzel einer Gleichung näherungsweise berechnet, schwebt gerade diese Art ihrer Bestimmung vor; und wenn man, wie es Herr Bertrand in seinem Werke ausschließlich thut (mir liegt die achte Auflage aus dem Jahre 1885 vor), die irrationale Zahl als Verhältniß meßbarer Größen auffaßt, so ist diese Art ihrer Bestimmtheit schon auf das Deutlichste in der berühmten Definition ausgesprochen, welche Euklid (Elemente V. 5) für die Gleichheit der Verhältnisse aufstellt. Eben diese uralte Ueberzeugung ist nun gewiß die Quelle meiner Theorie, wie derjenigen des Herrn Bertrand und mancher anderen, mehr oder weniger durchgeführten Versuche gewesen, die Einführung der irrationalen Zahlen in die Arithmetik zu begründen. Aber wenn man Herrn Tannery soweit vollständig beistimmen wird, so muß man bei einer wirklichen Prüfung doch sofort bemerken, daß die Darstellung des Herrn Bertrand, in der die Erscheinung des Schnittes in ihrer logischen Reinheit gar nicht einmal erwähnt wird, mit der meinigen durchaus keine Aehnlichkeit hat, insofern sie sogleich ihre Zuflucht zu der Existenz einer meßbaren Größe nimmt, was ich aus den oben besprochenen Gründen gänzlich verwerfe; und abgesehen von diesem Umstande scheint mir diese Darstellung auch in den nachfolgenden, auf die Annahme dieser Existenz gegründeten \NFolio{W}{XV}Definitionen und Beweisen noch einige so wesentliche Lücken darzubieten, daß ich die in meiner Schrift (\Sec{8}{\S.~6}) ausgesprochene Behauptung, der Satz $\sqrt{2}\cdot\sqrt{3}=\sqrt{6}$ sei noch nirgends streng bewiesen, auch in Hinsicht auf dieses, in mancher anderen Beziehung treffliche Werk, welches ich damals noch nicht kannte, für gerechtfertigt halte.

\Dated{Harzburg, 5. October 1887.}
\Signed{R.~Dedekind.}

\PaperStart{12}{2}{Vorwort zur zweiten Auflage (1893)}{0}
\NFolio{W}{XVI}\PTitle{Vorwort zur zweiten Auflage}

Die vorliegende Schrift hat bald nach ihrem Erscheinen neben günstigen auch ungünstige Beurtheilungen gefunden, ja es sind ihr arge Fehler vorgeworfen. Ich habe mich von der Richtigkeit dieser Vorwürfe nicht überzeugen können und lasse jetzt die seit Kurzem vergriffene Schrift, zu deren öffentlicher Vertheidigung es mir an Zeit fehlt, ohne jede Aenderung wieder abdrucken, indem ich nur folgende Bemerkungen dem ersten Vorworte hinzufüge.

Die Eigenschaft, welche ich als Definition (\R{64}) des unendlichen Systems benutzt habe, ist schon vor dem Erscheinen meiner Schrift von G. Cantor (Ein Beitrag zur Mannigfaltigkeitslehre, Crelle's Journal, Bd. 84; 1878), ja sogar schon von Bolzano (Paradoxien des Unendlichen \S.~20; 1851) hervorgehoben. Aber keiner der genannten Schriftsteller hat den Versuch gemacht, diese Eigenschaft zur Definition des Unendlichen zu erheben und auf dieser Grundlage die Wissenschaft von den Zahlen streng logisch aufzubauen, und gerade hierin besteht der Inhalt meiner mühsamen Arbeit, die ich in allem Wesentlichen schon mehrere Jahre vor dem Erscheinen der Abhandlung von G. Cantor und zu einer Zeit vollendet hatte, als mir das Werk von Bolzano selbst dem Namen nach gänzlich unbekannt war. Für Diejenigen, welche Interesse und Verständniß für die Schwierigkeiten einer solchen Untersuchung haben, bemerke \NFolio{W}{XVII}ich noch Folgendes. Man kann eine ganz andere Definition des Endlichen und Unendlichen aufstellen, welche insofern noch einfacher erscheint, als bei ihr nicht einmal der Begriff der Aehnlichkeit einer Abbildung (\R{26}) vorausgesetzt wird, nämlich:

„Ein System $S$ heißt endlich, wenn es sich so in sich selbst abbilden läßt (\R{36}), daß kein echter Theil (\R{6}) von $S$ in sich selbst abgebildet wird; im entgegengesetzten Falle heißt $S$ ein unendliches System.“

Nun mache man einmal den Versuch, auf dieser neuen Grundlage das Gebäude zu errichten! Man wird alsbald auf große Schwierigkeiten stoßen, und ich glaube behaupten zu dürfen, daß selbst der Nachweis der vollständigen Uebereinstimmung dieser Definition mit der früheren nur dann (und dann auch leicht) gelingt, wenn man die Reihe der natürlichen Zahlen schon als entwickelt ansehen und auch die Schlußbetrachtung in (\R{131}) zu Hülfe nehmen darf; und doch ist von allen diesen Dingen weder in der einen noch in der anderen Definition die Rede! Man wird dabei erkennen, wie sehr groß die Anzahl der Gedankenschritte ist, die zu einer solchen Umformung einer Definition erforderlich sind.

Etwa ein Jahr nach der Herausgabe meiner Schrift habe ich die schon im Jahre 1884 erschienenen Grundlagen der Arithmetik von G. Frege kennen gelernt. Wie verschieden die in diesem Werke niedergelegte Ansicht über das Wesen der Zahl von der meinigen auch sein mag, so enthält es, namentlich von \S.~79 an, doch auch sehr nahe Berührungspuncte mit meiner Schrift, insbesondere mit meiner Erklärung (\R{44}). Freilich ist die Uebereinstimmung wegen der abweichenden Ausdrucksweise nicht leicht zu erkennen; aber schon die Bestimmtheit, mit welcher der Verfasser sich über die Schlußweise von $n$ auf $n+1$ ausspricht (unten auf S. 93), zeigt deutlich, daß er hier auf demselben Boden mit mir steht.

Inzwischen sind (1890--1891) die Vorlesungen über die Algebra der Logik von E. Schröder fast vollständig erschienen. \NFolio{W}{XVIII}Auf die Bedeutung dieses höchst anregenden Werkes, dem ich meine größte Anerkennung zolle, hier näher einzugehen ist unmöglich; vielmehr möchte ich mich nur entschuldigen, daß ich trotz der auf S. 253 des ersten Theiles gemachten Bemerkung meine etwas schwerfälligen Bezeichnungen (\R{8}) und (\R{17}) doch beibehalten habe; dieselben machen keinen Anspruch darauf, allgemein angenommen zu werden, sondern bescheiden sich, lediglich den Zwecken dieser arithmetischen Schrift zu dienen, wozu sie nach meiner Ansicht besser geeignet sind, als Summen- und Productzeichen.

\Dated{Harzburg, 24. August 1893.}
\Signed{R.~Dedekind.}

\PaperStart{13}{2}{Vorwort zur dritten Auflage (1911)}{0}
\PTitle{Vorwort zur dritten Auflage}

Als ich vor etwa acht Jahren aufgefordert wurde, die damals schon vergriffene zweite Auflage dieser Schrift durch eine dritte zu ersetzen, trug ich Bedenken darauf einzugehen, weil inzwischen sich Zweifel an der Sicherheit wichtiger Grundlagen meiner Auffassung geltend gemacht hatten. Die Bedeutung und teilweise Berechtigung dieser Zweifel verkenne ich auch heute nicht. Aber mein Vertrauen in die innere Harmonie unserer Logik ist dadurch nicht erschüttert; ich glaube, daß eine strenge Untersuchung der Schöpferkraft des Geistes, aus bestimmten Elementen ein neues Bestimmtes, ihr System zu erschaffen, das notwendig von jedem dieser Elemente verschieden ist, gewiß dazu führen wird, die Grundlagen meiner Schrift einwandfrei zu gestalten. Durch andere Arbeiten bin ich jedoch verhindert eine so schwierige Untersuchung zu Ende zu führen, und ich bitte daher um Nachsicht, wenn die Schrift jetzt doch in ungeänderter Form zum dritten Male erscheint, was sich nur dadurch rechtfertigen läßt, daß das Interesse an ihr, wie die anhaltende Nachfrage zeigt, noch nicht erloschen ist.

\Dated{Braunschweig, 30. September 1911.}
\Signed{R.~Dedekind.}

\PaperStart{14}{2}{§ 1. Systeme von Elementen}{1}
\NFolio{W}{1}\ParTitle{1}{Systeme von Elementen.}

\Art{1}{} Im Folgenden verstehe ich unter einem \Example{18}\emph{Ding} jeden Gegenstand unseres Denkens. Um bequem von den Dingen sprechen zu können, bezeichnet man sie durch Zeichen, z.~B. durch Buchstaben, und man erlaubt sich, kurz von dem Ding $a$ oder gar von $a$ zu sprechen, wo man in Wahrheit das durch $a$ bezeichnete Ding, keineswegs den Buchstaben $a$ selbst meint. Ein Ding ist vollständig bestimmt durch alles Das, was von ihm ausgesagt oder gedacht werden kann. Ein Ding $a$ ist dasselbe wie $b$ (identisch mit $b$), und $b$ dasselbe wie $a$, wenn Alles, was von $a$ gedacht werden kann, auch von $b$, und wenn Alles, was von $b$ gilt, auch von $a$ gedacht werden kann. Daß $a$ und $b$ nur Zeichen oder Namen für ein und dasselbe Ding sind, wird durch das Zeichen $a=b$, und ebenso durch $b=a$ angedeutet. Ist außerdem $b=c$, ist also $c$ ebenfalls, wie $a$, ein Zeichen für das mit $b$ bezeichnete Ding, so ist auch $a=c$. Ist die obige Uebereinstimmung des durch $a$ bezeichneten Dinges mit dem durch $b$ bezeichneten Dinge nicht vorhanden, so heißen diese Dinge $a,b$ verschieden, $a$ ist ein anderes Ding wie $b$, $b$ ein anderes Ding wie $a$; es giebt irgend eine Eigenschaft, die dem einen zukommt, dem anderen nicht zukommt.

\Gap
\Art{2}{} Es kommt sehr häufig vor, daß verschiedene Dinge $a,b,c\ldots$ aus irgend einer Veranlassung unter einem gemeinsamen \NFolio{W}{2}Gesichtspuncte aufgefaßt, im Geiste zusammengestellt werden, und man sagt dann, daß sie \Example{84}ein \emph{System} $S$ bilden; man nennt die Dinge $a,b,c\ldots$ \Example{25}die \emph{Elemente} des Systems $S$, sie sind \emph{enthalten} in $S$; umgekehrt \emph{besteht} $S$ aus diesen Elementen. Ein solches System $S$ (\Example{52}oder ein Inbegriff, \Example{62}eine Mannigfaltigkeit, \Example{38}eine Gesammtheit) ist als Gegenstand unseres Denkens ebenfalls ein Ding (\R{1}); es ist vollständig bestimmt, wenn von jedem Ding bestimmt ist, ob es Element von $S$ ist oder nicht.\Fn{Auf welche Weise diese Bestimmtheit zu Stande kommt, und ob wir einen Weg kennen, um hierüber zu entscheiden, ist für alles Folgende gänzlich gleichgültig; die zu entwickelnden allgemeinen Gesetze hängen davon gar nicht ab, sie gelten unter allen Umständen. Ich erwähne dies ausdrücklich, weil Herr Kronecker vor Kurzem (im Band 99 des Journals für Mathematik, S. 334 bis 336) der freien Begriffsbildung in der Mathematik gewisse Beschränkungen hat auferlegen wollen, die ich nicht als berechtigt anerkenne; näher hierauf einzugehen erscheint aber erst dann geboten, wenn der ausgezeichnete Mathematiker seine Gründe für die Nothwendigkeit oder auch nur die Zweckmäßigkeit dieser Beschränkungen veröffentlicht haben wird.} Das System $S$ ist daher dasselbe wie das System $T$, in Zeichen $S=T$, wenn jedes Element von $S$ auch Element von $T$, und jedes Element von $T$ auch Element von $S$ ist. Für die Gleichförmigkeit der Ausdrucksweise ist es vortheilhaft, auch den besonderen Fall zuzulassen, daß ein System $S$ aus einem \emph{einzigen} (aus einem und nur einem) Element $a$ besteht, d.~h. daß das Ding $a$ Element von $S$, aber jedes von $a$ verschiedene Ding kein Element von $S$ ist. Dagegen wollen wir das leere System, welches gar kein Element enthält, aus gewissen Gründen hier ganz ausschließen, obwohl es für andere Untersuchungen bequem sein kann, ein solches zu erdichten.

\Gap
\Art{3}{Erklärung.} Ein System $A$ \Example{85}heißt \emph{Theil} eines Systems $S$, wenn jedes Element von $A$ auch Element von $S$ ist. Da diese Beziehung zwischen einem System $A$ und einem System $S$ im Folgenden immer wieder zur Sprache kommen wird, so wollen wir dieselbe zur Abkürzung durch das Zeichen $A\partof S$ ausdrücken. Das \NFolio{W}{3}umgekehrte Zeichen $S\wholeof A$, wodurch dieselbe Thatsache bezeichnet werden könnte, werde ich der Deutlichkeit und Einfachheit halber gänzlich vermeiden, aber ich werde in Ermangelung eines besseren Wortes bisweilen sagen, daß $S$ \Example{32}\emph{Ganzes} von $A$ ist, wodurch also ausgedrückt werden soll, daß unter den Elementen von $S$ sich auch alle Elemente von $A$ befinden. Da ferner jedes Element $s$ eines Systems $S$ nach \R{2} selbst als System aufgefaßt werden kann, so können wir auch hierauf die Bezeichnung $s\partof S$ anwenden.

\Gap
\Art{4}{Satz.} Zufolge \R{3} ist $A\partof A$.

\Gap
\Art{5}{Satz.} Ist $A\partof B$ und $B\partof A$, so ist $A=B$.

Der Beweis folgt aus \R{3}, \R{2}.

\Gap
\Art{6}{Erklärung.} Ein System $A$ heißt \Example{20}\emph{echter} Theil von $S$, wenn $A$ Theil von $S$, aber verschieden von $S$ ist. Nach \R{5} ist dann $S$ kein Theil von $A$, d.~h. (\R{3}) es giebt in $S$ ein Element, welches kein Element von $A$ ist.

\Gap
\Art{7}{Satz.} Ist $A\partof B$, und $B\partof C$, was auch kurz durch $A\partof B\partof C$ bezeichnet werden kann, so ist $A\partof C$, und zwar ist $A$ gewiß echter Theil von $C$, wenn $A$ echter Theil von $B$, oder wenn $B$ echter Theil von $C$ ist.

Der Beweis folgt aus \R{3}, \R{6}.

\Gap
\Art{8}{Erklärung.} Unter dem aus irgend welchen Systemen $A,B,C\ldots$ \Example{104}\emph{zusammengesetzten} System, welches mit $\Mf(A,B,C\ldots)$ bezeichnet werden soll, wird dasjenige System verstanden, dessen Elemente durch folgende Vorschrift bestimmt werden: ein Ding gilt dann und nur dann als Element von $\Mf(A,B,C\ldots)$, wenn es Element von irgend einem der Systeme $A,B,C\ldots$, d.~h. Element von $A$ \emph{oder} $B$ \emph{oder} $C\ldots$ ist. Wir lassen auch den Fall zu, daß nur ein einziges System $A$ vorliegt; dann ist offenbar $\Mf(A)=A$. Wir bemerken ferner, daß das aus $A,B,C\ldots$ zusammengesetzte System $\Mf(A,B,C\ldots)$ wohl zu unterscheiden ist von demjenigen System, dessen Elemente die Systeme $A,B,C\ldots$ selbst sind.

\Gap
\NFolio{W}{4}\Art{9}{Satz.} Die Systeme $A,B,C\ldots$ sind Theile von
\[
\Mf(A,B,C\ldots).
\]

Der Beweis folgt aus \R{8}, \R{3}.

\Gap
\Art{10}{Satz.} Sind $A,B,C\ldots$ Theile eines Systems $S$, so ist $\Mf(A,B,C\ldots)\partof S$.

Der Beweis folgt aus \R{8}, \R{3}.

\Gap
\Art{11}{Satz.} Ist $P$ Theil von einem der Systeme $A,B,C\ldots$, so ist $P\partof\Mf(A,B,C\ldots)$.

Der Beweis folgt aus \R{9}, \R{7}.

\Gap
\Art{12}{Satz.} Ist jedes der Systeme $P,Q\ldots$ Theil von einem der Systeme $A,B,C\ldots$, so ist $\Mf(P,Q\ldots)\partof\Mf(A,B,C\ldots)$.

Der Beweis folgt aus \R{11}, \R{10}.

\Gap
\Art{13}{Satz.} Ist $A$ zusammengesetzt aus irgend welchen der Systeme $P,Q\ldots$, so ist $A\partof\Mf(P,Q\ldots)$.

Beweis. Denn jedes Element von $A$ ist nach \R{8} Element von einem der Systeme $P,Q\ldots$, folglich nach \R{8} auch Element von $\Mf(P,Q\ldots)$, woraus nach \R{3} der Satz folgt.

\Gap
\Art{14}{Satz.} Ist jedes der Systeme $A,B,C\ldots$ zusammengesetzt aus irgend welchen der Systeme $P,Q\ldots$, so ist
\[
\Mf(A,B,C\ldots)\partof\Mf(P,Q\ldots).
\]

Der Beweis folgt aus \R{13}, \R{10}.

\Gap
\Art{15}{Satz.} Ist jedes der Systeme $P,Q\ldots$ Theil von einem der Systeme $A,B,C\ldots$, und ist jedes der letzteren zusammengesetzt aus irgend welchen der ersteren, so ist
\[
\Mf(P,Q\ldots)=\Mf(A,B,C\ldots).
\]

Der Beweis folgt aus \R{12}, \R{14}, \R{5}.

\Gap
\Art{16}{Satz.} Ist $A=\Mf(P,Q)$, und $B=\Mf(Q,R)$, so ist $\Mf(A,R)=\Mf(P,B)$.

Beweis. Denn nach dem vorhergehenden Satze \R{15} ist sowohl $\Mf(A,R)$ als $\Mf(P,B)=\Mf(P,Q,R)$.

\Gap
\Art{17}{Erklärung.} Ein Ding $g$ heißt \emph{gemeinsames} Element der Systeme $A,B,C\ldots$, wenn es in jedem dieser Systeme (also \NFolio{W}{5}in $A$ \emph{und} in $B$ \emph{und} in $C\ldots$) enthalten ist. Ebenso heißt ein System $T$ ein \Example{36}\emph{Gemeintheil} von $A,B,C\ldots$, wenn $T$ Theil von jedem dieser Systeme ist, und unter \Example{35}der \emph{Gemeinheit} der Systeme $A,B,C\ldots$ verstehen wir das vollständig bestimmte System $\Gf(A,B,C\ldots)$, welches aus allen gemeinsamen Elementen $g$ von $A,B,C\ldots$ besteht und folglich ebenfalls ein Gemeintheil derselben Systeme ist. Wir lassen auch wieder den Fall zu, daß nur ein einziges System $A$ vorliegt; dann ist $\Gf(A)=A$ zu setzen. Es kann aber auch der Fall eintreten, daß die Systeme $A,B,C\ldots$ gar kein gemeinsames Element, also auch keinen Gemeintheil, keine Gemeinheit besitzen; sie heißen dann Systeme \emph{ohne} Gemeintheil, und das Zeichen $\Gf(A,B,C\ldots)$ ist bedeutungslos (vergl. den Schluß von \R{2}). Wir werden es aber fast immer dem Leser überlassen, bei Sätzen über Gemeinheiten die Bedingung ihrer Existenz hinzuzudenken und die richtige Deutung dieser Sätze auch für den Fall der Nicht-Existenz zu finden.

\Gap
\Art{18}{Satz.} Jeder Gemeintheil von $A,B,C\ldots$ ist Theil von $\Gf(A,B,C\ldots)$.

Der Beweis folgt aus \R{17}.

\Gap
\Art{19}{Satz.} Jeder Theil von $\Gf(A,B,C\ldots)$ ist Gemeintheil von $A,B,C\ldots$

Der Beweis folgt aus \R{17}, \R{7}.

\Gap
\Art{20}{Satz.} Ist jedes der Systeme $A,B,C\ldots$ Ganzes (\R{3}) von einem der Systeme $P,Q\ldots$, so ist
\[
\Gf(P,Q\ldots)\partof\Gf(A,B,C\ldots).
\]

Beweis. Denn jedes Element von $\Gf(P,Q\ldots)$ ist gemeinsames Element von $P,Q\ldots$, also auch gemeinsames Element von $A,B,C\ldots$, w.~z.~b.~w.

\PaperStart{15}{2}{§ 2. Abbildung eines Systems}{0}
\NFolio{W}{6}\ParTitle{2}{Abbildung eines Systems.}

\Art{21}{Erklärung.}\Fn{Vergl. Dirichlet's Vorlesungen über Zahlentheorie, dritte Auflage, 1879, \S.~163.} \Example{1}Unter einer \emph{Abbildung} $\varphi$ eines Systems $S$ wird ein Gesetz verstanden, nach welchem zu jedem bestimmten Element $s$ von $S$ ein bestimmtes Ding \emph{gehört}, welches \Example{11}das \emph{Bild} von $s$ heißt und mit $\varphi(s)$ bezeichnet wird; wir sagen auch, daß $\varphi(s)$ dem Element $s$ \emph{entspricht}, daß $\varphi(s)$ durch die Abbildung $\varphi$ aus $s$ \emph{entsteht} oder \emph{erzeugt} wird, daß $s$ durch die Abbildung $\varphi$ in $\varphi(s)$ \emph{übergeht}. Ist nun $T$ irgend ein Theil von $S$, so ist in der Abbildung $\varphi$ von $S$ zugleich eine bestimmte Abbildung von $T$ enthalten, welche der Einfachheit wegen wohl mit demselben Zeichen $\varphi$ bezeichnet werden darf und darin besteht, daß jedem Elemente $t$ des Systems $T$ dasselbe Bild $\varphi(t)$ entspricht, welches $t$ als Element von $S$ besitzt; zugleich soll das System, welches aus allen Bildern $\varphi(t)$ besteht, das \emph{Bild} von $T$ heißen und mit $\varphi(T)$ bezeichnet werden, wodurch auch die Bedeutung von $\varphi(S)$ erklärt ist. Als ein Beispiel einer Abbildung eines Systems ist schon die Belegung seiner Elemente mit bestimmten Zeichen oder Namen anzusehen. Die einfachste Abbildung eines Systems ist diejenige, durch welche jedes seiner Elemente in sich selbst übergeht; sie soll die \Example{51}\emph{identische} Abbildung des Systems heißen. Der Bequemlichkeit halber wollen wir in den folgenden Sätzen \R{22}, \R{23}, \R{24}, die sich auf eine beliebige Abbildung $\varphi$ eines beliebigen Systems $S$ beziehen, die Bilder von Elementen $s$ und Theilen $T$ entsprechend durch $s'$ und $T'$ bezeichnen; außerdem setzen wir fest, daß kleine und große lateinische Buchstaben ohne Accent immer Elemente und Theile dieses Systems $S$ bedeuten sollen.

\Gap
\NFolio{W}{7}\Art{22}{Satz.}\Fn{Vergl. Satz \R{27}.} Ist $A\partof B$, so ist $A'\partof B'$.

Beweis. Denn jedes Element von $A'$ ist das Bild eines in $A$, also auch in $B$ enthaltenen Elementes und ist folglich Element von $B'$, w.~z.~b.~w.

\Gap
\Art{23}{Satz.} Das Bild von $\Mf(A,B,C\ldots)$ ist $\Mf(A',B',C'\ldots)$.

Beweis. Bezeichnet man das System $\Mf(A,B,C\ldots)$, welches nach \R{10} ebenfalls Theil von $S$ ist, mit $M$, so ist jedes Element seines Bildes $M'$ das Bild $m'$ eines Elementes $m$ von $M$; da nun $m$ nach \R{8} auch Element von einem der Systeme $A,B,C\ldots$, und folglich $m'$ Element von einem der Systeme $A',B',C'\ldots$, also nach \R{8} auch Element von $\Mf(A',B',C'\ldots)$ ist, so ist nach \R{3}
\[
M'\partof\Mf(A',B',C'\ldots).
\]
 Andererseits, da $A,B,C\ldots$ nach \R{9} Theile von $M$, also $A',B',C'\ldots$ nach \R{22} Theile von $M'$ sind, so ist nach \R{10} auch
\[
\Mf(A',B',C'\ldots)\partof M',
\]
und hieraus in Verbindung mit dem Obigen folgt nach \R{5} der zu beweisende Satz
\[
M'=\Mf(A',B',C'\ldots).
\]

\Gap
\Art{24}{Satz.}\Fn{Vergl. Satz \R{29}.} Das Bild jedes Gemeintheils von $A,B,C\ldots$, also auch das der Gemeinheit $\Gf(A,B,C\ldots)$ ist Theil von $\Gf(A',B',C'\ldots)$.

Beweis. Denn dasselbe ist nach \R{22} Gemeintheil von $A',B',C'\ldots$, woraus der Satz nach \R{18} folgt.

\Gap
\Art{25}{Erklärung und Satz.} Ist $\varphi$ eine Abbildung eines Systems $S$, und $\psi$ eine Abbildung des Bildes $S'=\varphi(S)$, so entspringt hieraus immer eine aus $\varphi$ und $\psi$ \Example{103}\emph{zusammengesetzte}\Fn{Eine Verwechselung dieser Zusammensetzung von Abbildungen mit derjenigen der Systeme von Elementen (\R{8}) ist wohl nicht zu befürchten.} Abbildung $\theta$ von $S$, welche darin besteht, daß jedem Elemente $s$ von $S$ das Bild
\[
\theta(s)=\psi(s')=\psi(\varphi(s))
\]
\NFolio{W}{8}entspricht, wo wieder $\varphi(s)=s'$ gesetzt ist. Diese Abbildung $\theta$ kann kurz durch das Symbol $\psi\cdot\varphi$ oder $\psi\varphi$, das Bild $\theta(s)$ durch $\psi\varphi(s)$ bezeichnet werden, wobei auf die Stellung der Zeichen $\varphi,\psi$ wohl zu achten ist, weil das Zeichen $\varphi\psi$ im Allgemeinen bedeutungslos ist und nur dann einen Sinn hat, wenn $\psi(S')\partof S$ ist. Bedeutet nun $\chi$ eine Abbildung des Systems $\psi(S')=\psi\varphi(S)$, und $\eta$ die aus $\psi$ und $\chi$ zusammengesetzte Abbildung $\chi\psi$ des Systems $S'$, so ist $\chi\theta(s)=\chi\psi(s')=\eta(s')=\eta\varphi(s)$, also stimmen die zusammengesetzten Abbildungen $\chi\theta$ und $\eta\varphi$ für jedes Element $s$ von $S$ mit einander überein, d.~h. es ist $\chi\theta=\eta\varphi$. Dieser Satz kann nach der Bedeutung von $\theta$ und $\eta$ füglich durch
\[
\chi\cdot\psi\varphi=\chi\psi\cdot\varphi
\]
ausgedrückt, und diese aus $\varphi,\psi,\chi$ zusammengesetzte Abbildung kann kurz durch $\chi\psi\varphi$ bezeichnet werden.

\PaperStart{16}{2}{§ 3. Aehnlichkeit einer Abbildung. Aehnliche Systeme}{0}
\ParTitle{3}{Aehnlichkeit einer Abbildung. Aehnliche Systeme.}

\Art{26}{Erklärung.} Eine Abbildung $\varphi$ eines Systems $S$ \Example{3}heißt \emph{ähnlich} (oder \emph{deutlich}), wenn verschiedenen Elementen $a,b$ des Systems $S$ stets verschiedene Bilder $a'=\varphi(a)$, $b'=\varphi(b)$ entsprechen. Da in diesem Falle umgekehrt aus $s'=t'$ stets $s=t$ folgt, so ist jedes Element des Systems $S'=\varphi(S)$ das Bild $s'$ von einem einzigen, vollständig bestimmten Elemente $s$ des Systems $S$, und man kann daher der Abbildung $\varphi$ von $S$ eine \Example{86}\emph{umgekehrte}, etwa mit $\overline{\varphi}$ zu bezeichnende Abbildung des Systems $S'$ gegenüberstellen, welche darin besteht, daß jedem Elemente $s'$ von $S'$ das Bild $\overline{\varphi}(s')=s$ entspricht, und offenbar ebenfalls ähnlich ist. Es leuchtet ein, daß $\overline{\varphi}(S')=S$, daß ferner $\varphi$ die zu $\overline{\varphi}$ gehörige umgekehrte Abbildung, und daß die nach \R{25} aus $\varphi$ und $\overline{\varphi}$ zusammengesetzte \NFolio{W}{9}Abbildung $\overline{\varphi}\varphi$ die identische Abbildung von $S$ ist (\R{21}). Zugleich ergeben sich folgende Ergänzungen zu \Sec{15}{\S.~2} unter Beibehaltung der dortigen Bezeichnungen.

\Gap
\Art{27}{Satz.}\Fn{Vergl. Satz \R{22}.} Ist $A'\partof B'$, so ist $A\partof B$.

Beweis. Denn wenn $a$ ein Element von $A$, so ist $a'$ ein Element von $A'$, also auch von $B'$, mithin $=b'$, wo $b$ ein Element von $B$; da aber aus $a'=b'$ immer $a=b$ folgt, so ist jedes Element $a$ von $A$ auch Element von $B$, w.~z.~b.~w.

\Gap
\Art{28}{Satz.} Ist $A'=B'$, so ist $A=B$.

Der Beweis folgt aus \R{27}, \R{4}, \R{5}.

\Gap
\Art{29}{Satz.}\Fn{Vergl. Satz \R{24}.} Ist $G=\Gf(A,B,C\ldots)$, so ist
\[
G'=\Gf(A',B',C'\ldots).
\]

Beweis. Jedes Element von $\Gf(A',B',C'\ldots)$ ist jedenfalls in $S'$ enthalten, also das Bild $g'$ eines in $S$ enthaltenen Elementes $g$; da aber $g'$ gemeinsames Element von $A',B',C'\ldots$ ist, so muß $g$ nach \R{27} gemeinsames Element von $A,B,C\ldots$, also auch Element von $G$ sein; mithin ist jedes Element von $\Gf(A',B',C'\ldots)$ Bild eines Elementes $g$ von $G$, also Element von $G'$, d.~h. es ist $\Gf(A',B',C'\ldots)\partof G'$, und hieraus folgt unser Satz mit Rücksicht auf \R{24}, \R{5}.

\Gap
\Art{30}{Satz.} Die identische Abbildung eines Systems ist immer eine ähnliche Abbildung.

\Gap
\Art{31}{Satz.} Ist $\varphi$ eine ähnliche Abbildung von $S$, und $\psi$ eine ähnliche Abbildung von $\varphi(S)$, so ist die aus $\varphi$ und $\psi$ zusammengesetzte Abbildung $\psi\varphi$ von $S$ ebenfalls eine ähnliche, und die zugehörige umgekehrte Abbildung $\overline{\psi\varphi}$ ist $=\overline{\varphi}\,\overline{\psi}$.

Beweis. Denn verschiedenen Elementen $a,b$ von $S$ entsprechen verschiedene Bilder $a'=\varphi(a)$, $b'=\varphi(b)$, und diesen wieder verschiedene Bilder $\psi(a')=\psi\varphi(a)$, $\psi(b')=\psi\varphi(b)$, also ist \NFolio{W}{10}$\psi\varphi$ eine ähnliche Abbildung. Außerdem geht jedes Element $\psi\varphi(s)=\psi(s')$ des Systems $\psi\varphi(S)$ durch $\overline{\psi}$ in $s'=\varphi(s)$ und dieses durch $\overline{\varphi}$ in $s$ über, also geht $\psi\varphi(s)$ durch $\overline{\varphi}\,\overline{\psi}$ in $s$ über, w.~z.~b.~w.

\Gap
\Art{32}{Erklärung.} Die Systeme $R,S$ \Example{4}heißen \emph{ähnlich}, wenn es eine derartige ähnliche Abbildung $\varphi$ von $S$ giebt, daß $\varphi(S)=R$, also auch $\overline{\varphi}(R)=S$ wird. Offenbar ist nach \R{30} jedes System sich selbst ähnlich.

\Gap
\Art{33}{Satz.} Sind $R,S$ ähnliche Systeme, so ist jedes mit $R$ ähnliche System $Q$ auch mit $S$ ähnlich.

Beweis. Denn sind $\varphi,\psi$ solche ähnliche Abbildungen von $S,R$, daß $\varphi(S)=R$, $\psi(R)=Q$ wird, so ist (nach \R{31}) $\psi\varphi$ eine solche ähnliche Abbildung von $S$, daß $\psi\varphi(S)=Q$ wird, w.~z.~b.~w.

\Gap
\Art{34}{Erklärung.} Man kann daher alle Systeme in \emph{Classen} eintheilen, indem man in eine bestimmte Classe alle und nur die Systeme $Q,R,S\ldots$ aufnimmt, welche einem bestimmten System $R$, dem \Example{75}\emph{Repräsentanten} der Classe, ähnlich sind; nach dem vorhergehenden Satze \R{33} ändert sich die Classe nicht, wenn irgend ein anderes, ihr angehöriges System $S$ als Repräsentant gewählt wird.

\Gap
\Art{35}{Satz.} Sind $R,S$ ähnliche Systeme, so ist jeder Theil von $S$ auch einem Theile von $R$, jeder echte Theil von $S$ auch einem echten Theile von $R$ ähnlich.

Beweis. Denn wenn $\varphi$ eine ähnliche Abbildung von $S$, $\varphi(S)=R$, und $T\partof S$ ist, so ist nach \R{22} das mit $T$ ähnliche System $\varphi(T)\partof R$; ist ferner $T$ echter Theil von $S$, und $s$ ein nicht in $T$ enthaltenes Element von $S$, so kann das in $R$ enthaltene Element $\varphi(s)$ nach \R{27} nicht in $\varphi(T)$ enthalten sein; mithin ist $\varphi(T)$ echter Theil von $R$, w.~z.~b.~w.

\PaperStart{17}{2}{§ 4. Abbildung eines Systems in sich selbst}{0}
\NFolio{W}{11}\ParTitle{4}{Abbildung eines Systems in sich selbst.}

\Art{36}{Erklärung.} Ist $\varphi$ eine ähnliche oder unähnliche Abbildung eines Systems $S$, und $\varphi(S)$ Theil eines Systems $Z$, so nennen wir $\varphi$ eine Abbildung von $S$ \emph{in} $Z$, und wir sagen, $S$ werde durch $\varphi$ in $Z$ abgebildet. Wir nennen daher $\varphi$ eine Abbildung des Systems $S$ \Example{2}\emph{in sich selbst}, wenn $\varphi(S)\partof S$ ist, und wir wollen in diesem Paragraphen die allgemeinen Gesetze einer solchen Abbildung $\varphi$ untersuchen. Hierbei bedienen wir uns derselben Bezeichnungen wie in \Sec{15}{\S.~2}, indem wir wieder $\varphi(s)=s'$, $\varphi(T)=T'$ setzen. Diese Bilder $s',T'$ sind zufolge \R{22}, \R{7} jetzt selbst wieder Elemente oder Theile von $S$, wie alle mit lateinischen Buchstaben bezeichneten Dinge.

\Gap
\Art{37}{Erklärung.} $K$ \Example{56}heißt eine \emph{Kette}, wenn $K'\partof K$ ist. Wir bemerken ausdrücklich, daß dieser Name dem Theile $K$ des Systems $S$ nicht etwa an sich zukommt, sondern nur in Beziehung auf die bestimmte Abbildung $\varphi$ ertheilt wird; in Bezug auf eine andere Abbildung des Systems $S$ in sich selbst kann $K$ sehr wohl keine Kette sein.

\Gap
\Art{38}{Satz.} $S$ ist eine Kette.

\Gap
\Art{39}{Satz.} Das Bild $K'$ einer Kette $K$ ist eine Kette.

Beweis. Denn aus $K'\partof K$ folgt nach \R{22} auch $(K')'\partof K'$, w.~z.~b.~w.

\Gap
\Art{40}{Satz.} Ist $A$ Theil einer Kette $K$, so ist auch $A'\partof K$.

Beweis. Denn aus $A\partof K$ folgt (nach \R{22}) $A'\partof K'$, und da (nach \R{37}) $K'\partof K$ ist, so folgt (nach \R{7}) $A'\partof K$, w.~z.~b.~w.

\Gap
\Art{41}{Satz.} Ist das Bild $A'$ Theil einer Kette $L$, so giebt es eine Kette $K$, welche den Bedingungen $A\partof K$, $K'\partof L$ genügt; und zwar ist $\Mf(A,L)$ eine solche Kette $K$.

\NFolio{W}{12}Beweis. Setzt man wirklich $K=\Mf(A,L)$, so ist nach \R{9} die eine Bedingung $A\partof K$ erfüllt. Da nach \R{23} ferner $K'=\Mf(A',L')$, und nach Annahme $A'\partof L$, $L'\partof L$ ist, so ist nach \R{10} auch die andere Bedingung $K'\partof L$ erfüllt, und hieraus folgt, weil (nach \R{9}) $L\partof K$ ist, auch $K'\partof K$, d.~h. $K$ ist eine Kette, w.~z.~b.~w.

\Gap
\Art{42}{Satz.} Ein aus lauter Ketten $A,B,C\ldots$ zusammengesetztes System $M$ ist eine Kette.

Beweis. Da (nach \R{23}) $M'=\Mf(A',B',C'\ldots)$, und nach Annahme $A'\partof A$, $B'\partof B$, $C'\partof C\ldots$ ist, so folgt (nach \R{12}) $M'\partof M$, w.~z.~b.~w.

\Gap
\Art{43}{Satz.} Die Gemeinheit $G$ von lauter Ketten $A,B,C\ldots$ ist eine Kette.

Beweis. Da $G$ nach \R{17} Gemeintheil von $A,B,C\ldots$, also $G'$ nach \R{22} Gemeintheil von $A',B',C'\ldots$, und nach Annahme $A'\partof A$, $B'\partof B$, $C'\partof C\ldots$ ist, so ist (nach \R{7}) $G'$ auch Gemeintheil von $A,B,C\ldots$ und folglich nach \R{18} auch Theil von $G$, w.~z.~b.~w.

\Gap
\Art{44}{Erklärung.} Ist $A$ irgend ein Theil von $S$, so wollen wir mit $A_0$ die Gemeinheit aller derjenigen Ketten (z.~B. $S$) bezeichnen, von welchen $A$ Theil ist; diese Gemeinheit $A_0$ existirt (vergl. \R{17}), weil ja $A$ selbst Gemeintheil aller dieser Ketten ist. Da ferner $A_0$ nach \R{43} eine Kette ist, so wollen wir $A_0$ die \Example{57}\emph{Kette des Systems} $A$ oder kurz die Kette von $A$ nennen. Auch diese Erklärung bezieht sich durchaus auf die zu Grunde liegende bestimmte Abbildung $\varphi$ des Systems $S$ in sich selbst, und wenn es später der Deutlichkeit wegen nöthig wird, so wollen wir statt $A_0$ lieber das Zeichen $\varphi_0(A)$ setzen, und ebenso werden wir die einer anderen Abbildung $\omega$ entsprechende Kette von $A$ mit $\omega_0(A)$ bezeichnen. Es gelten nun für diesen sehr wichtigen Begriff die folgenden Sätze.

\Gap
\Art{45}{Satz.} Es ist $A\partof A_0$.

Beweis. Denn $A$ ist Gemeintheil aller derjenigen Ketten, deren Gemeinheit $A_0$ ist, woraus der Satz nach \R{18} folgt.

\Gap
\NFolio{W}{13}\Art{46}{Satz.} Es ist $(A_0)'\partof A_0$.

Beweis. Denn nach \R{44} ist $A_0$ eine Kette (\R{37}).

\Gap
\Art{47}{Satz.} Ist $A$ Theil einer Kette $K$, so ist auch $A_0\partof K$.

Beweis. Denn $A_0$ ist die Gemeinheit und folglich auch ein Gemeintheil aller der Ketten $K$, von denen $A$ Theil ist.

\Gap
\Art{48}{Bemerkung.} Man überzeugt sich leicht, daß der in \R{44} erklärte Begriff der Kette $A_0$ durch die vorstehenden Sätze \R{45}, \R{46}, \R{47} vollständig charakterisirt ist.

\Gap
\Art{49}{Satz.} Es ist $A'\partof(A_0)'$.

Der Beweis folgt aus \R{45}, \R{22}.

\Gap
\Art{50}{Satz.} Es ist $A'\partof A_0$.

Der Beweis folgt aus \R{49}, \R{46}, \R{7}.

\Gap
\Art{51}{Satz.} Ist $A$ eine Kette, so ist $A_0=A$.

Beweis. Da $A$ Theil der Kette $A$ ist, so ist nach \R{47} auch $A_0\partof A$, woraus nach \R{45}, \R{5} der Satz folgt.

\Gap
\Art{52}{Satz.} Ist $B\partof A$, so ist $B\partof A_0$.

Der Beweis folgt aus \R{45}, \R{7}.

\Gap
\Art{53}{Satz.} Ist $B\partof A_0$, so ist $B_0\partof A_0$, und umgekehrt.

Beweis. Weil $A_0$ eine Kette ist, so folgt nach \R{47} aus $B\partof A_0$ auch $B_0\partof A_0$; umgekehrt, wenn $B_0\partof A_0$, so folgt nach \R{7} auch $B\partof A_0$, weil (nach \R{45}) $B\partof B_0$ ist.

\Gap
\Art{54}{Satz.} Ist $B\partof A$, so ist $B_0\partof A_0$.

Der Beweis folgt aus \R{52}, \R{53}.

\Gap
\Art{55}{Satz.} Ist $B\partof A_0$, so ist auch $B'\partof A_0$.

Beweis. Denn nach \R{53} ist $B_0\partof A_0$, und da (nach \R{50}) $B'\partof B_0$ ist, so folgt der zu beweisende Satz aus \R{7}. Dasselbe ergiebt sich, wie leicht zu sehen, auch aus \R{22}, \R{46}, \R{7}, oder auch aus \R{40}.

\Gap
\Art{56}{Satz.} Ist $B\partof A_0$, so ist $(B_0)'\partof(A_0)'$.

Der Beweis folgt aus \R{53}, \R{22}.

\Gap
\Art{57}{Satz und Erklärung.} Es ist $(A_0)'=(A')_0$, d.~h. das Bild der Kette von $A$ ist zugleich die Kette des Bildes von $A$. Man kann daher dieses System kurz durch $A'_0$ bezeichnen und nach \NFolio{W}{14}Belieben das \Example{58}\emph{Kettenbild} oder die \emph{Bildkette} von $A$ nennen. Nach der deutlicheren in \R{44} angegebenen Bezeichnung würde der Satz durch $\varphi(\varphi_0(A))=\varphi_0(\varphi(A))$ auszudrücken sein.

Beweis. Setzt man zur Abkürzung $(A')_0=L$, so ist $L$ eine Kette (\R{44}), und nach \R{45} ist $A'\partof L$, mithin giebt es nach \R{41} eine Kette $K$, welche den Bedingungen $A\partof K$, $K'\partof L$ genügt; hieraus folgt nach \R{47} auch $A_0\partof K$, also $(A_0)'\partof K'$, und folglich nach \R{7} auch $(A_0)'\partof L$, d.~h.
\[
(A_0)'\partof(A')_0.
\]
Da nach \R{49} ferner $A'\partof(A_0)'$, und $(A_0)'$ nach \R{44}, \R{39} eine Kette ist, so ist nach \R{47} auch
\[
(A')_0\partof(A_0)',
\]
woraus in Verbindung mit dem obigen Ergebniß der zu beweisende Satz folgt (\R{5}).

\Gap
\Art{58}{Satz.} Es ist $A_0=\Mf(A,A'_0)$, d.~h. die Kette von $A$ ist zusammengesetzt aus $A$ und der Bildkette von $A$.

Beweis. Setzt man zur Abkürzung wieder
\[
L=A'_0=(A_0)'=(A')_0 \quad\text{und}\quad K=\Mf(A,L),
\]
so ist (nach \R{45}) $A'\partof L$, und da $L$ eine Kette ist, so gilt nach \R{41} dasselbe von $K$; da ferner $A\partof K$ ist (\R{9}), so folgt nach \R{47} auch
\[
A_0\partof K.
\]
Andererseits, da (nach \R{45}) $A\partof A_0$, und nach \R{46} auch $L\partof A_0$, so ist nach \R{10} auch
\[
K\partof A_0,
\]
woraus in Verbindung mit dem obigen Ergebniß der zu beweisende Satz $A_0=K$ folgt (\R{5}).

\Gap
\Art{59}{\Example{92}Satz der vollständigen Induction.} Um zu beweisen, daß die Kette $A_0$ Theil irgend eines Systems $\Sigma$ ist~--- mag letzteres Theil von $S$ sein oder nicht~---, genügt es zu zeigen,

$\varrho$. daß $A\partof\Sigma$, und

$\sigma$. daß das Bild jedes gemeinsamen Elementes von $A_0$ und $\Sigma$ ebenfalls Element von $\Sigma$ ist.

\NFolio{W}{15}Beweis. Denn wenn $\varrho$ wahr ist, so existirt nach \R{45} jedenfalls die Gemeinheit $G=\Gf(A_0,\Sigma)$, und zwar ist (nach \R{18}) $A\partof G$; da außerdem nach \R{17}
\[
G\partof A_0
\]
ist, so ist $G$ auch Theil unseres Systems $S$, welches durch $\varphi$ in sich selbst abgebildet ist, und zugleich folgt nach \R{55} auch $G'\partof A_0$. Wenn nun $\sigma$ ebenfalls wahr, d.~h. wenn $G'\partof\Sigma$ ist, so muß $G'$ als Gemeintheil der Systeme $A_0,\Sigma$ nach \R{18} Theil ihrer Gemeinheit $G$ sein, d.~h. $G$ ist eine Kette (\R{37}), und da, wie schon oben bemerkt, $A\partof G$ ist, so folgt nach \R{47} auch
\[
A_0\partof G,
\]
und hieraus in Verbindung mit dem obigen Ergebniß $G=A_0$, also nach \R{17} auch $A_0\partof\Sigma$, w.~z.~b.~w.

\Gap
\Art{60}{} Der vorstehende Satz bildet, wie sich später zeigen wird, die wissenschaftliche Grundlage für die unter dem Namen der \emph{vollständigen Induction} (des Schlusses von $n$ auf $n+1$) bekannte Beweisart, und er kann auch auf folgende Weise ausgesprochen werden: Um zu beweisen, daß alle Elemente der Kette $A_0$ eine gewisse Eigenschaft $\mathbffrak{E}$ besitzen (oder daß ein Satz $\mathbffrak{S}$, in welchem von einem unbestimmten Dinge $n$ die Rede ist, wirklich für alle Elemente $n$ der Kette $A_0$ gilt), genügt es zu zeigen,

$\varrho$. daß alle Elemente $a$ des Systems $A$ die Eigenschaft $\mathbffrak{E}$ besitzen (oder daß $\mathbffrak{S}$ für alle $a$ gilt), und

$\sigma$. daß dem Bilde $n'$ jedes solchen Elementes $n$ von $A_0$, welches die Eigenschaft $\mathbffrak{E}$ besitzt, dieselbe Eigenschaft $\mathbffrak{E}$ zukommt (oder daß der Satz $\mathbffrak{S}$, sobald er für ein Element $n$ von $A_0$ gilt, gewiß auch für dessen Bild $n'$ gelten muß).

In der That, bezeichnet man mit $\Sigma$ das System aller Dinge, welche die Eigenschaft $\mathbffrak{E}$ besitzen (oder für welche der Satz $\mathbffrak{S}$ gilt), so leuchtet die vollständige Uebereinstimmung der jetzigen Ausdrucksweise des Satzes mit der in \R{59} gebrauchten unmittelbar ein.

\Gap
\Art{61}{Satz.} Die Kette von $\Mf(A,B,C\ldots)$ ist $\Mf(A_0,B_0,C_0\ldots)$.

\NFolio{W}{16}Beweis. Bezeichnet man mit $M$ das erstere, mit $K$ das letztere System, so ist $K$ nach \R{42} eine Kette. Da nun jedes der Systeme $A,B,C\ldots$ nach \R{45} Theil von einem der Systeme $A_0,B_0,C_0\ldots$, mithin (nach \R{12}) $M\partof K$ ist, so folgt nach \R{47} auch
\[
M_0\partof K.
\]
Andererseits, da nach \R{9} jedes der Systeme $A,B,C\ldots$ Theil von $M$, also nach \R{45}, \R{7} auch Theil der Kette $M_0$ ist, so muß nach \R{47} auch jedes der Systeme $A_0,B_0,C_0\ldots$ Theil von $M_0$, mithin nach \R{10}
\[
K\partof M_0
\]
sein, woraus in Verbindung mit dem Obigen der zu beweisende\Sic{satz} $M_0=K$ folgt (\R{5}).

\Gap
\Art{62}{Satz.} Die Kette von $\Gf(A,B,C\ldots)$ ist Theil von $\Gf(A_0,B_0,C_0\ldots)$.

Beweis. Bezeichnet man mit $G$ das erstere, mit $K$ das letztere System, so ist $K$ nach \R{43} eine Kette. Da nun jedes der Systeme $A_0,B_0,C_0\ldots$ nach \R{45} Ganzes von einem der Systeme $A,B,C\ldots$, mithin (nach \R{20}) $G\partof K$ ist, so folgt aus \R{47} der zu beweisende Satz $G_0\partof K$.

\Gap
\Art{63}{Satz.} Ist $K'\partof L\partof K$, also $K$ eine Kette, so ist auch $L$ eine Kette. Ist dieselbe echter Theil von $K$, und $U$ das System aller derjenigen Elemente von $K$, die nicht in $L$ enthalten sind, ist ferner die Kette $U_0$ echter Theil von $K$, und $V$ das System aller derjenigen Elemente von $K$, die nicht in $U_0$ enthalten sind, so ist $K=\Mf(U_0,V)$ und $L=\Mf(U'_0,V)$. Ist endlich $L=K'$, so ist $V\partof V'$.

Der Beweis dieses Satzes, von dem wir (wie von den beiden vorhergehenden) keinen Gebrauch machen werden, möge dem Leser überlassen bleiben.

\PaperStart{18}{2}{§ 5. Das Endliche und Unendliche}{0}
\NFolio{W}{17}\ParTitle{5}{Das Endliche und Unendliche.}

\Art{64}{Erklärung.}\Fn{Will man den Begriff ähnlicher Systeme (\R{32}) nicht benutzen, so muß man sagen: $S$ heißt unendlich, wenn es einen echten Theil von $S$ giebt (\R{6}), in welchem $S$ sich deutlich (ähnlich) abbilden läßt (\R{26}, \R{36}). In dieser Form habe ich die Definition des Unendlichen, welche den Kern meiner ganzen Untersuchung bildet, im September 1882 Herrn G. Cantor, und schon mehrere Jahre früher auch den Herren Schwarz und Weber mitgetheilt. Alle anderen mir bekannten Versuche, das Unendliche vom Endlichen zu unterscheiden, scheinen mir so wenig gelungen zu sein, daß ich auf eine Kritik derselben verzichten zu dürfen glaube.} Ein System $S$ \Example{26}heißt \emph{unendlich}, wenn es einem echten Theile seiner selbst ähnlich ist (\R{32}); im entgegengesetzten Falle heißt $S$ ein \emph{endliches} System.

\Gap
\Art{65}{Satz.} Jedes aus einem einzigen Elemente bestehende System ist endlich.

Beweis. Denn ein solches System besitzt gar keinen echten Theil (\R{2}, \R{6}).

\Gap
\Art{66}{Satz.} Es giebt unendliche Systeme.

Beweis.\Fn{Eine ähnliche Betrachtung findet sich in \S.~13 der Paradoxien des Unendlichen von Bolzano (Leipzig, 1851).} Meine Gedankenwelt, d.~h. die Gesammtheit $S$ aller Dinge, welche Gegenstand meines Denkens sein können, ist unendlich. Denn wenn $s$ ein Element von $S$ bedeutet, so ist der Gedanke $s'$, daß $s$ Gegenstand meines Denkens sein kann, selbst ein Element von $S$. Sieht man dasselbe als Bild $\varphi(s)$ des Elementes $s$ an, so hat daher die hierdurch bestimmte Abbildung $\varphi$ von $S$ die Eigenschaft, daß das Bild $S'$ Theil von $S$ ist; und zwar ist $S'$ echter Theil von $S$, weil es in $S$ Elemente giebt (z.~B. mein eigenes Ich), welche von jedem solchen Gedanken $s'$ verschieden und deshalb nicht in $S'$ enthalten sind. Endlich leuchtet ein, daß, wenn \NFolio{W}{18}$a,b$ verschiedene Elemente von $S$ sind, auch ihre Bilder $a',b'$ verschieden sind, daß also die Abbildung $\varphi$ eine deutliche (ähnliche) ist (\R{26}). Mithin ist $S$ unendlich, w.~z.~b.~w.

\Gap
\Art{67}{Satz.} Sind $R,S$ ähnliche Systeme, so ist $R$ endlich oder unendlich, je nachdem $S$ endlich oder unendlich ist.

Beweis. Ist $S$ unendlich, also ähnlich einem echten Theile $S'$ seiner selbst, so muß, wenn $R$ und $S$ ähnlich sind, $S'$ nach \R{33} ähnlich mit $R$ und nach \R{35} zugleich ähnlich mit einem echten Theile von $R$ sein, welcher mithin nach \R{33} selbst ähnlich mit $R$ ist; also ist $R$ unendlich, w.~z.~b.~w.

\Gap
\Art{68}{Satz.} Jedes System $S$, welches einen unendlichen Theil $T$ besitzt, ist ebenfalls unendlich; oder mit anderen Worten, jeder Theil eines endlichen Systems ist endlich.

Beweis. Ist $T$ unendlich, giebt es also eine solche ähnliche Abbildung $\psi$ von $T$, daß $\psi(T)$ ein echter Theil von $T$ wird, so kann man, wenn $T$ Theil von $S$ ist, diese Abbildung $\psi$ zu einer Abbildung $\varphi$ von $S$ erweitern, indem man, wenn $s$ irgend ein Element von $S$ bedeutet, $\varphi(s)=\psi(s)$ oder $\varphi(s)=s$ setzt, je nachdem $s$ Element von $T$ ist oder nicht. Diese Abbildung $\varphi$ ist eine ähnliche; bedeuten nämlich $a,b$ verschiedene Elemente von $S$, so ist, wenn sie zugleich in $T$ enthalten sind, das Bild $\varphi(a)=\psi(a)$ verschieden von dem Bilde $\varphi(b)=\psi(b)$, weil $\psi$ eine ähnliche Abbildung ist; wenn ferner $a$ in $T$, $b$ nicht in $T$ enthalten ist, so ist $\varphi(a)=\psi(a)$ verschieden von $\varphi(b)=b$, weil $\psi(a)$ in $T$ enthalten ist; wenn endlich weder $a$ noch $b$ in $T$ enthalten ist, so ist ebenfalls $\varphi(a)=a$ verschieden von $\varphi(b)=b$, was zu zeigen war. Da ferner $\psi(T)$ Theil von $T$, also nach \R{7} auch Theil von $S$ ist, so leuchtet ein, daß auch $\varphi(S)\partof S$ ist. Da endlich $\psi(T)$ echter Theil von $T$ ist, so giebt es in $T$, also auch in $S$ ein Element $t$, welches nicht in $\psi(T)=\varphi(T)$ enthalten ist; da nun das Bild $\varphi(s)$ jedes nicht in $T$ enthaltenen Elementes $s$ selbst $=s$, also auch von $t$ verschieden ist, so kann $t$ überhaupt nicht in $\varphi(S)$ \NFolio{W}{19}enthalten sein; mithin ist $\varphi(S)$ echter Theil von $S$, und folglich ist $S$ unendlich, w.~z.~b.~w.

\Gap
\Art{69}{Satz.} Jedes System, welches einem Theile eines endlichen Systems ähnlich ist, ist selbst endlich.

Der Beweis folgt aus \R{67}, \R{68}.

\Gap
\Art{70}{Satz.} Ist $a$ ein Element von $S$, und ist der Inbegriff $T$ aller von $a$ verschiedenen Elemente von $S$ endlich, so ist auch $S$ endlich.

Beweis. Wir haben (nach \R{64}) zu zeigen, daß, wenn $\varphi$ irgend eine ähnliche Abbildung von $S$ in sich selbst bedeutet, das Bild $\varphi(S)$ oder $S'$ niemals ein echter Theil von $S$, sondern immer $=S$ ist. Offenbar ist $S=\Mf(a,T)$, und folglich nach \R{23}, wenn die Bilder wieder durch Accente bezeichnet werden, $S'=\Mf(a',T')$, und wegen der Aehnlichkeit der Abbildung $\varphi$ ist $a'$ nicht in $T'$ enthalten (\R{26}). Da ferner nach Annahme $S'\partof S$ ist, so muß $a'$ und ebenso jedes Element von $T'$ entweder $=a$, oder Element von $T$ sein. Wenn daher~--- welchen Fall wir zunächst behandeln wollen~--- $a$ nicht in $T'$ enthalten ist, so muß $T'\partof T$ und folglich $T'=T$ sein, weil $\varphi$ eine ähnliche Abbildung, und weil $T$ ein endliches System ist; und da $a'$, wie bemerkt, nicht in $T'$, d.~h. nicht in $T$ enthalten ist, so muß $a'=a$ sein, und folglich ist in diesem Falle wirklich $S'=S$, wie behauptet war. Im entgegengesetzten Falle, wenn $a$ in $T'$ enthalten und folglich das Bild $b'$ eines in $T$ enthaltenen Elementes $b$ ist, wollen wir mit $U$ den Inbegriff aller derjenigen Elemente $u$ von $T$ bezeichnen, welche von $b$ verschieden sind; dann ist $T=\Mf(b,U)$, und (nach \R{15}) $S=\Mf(a,b,U)$, also $S'=\Mf(a',a,U')$. Wir bestimmen nun eine neue Abbildung $\psi$ von $T$, indem wir $\psi(b)=a'$ und allgemein $\psi(u)=u'$ setzen, wodurch (nach \R{23}) $\psi(T)=\Mf(a',U')$ wird. Offenbar ist $\psi$ eine ähnliche Abbildung, weil $\varphi$ eine solche war, und weil $a$ nicht in $U$, also auch $a'$ nicht in $U'$ enthalten ist. Da ferner $a$ und jedes Element $u$ verschieden von $b$ ist, so muß \NFolio{W}{20}(wegen der Aehnlichkeit von $\varphi$) auch $a'$ und jedes Element $u'$ verschieden von $a$ und folglich in $T$ enthalten sein; mithin ist $\psi(T)\partof T$, und da $T$ endlich ist, so muß $\psi(T)=T$, also $\Mf(a',U')=T$ sein. Hieraus folgt aber (nach \R{15})
\[
\Mf(a',a,U')=\Mf(a,T),
\]
d.~h. nach dem Obigen $S'=S$. Also ist auch in diesem Falle der erforderliche Beweis geführt.

\PaperStart{19}{2}{§ 6. Einfach unendliche Systeme. Reihe der natürlichen Zahlen}{0}
\ParTitle{6}{Einfach unendliche Systeme. Reihe der natürlichen Zahlen.}

\Art{71}{Erklärung.} Ein System $N$ heißt \Example{22}\emph{einfach unendlich}, wenn es eine solche ähnliche Abbildung $\varphi$ von $N$ in sich selbst giebt, daß $N$ als Kette (\R{44}) eines Elementes erscheint, welches nicht in $\varphi(N)$ enthalten ist. Wir nennen dies Element, das wir im Folgenden durch das Symbol $1$ bezeichnen wollen, das \Example{44}\emph{Grundelement} von $N$ und sagen zugleich, das einfach unendliche System $N$ sei durch diese Abbildung $\varphi$ \Example{37}\emph{geordnet}. Behalten wir die früheren bequemen Bezeichnungen für die Bilder und Ketten bei (\Sec{17}{\S.~4}), so besteht mithin das Wesen eines einfach unendlichen Systems $N$ in der Existenz einer Abbildung $\varphi$ von $N$ und eines Elementes $1$, die den folgenden Bedingungen $\alpha,\beta,\gamma,\delta$ genügen:

$\alpha$. $N'\partof N$.

$\beta$. $N=1_0$.

$\gamma$. Das Element $1$ ist nicht in $N'$ enthalten.

$\delta$. Die Abbildung $\varphi$ ist ähnlich.

Offenbar folgt aus $\alpha,\gamma,\delta$, daß jedes einfach unendliche System $N$ wirklich ein unendliches System ist (\R{64}), weil es einem echten Theile $N'$ seiner selbst ähnlich ist.

\Gap
\Art{72}{Satz.} In jedem unendlichen Systeme $S$ ist ein einfach unendliches System $N$ als Theil enthalten.

\NFolio{W}{21}Beweis. Es giebt nach \R{64} eine solche ähnliche Abbildung $\varphi$ von $S$, daß $\varphi(S)$ oder $S'$ ein echter Theil von $S$ wird; es giebt also ein Element $1$ in $S$, welches nicht in $S'$ enthalten ist. Die Kette $N=1_0$, welche dieser Abbildung $\varphi$ des Systems $S$ in sich selbst entspricht (\R{44}), ist ein einfach unendliches, durch $\varphi$ geordnetes System; denn die charakteristischen Bedingungen $\alpha,\beta,\gamma,\delta$ in \R{71} sind offenbar sämmtlich erfüllt.

\Gap
\Art{73}{Erklärung.} Wenn man bei der Betrachtung eines einfach unendlichen, durch eine Abbildung $\varphi$ geordneten Systems $N$ von der besonderen Beschaffenheit der Elemente gänzlich absieht, lediglich ihre Unterscheidbarkeit festhält und nur die Beziehungen auffaßt, in die sie durch die ordnende Abbildung $\varphi$ zu einander gesetzt sind, so heißen diese Elemente \Example{67}\emph{natürliche Zahlen} oder \Example{68}\emph{Ordinalzahlen} oder auch schlechthin \emph{Zahlen}, und das Grundelement $1$ heißt die \Example{45}\emph{Grundzahl} der \Example{100}\emph{Zahlenreihe} $N$. In Rücksicht auf diese Befreiung der Elemente von jedem anderen Inhalt (Abstraction) kann man die Zahlen mit Recht eine freie Schöpfung des menschlichen Geistes nennen. Die Beziehungen oder Gesetze, welche ganz allein aus den Bedingungen $\alpha,\beta,\gamma,\delta$ in \R{71} abgeleitet werden und deshalb in allen geordneten einfach unendlichen Systemen immer dieselben sind, wie auch die den einzelnen Elementen zufällig gegebenen Namen lauten mögen (vergl. \R{134}), bilden den nächsten Gegenstand der \Example{95}\emph{Wissenschaft von den Zahlen} oder der \emph{Arithmetik}. Aus den allgemeinen Begriffen und Sätzen des \Sec{17}{\S.~4} über Abbildung eines Systems in sich selbst entnehmen wir zunächst unmittelbar die folgenden Grundsätze, wobei unter $a,b\ldots m,n\ldots$ stets Elemente von $N$, also Zahlen, unter $A,B,C\ldots$ Theile von $N$, unter $a',b'\ldots m',n'\ldots A',B',C'\ldots$ die entsprechenden Bilder verstanden werden, welche durch die ordnende Abbildung $\varphi$ erzeugt und stets wieder Elemente oder Theile von $N$ sind; das Bild $n'$ einer Zahl $n$ wird auch die auf $n$ \emph{folgende} Zahl genannt.

\Gap
\NFolio{W}{22}\Art{74}{Satz.} Jede Zahl $n$ ist nach \R{45} in ihrer Kette $n_0$ enthalten, und nach \R{53} ist die Bedingung $n\partof m_0$ gleichwerthig mit $n_0\partof m_0$.

\Gap
\Art{75}{Satz.} Zufolge \R{57} ist $n'_0=(n_0)'=(n')_0$.

\Gap
\Art{76}{Satz.} Zufolge \R{46} ist $n'_0\partof n_0$.

\Gap
\Art{77}{Satz.} Zufolge \R{58} ist $n_0=\Mf(n,n'_0)$.

\Gap
\Art{78}{Satz.} Es ist $N=\Mf(1,N')$, also ist jede von der Grundzahl $1$ verschiedene Zahl Element von $N'$, d.~h. Bild einer Zahl.

Der Beweis folgt aus \R{77} und \R{71}.

\Gap
\Art{79}{Satz.} $N$ ist die \Example{99}einzige Zahlenkette, in welcher die Grundzahl $1$ enthalten ist.

Beweis. Denn wenn $1$ Element einer Zahlenkette $K$ ist, so ist nach \R{47} die zugehörige Kette $N\partof K$, folglich $N=K$, weil selbstverständlich $K\partof N$ ist.

\Gap
\Art{80}{Satz der vollständigen Induction (Schluß von $n$ auf $n'$).} Um zu beweisen, daß ein Satz für alle Zahlen $n$ einer Kette $m_0$ gilt, genügt es zu zeigen,

$\varrho$. daß er für $n=m$ gilt, und

$\sigma$. daß aus der Gültigkeit des Satzes für eine Zahl $n$ der Kette $m_0$ stets seine Gültigkeit auch für die folgende Zahl $n'$ folgt.

Dies ergiebt sich unmittelbar aus dem allgemeineren Satze \R{59} oder \R{60}. Am häufigsten wird der Fall auftreten, wo $m=1$, also $m_0$ die volle Zahlenreihe $N$ ist.

\PaperStart{20}{2}{§ 7. Größere und kleinere Zahlen}{0}
\ParTitle{7}{Größere und kleinere Zahlen.}

\Art{81}{Satz.} Jede Zahl $n$ ist verschieden von der auf sie folgenden Zahl $n'$.

Beweis durch vollständige Induction (\R{80}). Denn

\NFolio{W}{23}$\varrho$. der Satz ist wahr für die Zahl $n=1$, weil sie nicht in $N'$ enthalten ist (\R{71}), während die folgende Zahl $1'$ als Bild der in $N$ enthaltenen Zahl $1$ Element von $N'$ ist.

$\sigma$. Ist der Satz wahr für eine Zahl $n$, und setzt man die folgende Zahl $n'=p$, so ist $n$ verschieden von $p$, woraus nach \R{26} wegen der Aehnlichkeit (\R{71}) der ordnenden Abbildung $\varphi$ folgt, daß $n'$, also $p$ verschieden von $p'$ ist. Mithin gilt der Satz auch für die auf $n$ folgende Zahl $p$, w.~z.~b.~w.

\Gap
\Art{82}{Satz.} In der Bildkette $n'_0$ einer Zahl $n$ ist zwar (nach \R{74}, \R{75}) deren Bild $n'$, nicht aber die Zahl $n$ selbst enthalten.

Beweis durch vollständige Induction (\R{80}). Denn

$\varrho$. der Satz ist wahr für $n=1$, weil $1'_0=N'$, und weil nach \R{71} die Grundzahl $1$ nicht in $N'$ enthalten ist.

$\sigma$. Ist der Satz wahr für eine Zahl $n$, und setzt man wieder $n'=p$, so ist $n$ nicht in $p_0$ enthalten, also verschieden von jeder in $p_0$ enthaltenen Zahl $q$, woraus wegen der Aehnlichkeit von $\varphi$ folgt, daß $n'$, also $p$ verschieden von jeder in $p'_0$ enthaltenen Zahl $q'$, also nicht in $p'_0$ enthalten ist. Mithin gilt der Satz auch für die auf $n$ folgende Zahl $p$, w.~z.~b.~w.

\Gap
\Art{83}{Satz.} Die Bildkette $n'_0$ ist echter Theil der Kette $n_0$.

Der Beweis folgt aus \R{76}, \R{74}, \R{82}.

\Gap
\Art{84}{Satz.} Aus $m_0=n_0$ folgt $m=n$.

Beweis. Da (nach \R{74}) $m$ in $m_0$ enthalten, und
\[
m_0=n_0=\Mf(n,n'_0)
\]
ist (\R{77}), so müßte, wenn der Satz falsch, also $m$ verschieden von $n$ wäre, $m$ in der Kette $n'_0$ enthalten, folglich nach \R{74} auch $m_0\partof n'_0$, d.~h. $n_0\partof n'_0$ sein; da dies dem Satze \R{83} widerspricht, so ist unser Satz bewiesen.

\Gap
\Art{85}{Satz.} Wenn die Zahl $n$ nicht in der Zahlenkette $K$ enthalten ist, so ist $K\partof n'_0$.

Beweis durch vollständige Induction (\R{80}). Denn

$\varrho$. der Satz ist nach \R{78} wahr für $n=1$.

\NFolio{W}{24}$\sigma$. Ist der Satz wahr für eine Zahl $n$, so gilt er auch für die folgende Zahl $p=n'$; denn wenn $p$ in der Zahlenkette $K$ nicht enthalten ist, so kann nach \R{40} auch $n$ nicht in $K$ enthalten sein, und folglich ist nach unserer Annahme $K\partof n'_0$; da nun (nach \R{77}) $n'_0=p_0=\Mf(p,p'_0)$, also $K\partof\Mf(p,p'_0)$, und $p$ nicht in $K$ enthalten ist, so muß $K\partof p'_0$ sein, w.~z.~b.~w.

\Gap
\Art{86}{Satz.} Wenn die Zahl $n$ nicht in der Zahlenkette $K$ enthalten ist, wohl aber ihr Bild $n'$, so ist $K=n'_0$.

Beweis. Da $n$ nicht in $K$ enthalten ist, so ist (nach \R{85}) $K\partof n'_0$, und da $n'\partof K$, so ist nach \R{47} auch $n'_0\partof K$, folglich $K=n'_0$, w.~z.~b.~w.

\Gap
\Art{87}{Satz.} In jeder Zahlenkette $K$ giebt es eine und (nach \R{84}) nur eine Zahl $k$, deren Kette $k_0=K$ ist.

Beweis. Ist die Grundzahl $1$ in $K$ enthalten, so ist (nach \R{79}) $K=N=1_0$. Im entgegengesetzten Falle sei $Z$ das System aller nicht in $K$ enthaltenen Zahlen; da die Grundzahl $1$ in $Z$ enthalten, aber $Z$ nur ein echter Theil der Zahlenreihe $N$ ist, so kann (nach \R{79}) $Z$ keine Kette, d.~h. $Z'$ kann nicht Theil von $Z$ sein; es giebt daher in $Z$ eine Zahl $n$, deren Bild $n'$ nicht in $Z$, also gewiß in $K$ enthalten ist; da ferner $n$ in $Z$, also nicht in $K$ enthalten ist, so ist (nach \R{86}) $K=n'_0$, also $k=n'$, w.~z.~b.~w.

\Gap
\Art{88}{Satz.} Sind $m,n$ verschiedene Zahlen, so ist eine und (nach \R{83}, \R{84}) nur eine der Ketten $m_0,n_0$ echter Theil der anderen, und zwar ist entweder $n_0\partof m'_0$, oder $m_0\partof n'_0$.

Beweis. Ist $n$ in $m_0$ enthalten, also nach \R{74} auch $n_0\partof m_0$, so kann $m$ nicht in der Kette $n_0$ enthalten sein (weil sonst nach \R{74} auch $m_0\partof n_0$, also $m_0=n_0$, mithin nach \R{84} auch $m=n$ wäre), und hieraus folgt nach \R{85}, daß $n_0\partof m'_0$ ist. Im entgegengesetzten Falle, wenn $n$ nicht in der Kette $m_0$ enthalten ist, muß (nach \R{85}) $m_0\partof n'_0$ sein, w.~z.~b.~w.

\Gap
\NFolio{W}{25}\Art{89}{Erklärung.} Die Zahl $m$ heißt \emph{kleiner} als die Zahl $n$, und zugleich heißt $n$ \emph{größer} als $m$, in Zeichen
\[
m<n \quad\text{und}\quad n>m,
\]
wenn die Bedingung
\[
n_0\partof m'_0
\]
erfüllt ist, welche nach \R{74} auch durch
\[
n\partof m'_0
\]
ausgedrückt werden kann.

\Gap
\Art{90}{Satz.} Sind $m,n$ irgend welche Zahlen, so findet immer einer und nur einer der folgenden Fälle $\lambda,\mu,\nu$ Statt:
\begin{align*}
\lambda.\quad& m=n,\quad n=m,\quad \text{d.~h. } m_0=n_0\\
\mu.\quad& m<n,\quad n>m,\quad \text{d.~h. } n_0\partof m'_0\\
\nu.\quad& m>n,\quad n<m,\quad \text{d.~h. } m_0\partof n'_0.
\end{align*}

Beweis. Denn wenn $\lambda$ Statt findet (\R{84}), so kann weder $\mu$ noch $\nu$ eintreten, weil nach \R{83} niemals $n_0\partof n'_0$ ist. Wenn aber $\lambda$ nicht Statt findet, so tritt nach \R{88} einer und nur einer der Fälle $\mu,\nu$ ein, w.~z.~b.~w.

\Gap
\Art{91}{Satz.} Es ist $n<n'$.

Beweis. Denn die Bedingung für den Fall $\nu$ in \R{90} wird durch $m=n'$ erfüllt.

\Gap
\Art{92}{Erklärung.} Um auszudrücken, daß $m$ entweder $=n$ oder $<n$, also nicht $>n$ ist (\R{90}), bedient man sich der Bezeichnung
\[
m\leqq n \quad\text{oder auch}\quad n\geqq m,
\]
und man sagt, $m$ sei \emph{höchstens gleich} $n$, und $n$ sei \emph{mindestens gleich} $m$.

\Gap
\Art{93}{Satz.} Jede der Bedingungen
\[
m\leqq n,\qquad m<n',\qquad n_0\partof m_0
\]
ist gleichwerthig mit jeder der anderen.

Beweis. Denn wenn $m\leqq n$, so folgt aus $\lambda,\mu$ in \R{90} immer $n_0\partof m_0$, weil (nach \R{76}) $m'_0\partof m_0$ ist. Umgekehrt, wenn $n_0\partof m_0$, also nach \R{74} auch $n\partof m_0$ ist, so folgt aus $m_0=\Mf(m,m'_0)$, daß \NFolio{W}{26}entweder $n=m$, oder $n\partof m'_0$, d.~h. $n>m$ ist. Mithin ist die Bedingung $m\leqq n$ gleichwerthig mit $n_0\partof m_0$. Außerdem folgt aus \R{22}, \R{27}, \R{75}, daß diese Bedingung $n_0\partof m_0$ wieder gleichwerthig mit $n'_0\partof m'_0$, d.~h. (nach $\mu$ in \R{90}) mit $m<n'$ ist, w.~z.~b.~w.

\Gap
\Art{94}{Satz.} Jede der Bedingungen
\[
m'\leqq n,\qquad m'<n',\qquad m<n
\]
ist gleichwerthig mit jeder der anderen.

Der Beweis folgt unmittelbar aus \R{93}, wenn man dort $m$ durch $m'$ ersetzt, und aus $\mu$ in \R{90}.

\Gap
\Art{95}{Satz.} Wenn $l<m$ und $m\leqq n$, oder wenn $l\leqq m$ und $m<n$, so ist $l<n$. Wenn aber $l\leqq m$ und $m\leqq n$, so ist $l\leqq n$.

Beweis. Denn aus den (nach \R{89}, \R{93}) entsprechenden Bedingungen $m_0\partof l'_0$ und $n_0\partof m_0$ folgt (nach \R{7}) $n_0\partof l'_0$, und dasselbe folgt auch aus den Bedingungen $m_0\partof l_0$ und $n_0\partof m'_0$, weil zufolge der ersteren auch $m'_0\partof l'_0$ ist. Endlich folgt aus $m_0\partof l_0$ und $n_0\partof m_0$ auch $n_0\partof l_0$, w.~z.~b.~w.

\Gap
\Art{96}{Satz.} In jedem Theile $T$ von $N$ giebt es eine und nur eine \emph{kleinste} Zahl $k$, d.~h. eine Zahl $k$, welche kleiner ist als jede andere in $T$ enthaltene Zahl. Besteht $T$ aus einer einzigen Zahl, so ist dieselbe auch die kleinste Zahl in $T$.

Beweis. Da $T_0$ eine Kette ist (\R{44}), so giebt es nach \R{87} eine Zahl $k$, deren Kette $k_0=T_0$ ist. Da hieraus (nach \R{45}, \R{77}) $T\partof\Mf(k,k'_0)$ folgt, so muß zunächst $k$ selbst in $T$ enthalten sein (weil sonst $T\partof k'_0$, also nach \R{47} auch $T_0\partof k'_0$, d.~h. $k_0\partof k'_0$ wäre, was nach \R{83} unmöglich ist), und außerdem muß jede von $k$ verschiedene Zahl des Systems $T$ in $k'_0$ enthalten, d.~h. $>k$ sein (\R{89}), woraus zugleich nach \R{90} folgt, daß es nur eine einzige kleinste Zahl in $T$ giebt, w.~z.~b.~w.

\Gap
\Art{97}{Satz.} Die kleinste Zahl der Kette $n_0$ ist $n$, und die Grundzahl $1$ ist die kleinste aller Zahlen.

\NFolio{W}{27}Beweis. Denn nach \R{74}, \R{93} ist die Bedingung $m\partof n_0$ gleichwerthig mit $m\geqq n$. Oder es folgt unser Satz auch unmittelbar aus dem Beweise des vorhergehenden Satzes, weil, wenn daselbst $T=n_0$ angenommen wird, offenbar $k=n$ wird (\R{51}).

\Gap
\Art{98}{Erklärung.} Ist $n$ irgend eine Zahl, so wollen wir mit $Z_n$ das System aller Zahlen bezeichnen, welche \emph{nicht größer} als $n$, also \emph{nicht} in $n'_0$ enthalten sind. Die Bedingung
\[
m\partof Z_n
\]
ist nach \R{92}, \R{93} offenbar gleichwerthig mit jeder der folgenden Bedingungen:
\[
m\leqq n,\qquad m<n',\qquad n_0\partof m_0.
\]

\Gap
\Art{99}{Satz.} Es ist $1\partof Z_n$ und $n\partof Z_n$.

Der Beweis folgt aus \R{98}, oder auch aus \R{71} und \R{82}.

\Gap
\Art{100}{Satz.} Jede der nach \R{98} gleichwerthigen Bedingungen
\[
m\partof Z_n,\qquad m\leqq n,\qquad m<n',\qquad n_0\partof m_0
\]
ist auch gleichwerthig mit der Bedingung
\[
Z_m\partof Z_n.
\]

Beweis. Denn wenn $m\partof Z_n$, also $m\leqq n$, und wenn $l\partof Z_m$, also $l\leqq m$, so ist nach \R{95} auch $l\leqq n$, d.~h. $l\partof Z_n$; wenn also $m\partof Z_n$, so ist jedes Element $l$ des Systems $Z_m$ auch Element von $Z_n$, d.~h. $Z_m\partof Z_n$. Umgekehrt, wenn $Z_m\partof Z_n$, so muß nach \R{7} auch $m\partof Z_n$ sein, weil (nach \R{99}) $m\partof Z_m$ ist, w.~z.~b.~w.

\Gap
\Art{101}{Satz.} Die Bedingungen für die Fälle $\lambda,\mu,\nu$ in \R{90} lassen sich auch in folgender Weise darstellen:
\begin{align*}
\lambda.\quad& m=n,\quad n=m,\quad Z_m=Z_n\\
\mu.\quad& m<n,\quad n>m,\quad Z_{m'}\partof Z_n\\
\nu.\quad& m>n,\quad n<m,\quad Z_{n'}\partof Z_m.
\end{align*}
Der Beweis folgt unmittelbar aus \R{90}, wenn man bedenkt, daß nach \R{100} die Bedingungen $n_0\partof m_0$ und $Z_m\partof Z_n$ gleichwerthig sind.

\Gap
\Art{102}{Satz.} Es ist $Z_1=1$.

Beweis. Denn die Grundzahl $1$ ist nach \R{99} in $Z_1$ enthalten, \NFolio{W}{28}und jede von $1$ verschiedene Zahl ist nach \R{78} in $1'_0$, also nach \R{98} nicht in $Z_1$ enthalten, w.~z.~b.~w.

\Gap
\Art{103}{Satz.} Zufolge \R{98} ist $N=\Mf(Z_n,n'_0)$.

\Gap
\Art{104}{Satz.} Es ist $n=\Gf(Z_n,n_0)$, d.~h. $n$ ist das einzige gemeinsame Element der Systeme $Z_n$ und $n_0$.

Beweis. Aus \R{99} und \R{74} folgt, daß $n$ in $Z_n$ und $n_0$ enthalten ist; aber jedes von $n$ verschiedene Element der Kette $n_0$ ist nach \R{77} in $n'_0$, also nach \R{98} nicht in $Z_n$ enthalten, w.~z.~b.~w.

\Gap
\Art{105}{Satz.} Zufolge \R{91}, \R{98} ist die Zahl $n'$ nicht in $Z_n$ enthalten.

\Gap
\Art{106}{Satz.} Ist $m<n$, so ist $Z_m$ echter Theil von $Z_n$, und umgekehrt.

Beweis. Wenn $m<n$, so ist (nach \R{100}) $Z_m\partof Z_n$, und da die nach \R{99} in $Z_n$ enthaltene Zahl $n$ nach \R{98} nicht in $Z_m$ enthalten sein kann, weil $n>m$ ist, so ist $Z_m$ echter Theil von $Z_n$. Umgekehrt, wenn $Z_m$ echter Theil von $Z_n$, so ist (nach \R{100}) $m\leqq n$, und da $m$ nicht $=n$ sein kann, weil sonst auch $Z_m=Z_n$ wäre, so muß $m<n$ sein, w.~z.~b.~w.

\Gap
\Art{107}{Satz.} $Z_n$ ist echter Theil von $Z_{n'}$.

Der Beweis folgt aus \R{106}, weil (nach \R{91}) $n<n'$ ist.

\Gap
\Art{108}{Satz.} $Z_{n'}=\Mf(Z_n,n')$.

Beweis. Denn jede in $Z_{n'}$ enthaltene Zahl ist (nach \R{98}) $\leqq n'$, also entweder $=n'$, oder $<n'$ und folglich nach \R{98} Element von $Z_n$; mithin ist gewiß $Z_{n'}\partof\Mf(Z_n,n')$. Da umgekehrt (nach \R{107}) $Z_n\partof Z_{n'}$ und (nach \R{99}) $n'\partof Z_{n'}$ ist, so folgt (nach \R{10})
\[
\Mf(Z_n,n')\partof Z_{n'},
\]
woraus sich unser Satz nach \R{5} ergiebt.

\Gap
\Art{109}{Satz.} Das Bild $Z'_n$ des Systems $Z_n$ ist echter Theil des Systems $Z_{n'}$.

Beweis. Denn jede in $Z'_n$ enthaltene Zahl ist das Bild $m'$ einer in $Z_n$ enthaltenen Zahl $m$, und da $m\leqq n$, also (nach \R{94}) $m'\leqq n'$, so folgt (nach \R{98}) $Z'_n\partof Z_{n'}$. Da ferner die Zahl $1$ \NFolio{W}{29}nach \R{99} in $Z_{n'}$, aber nach \R{71} nicht in dem Bilde $Z'_n$ enthalten sein kann, so ist $Z'_n$ echter Theil von $Z_{n'}$, w.~z.~b.~w.

\Gap
\Art{110}{Satz.} $Z_{n'}=\Mf(1,Z'_n)$.

Beweis. Jede von $1$ verschiedene Zahl des Systems $Z_{n'}$ ist nach \R{78} das Bild $m'$ einer Zahl $m$, und diese muß $\leqq n$, also nach \R{98} in $Z_n$ enthalten sein (weil sonst $m>n$, also nach \R{94} auch $m'>n'$, mithin $m'$ nach \R{98} nicht in $Z_{n'}$ enthalten wäre); aus $m\partof Z_n$ folgt aber $m'\partof Z'_n$, und folglich ist gewiß
\[
Z_{n'}\partof\Mf(1,Z'_n).
\]
Da umgekehrt (nach \R{99}) $1\partof Z_{n'}$ und (nach \R{109}) $Z'_n\partof Z_{n'}$, so folgt (nach \R{10}) $\Mf(1,Z'_n)\partof Z_{n'}$ und hieraus ergiebt sich unser Satz nach \R{5}.

\Gap
\Art{111}{Erklärung.} Wenn es in einem System $E$ von Zahlen ein Element $g$ giebt, welches größer als jede andere in $E$ enthaltene Zahl ist, so heißt $g$ die \emph{größte} Zahl des Systems $E$, und offenbar kann es nach \R{90} nur eine solche größte Zahl in $E$ geben. Besteht ein System aus einer einzigen Zahl, so ist diese selbst die größte Zahl des Systems.

\Gap
\Art{112}{Satz.} Zufolge \R{98} ist $n$ die größte Zahl des Systems $Z_n$.

\Gap
\Art{113}{Satz.} Giebt es in $E$ eine größte Zahl $g$, so ist $E\partof Z_g$.

Beweis. Denn jede in $E$ enthaltene Zahl ist $\leqq g$, mithin nach \R{98} in $Z_g$ enthalten, w.~z.~b.~w.

\Gap
\Art{114}{Satz.} Ist $E$ Theil eines Systems $Z_n$, oder giebt es, was dasselbe sagt, eine Zahl $n$ von der Art, daß alle in $E$ enthaltenen Zahlen $\leqq n$ sind, so besitzt $E$ eine größte Zahl $g$.

Beweis. Das System aller Zahlen $p$, welche der Bedingung $E\partof Z_p$ genügen~--- und nach unserer Annahme giebt es solche~---, ist eine Kette (\R{37}), weil nach \R{107}, \R{7} auch $E\partof Z_{p'}$ folgt, und ist daher (nach \R{87}) $=g_0$, wo $g$ die kleinste dieser Zahlen bedeutet (\R{96}, \R{97}). Es ist daher auch $E\partof Z_g$, folglich (\R{98}) ist jede in $E$ enthaltene Zahl $\leqq g$, und wir haben nur noch zu zeigen, daß die \NFolio{W}{30}Zahl $g$ selbst in $E$ enthalten ist. Dies leuchtet unmittelbar ein, wenn $g=1$ ist, weil dann (nach \R{102}) $Z_g$ und folglich auch $E$ aus der einzigen Zahl $1$ besteht. Ist aber $g$ von $1$ verschieden und folglich nach \R{78} das Bild $f'$ einer Zahl $f$, so ist (nach \R{108}) $E\partof\Mf(Z_f,g)$; wäre nun $g$ nicht in $E$ enthalten, so müßte $E\partof Z_f$ sein, und es gäbe daher unter den Zahlen $p$ eine Zahl $f$, welche (nach \R{91}) $<g$ ist, was dem Obigen widerspricht; mithin ist $g$ in $E$ enthalten, w.~z.~b.~w.

\Gap
\Art{115}{Erklärung.} Ist $l<m$ und $m<n$, so sagen wir, die Zahl $m$ \emph{liege zwischen} $l$ und $n$ (auch zwischen $n$ und $l$).

\Gap
\Art{116}{Satz.} Es giebt keine Zahl, die zwischen $n$ und $n'$ liegt.

Beweis. Denn sobald $m<n'$, also (nach \R{93}) $m\leqq n$ ist, so kann nach \R{90} nicht $n<m$ sein, w.~z.~b.~w.

\Gap
\Art{117}{Satz.} Ist $t$ eine Zahl in $T$, aber nicht die kleinste (\R{96}), so giebt es in $T$ eine und nur eine \Example{66}\emph{nächst kleinere} Zahl $s$, d.~h. eine Zahl $s$ von der Art, daß $s<t$, und daß es in $T$ keine zwischen $s$ und $t$ liegende Zahl giebt. Ebenso giebt es, wenn nicht etwa $t$ die größte Zahl in $T$ ist (\R{111}), in $T$ immer eine und nur eine \emph{nächst größere} Zahl $u$, d.~h. eine Zahl $u$ von der Art, daß $t<u$, und daß es in $T$ keine zwischen $t$ und $u$ liegende Zahl giebt. Zugleich ist $t$ in $T$ nächst größer als $s$ und nächst kleiner als $u$.

Beweis. Wenn $t$ nicht die kleinste Zahl in $T$ ist, so sei $E$ das System aller derjenigen Zahlen von $T$, welche $<t$ sind; dann ist (nach \R{98}) $E\partof Z_t$, und folglich (\R{114}) giebt es in $E$ eine größte Zahl $s$, welche offenbar die im Satze angegebenen Eigenschaften besitzt, und auch die einzige solche Zahl ist. Wenn ferner $t$ nicht die größte Zahl in $T$ ist, so giebt es nach \R{96} unter allen den Zahlen von $T$, welche $>t$ sind, gewiß eine kleinste $u$, welche, und zwar allein, die im Satze angegebenen Eigenschaften besitzt. Ebenso leuchtet die Richtigkeit der Schlußbemerkung des Satzes ein.

\Gap
\NFolio{W}{31}\Art{118}{Satz.} In $N$ ist die Zahl $n'$ nächst größer als $n$, und $n$ nächst kleiner als $n'$.

Der Beweis folgt aus \R{116}, \R{117}.

\PaperStart{21}{2}{§ 8. Endliche und unendliche Theile der Zahlenreihe}{0}
\ParTitle{8}{Endliche und unendliche Theile der Zahlenreihe.}

\Art{119}{Satz.} Jedes System $Z_n$ in \R{98} ist endlich.

Beweis durch vollständige Induction (\R{80}). Denn

$\varrho$. der Satz ist wahr für $n=1$ zufolge \R{65}, \R{102}.

$\sigma$. Ist $Z_n$ endlich, so folgt aus \R{108} und \R{70}, daß auch $Z_{n'}$ endlich ist, w.~z.~b.~w.

\Gap
\Art{120}{Satz.} Sind $m,n$ verschiedene Zahlen, so sind $Z_m,Z_n$ unähnliche Systeme.

Beweis. Der Symmetrie wegen dürfen wir nach \R{90} annehmen, es sei $m<n$; dann ist $Z_m$ nach \R{106} echter Theil von $Z_n$, und da $Z_n$ nach \R{119} endlich ist, so können (nach \R{64}) $Z_m$ und $Z_n$ nicht ähnlich sein, w.~z.~b.~w.

\Gap
\Art{121}{Satz.} Jeder Theil $E$ der Zahlenreihe $N$, welcher eine größte Zahl besitzt (\R{111}), ist endlich.

Der Beweis folgt aus \R{113}, \R{119}, \R{68}.

\Gap
\Art{122}{Satz.} Jeder Theil $U$ der Zahlenreihe $N$, welcher keine größte Zahl besitzt, ist einfach unendlich (\R{71}).

Beweis. Ist $u$ irgend eine Zahl in $U$, so giebt es nach \R{117} in $U$ eine und nur eine nächst größere Zahl als $u$, die wir mit $\psi(u)$ bezeichnen und als Bild von $u$ ansehen wollen. Die hierdurch vollständig bestimmte Abbildung $\psi$ des Systems $U$ hat offenbar die Eigenschaft
\[
\alpha.\quad \psi(U)\partof U,
\]
d.~h. $U$ wird durch $\psi$ in sich selbst abgebildet. Sind ferner $u,v$ verschiedene Zahlen in $U$, so dürfen wir der Symmetrie wegen nach \R{90} annehmen, es sei $u<v$; dann folgt nach \R{117} aus der \NFolio{W}{32}Definition von $\psi$, daß $\psi(u)\leqq v$ und $v<\psi(v)$, also (nach \R{95}) $\psi(u)<\psi(v)$ ist; mithin sind nach \R{90} die Bilder $\psi(u)$, $\psi(v)$ verschieden, d.~h.
\[
\delta.\quad \text{die Abbildung }\psi\text{ ist ähnlich.}
\]
Bedeutet ferner $u_1$ die kleinste Zahl (\R{96}) des Systems $U$, so ist jede in $U$ enthaltene Zahl $u\geqq u_1$, und da allgemein $u<\psi(u)$, so ist (nach \R{95}) $u_1<\psi(u)$, also ist $u_1$ nach \R{90} verschieden von $\psi(u)$, d.~h.
\[
\gamma.\quad \text{das Element }u_1\text{ von }U\text{ ist nicht in }\psi(U)\text{ enthalten.}
\]
Mithin ist $\psi(U)$ ein echter Theil von $U$, und folglich ist $U$ nach \R{64} ein unendliches System. Bezeichnen wir nun in Uebereinstimmung mit \R{44}, wenn $V$ irgend ein Theil von $U$ ist, mit $\psi_0(V)$ die der Abbildung $\psi$ entsprechende Kette von $V$, so wollen wir endlich noch zeigen, daß
\[
\beta.\quad U=\psi_0(u_1)
\]
ist. In der That, da jede solche Kette $\psi_0(V)$ zufolge ihrer Definition (\R{44}) ein Theil des durch $\psi$ in sich selbst abgebildeten Systems $U$ ist, so ist selbstverständlich $\psi_0(u_1)\partof U$; umgekehrt leuchtet aus \R{45} zunächst ein, daß das in $U$ enthaltene Element $u_1$ gewiß in $\psi_0(u_1)$ enthalten ist; nehmen wir aber an, es gebe Elemente von $U$, die nicht in $\psi_0(u_1)$ enthalten sind, so muß es unter ihnen nach \R{96} eine kleinste Zahl $w$ geben, und da dieselbe nach dem eben Gesagten verschieden von der kleinsten Zahl $u_1$ des Systems $U$ ist, so muß es nach \R{117} in $U$ auch eine Zahl $v$ geben, welche nächst kleiner als $w$ ist, woraus zugleich folgt, daß $w=\psi(v)$ ist; da nun $v<w$, so muß $v$ zufolge der Definition von $w$ gewiß in $\psi_0(u_1)$ enthalten sein; hieraus folgt aber nach \R{55}, daß auch $\psi(v)$, also $w$ in $\psi_0(u_1)$ enthalten sein muß, und da dies im Widerspruch mit der Definition von $w$ steht, so ist unsere obige Annahme unzulässig; mithin ist $U\partof\psi_0(u_1)$ und folglich auch $U=\psi_0(u_1)$, wie behauptet war. Aus $\alpha,\beta,\gamma,\delta$ geht nun nach \R{71} hervor, daß $U$ ein durch $\psi$ geordnetes einfach unendliches System ist, w.~z.~b.~w.

\Gap
\NFolio{W}{33}\Art{123}{Satz.} Zufolge \R{121}, \R{122} ist irgend ein Theil $T$ der Zahlenreihe $N$ endlich oder einfach unendlich, je nachdem es in $T$ eine größte Zahl giebt oder nicht giebt.

\PaperStart{22}{2}{§ 9. Definition einer Abbildung der Zahlenreihe durch Induction}{0}
\ParTitle{9}{Definition einer Abbildung der Zahlenreihe durch Induction.}

\Art{124}{} Wir bezeichnen auch im Folgenden mit kleinen lateinischen Buchstaben Zahlen und behalten überhaupt alle Bezeichnungen der vorhergehenden \Sec{19}{\S\S.~6} bis 8 bei, während $\Omega$ ein beliebiges System bedeutet, dessen Elemente nicht nothwendig in $N$ enthalten zu sein brauchen.

\Gap
\Art{125}{Satz.} Ist eine beliebige (ähnliche oder unähnliche) Abbildung $\theta$ eines Systems $\Omega$ in sich selbst, und außerdem ein bestimmtes Element $\omega$ in $\Omega$ gegeben, so entspricht jeder Zahl $n$ eine und nur eine Abbildung $\psi_n$ des zugehörigen, in \R{98} erklärten Zahlensystems $Z_n$, welche den Bedingungen\Fn{Der Deutlichkeit wegen habe ich hier und im folgenden Satze \R{126} die Bedingung I besonders angeführt, obwohl sie eigentlich schon eine Folge von II und III ist.}
\begin{align*}
\text{I.}\quad& \psi_n(Z_n)\partof\Omega\\
\text{II.}\quad& \psi_n(1)=\omega\\
\text{III.}\quad& \psi_n(t')=\theta\psi_n(t),\quad \text{wenn }t<n,
\end{align*}
genügt, wo das Zeichen $\theta\psi_n$ die in \R{25} angegebene Bedeutung hat.

Beweis durch vollständige Induction (\R{80}). Denn

$\varrho$. der Satz ist wahr für $n=1$. In diesem Falle besteht nämlich nach \R{102} das System $Z_n$ aus der einzigen Zahl $1$, und die Abbildung $\psi_1$ ist daher schon durch II vollständig und so definirt, daß I erfüllt ist, während III gänzlich wegfällt.

$\sigma$. Ist der Satz wahr für eine Zahl $n$, so zeigen wir, daß er auch für die folgende Zahl $p=n'$ gilt, und zwar beginnen wir \NFolio{W}{34}mit dem Nachweise, daß es nur eine einzige entsprechende Abbildung $\psi_p$ des Systems $Z_p$ geben kann. In der That, genügt eine Abbildung $\psi_p$ den Bedingungen
\begin{align*}
\mathrm{I}'.\quad& \psi_p(Z_p)\partof\Omega\\
\mathrm{II}'.\quad& \psi_p(1)=\omega\\
\mathrm{III}'.\quad& \psi_p(m')=\theta\psi_p(m),\quad \text{wenn }m<p,
\end{align*}
so ist in ihr nach \R{21}, weil $Z_n\partof Z_p$ ist (\R{107}), auch eine Abbildung von $Z_n$ enthalten, welche offenbar denselben Bedingungen I, II, III genügt wie $\psi_n$, und folglich mit $\psi_n$ gänzlich übereinstimmt; für alle in $Z_n$ enthaltenen, also (\R{98}) für alle Zahlen $m$, die $<p$, d.~h. $\leqq n$ sind, muß daher
\[
\psi_p(m)=\psi_n(m) \tag{$m$}
\]
sein, woraus als besonderer Fall auch
\[
\psi_p(n)=\psi_n(n) \tag{$n$}
\]
folgt; da ferner $p$ nach \R{105}, \R{108} die einzige nicht in $Z_n$ enthaltene Zahl des Systems $Z_p$ ist, und da nach $\mathrm{III}'$ und $(n)$ auch
\[
\psi_p(p)=\theta\psi_n(n) \tag{$p$}
\]
sein muß, so ergiebt sich die Richtigkeit unserer obigen Behauptung, daß es nur eine einzige, den Bedingungen $\mathrm{I}'$, $\mathrm{II}'$, $\mathrm{III}'$ genügende Abbildung $\psi_p$ des Systems $Z_p$ geben kann, weil $\psi_p$ durch die eben abgeleiteten Bedingungen $(m)$ und $(p)$ vollständig auf $\psi_n$ zurückgeführt ist. Wir haben nun zu zeigen, daß umgekehrt diese durch $(m)$ und $(p)$ vollständig bestimmte Abbildung $\psi_p$ des Systems $Z_p$ wirklich den Bedingungen $\mathrm{I}'$, $\mathrm{II}'$, $\mathrm{III}'$ genügt. Offenbar ergiebt sich $\mathrm{I}'$ aus $(m)$ und $(p)$ mit Rücksicht auf I und darauf, daß $\theta(\Omega)\partof\Omega$ ist. Ebenso folgt $\mathrm{II}'$ aus $(m)$ und II, weil die Zahl $1$ nach \R{99} in $Z_n$ enthalten ist. Die Richtigkeit von $\mathrm{III}'$ folgt zunächst für diejenigen Zahlen $m$, welche $<n$ sind, aus $(m)$ und III, und für die einzige noch übrige Zahl $m=n$ ergiebt sie sich aus $(p)$ und $(n)$. Hiermit ist vollständig dargethan, daß aus der Gültigkeit unseres Satzes für die Zahl $n$ immer auch seine Gültigkeit für die folgende Zahl $p$ folgt, w.~z.~b.~w.

\Gap
\NFolio{W}{35}\Art{126}{\Example{17}Satz der Definition durch Induction.} Ist eine beliebige (ähnliche oder unähnliche) Abbildung $\theta$ eines Systems $\Omega$ in sich selbst, und außerdem ein bestimmtes Element $\omega$ in $\Omega$ gegeben, so giebt es eine und nur eine Abbildung $\psi$ der Zahlenreihe $N$, welche den Bedingungen
\begin{align*}
\text{I.}\quad& \psi(N)\partof\Omega\\
\text{II.}\quad& \psi(1)=\omega\\
\text{III.}\quad& \psi(n')=\theta\psi(n)
\end{align*}
genügt, wo $n$ jede Zahl bedeutet.

Beweis. Da, wenn es wirklich eine solche Abbildung $\psi$ giebt, in ihr nach \R{21} auch eine Abbildung $\psi_n$ des Systems $Z_n$ enthalten ist, welche den in \R{125} angegebenen Bedingungen I, II, III genügt, so muß, weil es stets eine und nur eine solche Abbildung $\psi_n$ giebt, nothwendig
\[
\psi(n)=\psi_n(n) \tag{$n$}
\]
sein. Da hierdurch $\psi$ vollständig bestimmt ist, so folgt, daß es auch nur eine einzige solche Abbildung $\psi$ geben kann (vergl. den Schluß von \R{130}). Daß umgekehrt die durch $(n)$ bestimmte Abbildung $\psi$ auch unseren Bedingungen I, II, III genügt, folgt mit Leichtigkeit aus $(n)$ unter Berücksichtigung der in \R{125} bewiesenen Eigenschaften I, II und $(p)$, w.~z.~b.~w.

\Gap
\Art{127}{Satz.} Unter den im vorhergehenden Satze gemachten Voraussetzungen ist
\[
\psi(T')=\theta\psi(T),
\]
wo $T$ irgend einen Theil der Zahlenreihe $N$ bedeutet.

Beweis. Denn wenn $t$ jede Zahl des Systems $T$ bedeutet, so besteht $\psi(T')$ aus allen Elementen $\psi(t')$, und $\theta\psi(T)$ aus allen Elementen $\theta\psi(t)$; hieraus folgt unser Satz, weil (nach III in \R{126}) $\psi(t')=\theta\psi(t)$ ist.

\Gap
\Art{128}{Satz.} Behält man dieselben Voraussetzungen bei und bezeichnet man mit $\theta_0$ die Ketten (\R{44}), welche der Abbildung $\theta$ des Systems $\Omega$ in sich selbst entsprechen, so ist
\[
\psi(N)=\theta_0(\omega).
\]

\NFolio{W}{36}Beweis. Wir zeigen zunächst durch vollständige Induction (\R{80}), daß
\[
\psi(N)\partof\theta_0(\omega),
\]
d.~h. daß jedes Bild $\psi(n)$ auch Element von $\theta_0(\omega)$ ist. In der That,

$\varrho$. dieser Satz ist wahr für $n=1$, weil (nach \R{126}. II) $\psi(1)=\omega$, und weil (nach \R{45}) $\omega\partof\theta_0(\omega)$ ist.

$\sigma$. Ist der Satz wahr für eine Zahl $n$, ist also $\psi(n)\partof\theta_0(\omega)$, so ist nach \R{55} auch $\theta(\psi(n))\partof\theta_0(\omega)$, d.~h. (nach \R{126}. III) $\psi(n')\partof\theta_0(\omega)$, also gilt der Satz auch für die folgende Zahl $n'$, w.~z.~b.~w.

Um ferner zu beweisen, daß jedes Element $\nu$ der Kette $\theta_0(\omega)$ in $\psi(N)$ enthalten, daß also
\[
\theta_0(\omega)\partof\psi(N)
\]
ist, wenden wir ebenfalls die vollständige Induction, nämlich den auf $\Omega$ und die Abbildung $\theta$ übertragenen Satz \R{59} an. In der That,

$\varrho$. das Element $\omega$ ist $=\psi(1)$, also in $\psi(N)$ enthalten.

$\sigma$. Ist $\nu$ ein gemeinsames Element der Kette $\theta_0(\omega)$ und des Systems $\psi(N)$, so ist $\nu=\psi(n)$, wo $n$ eine Zahl bedeutet, und hieraus folgt (nach \R{126}. III) $\theta(\nu)=\theta\psi(n)=\psi(n')$, mithin ist auch $\theta(\nu)$ in $\psi(N)$ enthalten, w.~z.~b.~w.

Aus den bewiesenen Sätzen $\psi(N)\partof\theta_0(\omega)$ und $\theta_0(\omega)\partof\psi(N)$ folgt (nach \R{5}) $\psi(N)=\theta_0(\omega)$, w.~z.~b.~w.

\Gap
\Art{129}{Satz.} Unter denselben Voraussetzungen ist allgemein
\[
\psi(n_0)=\theta_0(\psi(n)).
\]

Beweis durch vollständige Induction \R{80}. Denn

$\varrho$. Der Satz gilt zufolge \R{128} für $n=1$, weil $1_0=N$ und $\psi(1)=\omega$ ist.

$\sigma$. Ist der Satz wahr für eine Zahl $n$, so folgt
\[
\theta(\psi(n_0))=\theta(\theta_0(\psi(n)));
\]
da nun nach \R{127}, \R{75}
\[
\theta(\psi(n_0))=\psi(n'_0),
\]
\NFolio{W}{37}und nach \R{57}, \R{126}. III
\[
\theta(\theta_0(\psi(n)))=\theta_0(\theta(\psi(n)))=\theta_0(\psi(n'))
\]
ist, so ergiebt sich
\[
\psi(n'_0)=\theta_0(\psi(n')),
\]
d.~h. der Satz gilt auch für die auf $n$ folgende Zahl $n'$, w.~z.~b.~w.

\Gap
\Art{130}{Bemerkung.} Bevor wir zu den wichtigsten Anwendungen des in \R{126} bewiesenen Satzes der Definition durch Induction übergehen (\Sec{23}{\S.\S.~10} bis 14), verlohnt es sich der Mühe, auf einen Umstand aufmerksam zu machen, durch welchen sich derselbe von dem in \R{80}, oder vielmehr schon in \R{59}, \R{60} bewiesenen Satze der Demonstration durch Induction wesentlich unterscheidet, so nahe auch die Verwandtschaft zwischen jenem und diesem zu sein scheint. Während nämlich der Satz \R{59} ganz allgemein für jede Kette $A_0$ gilt, wo $A$ irgend ein Theil eines durch eine beliebige Abbildung $\varphi$ in sich selbst abgebildeten Systems $S$ ist (\Sec{17}{\S.~4}), so verhält es sich ganz anders mit dem Satze \R{126}, welcher nur die Existenz einer widerspruchsfreien (oder eindeutigen) Abbildung $\psi$ des einfach unendlichen Systems $1_0$ behauptet. Wollte man in dem letzteren Satze (unter Beibehaltung der Voraussetzungen über $\Omega$ und $\theta$) an Stelle der Zahlenreihe $1_0$ eine beliebige Kette $A_0$ aus einem solchen System $S$ setzen, und etwa eine Abbildung $\psi$ von $A_0$ in $\Omega$ auf ähnliche Weise wie in \R{126}. II, III dadurch definiren, daß

$\varrho$. jedem Element $a$ von $A$ ein bestimmtes aus $\Omega$ gewähltes Element $\psi(a)$ entsprechen, und

$\sigma$. daß für jedes in $A_0$ enthaltene Element $n$ und dessen Bild $n'=\varphi(n)$ die Bedingung $\psi(n')=\theta\psi(n)$ gelten soll,

\noindent so würde sehr häufig der Fall eintreten, daß es eine solche Abbildung $\psi$ gar nicht giebt, weil diese Bedingungen $\varrho$, $\sigma$ selbst dann noch in Widerspruch mit einander gerathen können, wenn man auch die in $\varrho$ enthaltene Wahlfreiheit von vornherein der Bedingung $\sigma$ gemäß beschränkt. Ein Beispiel wird genügen, um sich hiervon zu \NFolio{W}{38}überzeugen. Ist das aus den verschiedenen Elementen $a$ und $b$ bestehende System $S$ durch $\varphi$ so in sich selbst abgebildet, daß $a'=b$, $b'=a$ wird, so ist offenbar $a_0=b_0=S$; es sei ferner das aus den verschiedenen Elementen $\alpha,\beta$ und $\gamma$ bestehende System $\Omega$ durch $\theta$ so in sich selbst abgebildet, daß $\theta(\alpha)=\beta$, $\theta(\beta)=\gamma$, $\theta(\gamma)=\alpha$ wird; verlangt man nun eine solche Abbildung $\psi$ von $a_0$ in $\Omega$, daß $\psi(a)=\alpha$, und außerdem für jedes in $a_0$ enthaltene Element $n$ immer $\psi(n')=\theta\psi(n)$ wird, so stößt man auf einen Widerspruch; denn für $n=a$ ergiebt sich $\psi(b)=\theta(\alpha)=\beta$, und hieraus folgt für $n=b$, daß $\psi(a)=\theta(\beta)=\gamma$ sein müßte, während doch $\psi(a)=\alpha$ war.

Giebt es aber eine Abbildung $\psi$ von $A_0$ in $\Omega$, welche den obigen Bedingungen $\varrho,\sigma$ ohne Widerspruch genügt, so folgt aus \R{60} leicht, daß sie vollständig bestimmt ist; denn wenn die Abbildung $\chi$ denselben Bedingungen genügt, so ist allgemein $\chi(n)=\psi(n)$, weil dieser Satz zufolge $\varrho$ für alle in $A$ enthaltenen Elemente $n=a$ gilt, und weil er, wenn er für ein Element $n$ von $A_0$ gilt, zufolge $\sigma$ auch für dessen Bild $n'$ gelten muß.

\Gap
\Art{131}{} Um die Tragweite unseres Satzes \R{126} ins Licht zu setzen, wollen wir hier eine Betrachtung einfügen, die auch für andere Untersuchungen, z.~B. für die sogenannte Gruppentheorie nützlich ist.

Wir betrachten ein System $\Omega$, dessen Elemente eine gewisse Verbindung gestatten, in der Art, daß aus einem Elemente $\nu$ durch Einwirkung eines Elementes $\omega$ immer wieder ein bestimmtes Element desselben Systems $\Omega$ entspringt, welches mit $\omega\cdot\nu$ oder $\omega\nu$ bezeichnet werden mag und im Allgemeinen von $\nu\omega$ zu unterscheiden ist. Man kann dies auch so auffassen, daß jedem bestimmten Elemente $\omega$ eine bestimmte, etwa durch $\dot\omega$ zu bezeichnende Abbildung des Systems $\Omega$ in sich selbst entspricht, insofern jedes Element $\nu$ das bestimmte Bild $\dot\omega(\nu)=\omega\nu$ liefert. Wendet man auf dieses System $\Omega$ und dessen Element $\omega$ den Satz \R{126} an, indem man \NFolio{W}{39}zugleich die dort mit $\theta$ bezeichnete Abbildung durch $\dot\omega$ ersetzt, so entspricht jeder Zahl $n$ ein bestimmtes, in $\Omega$ enthaltenes Element $\psi(n)$, das jetzt durch das Symbol $\omega^n$ bezeichnet werden mag und bisweilen die $n$te Potenz von $\omega$ genannt wird; dieser Begriff ist vollständig erklärt durch die ihm auferlegten Bedingungen
\begin{align*}
\text{II.}\quad& \omega^1=\omega\\
\text{III.}\quad& \omega^{n'}=\omega\omega^n,
\end{align*}
und seine Existenz ist durch den Beweis des Satzes \R{126} gesichert.

Ist die obige Verbindung der Elemente außerdem so beschaffen, daß für beliebige Elemente $\mu,\nu,\omega$ stets $\omega(\nu\mu)=(\omega\nu)\mu$ ist, so gelten auch die Sätze
\[
\omega^{n'}=\omega^n\omega,
\qquad
\omega^m\omega^n=\omega^n\omega^m,
\]
deren Beweise leicht durch vollständige Induction (\R{80}) zu führen sind und dem Leser überlassen bleiben mögen.

Die vorstehende allgemeine Betrachtung läßt sich unmittelbar auf folgendes Beispiel anwenden. Ist $S$ ein System von beliebigen Elementen, und $\Omega$ das zugehörige System, dessen Elemente die sämmtlichen Abbildungen $\nu$ von $S$ in sich selbst sind (\R{36}), so lassen diese Elemente sich nach \R{25} immer zusammensetzen, weil $\nu(S)\partof S$ ist, und die aus solchen Abbildungen $\nu$ und $\omega$ zusammengesetzte Abbildung $\omega\nu$ ist selbst wieder Element von $\Omega$. Dann sind auch alle Elemente $\omega^n$ Abbildungen von $S$ in sich selbst, und man sagt, sie entstehen durch Wiederholung der Abbildung $\omega$. Wir wollen nun einen einfachen Zusammenhang hervorheben, der zwischen diesem Begriffe und dem in \R{44} erklärten Begriffe der Kette $\omega_0(A)$ besteht, wo $A$ wieder irgend einen Theil von $S$ bedeutet. Bezeichnet man der Kürze halber das durch die Abbildung $\omega^n$ erzeugte Bild $\omega^n(A)$ mit $A_n$, so folgt aus III und \R{25}, daß $\omega(A_n)=A_{n'}$ ist. Hieraus ergiebt sich leicht durch vollständige Induction (\R{80}), daß alle diese Systeme $A_n$ Theile der Kette $\omega_0(A)$ sind; denn

$\varrho$. diese Behauptung gilt zufolge \R{50} für $n=1$, und

\NFolio{W}{40}$\sigma$. wenn sie für eine Zahl $n$ gilt, so folgt aus \R{55} und aus $A_{n'}=\omega(A_n)$, daß sie auch für die folgende Zahl $n'$ gilt, w.~z.~b.~w. Da ferner nach \R{45} auch $A\partof\omega_0(A)$ ist, so ergiebt sich aus \R{10}, daß auch das aus $A$ und aus allen Bildern $A_n$ zusammengesetzte System $K$ Theil von $\omega_0(A)$ ist. Umgekehrt, da (nach \R{23}) $\omega(K)$ aus $\omega(A)=A_1$ und aus allen Systemen $\omega(A_n)=A_{n'}$, also (nach \R{78}) aus allen Systemen $A_n$ zusammengesetzt ist, welche nach \R{9} Theile von $K$ sind, so ist (nach \R{10}) $\omega(K)\partof K$, d.~h. $K$ ist eine Kette (\R{37}), und da (nach \R{9}) $A\partof K$ ist, so folgt nach \R{47}, daß auch $\omega_0(A)\partof K$ ist. Mithin ist $\omega_0(A)=K$, d.~h. es besteht folgender Satz: Ist $\omega$ eine Abbildung eines Systems $S$ in sich selbst, und $A$ irgend ein Theil von $S$, so ist die der Abbildung $\omega$ entsprechende Kette von $A$ zusammengesetzt aus $A$ und allen durch Wiederholung von $\omega$ entstehenden Bildern $\omega^n(A)$. Wir empfehlen dem Leser, mit dieser Auffassung einer Kette zu den früheren Sätzen \R{57}, \R{58} zurückzukehren.

\PaperStart{23}{2}{§ 10. Die Classe der einfach unendlichen Systeme}{0}
\ParTitle{10}{Die Classe der einfach unendlichen Systeme.}

\Art{132}{Satz.} Alle einfach unendlichen Systeme sind der Zahlenreihe $N$ und folglich (nach \R{33}) auch einander ähnlich.

Beweis. Es sei das einfach unendliche System $\Omega$ durch die Abbildung $\theta$ geordnet (\R{71}), und es sei $\omega$ das hierbei auftretende Grundelement von $\Omega$; bezeichnen wir mit $\theta_0$ wieder die der Abbildung $\theta$ entsprechenden Ketten (\R{44}), so gilt nach \R{71} Folgendes:

$\alpha$. $\theta(\Omega)\partof\Omega$.

$\beta$. $\Omega=\theta_0(\omega)$.

$\gamma$. $\omega$ ist nicht in $\theta(\Omega)$ enthalten.

$\delta$. Die Abbildung $\theta$ ist eine ähnliche.

\NFolio{W}{41}Bedeutet nun $\psi$ die in \R{126} definirte Abbildung der Zahlenreihe $N$, so folgt aus $\beta$ und \R{128} zunächst
\[
\psi(N)=\Omega,
\]
und wir haben daher nach \R{32} nur noch zu zeigen, daß $\psi$ eine ähnliche Abbildung ist, d.~h. (\R{26}) daß verschiedenen Zahlen $m,n$ auch verschiedene Bilder $\psi(m),\psi(n)$ entsprechen. Der Symmetrie wegen dürfen wir nach \R{90} annehmen, es sei $m>n$, also $m\partof n'_0$, und der zu beweisende Satz kommt darauf hinaus, daß $\psi(n)$ nicht in $\psi(n'_0)$, also (nach \R{127}) nicht in $\theta\psi(n_0)$ enthalten ist. Dies beweisen wir für jede Zahl $n$ durch vollständige Induction (\R{80}). In der That,

$\varrho$. dieser Satz gilt nach $\gamma$ für $n=1$, weil $\psi(1)=\omega$, und $\psi(1_0)=\psi(N)=\Omega$ ist.

$\sigma$. Ist der Satz wahr für eine Zahl $n$, so gilt er auch für die folgende Zahl $n'$; denn wäre $\psi(n')$, d.~h. $\theta\psi(n)$ in $\theta\psi(n'_0)$ enthalten, so müßte (nach $\delta$ und \R{27}) auch $\psi(n)$ in $\psi(n'_0)$ enthalten sein, während unsere Annahme gerade das Gegentheil besagt, w.~z.~b.~w.

\Gap
\Art{133}{Satz.} Jedes System, welches einem einfach unendlichen System und folglich (nach \R{132}, \R{33}) auch der Zahlenreihe $N$ ähnlich ist, ist einfach unendlich.

Beweis. Ist $\Omega$ ein der Zahlenreihe $N$ ähnliches System, so giebt es nach \R{32} eine solche ähnliche Abbildung $\psi$ von $N$, daß
\[
\text{I.}\quad \psi(N)=\Omega
\]
wird; dann setzen wir
\[
\text{II.}\quad \psi(1)=\omega.
\]
Bezeichnet man nach \R{26} mit $\overline{\psi}$ die umgekehrte, ebenfalls ähnliche Abbildung von $\Omega$, so entspricht jedem Elemente $\nu$ von $\Omega$ eine bestimmte Zahl $\overline{\psi}(\nu)=n$, nämlich diejenige, deren Bild $\psi(n)=\nu$ ist. Da nun dieser Zahl $n$ eine bestimmte folgende Zahl $\varphi(n)=n'$, und dieser wieder ein bestimmtes Element $\psi(n')$ in $\Omega$ entspricht, so gehört zu jedem Elemente $\nu$ des Systems $\Omega$ auch ein bestimmtes \NFolio{W}{42}Element $\psi(n')$ desselben Systems, das wir als Bild von $\nu$ mit $\theta(\nu)$ bezeichnen wollen. Hierdurch ist eine Abbildung $\theta$ von $\Omega$ in sich selbst vollständig bestimmt\Fn{Offenbar ist $\theta$ die nach \R{25} aus $\overline{\psi}$, $\varphi$, $\psi$ zusammengesetzte Abbildung $\psi\varphi\overline{\psi}$.}, und um unseren Satz zu beweisen, wollen wir zeigen, daß $\Omega$ durch $\theta$ als einfach unendliches System geordnet ist (\R{71}), d.~h. daß die in dem Beweise von \R{132} angegebenen Bedingungen $\alpha,\beta,\gamma,\delta$ sämmtlich erfüllt sind. Zunächst leuchtet $\alpha$ aus der Definition von $\theta$ unmittelbar ein. Da ferner jeder Zahl $n$ ein Element $\nu=\psi(n)$ entspricht, für welches $\theta(\nu)=\psi(n')$ wird, so ist allgemein
\[
\text{III.}\quad \psi(n')=\theta\psi(n),
\]
und hieraus in Verbindung mit I, II, $\alpha$ ergiebt sich, daß die Abbildungen $\theta,\psi$ alle Bedingungen des Satzes \R{126} erfüllen; mithin folgt $\beta$ aus \R{128} und I. Nach \R{127} und I ist ferner
\[
\psi(N')=\theta\psi(N)=\theta(\Omega),
\]
und hieraus in Verbindung mit II und der Aehnlichkeit der Abbildung $\psi$ folgt $\gamma$, weil sonst $\psi(1)$ in $\psi(N')$, also (nach \R{27}) die Zahl $1$ in $N'$ enthalten sein müßte, was (nach \R{71}. $\gamma$) nicht der Fall ist. Wenn endlich $\mu,\nu$ Elemente von $\Omega$, und $m,n$ die entsprechenden Zahlen bedeuten, deren Bilder $\psi(m)=\mu$, $\psi(n)=\nu$ sind, so folgt aus der Annahme $\theta(\mu)=\theta(\nu)$ nach dem Obigen, daß $\psi(m')=\psi(n')$, hieraus wegen der Aehnlichkeit von $\psi,\varphi$, daß $m'=n'$, $m=n$, also auch $\mu=\nu$ ist; mithin gilt auch $\delta$, w.~z.~b.~w.

\Gap
\Art{134}{Bemerkung.} Zufolge der beiden vorhergehenden Sätze \R{132}, \R{133} bilden alle einfach unendlichen Systeme eine Classe im Sinne von \R{34}. Zugleich leuchtet mit Rücksicht auf \R{71}, \R{73} ein, daß jeder Satz über die Zahlen, d.~h. über die Elemente $n$ des durch die Abbildung $\varphi$ geordneten einfach unendlichen Systems $N$, und zwar jeder solche Satz, in welchem von der besonderen Beschaffenheit der Elemente $n$ gänzlich abgesehen wird und nur von solchen \NFolio{W}{43}Begriffen die Rede ist, die aus der Anordnung $\varphi$ entspringen, ganz allgemeine Gültigkeit auch für jedes andere durch eine Abbildung $\theta$ geordnete einfach unendliche System $\Omega$ und dessen Elemente $\nu$ besitzt, und daß die Uebertragung von $N$ auf $\Omega$ (z.~B. auch die Uebersetzung eines arithmetischen Satzes aus einer Sprache in eine andere) durch die in \R{132}, \R{133} betrachtete Abbildung $\psi$ geschieht, welche jedes Element $n$ von $N$ in ein Element $\nu$ von $\Omega$, nämlich in $\psi(n)$ verwandelt. Dieses Element $\nu$ kann man das $n$te Element von $\Omega$ nennen, und hiernach ist die Zahl $n$ selbst die $n$te Zahl der Zahlenreihe $N$. Dieselbe Bedeutung, welche die Abbildung $\varphi$ für die Gesetze im Gebiete $N$ besitzt, insofern jedem Elemente $n$ ein bestimmtes Element $\varphi(n)=n'$ folgt, kommt nach der durch $\psi$ bewirkten Verwandlung der Abbildung $\theta$ zu für dieselben Gesetze im Gebiete $\Omega$, insofern dem durch Verwandlung von $n$ entstandenen Elemente $\nu=\psi(n)$ das durch Verwandlung von $n'$ entstandene Element $\theta(\nu)=\psi(n')$ folgt; man kann daher mit Recht sagen, daß $\varphi$ durch $\psi$ in $\theta$ verwandelt wird, was sich symbolisch durch $\theta=\psi\varphi\overline{\psi}$, $\varphi=\overline{\psi}\theta\psi$ ausdrückt. Durch diese Bemerkungen wird, wie ich glaube, die in \R{73} aufgestellte Erklärung des Begriffes der Zahlen vollständig gerechtfertigt. Wir gehen nun zu ferneren Anwendungen des Satzes \R{126} über.

\PaperStart{24}{2}{§ 11. Addition der Zahlen}{0}
\ParTitle{11}{Addition der Zahlen.}

\Art{135}{Erklärung.} Es liegt nahe, die im Satze \R{126} dargestellte Definition einer Abbildung $\psi$ der Zahlenreihe $N$ oder der durch dieselbe bestimmten \emph{Function} $\psi(n)$ auf den Fall anzuwenden, wo das dort mit $\Omega$ bezeichnete System, in welchem das Bild $\psi(N)$ enthalten sein soll, die Zahlenreihe $N$ selbst ist, weil für dieses System $\Omega$ schon eine Abbildung $\theta$ von $\Omega$ in sich selbst \NFolio{W}{44}vorliegt, nämlich diejenige Abbildung $\varphi$, durch welche $N$ als einfach unendliches System geordnet ist (\R{71}, \R{73}). Dann wird also $\Omega=N$, $\theta(n)=\varphi(n)=n'$, mithin
\[
\text{I.}\quad \psi(N)\partof N,
\]
und es bleibt, um $\psi$ vollständig zu bestimmen, nur noch übrig, das Element $\omega$ aus $\Omega$, d.~h. aus $N$ nach Belieben zu wählen. Nehmen wir $\omega=1$, so wird $\psi$ offenbar die identische Abbildung (\R{21}) von $N$, weil den Bedingungen
\[
\psi(1)=1,\qquad \psi(n')=(\psi(n))'
\]
allgemein durch $\psi(n)=n$ genügt wird. Soll also eine andere Abbildung $\psi$ von $N$ erzeugt werden, so muß für $\omega$ eine von $1$ verschiedene, nach \R{78} in $N'$ enthaltene Zahl $m'$ gewählt werden, wo $m$ selbst irgend eine Zahl bedeutet; da die Abbildung $\psi$ offenbar von der Wahl dieser Zahl $m$ abhängig ist, so bezeichnen wir das entsprechende Bild $\psi(n)$ einer beliebigen Zahl $n$ durch das Symbol $m+n$, und nennen diese Zahl \Example{83}die \emph{Summe}, welche aus der Zahl $m$ durch \emph{Addition} der Zahl $n$ entsteht, oder kurz die Summe der Zahlen $m,n$. Dieselbe ist daher nach \R{126} vollständig bestimmt durch die Bedingungen\Fn{Die obige, unmittelbar auf den Satz \R{126} gegründete Erklärung der Addition scheint mir die einfachste zu sein. Mit Zuziehung des in \R{131} entwickelten Begriffes kann man aber die Summe $m+n$ auch durch $\varphi^n(m)$ oder auch durch $\varphi^m(n)$ definiren, wo $\varphi$ wieder die obige Bedeutung hat. Um die vollständige Uebereinstimmung dieser Definitionen mit der obigen zu beweisen, braucht man nach \R{126} nur zu zeigen, daß, wenn $\varphi^n(m)$ oder $\varphi^m(n)$ mit $\psi(n)$ bezeichnet wird, die Bedingungen $\psi(1)=m'$, $\psi(n')=\varphi\psi(n)$ erfüllt sind, was mit Hülfe der vollständigen Induction (\R{80}) unter Zuziehung von \R{131} leicht gelingt.}
\begin{align*}
\text{II.}\quad& m+1=m'\\
\text{III.}\quad& m+n'=(m+n)'.
\end{align*}

\Gap
\Art{136}{Satz.} Es ist $m'+n=m+n'$.

Beweis durch vollständige Induction (\R{80}). Denn

$\varrho$. der Satz ist wahr für $n=1$, weil (nach \R{135}. II)
\NFolio{W}{45}
\[
m'+1=(m')'=(m+1)',
\]
und (nach \R{135}. III) $(m+1)'=m+1'$ ist.

$\sigma$. Ist der Satz wahr für eine Zahl $n$, und setzt man die folgende Zahl $n'=p$, so ist $m'+n=m+p$, also auch $(m'+n)'=(m+p)'$, woraus (nach \R{135}. III) $m'+p=m+p'$ folgt; mithin gilt der Satz auch für die folgende Zahl $p$, w.~z.~b.~w.

\Gap
\Art{137}{Satz.} Es ist $m'+n=(m+n)'$.

Der Beweis folgt aus \R{136} und \R{135}. III.

\Gap
\Art{138}{Satz.} Es ist $1+n=n'$.

Beweis durch vollständige Induction (\R{80}). Denn

$\varrho$. der Satz ist nach \R{135}. II wahr für $n=1$.

$\sigma$. Gilt der Satz für eine Zahl $n$, und setzt man $n'=p$, so ist $1+n=p$, also auch $(1+n)'=p'$, mithin (nach \R{135}. III) $1+p=p'$, d.~h. der Satz gilt auch für die folgende Zahl $p$, w.~z.~b.~w.

\Gap
\Art{139}{Satz.} Es ist $1+n=n+1$.

Der Beweis folgt aus \R{138} und \R{135}. II.

\Gap
\Art{140}{Satz.} Es ist $m+n=n+m$.

Beweis durch vollständige Induction (\R{80}). Denn

$\varrho$. der Satz ist nach \R{139} wahr für $n=1$.

$\sigma$. Gilt der Satz für eine Zahl $n$, so folgt daraus auch $(m+n)'=(n+m)'$, d.~h. (nach \R{135}. III) $m+n'=n+m'$, mithin (nach \R{136}) $m+n'=n'+m$; mithin gilt der Satz auch für die folgende Zahl $n'$, w.~z.~b.~w.

\Gap
\Art{141}{Satz.} Es ist $(l+m)+n=l+(m+n)$.

Beweis durch vollständige Induction (\R{80}). Denn

$\varrho$. der Satz ist wahr für $n=1$, weil (nach \R{135}. II, III, II) $(l+m)+1=(l+m)'=l+m'=l+(m+1)$ ist.

$\sigma$. Gilt der Satz für eine Zahl $n$, so folgt daraus auch $((l+m)+n)'=(l+(m+n))'$, d.~h. (nach \R{135}. III)
\[
(l+m)+n'=l+(m+n)'=l+(m+n'),
\]
also gilt der Satz auch für die folgende Zahl $n'$, w.~z.~b.~w.

\Gap
\NFolio{W}{46}\Art{142}{Satz.} Es ist $m+n>m$.

Beweis durch vollständige Induction (\R{80}). Denn

$\varrho$. der Satz ist nach \R{135}. II und \R{91} wahr für $n=1$.

$\sigma$. Gilt der Satz für eine Zahl $n$, so gilt er nach \R{95} auch für die folgende Zahl $n'$, weil (nach \R{135}. III und \R{91})
\[
m+n'=(m+n)'>m+n
\]
ist, w.~z.~b.~w.

\Gap
\Art{143}{Satz.} Die Bedingungen $m>a$ und $m+n>a+n$ sind gleichwerthig.

Beweis durch vollständige Induction (\R{80}). Denn

$\varrho$. der Satz gilt zufolge \R{135}. II und \R{94} für $n=1$.

$\sigma$. Gilt der Satz für eine Zahl $n$, so gilt er auch für die folgende Zahl $n'$, weil die Bedingung $m+n>a+n$ nach \R{94} mit $(m+n)'>(a+n)'$, also nach \R{135}. III auch mit
\[
m+n'>a+n'
\]
gleichwerthig ist, w.~z.~b.~w.

\Gap
\Art{144}{Satz.} Ist $m>a$ und $n>b$, so ist auch
\[
m+n>a+b.
\]

Beweis. Denn aus unseren Voraussetzungen folgt (nach \R{143}) $m+n>a+n$ und $n+a>b+a$ oder, was nach \R{140} dasselbe ist, $a+n>a+b$, woraus sich der Satz nach \R{95} ergiebt.

\Gap
\Art{145}{Satz.} Ist $m+n=a+n$, so ist $m=a$.

Beweis. Denn wenn $m$ nicht $=a$, also nach \R{90} entweder $m>a$ oder $m<a$ ist, so ist nach \R{143} entsprechend $m+n>a+n$ oder $m+n<a+n$, also kann (nach \R{90}) $m+n$ gewiß nicht $=a+n$ sein, w.~z.~b.~w.

\Gap
\Art{146}{Satz.} Ist $l>n$, so giebt es eine und (nach \R{145}) nur eine Zahl $m$, welche der Bedingung $m+n=l$ genügt.

Beweis durch vollständige Induction (\R{80}). Denn

$\varrho$. der Satz ist wahr für $n=1$. In der That, wenn $l>1$, d.~h. (\R{89}) wenn $l$ in $N'$ enthalten, also das Bild $m'$ einer Zahl $m$ ist, so folgt aus \R{135}. II, daß $l=m+1$ ist, w.~z.~b.~w.

\NFolio{W}{47}$\sigma$. Gilt der Satz für eine Zahl $n$, so zeigen wir, daß er auch für die folgende Zahl $n'$ gilt. In der That, wenn $l>n'$ ist, so ist nach \R{91}, \R{95} auch $l>n$, und folglich giebt es eine Zahl $k$, welche der Bedingung $l=k+n$ genügt; da dieselbe nach \R{138} verschieden von $1$ ist (weil sonst $l=n'$ wäre), so ist sie nach \R{78} das Bild $m'$ einer Zahl $m$, und folglich ist $l=m'+n$, also nach \R{136} auch $l=m+n'$, w.~z.~b.~w.

\PaperStart{25}{2}{§ 12. Multiplication der Zahlen}{0}
\ParTitle{12}{Multiplication der Zahlen.}

\Art{147}{Erklärung.} Nachdem im vorhergehenden \Sec{24}{\S.~11} ein unendliches System neuer Abbildungen der Zahlenreihe $N$ in sich selbst gefunden ist, kann man jede derselben nach \R{126} wieder benutzen, um abermals neue Abbildungen $\psi$ von $N$ zu erzeugen. Indem man daselbst $\Omega=N$, und $\theta(n)=m+n=n+m$ setzt, wo $m$ eine bestimmte Zahl, wird jedenfalls wieder
\[
\text{I.}\quad \psi(N)\partof N,
\]
und es bleibt, um $\psi$ vollständig zu bestimmen, nur noch übrig, das Element $\omega$ aus $N$ nach Belieben zu wählen. Der einfachste Fall tritt dann ein, wenn man diese Wahl in eine gewisse Uebereinstimmung mit der Wahl von $\theta$ bringt, indem man $\omega=m$ setzt. Da die hierdurch vollständig bestimmte Abbildung $\psi$ von dieser Zahl $m$ abhängt, so bezeichnen wir das entsprechende Bild $\psi(n)$ einer beliebigen Zahl $n$ durch das Symbol $m\times n$ oder $m\cdot n$ oder $mn$, und nennen diese Zahl das \Example{71}\emph{Product}, welches aus der Zahl $m$ durch \emph{Multiplication} mit der Zahl $n$ entsteht, oder kurz das Product der Zahlen $m,n$. Dasselbe ist daher nach \R{126} vollständig bestimmt durch die Bedingungen
\begin{align*}
\text{II.}\quad& m\cdot1=m\\
\text{III.}\quad& mn'=mn+m.
\end{align*}

\Gap
\NFolio{W}{48}\Art{148}{Satz.} Es ist $m'n=mn+n$.

Beweis durch vollständige Induction (\R{80}). Denn

$\varrho$. der Satz ist nach \R{147}. II und \R{135}. II wahr für $n=1$.

$\sigma$. Gilt der Satz für eine Zahl $n$, so folgt
\[
m'n+m'=(mn+n)+m'
\]
und hieraus (nach \R{147}. III, \R{141}, \R{140}, \R{136}, \R{141}, \R{147}. III)
\begin{align*}
m'n'&=mn+(n+m')=mn+(m'+n)\\
&=mn+(m+n')=(mn+m)+n'=mn'+n';
\end{align*}
also gilt der Satz auch für die folgende Zahl $n'$, w.~z.~b.~w.

\Gap
\Art{149}{Satz.} Es ist $1\cdot n=n$.

Beweis durch vollständige Induction (\R{80}). Denn

$\varrho$. der Satz ist nach \R{147}. II wahr für $n=1$.

$\sigma$. Gilt der Satz für eine Zahl $n$, so folgt $1\cdot n+1=n+1$, d.~h. (nach \R{147}. III, \R{135}. II) $1\cdot n'=n'$, also gilt der Satz auch für die folgende Zahl $n'$, w.~z.~b.~w.

\Gap
\Art{150}{Satz.} Es ist $mn=nm$.

Beweis durch vollständige Induction (\R{80}). Denn

$\varrho$. der Satz gilt nach \R{147}. II, \R{149} für $n=1$.

$\sigma$. Gilt der Satz für eine Zahl $n$, so folgt
\[
mn+m=nm+m,
\]
d.~h. (nach \R{147}. III, \R{148}) $mn'=n'm$, also gilt der Satz auch für die folgende Zahl $n'$, w.~z.~b.~w.

\Gap
\Art{151}{Satz.} Es ist $l(m+n)=lm+ln$.

Beweis durch vollständige Induction (\R{80}). Denn

$\varrho$. der Satz ist nach \R{135}. II, \R{147}. III, \R{147}. II wahr für $n=1$.

$\sigma$. Gilt der Satz für eine Zahl $n$, so folgt
\[
l(m+n)+l=(lm+ln)+l;
\]
nach \R{147}. III, \R{135}. III ist aber
\[
l(m+n)+l=l(m+n)'=l(m+n'),
\]
und nach \R{141}, \R{147}. III ist
\[
(lm+ln)+l=lm+(ln+l)=lm+ln',
\]
\NFolio{W}{49}mithin ist $l(m+n')=lm+ln'$, d.~h. der Satz gilt auch für die folgende Zahl $n'$, w.~z.~b.~w.

\Gap
\Art{152}{Satz.} Es ist $(m+n)l=ml+nl$.

Der Beweis folgt aus \R{151}, \R{150}.

\Gap
\Art{153}{Satz.} Es ist $(lm)n=l(mn)$.

Beweis durch vollständige Induction (\R{80}). Denn

$\varrho$. der Satz gilt nach \R{147}. II für $n=1$.

$\sigma$. Gilt der Satz für eine Zahl $n$, so folgt
\[
(lm)n+lm=l(mn)+lm,
\]
d.~h. (nach \R{147}. III, \R{151}, \R{147}. III)
\[
(lm)n'=l(mn+m)=l(mn'),
\]
also gilt der Satz auch für die folgende Zahl $n'$, w.~z.~b.~w.

\Gap
\Art{154}{Bemerkung.} Hätte man in \R{147} keine Beziehung zwischen $\omega$ und $\theta$ angenommen, sondern $\omega=k$, $\theta(n)=m+n$ gesetzt, so würde hieraus nach \R{126} eine weniger einfache Abbildung $\psi$ der Zahlenreihe $N$ entstanden sein; für die Zahl $1$ würde $\psi(1)=k$, und für jede andere, also in der Form $n'$ enthaltene Zahl würde $\psi(n')=mn+k$; denn hierdurch wird, wovon man sich mit Zuziehung der vorhergehenden Sätze leicht überzeugt, die Bedingung $\psi(n')=\theta\psi(n)$, d.~h. $\psi(n')=m+\psi(n)$ für alle Zahlen $n$ erfüllt.

\PaperStart{26}{2}{§ 13. Potenzirung der Zahlen}{0}
\ParTitle{13}{Potenzirung der Zahlen.}

\Art{155}{Erklärung.} Wenn man in dem Satze \R{126} wieder $\Omega=N$, ferner $\omega=a$, $\theta(n)=an=na$ setzt, so entsteht eine Abbildung $\psi$ von $N$, welche abermals der Bedingung
\[
\text{I.}\quad \psi(N)\partof N
\]
genügt; das entsprechende Bild $\psi(n)$ einer beliebigen Zahl $n$ bezeichnen wir mit dem Symbol $a^n$, und nennen diese Zahl \Example{70}eine \emph{Potenz} der \Example{9}\emph{Basis} $a$, während $n$ der \emph{Exponent} dieser Potenz \NFolio{W}{50}von $a$ heißt. Dieser Begriff ist daher vollständig bestimmt durch die Bedingungen
\begin{align*}
\text{II.}\quad& a^1=a\\
\text{III.}\quad& a^{n'}=a\cdot a^n=a^n\cdot a.
\end{align*}

\Gap
\Art{156}{Satz.} Es ist $a^{m+n}=a^m\cdot a^n$.

Beweis durch vollständige Induction (\R{80}). Denn

$\varrho$. der Satz gilt nach \R{135}. II, \R{155}. III, \R{155}. II für $n=1$.

$\sigma$. Gilt der Satz für eine Zahl $n$, so folgt
\[
a^{m+n}\cdot a=(a^m\cdot a^n)a;
\]
nach \R{155}. III, \R{135}. III ist aber $a^{m+n}\cdot a=a^{(m+n)'}=a^{m+n'}$, und nach \R{153}, \R{155}. III ist $(a^m\cdot a^n)a=a^m(a^n\cdot a)=a^m\cdot a^{n'}$; mithin ist $a^{m+n'}=a^m\cdot a^{n'}$, d.~h. der Satz gilt auch für die folgende Zahl $n'$, w.~z.~b.~w.

\Gap
\Art{157}{Satz.} Es ist $(a^m)^n=a^{mn}$.

Beweis durch vollständige Induction (\R{80}). Denn

$\varrho$. der Satz gilt nach \R{155}. II, \R{147}. II für $n=1$.

$\sigma$. Gilt der Satz für eine Zahl $n$, so folgt
\[
(a^m)^n\cdot a^m=a^{mn}\cdot a^m;
\]
nach \R{155}. III ist aber $(a^m)^n\cdot a^m=(a^m)^{n'}$, und nach \R{156}, \R{147}. III ist $a^{mn}\cdot a^m=a^{mn+m}=a^{mn'}$; mithin ist $(a^m)^{n'}=a^{mn'}$, d.~h. der Satz gilt auch für die folgende Zahl $n'$, w.~z.~b.~w.

\Gap
\Art{158}{Satz.} Es ist $(ab)^n=a^n\cdot b^n$.

Beweis durch vollständige Induction (\R{80}). Denn

$\varrho$. der Satz gilt nach \R{155}. II für $n=1$.

$\sigma$. Gilt der Satz für eine Zahl $n$, so folgt nach \R{150}, \R{153}, \R{155}. III auch $(ab)^n\cdot a=a(a^n\cdot b^n)=(a\cdot a^n)b^n=a^{n'}\cdot b^n$, und hieraus $((ab)^n\cdot a)b=(a^{n'}\cdot b^n)b$; nach \R{153}, \R{155}. III ist aber $((ab)^n\cdot a)b=(ab)^n\cdot(ab)=(ab)^{n'}$, und ebenso
\[
(a^{n'}\cdot b^n)b=a^{n'}\cdot(b^n\cdot b)=a^{n'}\cdot b^{n'};
\]
mithin ist $(ab)^{n'}=a^{n'}\cdot b^{n'}$, d.~h. der Satz gilt auch für die folgende Zahl $n'$, w.~z.~b.~w.

\PaperStart{27}{2}{§ 14. Anzahl der Elemente eines endlichen Systems}{0}
\NFolio{W}{51}\ParTitle{14}{Anzahl der Elemente eines endlichen Systems.}

\Art{159}{Satz.} Ist $\Sigma$ ein unendliches System, so ist jedes der in \R{98} erklärten Zahlensysteme $Z_n$ ähnlich abbildbar in $\Sigma$ (d.~h. ähnlich einem Theile von $\Sigma$), und umgekehrt.

Beweis. Wenn $\Sigma$ unendlich ist, so giebt es nach \R{72} gewiß einen Theil $T$ von $\Sigma$, welcher einfach unendlich, also nach \R{132} der Zahlenreihe $N$ ähnlich ist, und folglich ist nach \R{35} jedes System $Z_n$ als Theil von $N$ auch einem Theile von $T$, also auch einem Theile von $\Sigma$ ähnlich, w.~z.~b.~w.

Der Beweis der Umkehrung~--- so einleuchtend dieselbe erscheinen mag~--- ist umständlicher. Wenn jedes System $Z_n$ ähnlich abbildbar in $\Sigma$ ist, so entspricht jeder Zahl $n$ eine solche ähnliche Abbildung $\alpha_n$ von $Z_n$, daß $\alpha_n(Z_n)\partof\Sigma$ wird. Aus der Existenz einer solchen, als gegeben anzusehenden Reihe von Abbildungen $\alpha_n$, über die aber weiter Nichts vorausgesetzt wird, leiten wir zunächst mit Hülfe des Satzes \R{126} die Existenz einer neuen Reihe von eben solchen Abbildungen $\psi_n$ ab, welche die besondere Eigenschaft besitzt, daß jedesmal, wenn $m\leqq n$, also (nach \R{100}) $Z_m\partof Z_n$ ist, die Abbildung $\psi_m$ des Theiles $Z_m$ in der Abbildung $\psi_n$ von $Z_n$ enthalten ist (\R{21}), d.~h. daß die Abbildungen $\psi_m$ und $\psi_n$ für alle in $Z_m$ enthaltenen Zahlen gänzlich mit einander übereinstimmen, also auch stets
\[
\psi_m(m)=\psi_n(m)
\]
wird. Um den genannten Satz diesem Ziele gemäß anzuwenden, verstehen wir unter $\Omega$ dasjenige System, dessen Elemente alle überhaupt möglichen ähnlichen Abbildungen aller Systeme $Z_n$ in $\Sigma$ sind, und definiren mit Hülfe der gegebenen, ebenfalls in $\Omega$ enthaltenen Elemente $\alpha_n$ auf folgende Weise eine Abbildung $\theta$ von $\Omega$ in sich selbst. Ist $\beta$ irgend ein Element von $\Omega$, also z.~B. eine \NFolio{W}{52}ähnliche Abbildung des bestimmten Systems $Z_n$ in $\Sigma$, so kann das System $\alpha_{n'}(Z_{n'})$ nicht Theil von $\beta(Z_n)$ sein, weil sonst $Z_{n'}$ nach \R{35} einem Theile von $Z_n$, also nach \R{107} einem echten Theile seiner selbst ähnlich, mithin unendlich wäre, was dem Satze \R{119} widersprechen würde; es giebt daher in $Z_{n'}$ gewiß eine Zahl oder verschiedene Zahlen $p$ der Art, daß $\alpha_{n'}(p)$ nicht in $\beta(Z_n)$ enthalten ist; von diesen Zahlen $p$ wählen wir~--- nur um etwas Bestimmtes festzusetzen~--- immer die kleinste $k$ (\R{96}), und definiren, da $Z_{n'}$ nach \R{108} aus $Z_n$ und $n'$ zusammengesetzt ist, eine Abbildung $\gamma$ von $Z_{n'}$ dadurch, daß für alle in $Z_n$ enthaltenen Zahlen $m$ das Bild $\gamma(m)=\beta(m)$, und außerdem $\gamma(n')=\alpha_{n'}(k)$ sein soll; diese, offenbar ähnliche, Abbildung $\gamma$ von $Z_{n'}$ in $\Sigma$ sehen wir nun als ein Bild $\theta(\beta)$ der Abbildung $\beta$ an, und hierdurch ist eine Abbildung $\theta$ des Systems $\Omega$ in sich selbst vollständig definirt. Nachdem die in \R{126} genannten Dinge $\Omega$ und $\theta$ bestimmt sind, wählen wir endlich für das mit $\omega$ bezeichnete Element von $\Omega$ die gegebene Abbildung $\alpha_1$; hierdurch ist nach \R{126} eine Abbildung $\psi$ der Zahlenreihe $N$ in $\Omega$ bestimmt, welche, wenn wir das zugehörige Bild einer beliebigen Zahl $n$ nicht mit $\psi(n)$, sondern mit $\psi_n$ bezeichnen, den Bedingungen
\begin{align*}
\text{II.}\quad& \psi_1=\alpha_1\\
\text{III.}\quad& \psi_{n'}=\theta(\psi_n)
\end{align*}
genügt. Durch vollständige Induction (\R{80}) ergiebt sich zunächst, daß $\psi_n$ eine ähnliche Abbildung von $Z_n$ in $\Sigma$ ist; denn

$\varrho$. dies ist zufolge II wahr für $n=1$, und

$\sigma$. wenn diese Behauptung für eine Zahl $n$ zutrifft, so folgt aus III und aus der Art des oben beschriebenen Ueberganges $\theta$ von $\beta$ zu $\gamma$, daß die Behauptung auch für die folgende Zahl $n'$ gilt, w.~z.~b.~w. Hierauf beweisen wir ebenfalls durch vollständige Induction (\R{80}), daß, wenn $m$ irgend eine Zahl ist, die oben angekündigte Eigenschaft
\[
\psi_n(m)=\psi_m(m)
\]
\NFolio{W}{53}wirklich allen Zahlen $n$ zukommt, welche $\geqq m$ sind, also nach \R{93}, \R{74} der Kette $m_0$ angehören; in der That,

$\varrho$. dies leuchtet unmittelbar ein für $n=m$, und

$\sigma$. wenn diese Eigenschaft einer Zahl $n$ zukommt, so folgt wieder aus III und der Beschaffenheit von $\theta$, daß sie auch der Zahl $n'$ zukommt, w.~z.~b.~w. Nachdem auch diese besondere Eigenschaft unserer neuen Reihe von Abbildungen $\psi_n$ festgestellt ist, können wir unseren Satz leicht beweisen. Wir definiren eine Abbildung $\chi$ der Zahlenreihe $N$, indem wir jeder Zahl $n$ das Bild $\chi(n)=\psi_n(n)$ entsprechen lassen; offenbar sind (nach \R{21}) alle Abbildungen $\psi_n$ in dieser einen Abbildung $\chi$ enthalten. Da $\psi_n$ eine Abbildung von $Z_n$ in $\Sigma$ war, so folgt zunächst, daß die Zahlenreihe $N$ durch $\chi$ ebenfalls in $\Sigma$ abgebildet wird, also $\chi(N)\partof\Sigma$ ist. Sind ferner $m,n$ verschiedene Zahlen, so darf man der Symmetrie wegen nach \R{90} annehmen, es sei $m<n$; dann ist nach dem Obigen $\chi(m)=\psi_m(m)=\psi_n(m)$, und $\chi(n)=\psi_n(n)$; da aber $\psi_n$ eine ähnliche Abbildung von $Z_n$ in $\Sigma$ war, und $m,n$ verschiedene Elemente von $Z_n$ sind, so ist $\psi_n(m)$ verschieden von $\psi_n(n)$, also auch $\chi(m)$ verschieden von $\chi(n)$, d.~h. $\chi$ ist eine ähnliche Abbildung von $N$. Da ferner $N$ ein unendliches System ist (\R{71}), so gilt nach \R{67} dasselbe von dem ihm ähnlichen System $\chi(N)$ und nach \R{68}, weil $\chi(N)$ Theil von $\Sigma$ ist, auch von $\Sigma$, w.~z.~b.~w.

\Gap
\Art{160}{Satz.} Ein System $\Sigma$ ist endlich oder unendlich, je nachdem es ein ihm ähnliches System $Z_n$ giebt oder nicht giebt.

Beweis. Wenn $\Sigma$ endlich ist, so giebt es nach \R{159} Systeme $Z_n$, welche nicht ähnlich abbildbar in $\Sigma$ sind; da nach \R{102} das System $Z_1$ aus der einzigen Zahl $1$ besteht und folglich in jedem Systeme ähnlich abbildbar ist, so muß die kleinste Zahl $k$ (\R{96}), der ein in $\Sigma$ nicht ähnlich abbildbares System $Z_k$ entspricht, verschieden von $1$, also (nach \R{78}) $=n'$ sein, und da $n<n'$ ist (\R{91}), so giebt es eine ähnliche Abbildung $\psi$ von $Z_n$ in $\Sigma$; wäre nun \NFolio{W}{54}$\psi(Z_n)$ nur ein echter Theil von $\Sigma$, gäbe es also ein Element $\alpha$ in $\Sigma$, welches nicht in $\psi(Z_n)$ enthalten ist, so könnte man, da $Z_{n'}=\Mf(Z_n,n')$ ist (\R{108}), diese Abbildung $\psi$ zu einer ähnlichen Abbildung $\psi$ von $Z_{n'}$ in $\Sigma$ erweitern, indem man $\psi(n')=\alpha$ setzte, während doch nach unserer Annahme $Z_{n'}$ nicht ähnlich abbildbar in $\Sigma$ ist. Mithin ist $\psi(Z_n)=\Sigma$, d.~h. $Z_n$ und $\Sigma$ sind ähnliche Systeme. Umgekehrt, wenn ein System $\Sigma$ einem Systeme $Z_n$ ähnlich ist, so ist $\Sigma$ nach \R{119}, \R{67} endlich, w.~z.~b.~w.

\Gap
\Art{161}{Erklärung.} Ist $\Sigma$ ein endliches System, so giebt es nach \R{160} eine, und nach \R{120}, \R{33} auch nur eine einzige Zahl $n$, welcher ein dem Systeme $\Sigma$ ähnliches System $Z_n$ entspricht; diese Zahl $n$ heißt die \Example{7}\emph{Anzahl} der in $\Sigma$ enthaltenen Elemente (oder auch \Example{40}der \emph{Grad} des Systems $\Sigma$), und man sagt, $\Sigma$ bestehe aus oder sei ein System von $n$ Elementen, oder die Zahl $n$ gebe an, \emph{wie viele} Elemente in $\Sigma$ enthalten sind\Fn{Der Deutlichkeit und Einfachheit wegen beschränken wir im Folgenden den Begriff der Anzahl durchaus auf endliche Systeme; wenn wir daher von einer Anzahl gewisser Dinge sprechen, so soll damit immer schon ausgedrückt sein, daß das System, dessen Elemente diese Dinge sind, ein endliches ist.}. Wenn die Zahlen benutzt werden, um diese bestimmte Eigenschaft endlicher Systeme genau auszudrücken, so heißen sie \Example{12}\emph{Cardinalzahlen}. Sobald eine bestimmte ähnliche Abbildung $\psi$ des Systems $Z_n$ gewählt ist, vermöge welcher $\psi(Z_n)=\Sigma$ wird, so entspricht jeder in $Z_n$ enthaltenen Zahl $m$ (d.~h. jeder Zahl $m$, welche $\leqq n$ ist) ein bestimmtes Element $\psi(m)$ des Systems $\Sigma$, und rückwärts entspricht nach \R{26} jedem Elemente von $\Sigma$ durch die umgekehrte Abbildung $\overline{\psi}$ eine bestimmte Zahl $m$ in $Z_n$. Sehr oft bezeichnet man alle Elemente von $\Sigma$ mit einem einzigen Buchstaben, z.~B. $\alpha$, dem man die unterscheidenden Zahlen $m$ als Zeiger anhängt, so daß $\psi(m)$ mit $\alpha_m$ bezeichnet wird. Man sagt auch, diese Elemente seien \Example{98}\emph{gezählt} und durch $\psi$ in bestimmter Weise \emph{geordnet}, und nennt $\alpha_m$ das $m$te Element von $\Sigma$; ist $m<n$, so heißt $\alpha_{m'}$ das auf $\alpha_m$ \emph{folgende} Element, und $\alpha_n$ heißt das \NFolio{W}{55}\emph{letzte} Element. Bei diesem Zählen der Elemente treten daher die Zahlen $m$ wieder als Ordinalzahlen auf (\R{73}).

\Gap
\Art{162}{Satz.} Alle einem endlichen Systeme ähnlichen Systeme besitzen dieselbe Anzahl von Elementen.

Der Beweis folgt unmittelbar aus \R{33}, \R{161}.

\Gap
\Art{163}{Satz.} Die Anzahl der in $Z_n$ enthaltenen, d.~h. derjenigen Zahlen, welche $\leqq n$ sind, ist $n$.

Beweis. Denn nach \R{32} ist $Z_n$ sich selbst ähnlich.

\Gap
\Art{164}{Satz.} Besteht ein System aus einem einzigen Element, so ist die Anzahl seiner Elemente $=1$, und umgekehrt.

Der Beweis folgt unmittelbar aus \R{2}, \R{26}, \R{32}, \R{102}, \R{161}.

\Gap
\Art{165}{Satz.} Ist $T$ echter Theil eines endlichen Systems $\Sigma$, so ist die Anzahl der Elemente von $T$ kleiner, als diejenige der Elemente von $\Sigma$.

Beweis. Nach \R{68} ist $T$ ein endliches System, also ähnlich einem Systeme $Z_m$, wo $m$ die Anzahl der Elemente von $T$ bedeutet; ist ferner $n$ die Anzahl der Elemente von $\Sigma$, also $\Sigma$ ähnlich $Z_n$, so ist $T$ nach \R{35} einem echten Theile $E$ von $Z_n$ ähnlich, und nach \R{33} sind auch $Z_m$ und $E$ einander ähnlich; wäre nun $n\leqq m$, also $Z_n\partof Z_m$, so wäre $E$ nach \R{7} auch echter Theil von $Z_m$, und folglich $Z_m$ ein unendliches System, was dem Satze \R{119} widerspricht; mithin ist (nach \R{90}) $m<n$, w.~z.~b.~w.

\Gap
\Art{166}{Satz.} Ist $\Gamma=\Mf(B,\gamma)$, wo $B$ ein System von $n$ Elementen, und $\gamma$ ein nicht in $B$ enthaltenes Element von $\Gamma$ bedeutet, so besteht $\Gamma$ aus $n'$ Elementen.

Beweis. Denn wenn $B=\psi(Z_n)$ ist, wo $\psi$ eine ähnliche Abbildung von $Z_n$ bedeutet, so läßt sich dieselbe nach \R{105}, \R{108} zu einer ähnlichen Abbildung $\psi$ von $Z_{n'}$ erweitern, indem man $\psi(n')=\gamma$ setzt, und zwar wird $\psi(Z_{n'})=\Gamma$, w.~z.~b.~w.

\Gap
\Art{167}{Satz.} Ist $\gamma$ ein Element eines aus $n'$ Elementen bestehenden Systems $\Gamma$, so ist $n$ die Anzahl aller anderen Elemente von $\Gamma$.

\NFolio{W}{56}Beweis. Denn wenn $B$ den Inbegriff aller von $\gamma$ verschiedenen Elemente in $\Gamma$ bedeutet, so ist $\Gamma=\Mf(B,\gamma)$; ist nun $b$ die Anzahl der Elemente des endlichen Systems $B$, so ist nach dem vorhergehenden Satze $b'$ die Anzahl der Elemente von $\Gamma$, also $=n'$, woraus nach \R{26} auch $b=n$ folgt, w.~z.~b.~w.

\Gap
\Art{168}{Satz.} Besteht $A$ aus $m$, und $B$ aus $n$ Elementen, und haben $A$ und $B$ kein gemeinsames Element, so besteht $\Mf(A,B)$ aus $m+n$ Elementen.

Beweis durch vollständige Induction (\R{80}). Denn

$\varrho$. der Satz ist wahr für $n=1$ zufolge \R{166}, \R{164}, \R{135}. II.

$\sigma$. Gilt der Satz für eine Zahl $n$, so gilt er auch für die folgende Zahl $n'$. In der That, wenn $\Gamma$ ein System von $n'$ Elementen ist, so kann man (nach \R{167}) $\Gamma=\Mf(B,\gamma)$ setzen, wo $\gamma$ ein Element und $B$ das System der $n$ anderen Elemente von $\Gamma$ bedeutet. Ist nun $A$ ein System von $m$ Elementen, deren jedes nicht in $\Gamma$, also auch nicht in $B$ enthalten ist, und setzt man $\Mf(A,B)=\Sigma$, so ist nach unserer Annahme $m+n$ die Anzahl der Elemente von $\Sigma$, und da $\gamma$ nicht in $\Sigma$ enthalten ist, so ist nach \R{166} die Anzahl der in $\Mf(\Sigma,\gamma)$ enthaltenen Elemente $=(m+n)'$, also (nach \R{135}. III) $=m+n'$; da aber nach \R{15} offenbar $\Mf(\Sigma,\gamma)=\Mf(A,B,\gamma)=\Mf(A,\Gamma)$ ist, so ist $m+n'$ die Anzahl der Elemente von $\Mf(A,\Gamma)$, w.~z.~b.~w.

\Gap
\Art{169}{Satz.} Sind $A,B$ endliche Systeme von beziehungsweise $m,n$ Elementen, so ist $\Mf(A,B)$ ein endliches System, und die Anzahl seiner Elemente ist $\leqq m+n$.

Beweis. Ist $B\partof A$, so ist $\Mf(A,B)=A$, und die Anzahl $m$ der Elemente dieses Systems ist (nach \R{142}) $<m+n$, wie behauptet war. Ist aber $B$ kein Theil von $A$, und $T$ das System aller derjenigen Elemente von $B$, welche nicht in $A$ enthalten sind, so ist nach \R{165} deren Anzahl $p\leqq n$, und da offenbar
\[
\Mf(A,B)=\Mf(A,T)
\]
\NFolio{W}{57}ist, so ist nach \R{143} die Anzahl $m+p$ der Elemente dieses Systems $\leqq m+n$, w.~z.~b.~w.

\Gap
\Art{170}{Satz.} Jedes aus einer Anzahl $n$ von endlichen Systemen zusammengesetzte System ist endlich.

Beweis durch vollständige Induction (\R{80}). Denn

$\varrho$. der Satz ist nach \R{8} selbstverständlich für $n=1$.

$\sigma$. Gilt der Satz für eine Zahl $n$, und ist $\Sigma$ zusammengesetzt aus $n'$ endlichen Systemen, so sei $A$ eines dieser Systeme, und $B$ das aus allen übrigen zusammengesetzte System; da deren Anzahl (nach \R{167}) $=n$ ist, so ist nach unserer Annahme $B$ ein endliches System. Da nun offenbar $\Sigma=\Mf(A,B)$ ist, so folgt hieraus und aus \R{169}, daß auch $\Sigma$ ein endliches System ist, w.~z.~b.~w.

\Gap
\Art{171}{Satz.} Ist $\psi$ eine unähnliche Abbildung eines endlichen Systems $\Sigma$ von $n$ Elementen, so ist die Anzahl der Elemente des Bildes $\psi(\Sigma)$ kleiner als $n$.

Beweis. Wählt man von allen denjenigen Elementen von $\Sigma$, welche ein und dasselbe Bild besitzen, immer nur ein einziges nach Belieben aus, so ist das System $T$ aller dieser ausgewählten Elemente offenbar ein echter Theil von $\Sigma$, weil $\psi$ eine unähnliche Abbildung von $\Sigma$ ist (\R{26}). Zugleich leuchtet aber ein, daß die (nach \R{21}) in $\psi$ enthaltene Abbildung dieses Theils $T$ eine ähnliche, und daß $\psi(T)=\psi(\Sigma)$ ist; mithin ist das System $\psi(\Sigma)$ ähnlich dem echten Theil $T$ von $\Sigma$, und hieraus folgt unser Satz nach \R{162}, \R{165}.

\Gap
\Art{172}{Schlußbemerkung.} Obgleich soeben bewiesen ist, daß die Anzahl $m$ der Elemente von $\psi(\Sigma)$ kleiner als die Anzahl $n$ der Elemente von $\Sigma$ ist, so sagt man in manchen Fällen doch gern, die Anzahl der Elemente von $\psi(\Sigma)$ sei $=n$. Natürlich wird dann das Wort Anzahl in einem anderen, als dem bisherigen Sinne (\R{161}) gebraucht; ist nämlich $\alpha$ ein Element von $\Sigma$, und $a$ die Anzahl aller derjenigen Elemente von $\Sigma$, welche ein und dasselbe Bild $\psi(\alpha)$ besitzen, so wird letzteres als Element von $\psi(\Sigma)$ häufig \NFolio{W}{58}doch noch als Vertreter von $a$ Elementen aufgefaßt, die wenigstens ihrer Abstammung nach als verschieden von einander angesehen werden können, und wird demgemäß als $a$faches Element von $\psi(\Sigma)$ gezählt. Man kommt auf diese Weise zu dem in vielen Fällen sehr nützlichen Begriffe von Systemen, in denen jedes Element mit einer gewissen \Example{46}Häufigkeitszahl ausgestattet ist, welche angiebt, wie oft dasselbe als Element des Systems gerechnet werden soll. Im obigen Falle würde man z.~B. sagen, daß $n$ die Anzahl der in diesem Sinne gezählten Elemente von $\psi(\Sigma)$ ist, während die Anzahl $m$ der wirklich verschiedenen Elemente dieses Systems mit der Anzahl der Elemente von $T$ übereinstimmt. Aehnliche Abweichungen von der ursprünglichen Bedeutung eines Kunstausdrucks, die nichts Anderes sind, als Erweiterungen der ursprünglichen Begriffe, treten sehr häufig in der Mathematik auf; doch liegt es nicht im Zweck dieser Schrift, näher hierauf einzugehen.

\clearpage\bookmark[dest=Dedekind-Zahlen-de-31,level=1]{Vortrag, Nachlaß und Briefe}\setcounter{footnote}{0}
\PaperStart{31}{2}{Über die Einführung neuer Funktionen in der Mathematik. Habilitationsrede (1854)}{1}
\NFolio{N}{428}\WTitle{LX.}{Im Hause des Prof.\ Hoeck, in Gegenwart von Hoeck, Gauß, Weber, Waitz.}{Über die Einführung neuer Funktionen in der Mathematik.}{(Gehalten am 30. Juni 1854.)}

Es ist zuerst erforderlich, einige Worte über den Sinn dieser Überschrift zu sagen.

Diese Vorlesung hat nicht etwa, wie man vielleicht die Überschrift deuten könnte, die Einführung einer bestimmten Klasse neuer Funktionen in \emph{die} Mathematik, sondern vielmehr allgemein die Art und Weise zum Gegenstande, wie in der fortschreitenden Entwicklung dieser Wissenschaft neue Funktionen, oder, wie man ebensowohl sagen kann, neue \emph{Operationen} zu der Kette der bisherigen hinzugefügt werden. Es ist leicht zu sehen, daß in dieser Auffassung das gewählte Thema eine Eigentümlichkeit bei dem systematischen Aufbau der Mathematik betrifft, eine Eigentümlichkeit, welche in mehr oder weniger ähnlicher Weise wohl in allen Wissenschaften wiederkehren wird. Möge es mir daher vergönnt sein, einige allgemeine Bemerkungen vorauszuschicken, um dann auf die Mathematik und zuletzt auch auf sehr spezielle Teile derselben zurückzukommen.

Findet man die Hauptaufgabe einer jeden Wissenschaft in dem Streben nach Ergründung der \emph{Wahrheit}, und zwar der Wahrheit, die entweder ganz außer uns, oder doch, wenn sie sich auf uns bezieht, nicht unsre willkürliche Schöpfung, sondern eine von unserm Zutun unabhängige Notwendigkeit ist, so erklärt man damit die letzten Resultate, das letzte Ziel, dem man sich allerdings meist nur annähern kann, für unwandelbar, für unveränderlich. Dagegen ist die Wissenschaft selbst, welche den Gang der menschlichen Erkenntnis bis zu diesen Resultaten hin repräsentiert, einer unendlichen Mannigfaltigkeit, unendlich verschiedener Darstellung fähig, weil sie als das Werk des Menschen seiner Willkür unterworfen und von allen Unvollkommen\NFolio{N}{429}heiten seiner geistigen Kräfte mit getroffen ist. Für einen mit unbegrenztem Verstande begabten Menschen, dem die letzten von uns durch eine lange Kette von Schlüssen erhaltenen Konsequenzen unmittelbar evidente Wahrheiten wären, würde eigentlich keine Wissenschaft mehr existieren, wenn er auch den Objekten derselben genau ebenso gegenüberstände, wie wir es tun. Diese Verschiedenheit der Auffassung des Gegenstands einer Wissenschaft findet ihren Ausdruck in den verschiedenen Formen, den verschiedenen Systemen, in welche man sie einzurahmen sucht. Dies zeigt sich überall. So in den beschreibenden Naturwissenschaften bei der Gruppierung, der Klassifikation des Materials. Je nach der größern oder geringern Wichtigkeit, welche der Naturforscher einem Merkmal, als einem zur Unterscheidung und Klassifikation geeigneten Begriffe, beilegt, erhebt er denselben zu einem Haupteinteilungsgrunde, oder benutzt ihn nur zur Bezeichnung unwesentlicher Verschiedenheiten. So streiten in der Mineralogie die Systeme miteinander, von denen das eine sich auf die chemische Konstitution der Mineralkörper, das andre auf ihre kristallographische, morphologische, Beschaffenheit stützt, ohne daß es bis jetzt gelungen wäre, beide miteinander in vollständige Harmonie zu setzen. Jedes dieser Systeme hat ein großes Recht für sich, weil die Wissenschaft weiterhin selbst lehrt, daß die ähnlichen Körper sich so am natürlichsten zusammengruppieren. Aber es wird keinem Mineralogen einfallen, etwa die \emph{Farbenverschiedenheiten} als die charakteristischsten Merkmale hervorzuheben und eine hierauf beruhende Einteilung allen andern vorzusetzen. A priori ließe sich natürlich kein Grund dagegen angeben; aber die \emph{Erfahrung} lehrt in dem weitern Fortgange der Forschung, daß die Farbe für die wahre Natur der Körper nicht von ebenso hoher Bedeutung ist als die vorher angeführten Merkmale, oder um mich so auszudrücken, sie lehrt, daß man mit diesem Merkmal nicht so sicher, so wirksam operieren kann, wie mit den andern. Die Einführung eines solchen Begriffs, als eines Motivs für die Gestaltung des Systems, ist gewissermaßen eine Hypothese, welche man an die innere Natur der Wissenschaft stellt; erst im weitern Verlauf antwortet sie auf dieselbe; die größere oder geringere \emph{Wirksamkeit} eines solchen Begriffs bestimmt seinen Wert oder Unwert.

Ähnliches wiederholt sich in der Rechtswissenschaft; bei dem Versuch, teils die Rechtsverhältnisse, teils die Rechte selbst zu syste\NFolio{N}{430}matisieren, d.~h. einige derselben als logische Konsequenzen andrer darzustellen, bildet der Systematiker gewisse Begriffe, z.~B. die der Rechtsinstitute, welche als Definitionen in die Wissenschaft eintreten, und mit deren Hilfe er imstande ist, die aus der unendlichen Mannigfaltigkeit des Einzelnen erkennbaren allgemeinen Wahrheiten auszusprechen. Diese Wahrheiten wirken aber selbst wieder auf die Bildung der Definitionen zurück. So zeigt sich wohl, daß die aus irgendeinem Motive eingeführten Begriffe, weil sie anfangs zu beschränkt oder zu weit gefaßt waren, einer Abänderung bedürfen, um ihre Wirksamkeit, ihre Tragweite auf ein größeres Gebiet erstrecken zu können. Dieses Drehen und Wenden der Definitionen, den aufgefundenen Gesetzen oder Wahrheiten zuliebe, in denen sie eine Rolle spielen, bildet die größte Kunst des Systematikers.

Es ist wohl überflüssig, analoge Verhältnisse in noch andern Wissenschaften nachzuweisen; daß die weitere Entwicklung einer jeden Wissenschaft immer wieder auf das System, durch welches man ihren Organismus aufzufassen sucht, neubildend zurückwirkt, ist nicht allein eine historische Tatsache, sondern beruht auch auf einer innern Notwendigkeit.

Auch die Mathematik, von der man behauptet, daß sie von allen Wissenschaften sich der größten Evidenz erfreue, macht keine Ausnahme von diesem allgemeinen Gesetze, wenn auch es sich in ihr auf ganz andre Weise zeigt wie in andern. Auch \emph{ihre} Definitionen treten anfangs notwendig in beschränkter Form auf, und erst durch weitere Entwicklung ergibt sich die Verallgemeinerung derselben. Aber, und dadurch unterscheidet sich die Mathematik rücksichtlich dieses Verhältnisses von andern Wissenschaften, diese Erweiterungen der Definitionen lassen der Willkür keinen Raum mehr, sondern sie folgen mit zwingender Notwendigkeit aus den frühern beschränkten, wenn man dabei den Grundsatz anwendet, Gesetze, welche aus den anfänglichen Definitionen hervorgehen und charakteristisch für die durch sie bezeichneten Begriffe sind, als \emph{allgemeingültig} anzusehen; dann werden umgekehrt diese Gesetze die Quelle der verallgemeinerten Definitionen, wenn man fragt: Wie muß die allgemeine Definition gefaßt werden, damit dem gefundenen charakteristischen Gesetze stets Genüge geschieht?~--- Dieses Prinzip der Induktion an einigen Beispielen durchzuführen, ist jetzt meine Absicht.

Die Elementararithmetik geht aus von der Bildung der Ordinal- und Kardinalzahlen; der sukzessive Fortschritt von einem Gliede der \NFolio{N}{431}Reihe der absoluten ganzen Zahlen zu dem nächstfolgenden ist die erste und einfachste Operation der Arithmetik; auf ihr fußen alle andern. Faßt man die mehre Male hintereinander wiederholte Ausführung dieser Elementaroperation in einen einzigen Akt zusammen, so gelangt man zum Begriffe der Addition. Aus diesem bildet sich auf ähnliche Weise der der Multiplikation, aus diesem der der Potenzierung. Aber die so gegebenen Definitionen dieser Grundoperationen genügen der weitern Entwicklung der Arithmetik nicht mehr, und zwar aus dem Grunde, weil sie die Zahlen, mit denen sie operieren lehrt, auf ein sehr kleines Gebiet beschränkt annimmt. Die Forderung der Arithmetik nämlich, durch jede dieser Operationen das gesamte vorhandene Zahlgebiet jedesmal von neuem zu erzeugen, oder mit andern Worten: die Forderung der unbedingten Ausführbarkeit der indirekten, umgekehrten Operationen, der Subtraktion, Division usw., führt auf die Notwendigkeit, neue Klassen von Zahlen zu schaffen, da mit der ursprünglichen Reihe der absoluten ganzen Zahlen dieser Forderung kein Genüge geleistet werden kann. So erhält man die negativen, gebrochenen, irrationalen und endlich auch die sog. imaginären Zahlen. Nachdem nun auf diese Weise das Zahlengebiet erweitert ist, wird es notwendig, die Operationen, deren Wirksamkeit bis dahin nur für die absolute ganze Zahlenreihe bestimmt war, von neuem zu definieren, um sie auch auf die neugeschaffenen Zahlen anwenden zu können. Und diese Erweiterungen der Definitionen sind nicht willkürlich, sobald man das oben ausgesprochene allgemeine Prinzip befolgt, nämlich die Gesetze, welchen die Operationen in ihrer beschränkten Auffassung gehorchten, für allgemeingültig erklärt, und daraus umgekehrt die Bedeutung der Operationen für die neuen Zahlengebiete ableitet.

Ein bestimmtes Beispiel liefert hier schon die Multiplikation, welche zuerst aus der Forderung hervorgeht, eine mehre Male wiederholte Ausführung derselben Operation nächst niederer Ordnung, nämlich der Addition eines bestimmten positiven oder negativen Addenden, des sog. Multiplikanden, in einem einzigen Akt zusammenzufassen. Der Multiplikator, d.~h. die Zahl, welche angibt, wie oft die Addition des Multiplikand wiederholt gedacht werden soll, ist daher anfangs notwendig eine absolute ganze Zahl; ein negativer Multiplikator würde nach dieser ersten Definition der Multiplikation durchaus keinen Sinn geben. Es bedarf daher einer besondern Definition, um auch \NFolio{N}{432}negative Multiplikatoren zuzulassen, und auf diese Weise die Operation von der anfänglichen Beschränkung zu befreien; eine solche involviert aber a priori vollständige Willkürlichkeit, und es würde sich erst später entscheiden, ob denn die so beliebig gewählte Definition der Arithmetik einen wesentlichen Nutzen brächte; und glückte es auch, so könnte man dies doch immer nur ein zufälliges Erraten, ein glückliches Zutreffen nennen, von welchem eine wissenschaftliche Methode sich frei halten soll. Statt dessen wenden wir ein allgemeines Prinzip an. Man muß untersuchen, welchen Gesetzen das Produkt unterworfen ist, wenn der Multiplikator sukzessive dieselben Veränderungen erleidet, durch welche überhaupt aus der absoluten ganzen Zahlenreihe die der negativen erzeugt wurde. Dazu genügt allein schon die Bestimmung der Veränderung, welche das Produkt erleidet, wenn man mit dem Multiplikator die einfachste Zahlenoperation vornimmt, nämlich ihn in die nächstfolgende Zahl übergehen läßt; durch sukzessive Wiederholung dieser Operation erhält man das bekannte Additionstheorem für den Multiplikator: um eine Zahl mit einer Summe zu multiplizieren, hat man sie mit jedem Summanden zu multiplizieren und dann diese Partialprodukte zu addieren, und hieraus ergibt sich unmittelbar ein Subtraktionstheorem für den Fall, daß der Minuend größer als der Subtrahend ist. Erklärt man nun diese Gesetze für allgemeingültig, also auch für den Fall, wo die Differenz, welche den Multiplikator darstellt, negativ wird, so erhält man hieraus die Definition der Multiplikation mit negativen Multiplikatoren; und es ist dann natürlich kein Zufall mehr, daß das allgemeine Gesetz, dem die Multiplikation gehorcht, für beide Fälle genau dasselbe ist.

In ähnlicher Weise will ich auch noch zeigen, wie sich auf diesem Wege die Definition der Potenzierung vervollständigt. Die sukzessive Wiederholung derselben Multiplikation, also die Bildung eines Produkts aus einer bestimmten Anzahl gleicher, jetzt rationaler, Faktoren, gibt, als eine einzige Operation aufgefaßt, den Begriff der Potenzierung; wieder aber zeigt sich, daß die bestimmende Zahl, welche angibt, wieviel solcher Faktoren gesetzt werden, und welche man den Exponenten der Potenz nennt, nur eine absolute ganze Zahl sein kann, wenn die geforderte Operation Sinn haben soll. Potenzen mit andern Exponenten als absoluten ganzen Zahlen bedürfen wieder einer neuen Definition; statt eine solche aber willkürlich zu wählen, muß man \NFolio{N}{433}vielmehr untersuchen, wie man sie zu bestimmen habe, um die aus der ursprünglichen Definition folgenden Gesetze allgemeingültig zu machen. Man muß daher dieselbe Methode anwenden, und nach den Veränderungen fragen, welche die Potenz erleidet, wenn man den Exponenten den Operationen der Addition, Subtraktion, Multiplikation, Division unterwirft, solange der so veränderte Exponent immer noch eine absolute ganze Zahl bleibt. Sind die hierin herrschenden Gesetze erkannt, so liefern sie umgekehrt die verallgemeinerten Definitionen, wenn man die Forderung stellt, daß diese Gesetze maßgebend für den Charakter der Potenzierung überhaupt sein sollen. Dies alles erreicht man durch den einzigen aus der Definition unmittelbar einleuchtenden Satz, daß durch abermalige Hinzufügung desselben Faktors der Exponent der erhaltenen Potenz in die nächstfolgende Zahl übergeht, wodurch die Bedeutung der einfachsten mit dem Exponenten vorgenommenen Operation, welche zugleich die Quelle aller folgenden ist, für die Potenz aufgefunden ist. Durch sukzessive Wiederholung dieser Veränderung ergibt sich ein Additionstheorem für den Exponenten, welches, wenn es als allgemein gültig angenommen wird, sukzessive die Definitionen der Potenzen mit jedem beliebigen rationalen Exponenten liefert. Aus dem Satze, daß eine Potenz, deren Exponent die Summe zweier absoluten ganzen Zahlen ist, gleich dem Produkte zweier Potenzen derselben Basis ist, deren Exponenten diese beide Zahlen sind, läßt sich ein Subtraktionstheorem ableiten, in welchem die Potenz mit einem Exponenten, welcher als Differenz auftritt, auf den Quotienten der beiden Potenzen reduziert wird, deren Exponenten resp. Minuend und Subtrahend jener Differenz sind, vorausgesetzt, daß ersterer größer als letzterer ist. Behält man aber diesen Satz als einen allgemein geltenden bei, so ergibt sich daraus unmittelbar die Definition der Potenzen mit dem Exponenten Null und negativen Exponenten. Damit ist die erste Erweiterung gefunden. Um nun auch auf Potenzen mit gebrochenen Exponenten zu kommen, muß man zuerst, was leicht geschieht, aus dem erwähnten Additionstheorem das Gesetz ableiten, daß einer Multiplikation des Exponenten eine gleichhohe Potenzierung der Potenz entspricht, woraus sogleich einleuchtet, daß jede Division eines Exponenten zuerst verlangt, die eine Umkehrung der ursprünglichen Operation der Potenzierung auszuführen, nämlich eine gegebene Zahl in eine gleichfalls gegebene Anzahl gleicher Faktoren zu zerlegen. Man wird bei dieser Aufgabe abermals \NFolio{N}{434}auf neue Zahlengebiete geführt, indem das bisherige der Forderung der allgemeinen Ausführbarkeit der arithmetischen Operationen nicht mehr Genüge leistet; man ist dadurch gezwungen, die irrationalen Zahlen, mit welchen zugleich der Begriff der Grenze auftritt, und endlich auch die imaginären Zahlen zu schaffen. Diese Fortschritte sind so unermeßlich, daß es schwer zu entscheiden ist, welche der vielen verschiedenen Bahnen, die sich hier auftun, man zuerst betreten soll. Aber das leuchtet ein, will man die Operationen der Arithmetik, wie sie bis dahin entwickelt sind, auf diese neuen Klassen von Zahlen anwenden, so sind abermals Erweiterungen der frühern Definitionen erforderlich, und hier, wenigstens mit dem Auftreten der imaginären Zahlen, beginnen die Hauptschwierigkeiten der systematischen Arithmetik. Indessen ist wohl zu hoffen, daß man durch beharrliche Anwendung des Grundsatzes, sich auch hier keine Willkürlichkeit zu erlauben, sondern immer durch die gefundenen Gesetze selbst sich weiterleiten zu lassen, zu einem wirklich festen Gebäude der Arithmetik gelangen wird. Bis jetzt ist bekanntlich eine vorwurfsfreie Theorie der imaginären, geschweige denn der neuerdings von \Name{Hamilton} erdachten Zahlen entweder nicht vorhanden, oder doch wenigstens noch nicht publiziert.

Ein dem letzten aus der Lehre von den Potenzen genommenen Beispiele durchaus verwandtes liefert ferner die geometrische Theorie der Winkelfunktionen, ich meine hier die Entwicklung der Definitionen von den mit den Namen Kosinus und Sinus belegten Begriffen. Mögen sie nun als Verhältnisse der Katheten zur Hypotenuse eines rechtwinkligen Dreiecks definiert werden, dessen Winkel ihre Argumente sind, oder, was im Grunde doch dasselbe ist, als Linien in einem Kreise, dessen Radius der Einheit gleich ist: immer sind auch diese Definitionen anfangs beschränkt, nämlich auf spitze Winkel, oder wenigstens erscheint die Art und Weise, wie sie bisweilen von vornherein allgemeiner gefaßt werden, durchaus willkürlich. In einigen Lehrbüchern findet sich folgendes Verfahren, um diese Funktionen zu verallgemeinern. Es wird ein Kreis mit dem Radius = 1 beschrieben und nach einem festen Punkt der Peripherie ein Radius gezogen. Denkt man sich nun einen beweglichen Radius, so beschreibt dieser von dem festen ausgehend nach der einen Seite hin positive, und nach der andern Richtung negative Winkel, und wir wollen wenigstens annehmen, es wäre die Berechtigung zu dieser Einführung \NFolio{N}{435}negativer Winkel nachgewiesen. Dann ist das von dem Endpunkt des beweglichen Radius auf den festen gefällte Lot der \emph{Sinus}, und das zwischen dem Fußpunkte dieses Lots und dem Mittelpunkte des Kreises liegende Stück des festen Radius der \emph{Kosinus} des beschriebenen Winkels. Aus der verschiedenen Lage, welche diese beiden Linien annehmen, wird dann \emph{gefolgert}, daß Sinus und Kosinus für gewisse Intervalle \emph{negativ} werden. Diese Art und Weise zu \emph{folgern}, muß natürlich verworfen werden, solange nicht allgemein nachgewiesen ist, daß entgegengesetzten Richtungen stets entgegengesetzte Zeichen entsprechen, was in dieser Allgemeinheit jedenfalls nicht möglich, weil es nicht richtig ist. Außerdem beruht aber diese ganze Ableitung darauf, daß jenes Lot vom Endpunkte des \emph{beweglichen} Radius auf den \emph{festen} gefällt wird, und sie verliert sogleich auch ihre letzte Kraft, sobald man statt dessen das Lot vom Endpunkte des festen Schenkels auf den beweglichen fällt, wogegen sich keine Erinnerung machen läßt, da das eine ebenso natürlich wie das andre ist.

Sodann wird durch eine geometrische Konstruktion ein Fundamentalsatz bewiesen, durch welchen Sinus und Kosinus einer Summe zweier Winkel auf die Sinus und Kosinus dieser Winkel selbst reduziert werden; aber diese Konstruktion wird meist nur für den Fall ausgeführt, daß alle 3 vorkommenden Winkel spitz sind, und entweder hält man es für selbstverständlich und nicht für der Mühe wert, zu beweisen, daß dieser Satz für alle Fälle gültig ist, welche Werte man auch den Winkeln beilegen mag, oder wenn dieser Mangel gefühlt wird, so fällt ein solcher Nachweis außerordentlich umständlich aus. Freilich bleibt es immer interessant zu sehen, daß bei den einmal angenommenen Definitionen der Satz zufällig auf \emph{alle} Fälle paßt. Ich sage \emph{zufällig}, denn anders kann man es nicht nennen; während man mit leichter Mühe einen konsequenten und natürlichen Weg entdecken kann, um zu denselben Resultaten zu gelangen. Man bedarf wirklich nur der Definitionen von Sinus und Kosinus spitzer Winkel; und wenn für diese das genannte Additionstheorem nachgewiesen ist, so liefert dasselbe, wenn es zu einem allgemeinen Gesetz erhoben wird, auf dem einfachsten Wege die erweiterten Definitionen mit zwingender Notwendigkeit. Denn läßt man den einen der beiden Winkel einem Rechten gleich werden, während der andre beliebig spitz bleibt, so erhält man die Definitionen für die goniometrischen Funktionen von stumpfen Winkeln; gibt man dann in demselben \NFolio{N}{436}Satze dem einen Winkel den Wert von 2 Rechten und läßt den andern das Gebiet der konkaven Winkel durchlaufen, so erhält man die Bedeutung des Sinus und Kosinus von Winkeln bis zur Größe von 4 Rechten, und wenn man so fortfährt, erhebt man sich leicht zur allgemeinen Definition für die positiven und auch auf analoge Weise durch Subtraktion zu der für negative Winkel. Das \emph{Gesetz} lehrt auch hier, wie man den \emph{Begriff} fassen soll, auf daß er am wirksamsten werde.

Diese Beispiele werden genügen, um die Eigentümlichkeit des Fortschritts von Begriffen, die sich nur auf ein beschränktes Gebiet beziehen, zu allgemeinern in der Mathematik nachzuweisen. In allen diesen Fällen blieb aber die ursprüngliche Definition für das beschränkte Gebiet unangetastet stehen. In einigen Teilen der Mathematik kommt es aber auch vor, daß diese ursprünglichen Definitionen durchaus aufgegeben werden müssen, um andern Platz zu machen. Ein solcher Fall tritt in der höhern Mathematik ein. Die Operation des Differentiierens lehrt auf bestimmte Weise aus gegebenen Funktionen die sogenannten derivierten Funktionen zu bilden, und die Integration wird anfänglich definiert als die Umkehrung der Differentiation, als die Operation, durch welche der Übergang von den derivierten Funktionen zu den ursprünglichen bewerkstelligt wird. Man kann aber hier nicht mit demselben Recht von vornherein die allgemeine Ausführbarkeit der Integration verlangen, wie früher die Umkehrung der Operationen der Elementararithmetik. Denn hier handelt es sich nicht direkt um numerische Resultate, um eine eigentliche Rechnung, vielmehr soll eine \emph{Form} gefunden werden, welche der mechanischen Operation des Differentiierens unterworfen die gegebene Form wiedergibt. Bei dieser rein formellen Auffassung des Differentiierens und Integrierens wäre die allgemeine Ausführbarkeit der Integration durchaus problematisch. Aber bei der eigentlichen Erforschung der Beziehungen zwischen Differential und Integral stellt sich ein von diesem formellen Ausdruck völlig befreiter Zusammenhang heraus, welcher in der Art reziprok ist, daß er stets sowohl den Übergang vom Integral zum Differential wie den umgekehrten als möglich erweist. Der dabei notwendige Begriff der Grenze darf hier um so weniger einen Anstoß erregen und etwa die Meinung aufkommen lassen, daß diese Operationen als unausführbar zu verwerfen wären, als dieser, wie schon oben bemerkt, sich mit Notwendigkeit selbst in die Elementararithmetik eindrängt. \NFolio{N}{437}Dann aber, wenn man ihr diese Bedeutung, nämlich den Grenzwert einer Summe einer immer größer werdenden Anzahl immer kleinerer Teile zu bilden, als allgemeine Definition unterlegt, tritt die Operation des Integrierens in vollkommener Selbständigkeit und Unabhängigkeit von der Differentialrechnung auf, ohne indessen den frühern Zusammenhang mit dieser zu verlieren. Von welcher Bedeutung und Fruchtbarkeit diese Auffassung der Integralrechnung als einer selbständigen Operation gewesen ist und auch noch ferner sein wird, das lehrt die Geschichte der neuern Mathematik. Ich brauche nur an die Theorie der \Name{Eulerschen} Integrale und Elliptischen Funktionen zu erinnern, die ja beide ihren ersten Keim in der Tat in der Integralrechnung gefunden haben. Aber interessant ist es zu sehen, daß auch bei diesen neu eingeführten Funktionen ein ähnlicher Entwicklungsgang sich bemerkbar gemacht hat wie in den oben angeführten Beispielen aus der Elementararithmetik. Die erstern, die sogenannten $\Gamma$-Funktionen, wurden als bestimmte Integrale definiert, und aus dieser Definition entwickelte man die Gesetze, denen sie gehorchten; allein diese Definition beschränkte sich nur auf das reelle positive Zahlengebiet, wenigstens hört die Wirksamkeit dieser Funktion schon für jeden negativen Wert des Arguments auf, da sie dann stets unendlich groß wird. Seitdem man aber gefunden hat, daß diese Funktion $\Gamma$ für alle positiven Werte ihres Arguments mit einer Funktion $\Pi$, welche als unendliches Produkt definiert wird und für alle andern Werte gleichfalls eine veränderliche, wenn auch an bestimmten Stellen unendlich werdende Funktion bleibt, identisch ist, wird man natürlich die frühere Definition verlassen und in ein Theorem verwandeln, und statt dessen die Funktion $\Pi$ als die Hauptfunktion definieren.

Etwas Ähnliches hat sich mit den Elliptischen Funktionen ereignet. Während man früher die Integralrechnung als die wahre Quelle der Theorie dieser Funktionen ansah~--- und in der Tat war sie es auch bis auf die neueste Zeit~---, macht sich jetzt das Bestreben geltend, ihnen eine selbständigere Stellung zu verschaffen, dadurch, daß man entweder von unendlichen Reihen oder von unendlichen Produkten ausgeht. Es ist indessen hier unmöglich, weiter auf die sukzessiven Umgestaltungen dieser noch immer sich weiter entwickelnden Theorie einzugehen; schon erfordert es ein bedeutendes Studium, sich in Besitz dieser neuen Ideen zu setzen; viel weniger fühle ich \NFolio{N}{438}mich der Aufgabe gewachsen, sie von einem sichern Standpunkt aus einer Kritik zu unterwerfen, und ich breche daher hiermit meinen Vortrag ab, indem ich nur noch hinzufügen will, daß durch einen merkwürdigen Zufall vor wenigen Stunden mir ein soeben erschienenes Buch von Prof. \Name{Apelt} zugegangen ist, welches, nach einem flüchtigen Anblick zu urteilen, nicht nur eine allgemeine Theorie der Induktion, sondern auch spezielle Anwendungen derselben auf die Mathematik zu geben versucht.

\EdStart \Ours{Dedekind nennt diesen Vortrag 1888 im Vorwort zur ersten Auflage von „Was sind und was sollen die Zahlen?“ (S.~\Pg{W}{XI}).}\EdEnd

\setcounter{footnote}{0}
\PaperStart{32}{2}{Ähnliche (deutliche) Abbildung und ähnliche Systeme (1887)}{0}
\NFolio{N}{447}\WTitle{LXII.}{}{Ähnliche (deutliche) Abbildung und ähnliche Systeme.}{1887. 7. 11.}

\Lead{Satz.} Ist $S$ ähnlich in sich selbst abgebildet, ist also das Bild $\varphi(S)=S'\partof S$, ist ferner $S'\partof T\partof S$, so ist auch $T$ dem $S$ ähnlich.

Beweis. Klar im Falle $T=S$. Im entgegengesetzten Fall, sei $U$ das System aller der Elemente von $S$, die \emph{nicht} in $T$ enthalten sind, und es sei $U_0$ die dieser Abbildung $\varphi$ von $S$ entsprechende \emph{Bildkette} (\Sec{17}{\S~4}) von $U$. Ist nun $s$ irgend ein Element von $S$, so setze man
\[
\psi(s)=\varphi(s)\quad\text{oder}\quad =s,
\]
je nachdem $s$ in $U_0$ enthalten ist oder nicht. Dann ist $\psi$ eine ähnliche Abbildung von $S$, und zwar ist $\psi(S)=T$. Hierzu ist zu zeigen

1. Ähnlichkeit der Abbildung $\psi$.~--- $\alpha)$ Wenn $a$ und $b$ verschieden und in $U_0$ enthalten sind, so sind $\psi(a)=\varphi(a)$ und $\psi(b)=\varphi(b)$ verschieden, weil $\varphi$ eine ähnliche Abbildung ist. $\beta)$ Wenn $a$ in $U_0$, $b$ \emph{nicht} in $U_0$ enthalten, so sind $\psi(a)=\varphi(a)$ und $\psi(b)=b$ verschieden, weil $U_0$ Kette, $\varphi(U_0)\partof U_0$, also $\psi(a)$ in $U_0$, $\psi(b)$ \emph{nicht} in $U_0$ enthalten. $\gamma)$ Wenn $a$ und $b$ \emph{nicht} in $U_0$ enthalten und verschieden, so sind $\psi(a)=a$, $\psi(b)=b$ verschieden.

2. $\psi(S)\partof T$.~--- Bezeichnet man mit $V$ das System aller der Elemente von $S$, welche \emph{nicht} in $U_0$ enthalten sind, so ist
\[
S=\Mf(U_0,V),\qquad \psi(S)=\Mf(\varphi(U_0),V).
\]
Nun ist, weil $U_0\partof S$, auch $\varphi(U_0)\partof\varphi(S)$, und da $\varphi(S)\partof T$, so ist auch $\varphi(U_0)\partof T$; da außerdem $V\partof T$ \{denn wäre ein Element $v$ von $V$ \emph{nicht} in $T$ enthalten, also in $U$, also (\Sec{17}{\S~4}) auch in $U_0$, gegen die Defin. von $V$; \emph{besser vorauszuschicken}\}, so folgt (\Sec{14}{\S~1}) $\psi(S)\partof T$.

\NFolio{N}{448}3. $T\partof\psi(S)$. $t$ irgend ein Element von $T$.~--- Ist $t$ in $V$ enthalten, so ist $t$ \{zufolge $\psi(S)=\Mf(\varphi(V_0),V)$\Sic{v0}\} auch in $\psi(S)$ enthalten. Ist aber $t$ nicht in $V$, also in $U_0$ enthalten, so muß, weil (\Sec{17}{\S~4}) $U_0=\Mf(U,\varphi(U_0))$ ist, nach Definition von $U$, $t$ in $\varphi(U_0)$, also auch in $\psi(S)$ enthalten sein. W.~Z.~B.~W.

Oder \emph{gleich klar} $T=\Mf(\varphi(U_0),V)=\psi(S)$.

\ShortRule\Lead{Satz:} Ist $A$ einem Teile von $B$, und ist $B$ einem Teile von $A$ ähnlich, so sind auch $A,B$ ähnlich.

Beweis. Deutliche Abbildungen $\varphi,\psi$; und
\[
\varphi(A)\partof B,
\qquad
\psi(B)\partof A,
\]
also
\[
\psi\varphi(A)\partof\psi(B)\partof A;
\]
da nun die Abbildung $\psi\varphi$ ebenfalls ähnlich ist, so ist $\psi\varphi(A)$ ähnlich $A$, also (nach vorigem Satze) auch $\psi(B)$ ähnlich $A$, und da $\psi(B)$ ähnlich $B$, so (einfachster Satz über Ähnlichkeit) ist auch $A$ ähnlich $B$. W.~Z.~B.~W.

\par\addvspace{14pt plus 3pt}\EdStart \Ours{J.~Cavaillès fand diesen Beweis im Nachlaß. Die Paragraphen, auf die der Beweis verweist, sind die der zweiten Schrift. Dort steht in Nr.~\R{63} ohne Beweis, daß \(T=\Mf(\varphi(U_0),V)\) ist. Am 29.~August 1899 schrieb Dedekind über den Satz an Georg Cantor:}

„Als der junge Herr \Name{Felix Bernstein} mich Pfingsten 1897 in Harzburg besuchte, sprach er von dem Satze B. auf S.~7 der Übersetzung von \Name{Marotte} und stutzte ein wenig, als ich meine Überzeugung aussprach, daß derselbe mit meinen Mitteln (Was sind und was sollen die Zahlen?) \emph{leicht} zu beweisen sei; doch kam es zu keiner weiteren Unterhaltung über seinen oder meinen Beweis. Nach seiner Abreise setzte ich mich daran und konstruierte den hier beiliegenden Beweis des offenbar mit B. gleichwertigen Satzes C.“\EdEnd

\setcounter{footnote}{0}
\PaperStart{33}{2}{Zweite Definition des Endlichen und Unendlichen (1889)}{0}
\NFolio{N}{450}\WTitle{LXIII.}{}{Zweite Definition (1889. 3. 9) des Endlichen und Unendlichen.}{}

\Ours{Dedekind veröffentlichte diese Definition zuerst 1893, im Vorwort zur zweiten Auflage von „Was sind und was sollen die Zahlen?“ (S.~\Pg{W}{XVII}). Sie lautet dort:}

Ein System $S$ heißt endlich, wenn es sich so in sich selbst abbilden läßt, daß kein echter Teil von $S$ in sich selbst abgebildet wird; im entgegengesetzten Fall heißt $S$ ein unendliches System.

Verfolgung dieser Definition eines endlichen Systems $S$ \emph{ohne Benutzung der natürlichen Zahlen}. Es sei $\varphi$ eine Abbildung von $S$ in sich selbst, durch welche kein echter Teil von $S$ in sich selbst abgebildet wird.~--- Kleine lateinische Buchstaben $a,b\ldots z$ bedeuten immer Elemente von $S$, große lateinische Buchstaben $A,B\ldots Z$ bedeuten Teile von $S$; die durch $\varphi$ erzeugten Bilder von $a,A$ werden resp. mit $a',A'$ bezeichnet. Daß $A$ Teil von $B$ ist, wird durch $A\partof B$ ausgedrückt. Das aus den Elementen $a,b,c\ldots$ bestehende System wird mit $[a,b,c\ldots]$ bezeichnet. Es ist also
\[S'\partof S\tag{1}\]
und
\[\text{aus } A'\partof A \text{ folgt } A=S.\tag{2}\]

\Gap
\NArt{1}{Satz:} $S'=S$.~--- Jedes Element von $S$ ist Bild von (mindestens) einem Element $r$ von $S$. Denn aus (1) folgt $(S')'\partof S'$, also nach (2) unser Satz.

Jedes aus einem einzigen Element $s$ bestehende System $[s]$ ist endlich, weil es keinen echten Teil besitzt und durch die identische Abbildung in sich selbst abgebildet wird. Dieser Fall wird im folgenden \emph{ausgeschlossen}, $S$ bedeutet ein endliches System, das \emph{nicht} aus einem einzigen Element besteht.

\Gap
\NArt{2}{Satz:} Jedes Element $s$ ist verschieden von seinem Bilde $s'$, in Zeichen: $s\ne s'$.~--- Denn wäre $s=s'$, so wäre $[s]'=[s']=[s]\partof [s]$, also nach (2) auch $[s]=S$ im Widerspruch zu unserer Annahme über $S$.

\Gap
\NFolio{N}{451}\NArt{3}{Definition.} Ist $s$ ein bestimmtes Element von $S$, so soll mit $H_s$ jeder solche Teil von $S$ bezeichnet werden, der den beiden folgenden Bedingungen genügt:
\It{I.}{$s$ ist Element von $H_s$, also $[s]\partof H_s$, also auch
\[
[s]+H_s=H_s.
\]}

\It{II.}{Ist $h$ ein von $s$ verschiedenes Element von $H_s$, so ist auch $h'$ Element von $H_s$; \emph{ist also $H\partof H_s$, aber $s$ nicht in $H$ enthalten, so ist $H'\partof H_s$.}}

\Gap
\NArt{4}{Satz.} $S$ und $[s]$ sind spezielle Systeme $H_s$, und $[s]$ ist \Example{19}der Durchschnitt (die Gemeinheit) aller dem Elemente $s$ entsprechenden Systeme $H_s$.~--- Offenbar.

\Gap
\NArt{5}{Satz.} $H_s$ ist $=S$ oder \emph{echter} Teil von $S$, je nachdem $s'$ in $H_s$ liegt oder nicht.~--- Denn wenn $s'$ in $H_s$ liegt, so folgt aus II in \NR{3}., daß $H_s'\partof H_s$, also nach (2), daß $H_s=S$ ist; und umgekehrt, wenn $H_s=S$, so liegt auch $s'$ in $H_s$.

\Gap
\NArt{6}{Satz.} Ist $H_s$ \emph{echter} Teil von $S$, so ist $s'$ das einzige Element von $H_s'$, das außerhalb $H_s$ liegt.~--- Denn jedes Element $k$ von $H_s'$ ist Bild $h'$ von mindestens einem Element $h$ in $H_s$; ist nun $k=h'$ verschieden von $s'$, so ist auch $h$ verschieden von $s$, und folglich (nach II in \NR{3}.) liegt $k=h'$ in $H_s$, während das Element $s'$ von $H_s'$ (nach \NR{5}.) außerhalb $H_s$ liegt.

\Gap
\NArt{7}{Satz.} Jedes System $H_s'$ ist ein System $H_{s'}$, d.~h. (Definition \NR{3}.):
\It{I$'$.}{$s'$ ist Element von $H_s'$.}

\It{II$'$.}{Ist $k$ ein von $s'$ verschiedenes Element von $H_s'$, so liegt auch $k'$ in $H_s'$.}\noindent Das Erste folgt daraus, daß $s$ in $H_s$ liegt, das Zweite daraus (Satz \NR{6}), daß $k$ in $H_s$ liegt.

\Gap
\NArt{8}{Satz.} Sind $A,B,C\ldots$ spezielle, demselben $s$ entsprechende Systeme $H_s$, so ist auch ihr Durchschnitt $H$ ein System $H_s$.

Denn zufolge \NR{3}. I. ist $s$ gemeinsames Element von $A$, von $B$, von $C,\ldots$, also auch Element von $H$. Ist ferner $h$ ein von $s$ verschiedenes Element von $H$, so ist (zufolge \NR{3}. II.) das Bild $h'$ Element von $A$, von $B$, von $C,\ldots$, also auch von $H$. Mithin erfüllt $H$ die beiden für jedes $H_s$ charakteristischen Bedingungen I, II in \NR{3}.

\Gap
\NArt{9}{Definition.} Sind $a,b$ bestimmte Elemente von $S$, so soll das Symbol $ab$ den Durchschnitt aller derjenigen Systeme $H_b$ bedeuten (\Example{81}\emph{Strecke $ab$}), welche (wie z.~B. $S$) das Element $a$ enthalten.

\Gap
\NFolio{N}{452}\NArt{10}{Satz.} $a$ ist Element von $ab$, d.~h. $[a]\partof ab$.~--- Denn $ab$ ist der Durchschnitt von lauter solchen Systemen $H_b$, in denen $a$ liegt.~--- ($a$ \Example{5}\emph{Anfang} von $ab$.)

\Gap
\NArt{11}{Satz.} $ab$ ist ein System $H_b$, d.~h. $[b]\partof ab$, und wenn $s$ ein von $b$ verschiedenes Element von $ab$, so ist $[s']\partof ab$.~--- Dies folgt aus \NR{8}.~--- Also $b$ Element (\emph{Ende}) von $ab$. Ist $H\partof ab$, aber $b$ nicht in $H$ enthalten, so ist $H'\partof ab$.

\Gap
\NArt{12}{Satz.} Aus $[a]\partof H_b$ folgt $ab\partof H_b$.~--- Unmittelbare Folge von \NR{9}.

\Gap
\NArt{13}{Satz.} $aa=[a]$.~--- Dies folgt aus \NR{4}., weil $aa$ der Durchschnitt aller $H_a$ ist, die ja alle das Element $a$ enthalten (nach \NR{3}. I.).

\Gap
\NArt{14}{Satz.} Ist $b'$ Element von $ab$, so ist $ab=S$.~--- Dies folgt aus \NR{11} und \NR{5}.

\Gap
\NArt{15}{Satz.} $b'b=S$.~--- Dies folgt aus \NR{14} und \NR{10}.

\Gap
\NArt{16}{Satz.} Ist $c$ Element von $ab$, so ist $cb\partof ab$.~--- Dies folgt aus \NR{12}, denn $ab$ ist ein $H_b$ (nach \NR{11}), welches das Element $c$ enthält.

\Gap
\NArt{17}{Satz.} Bedeutet $A+B$ das aus $A,B$ \emph{zusammengesetzte} System, so ist
\[
a'b+b'a=S.
\]

Denn wenn $s$ Element von $a'b$, so ist $s'$ in $b'a$ oder $a'b$ enthalten, je nachdem $s=b$ oder verschieden von $b$ (zufolge \NR{10} oder \NR{11} und \NR{3}. II), und ebenso, wenn $s$ Element von $b'a$, so ist $s'$ in $a'b$ oder $b'a$ enthalten; also ist $(a'b+b'a)'\partof a'b+b'a$; hieraus folgt der Satz nach (2).

\Gap
\NArt{18}{Satz.} Ist $a$ verschieden von $b$, so ist $ab=[a]+a'b$.~--- Denn da $a$ ein von $b$ verschiedenes Element von $ab$ ist, so ist $a'$ Element von $ab$ (\NR{10}, \NR{11}), und folglich (\NR{16}) ist $a'b\partof ab$; da ferner (\NR{10}) auch $[a]\partof ab$, mithin
\[
[a]+a'b\partof ab.
\]
Ferner: jedes von $b$ verschiedene Element $s$ von $[a]+a'b$ ist entweder $=a$ oder ein von $b$ verschiedenes Element von $a'b$, in beiden Fällen ist $s'$ (nach \NR{10}, \NR{11}) Element von $a'b$, also auch von $[a]+a'b$, und da (\NR{11}) auch $[b]\partof [a]+a'b$, so ist $[a]+a'b$ ein System $H_b$; da endlich auch $[a]\partof [a]+a'b$, so ist (\NR{12}) auch
\[
ab\partof [a]+a'b.
\]
Aus der Vergleichung beider Resultate folgt der Satz.

\Gap
\NFolio{N}{453}\NArt{19}{Satz.} Sind $a,b$ verschiedene Elemente von $S$, so liegt $a$ außerhalb $a'b$, und $b$ liegt außerhalb $b'a$.

Beweis. Nimmt man nämlich das Gegenteil an, es gebe ein von $b$ verschiedenes Element $a$, das in $a'b$ liegt, und bezeichnet mit $A$ das System aller solcher Elemente $a$, so ergibt sich folgendes. Setzt man $a'=s$, so liegt $a$ in $sb$, und da $a$ verschieden von $b$ ist, also (nach \NR{13}) nicht in $bb$ liegt, so ist $s$ \emph{verschieden von $b$}, und hieraus folgt (nach \NR{18}), daß $sb=[s]+s'b$ ist. Da ferner $a$ (nach \NR{2}) verschieden von $s$ ist und in $sb$ liegt, so muß $a$ in $s'b$ liegen, und hieraus folgt wieder (nach \NR{1})\Sic{nach11}, daß auch $s$ (als Bild $a'$) \emph{in $s'b$ liegt}. Mithin ist das Bild $a'$ eines jeden Elementes $a$ von $A$ ebenfalls in $A$ enthalten, also $A'\partof A$. Da aber hieraus $A=S$ folgen würde, während doch $A$ das Element $b$ nicht enthält, so ist unsere Annahme unzulässig, also der Satz wahr, w.~z.~b.~w. Der zweite Teil folgt durch Vertauschung von $a$ mit $b$.

\Gap
\NArt{20}{Satz.} Sind $a,b$ verschieden, so haben die Strecken $a'b$, $b'a$ kein gemeinsames Element.

Beweis. Nimmt man nämlich das Gegenteil an, es gebe ein gemeinsames Element $m$ von $a'b$, $b'a$, so folgt aus dem vorhergehenden Satz \NR{19}, daß $m$ verschieden von $b$ und von $a$ ist; mithin muß (nach \NR{11}) das Bild $m'$ ebenfalls gemeinsames Element von $a'b$ und $b'a$ sein; bezeichnet man daher mit $M$ das System aller solcher Elemente $m$, so ist $M'\partof M$, also $M=S$. Dies ist aber \emph{unmöglich}, weil $a,b$ Elemente von $S$, aber nicht Elemente von $M$ sind. Also ist unser Satz wahr.

\Gap
\NArt{21}{Satz.} Sind $a,b$ verschieden, so sind auch die Bilder $a',b'$ verschieden.

Beweis. Denn sonst hätten die Strecken $a'b$, $b'a$ ein gemeinsames Element $a'=b'$, weil $a'$ (nach \NR{10}) Element von $a'b$ und $b'$ Element von $b'a$ ist.

\Gap
\NArt{22}{Satz.} Aus $cb=S$ folgt $c=b'$.

Beweis. Es gibt (nach \NR{1} und \NR{21}) in $S$ ein und nur ein Element $a$, welches der Bedingung $a'=c$ genügt, und es ist also $a'b=S$, mithin $[a]\partof a'b$; es muß daher (\NR{19}) $a=b$, also $c=b'$ sein, w.~z.~b.~w.

\Gap
\NArt{23}{Satz.} Sind $a,b$ verschieden, so ist jedes Element von $S$ in einer und nur einer der Strecken $a'b$, $b'a$ enthalten.~--- Dies folgt aus \NR{17} und \NR{20}.

\Gap
\NFolio{N}{454}\NArt{24}{Satz.} Sind $a,b,c$ verschieden, so haben die Strecken $b'c$, $c'a$, $a'b$ kein gemeinsames Element, und dasselbe gilt von den Strecken $a'c$, $b'a$, $c'b$.

Beweis. Denn die gegenteilige Annahme, es gebe ein den Strecken $b'c$, $c'a$, $a'b$ gemeinsames Element $m$, führt zu einem Widerspruch. Es sei $M$ das System aller solcher Elemente. Da (nach \NR{19}) $a$ nicht in $a'b$, $b$ nicht in $b'c$, $c$ nicht in $c'a$ liegt, so ist $m$ verschieden von $c,a,b$, und folglich (\NR{11}) ist $m'$ ebenfalls gemeinsames Element von $b'c$, $c'a$, $a'b$, also Element von $M$; mithin ist $M'\partof M$, also $M=S$. Dies ist aber \emph{unmöglich}, weil $M$ keins der Elemente $a,b,c$ enthält. Also ist unser Satz wahr.~--- Der zweite Teil ergibt sich aus dem ersten, wenn man $a$ mit $b$ vertauscht, wodurch die Annahme nicht geändert wird.~---

\Example{105}Zusatz. Setzt man (wie auch in dem folgenden \NR{25}):
\[
A=c'b,
\quad B=a'c,
\quad C=b'a;
\quad A_1=b'c,
\quad B_1=c'a,
\quad C_1=a'b,
\]
so ist $A-B-C=0$\Fn{\Ours{Das Zeichen \(-\) steht hier für den Durchschnitt.}} (leer) und $A_1-B_1-C_1=0$ (leer) und (nach \NR{17}, \NR{20}) ist
\[
S=A+A_1=B+B_1=C+C_1;
\]
\[
0=A-A_1=B-B_1=C-C_1.
\]
Dies gilt auch dann (nach \NR{20}), wenn von den Elementen $a,b,c$ \emph{wenigstens zwei verschieden sind}.

\Gap
\NArt{25}{Satz.} Sind $a,b,c$ verschieden, so tritt einer und nur einer der beiden folgenden Fälle ein: \emph{Entweder} ist
\[
b'c=b'a+a'c,\qquad c'a=c'b+b'a,\qquad a'b=a'c+c'b,
\]
\[
c'b=c'a-a'b,\qquad a'c=a'b-b'c,\qquad b'a=b'c-c'a
\]
und jedes Element von $S$ liegt in einer, aber nur einer der Strecken $c'b$, $a'c$, $b'a$; \emph{oder} es ist
\[
c'b=c'a+a'b,\qquad a'c=a'b+b'c,\qquad b'a=b'c+c'a,
\]
\[
b'c=b'a-a'c,\qquad c'a=c'b-b'a,\qquad a'b=a'c-c'b
\]
und jedes Element von $S$ liegt in einer, aber nur einer der Strecken $b'c$, $c'a$, $a'b$.

Beweis. Zufolge \NR{23} liegt $c$ entweder in $a'b$ oder in $b'a$. Wir betrachten nur den ersten Fall, weil aus ihm der zweite durch Vertauschung von $a$ mit $b$ hervorgeht. Da $c$ in $a'b$ liegt und von $b$ \NFolio{N}{455}verschieden ist, so liegt (nach \NR{11}) auch $c'$ in $a'b$, und folglich (\NR{16}) ist $c'b\partof a'b$; hieraus folgt (\NR{19})\Sic{nach20a}, daß $c'b$ mit $b'a$ kein gemeinsames Element hat; nun ist (\NR{17}) $a'b+b'a=b'c+c'b$, mithin $b'a\partof b'c$, und folglich (\NR{11}) liegt $a$ in $b'c$. Aus der Annahme, daß $c$ in $a'b$ liegt, hat sich also ergeben: $c'b\partof a'b$, $b'a\partof b'c$, $a$ liegt in $b'c$. Auf dieselbe Weise ergeben sich aus dieser letzten Folgerung, wenn man $c,a,b$ in der Annahme resp. durch $a,b,c$ ersetzt, wieder die Folgerungen $a'c\partof b'c$, $c'b\partof c'a$, $b$ liegt in $c'a$; und hieraus folgt abermals $b'a\partof c'a$, $a'c\partof a'b$ (und die erste Annahme: $c$ liegt in $a'b$).
\TwoCircles
\noindent Es ist also: $c'b\partof a'b$, $b'a\partof b'c$, $a'c\partof b'c$, $c'b\partof c'a$, $b'a\partof c'a$, $a'c\partof a'b$, also auch $b'a+a'c\partof b'c$, $c'b+b'a\partof c'a$, $a'c+c'b\partof a'b$. Läge nun z.~B. ein Element von $b'c$ weder in $b'a$, noch in $a'c$, so wäre es (nach \NR{23}) gemeinsames Element von $b'c$, $a'b$, $c'a$, was (nach \NR{24}) unmöglich ist; mithin ist $b'c\partof b'a+a'c$, also auch $b'c=b'a+a'c$, und ebenso folgt $c'a=c'b+b'a$, $a'b=a'c+c'b$. Hätten nun z.~B. $b'a$, $a'c$ ein gemeinsames Element, so wäre dasselbe auch gemeinsames Element von $b'c$, $c'a$, $a'b$, was (nach \NR{24}) nicht der Fall ist. Aus $S=b'c+c'b$ folgt endlich $S=b'a+a'c+c'b$, womit unser Satz vollständig bewiesen ist.

Zusatz. Es kann \emph{nie} gleichzeitig $[a]\partof cb$ und $[b]\partof ca$ sein; weil (nach \NR{18}) dann auch gleichzeitig $[a]\partof c'b$ und $[b]\partof c'a$ sein müßte, was \emph{unmöglich}.

\Gap
\NArt{26}{Satz.} Aus $ab=cb$ folgt $a=c$, und wenn $ab=cd$ ein echter Teil von $S$ ist, so ist $a=c$, $b=d$.

Dies folgt schon aus \emph{früheren} Sätzen. Da (\NR{10}) $c$ in $cb$, also auch in $ab$ liegt, so muß, falls $a=b$, also $ab=[a]$ ist, auch $c=a$ sein. Ist aber $a$ verschieden von $b$, so ist (\NR{18}) $ab=[a]$\NFolio{N}{456}${}+a'b$, und (\NR{19}) $a'b$ ist echter Teil von $ab$; nimmt man an, es sei $c$ verschieden von $a$, so muß $c$ in $a'b$ liegen, also ist (\NR{16}) $cb\partof a'b$, also $cb$ echter Teil von $ab$; da aber $cb=ab$ ist, so ist diese Annahme unzulässig, mithin immer $c=a$, w.~z.~b.~w. Ist ferner $ab=cd$ ein echter Teil von $S$, so muß $b=d$ sein; ist nämlich $b$ verschieden von $d$, so muß (\NR{11}) auch $b'$ in $cd$, also auch in $ab$ liegen; dann wäre aber (\NR{14}) $ab=S$ gegen die Voraussetzung, also ist $b=d$, mithin $ab=cb$, also auch $a=c$, w.~z.~b.~w.

\Gap
\NArt{27}{Satz.} Jedes (in \NR{3}. erklärte) System $H_s$ ist eine Strecke $a's$ mit dem Ende $s$ und ihr Anfang $a'$ ist völlig bestimmt.

Beweis. Ist $H_s=S$, so ist $H_s=s's$ (nach \NR{15}). Ist aber $H_s$ \emph{echter} Teil von $S$, so sei $A$ das System aller außerhalb $H_s$ liegenden Elemente von $S$, also $S=A+H_s$. Da $A$ echter Teil von $S$ ist, so kann nicht $A'\partof A$ sein, es gibt also gewiß ein Element $a$ in $A$, dessen Bild $a'$ außerhalb $A$, also in $H_s$ liegt; da (nach \NR{12}) folglich $a's\partof H_s$ ist, so haben $a's$, $A$ kein gemeinsames Element. Da $a$ in $A$, $s$ in $H_s$ (sogar in $a's$) liegt, so sind $a,s$ verschieden, also haben (nach \NR{20}) die Strecken $a's$, $s'a$ kein gemeinsames Element, und (nach \NR{17}) ist $a's+s'a=S=H_s+A$, mithin $A\partof s'a$. Nimmt man nun an, es sei $a's$ ein \emph{echter} Teil von $H_s$, und bezeichnet mit $H$ das System aller derjenigen Elemente von $H_s$, welche außerhalb $a's$, also in $s'a$\Sic{liegen}, so ist $H_s=H+a's$, und $s'a=H+A$, also ist $H=H_s-s'a$ der Durchschnitt der Systeme $H_s$, $s'a$. Da nun weder $s$, noch $a$ in $H$ liegt, so folgt aus $H\partof H_s$ und $H\partof s'a$ (nach \NR{3} und \NR{11}), daß auch $H'\partof H_s$ und $H'\partof s'a$, also auch $H'\partof H$, mithin $H=S$ ist. Dies ist aber unmöglich, weil $s$ (und ebenso $a$) außerhalb $H$ liegt. Mithin ist gewiß $H_s=a's$, und $A=s'a$, w.~z.~b.~w.

\Gap
\NArt{28}{Satz.} Der Durchschnitt von solchen Strecken $as$, $bs\ldots$, welche dasselbe Ende $s$ haben, ist selbst eine solche Strecke $hs$, und ihr Anfang $h$ ist vollständig bestimmt.

Denn jede solche Strecke ist (nach \NR{11}) ein System $H_s$, und (nach \NR{8}) gilt dasselbe von ihrem Durchschnitt, woraus der Satz (nach \NR{27}) folgt.

Zusatz zu \NR{28}. Der Durchschnitt der Strecken $as$, $bs$, $cs\ldots$ ist selbst eine dieser Strecken.~--- Zum Beweise schicke man voraus den

\Example{48}Hülfssatz. Ist $hs$ \emph{echter} Teil von $as$, und $k$ das Element, dessen Bild $k'=h$ ist, so ist $hs$ auch echter Teil von $ks$, und zugleich ist $ks\partof as$.

\NFolio{N}{457}Beweis. Wäre $k=s$, so wäre $hs=s's=S$, während doch $hs$ echter Teil von $as$, also auch von $S$ ist. Da also $k$ verschieden von $s$ ist, so ist (\NR{18}) $ks=[k]+hs$, und (nach \NR{19}) $k$ \emph{nicht} in $hs$ enthalten, also $hs$ echter Teil von $ks$. Da $hs$ echter Teil von $as$ ist, so sei $as=M+hs$, wo $M$ das System aller Elemente $m$ von $as$, die außerhalb $hs$ liegen und also auch von $s$ verschieden sind; daraus folgt $M'\partof as$, und da offenbar $M'$ nicht Teil von $M$ sein kann (weil $M$ nicht $=S$ ist), so muß es in $M$ ein Element $m$ geben, dessen Bild $m'$ außerhalb $M$, also in $hs$ liegt, woraus $m's\partof hs$ folgt\Fn{\Ours{Dieser Beweis ist nicht vollständig. J.~Cavaillès hat bemerkt, daß der Hülfssatz aus \NR{25} folgt, wenn man dort \(a,k,s\) statt \(a,b,c\) setzt. Der Zusatz folgt dann aus \NR{28}.}}.

\Gap
\NArt{29}{Satz.} Ist $T$ ein Teil von $S$, und $s$ ein Element von $S$, so gibt es in $S$ immer ein und nur ein zugehöriges Element $s_1$, welches die beiden folgenden Eigenschaften hat:
\It{1.}{Wenn $a$ der Bedingung $T\partof as$ genügt, so ist $s_1s\partof as$}
\It{2.}{$T\partof s_1s$}\noindent und hieraus folgen die beiden Eigenschaften
\It{3.}{$s_1$ liegt in $T$}
\It{4.}{Die Strecke $ss_1$ enthält kein von $s$ und $s_1$ verschiedenes Element von $T$.}

Beweis. Da $s's=S$, also $T\partof s's$ ist (\NR{15}), so gibt es mindestens ein Element $a$, das der Bedingung $T\partof as$ genügt. Ist $A$ das System aller dieser Elemente $a$, so ist (nach \NR{28}) der Durchschnitt aller ihnen entsprechenden Strecken eine Strecke $s_1s$, wo $s_1$ ein völlig bestimmtes Element von $S$. Nach dem Begriffe eines Durchschnitts hat $s_1$ die Eigenschaft 1., aber auch die Eigenschaft 2., weil $T$ ein gemeinsamer Teil aller $as$, mithin auch Teil ihres Durchschnitts $s_1s$ ist. Ist $s_1=s$, also $s_1s=ss=[s]$, so folgt aus 2., daß $T$ aus dem einzigen Elemente $s$ besteht; und umgekehrt, wenn $s$ in $T$ liegt und das einzige Element von $T$ ist, so ist $T=[s]=ss$, also nach 1. auch $s_1s\partof ss$, mithin $s_1=s$; in diesem Falle hat daher $s_1$ die Eigenschaft 3. und offenbar auch die Eigenschaft 4. Ist aber $s_1$ verschieden von $s$, so ist (nach \NR{18}) $s_1s=[s_1]+(s_1)'s$. Nimmt man nun an, $s_1$ liege außerhalb $T$, es sei also jedes Element von $T$ verschieden von $s_1$, so folgt aus 2. auch $T\partof (s_1)'s$, und hieraus nach 1. auch $s_1s\partof (s_1)'s$, was aber unmöglich ist, weil das (nach \NR{10}) in $s_1s$ liegende Element $s_1$ (nach \NR{19}) außerhalb $(s_1)'s$ liegt; mithin \NFolio{N}{458}ist unsere Annahme unzulässig, d.~h. $s_1$ hat die Eigenschaft 3. Wir betrachten nun die Strecke $ss_1$; besitzt sie ein von $s$ und $s_1$ verschiedenes Element $u$, so ist auch $s$ verschieden von $s_1$ (weil sonst $ss_1=[s]$, also auch $u=s$ wäre), und (nach \NR{18}) $ss_1=[s]+s's_1$; mithin liegt $u$ in $s's_1$, also (nach \NR{19})\Sic{nach20b} außerhalb $(s_1)'s$, und da (wie oben) $s_1s=[s_1]+(s_1)'s$, und $u$ auch von $s_1$ verschieden ist, so liegt $u$ auch außerhalb $s_1s$, also zufolge 2. auch außerhalb $T$, d.~h. $s_1$ hat auch die Eigenschaft 4.

\Gap
\NArt{30}{\emph{Abbildung von $S$ in $T$.}} Durch (\NR{29}) ist eine Abbildung $\psi$ von $S$ in $T$ hergestellt, welche dadurch definiert wird, daß jedes Element $s$ von $S$ durch $\psi$ in das dort erklärte, (nach 3.) in $T$ liegende Element $s_1$ übergeht. Ist dann $A$ irgend ein Teil von $S$, so soll $A_1$ das zugehörige Bild von $A$ (d.~h. das System der Bilder $a_1$ aller Elemente $a$ von $A$) bedeuten. Es ist also $S_1\partof T$, also auch $T_1\partof T$, d.~h. $T$ wird durch $\psi$ in sich selbst abgebildet.

\Gap
\NArt{31}{Satz.} Diese Abbildung $\psi$ von $T$ in sich selbst ist eine \emph{ähnliche}, d.~h.: sind $a,b$ verschiedene Elemente von $T$, so sind auch deren Bilder $a_1,b_1$ verschieden.

Beweis. Nach \NR{29} ist $T\partof a_1a$ und $T\partof b_1b$. Da nun $a,b$ Elemente von $T$ sind, so ist auch $[a]\partof b_1b$, $[b]\partof a_1a$. Wäre nun, obgleich $a,b$ verschieden sind, doch $a_1=b_1=c$, so wäre $[a]\partof cb$, $[b]\partof ca$; da aber $c$ von $a$ und $b$ verschieden ist (weil sonst auch $a=b$ wäre), so ist dies (nach Zusatz zu \NR{25}) unmöglich. Mithin sind $a_1,b_1$ verschieden, w.~z.~b.~w.

\par\addvspace{14pt plus 3pt}\EdStart \Ours{Wie diese Definition mit der gewöhnlichen zusammenhängt, die das Zählen benutzt, zeigte er in einem Brief an Heinrich Weber:}

\NFolio{N}{459}„Die kürzeste Charakterisierung des Endlichen und Unendlichen ist, wie ich glaube, diejenige, welche ich am 9. März 1889 gefunden und in dem Vorwort (S. XI\Sic{s11}) zur zweiten Auflage (1893) der Schrift ,Was sind und was sollen die Zahlen?{}‘ mitgeteilt habe. Ich spreche sie so aus: ,Ein System $S$ \emph{heißt} endlich, wenn es eine Abbildung von $S$ in sich selbst gibt, durch welche kein echter Teil von $S$ in sich selbst abgebildet wird; im entgegengesetzten Falle \emph{heißt} $S$ ein unendliches System.‘

Nimmt man aber an, daß man die natürliche Zahlenreihe und ihre Gesetze schon vollständig kennt, und ersetzt man im vorstehenden das Wort ,\emph{heißt}‘ durch das Wort ,ist‘, so verwandelt sich diese \emph{Definition} in einen \emph{Satz}, der sich so \emph{beweisen} läßt:

Es sei $\varphi$ eine Abbildung eines Systems $S$ in sich selbst, durch welche kein echter Teil von $S$ in sich selbst abgebildet wird. Das Bild eines Elementes $a$ oder eines Teiles $A$ von $S$ bezeichne ich mit $a\varphi$ oder $A\varphi$ (viel natürlicher als $\varphi(a)$ oder $\varphi(A)$). Ist $a$ irgendein Element von $S$, so sind auch alle Bilder
\[
a\varphi,
\quad a\varphi^2=(a\varphi)\varphi\ldots,
\quad a\varphi^{n+1}=(a\varphi^n)\varphi\ldots
\]
Elemente von $S$, also ist auch das System $A$ aller dieser Bilder ein Teil von $S$, und da $A\varphi$ das System aller Bilder
\[
(a\varphi)\varphi=a\varphi^2,
\qquad
(a\varphi^2)\varphi=a\varphi^3,
\]
also ein Teil von $A$ ist, so wird $A$ durch $\varphi$ in sich selbst abgebildet; und folglich ist $A=S$. Mithin ist $a$ auch Element von $A$, es gibt also eine \emph{kleinste} natürliche Zahl $n$, die der Bedingung
\[
a\varphi^n=a
\]
genügt. Dann ist $S$ das System der $n$ Elemente
\[
a\varphi,
\quad a\varphi^2\ldots a\varphi^n
\]
und diese sind voneinander verschieden. Denn zufolge der Definition von $n$ ist das letzte Element verschieden von allen vorhergehenden; wäre ferner $1\leqslant r<s<n$ und
\[
a\varphi^r=a\varphi^s,
\]
so wäre
\[
(a\varphi^r)\varphi^{n-s}=(a\varphi^s)\varphi^{n-s},
\]
also
\[
a\varphi^{r+n-s}=a\varphi^n=a;
\]
\emph{obgleich} $1<r+n-s<n$. Daß endlich $S$ keine anderen als diese $n$ Elemente enthält, folgt aus $a\varphi^{m+n}=a\varphi^m$. Also ist wirklich $S$ ein \emph{endliches} System (im üblichen Sinne), und zugleich ergibt sich, daß $\varphi$ eine zyklische Permutation \NFolio{N}{460}der $n$ Elemente von $S$, also auch eine \emph{ähnliche} (d.~h. eindeutig umkehrbare) Abbildung ist.

\emph{Umgekehrt}, besteht ein (im üblichen Sinne) endliches System $S$ aus $n$ verschiedenen Elementen
\[
a_1,a_2\ldots a_{n-1},a_n
\]
und definiert man eine Abbildung $\varphi$ von $S$ durch
\[
a_n\varphi=a_1,
\qquad
a_r\varphi=a_{r+1}
\]
für $1\leqslant r<n$, so ist $S'=S$, also $\varphi$ eine Abbildung von $S$ in sich selbst, und man zeigt leicht, daß kein \emph{echter} Teil von $S$ in sich selbst abgebildet wird. Denn wenn ein Teil $A$ von $S$ durch $\varphi$ in sich selbst abgebildet wird und ein Element $a$ enthält, so muß $A$ auch alle Elemente $a\varphi,a\varphi^2,a\varphi^3,\ldots$, also alle Elemente von $S$ enthalten, mithin $=S$ sein. W.~z.~b.~w.“\EdEnd

\setcounter{footnote}{0}
\PaperStart{34}{2}{Aus Briefen an R. Lipschitz (1876)}{1}
\NFolio{N}{464}\WTitle{LXV.}{}{Aus Briefen an R. Lipschitz.}{}

\LDate{Braunschweig, 29 April 1876.}

Sie haben mir durch Ihren Brief eine sehr große und zugleich sehr unverhoffte Freude gemacht, da ich seit einigen Jahren so ziemlich die Hoffnung aufgegeben hatte, daß meine Darstellung und Auffassung einer allgemeinen \Example{50}Theorie der Ideale in jetziger Zeit noch irgend Jemand außer mir interessiren würde. Mit Ausnahme des Prof. H. \Name{Weber} in Königsberg, der als Herausgeber der demnächst erscheinenden gesammelten Werke \Name{Riemann's} in einen nahen Verkehr mit mir getreten ist und mir neulich, wohl durch diesen Umstand veranlaßt, seine Absicht zu erkennen gegeben hat, sich mit dieser Theorie zu beschäftigen, sind Sie der erste, der nicht blos ein Interesse an dem Gegenstande äußert, sondern dasselbe auch in so praktischer Weise bethätigt, daß ich daraus die Hoffnung schöpfe, nicht ganz vergeblich gearbeitet zu haben. Ich hatte geglaubt, daß die Aufnahme dieser Untersuchung in \Name{Dirichlet's} Zahlentheorie das sicherste Mittel wäre, um einen größeren Kreis von Mathematikern für die Bearbeitung dieses Feldes zu gewinnen, allein ich habe mich nach und nach davon überzeugt, daß die Darstellung selbst wohl die Schuld an dem Mißlingen dieses Planes trägt. Ich muß vermuthen, daß die Darstellung durch übertriebene Kürze und Gedrängtheit die Leser abgeschreckt hat, und ich habe daher seit dem Herbst meine freie Zeit, die ich durch Niederlegung meines dreijährigen Directorats des hiesigen Polytechnikums gewonnen habe, dazu benutzt, eine ausführlichere Darstellung der Theorie der Ideale auszuarbeiten, mit welcher ich auch so weit gekommen bin, daß die eigentliche Grundlage (der Inhalt des \S~163) in einer etwas verbesserten Form gewonnen ist. Die Änderung ist indessen keine \emph{wesentliche}, und ich glaube auch, daß eine solche, wenigstens bei dem von mir eingeschlagenen Wege, gar nicht möglich ist; die Schwierigkeiten, die ich bei der \NFolio{N}{465}Herstellung dieser allgemeinen, ausnahmelosen Theorie vor sechs Jahren zu überwinden gehabt habe, finden nach meiner Überzeugung ihren innern Grund in dem Umstande, daß neben dieser Theorie, welche \emph{alle} ganzen Zahlen eines beliebigen Körpers umfaßt, immer unendlich viele mit Ausnahmen behaftete Theorieen nebenher laufen, die sich immer nur auf einen \emph{Theil} aller ganzen Zahlen (auf Ordnungen, derivirte Formen) beziehen. Und diese Schwierigkeit, durch welche die Beweisführung sehr verlängert wird, halte ich für ganz unvermeidlich. Leider! denn jeder Leser wird schon auf dem halben Wege glauben, dem Abschlusse der Beweisführung ganz nahe zu sein, und dann immer zu seinem Verdrusse bemerken, daß noch neue Hülfsmittel zugezogen werden müssen. Allerdings kommt dann endlich der Abschluß, aber der Weg ist weit.

Ich bitte Sie nun sehr um Entschuldigung, daß ich nicht schon längst Ihnen meinen Dank für Ihre mir überaus erfreuliche und werthvolle Theilnahme ausgesprochen habe; mein Zögern, das, wie ich fürchte, Ihnen auffällig und kaum erklärlich sein wird, hat theils seinen Grund in der großen Menge von Geschäften und Arbeiten, die ich gerade in dieser Zeit zu erledigen hatte, theils und vor Allem in meiner Unentschlossenheit über die Art, wie der von Ihnen geäußerte Gedanke sich wohl verwirklichen ließe; so ist es gekommen, daß ich schon mehrere Male begonnen habe Ihnen zu schreiben, dann aber durch neue Zweifel an der Ausführbarkeit meiner Vorschläge bewogen bin, sie noch zurückzuhalten. Nach nochmaliger reiflicher Überlegung erlaube ich mir nun, Ihnen meine Ansicht mitzutheilen, in der Hoffnung, daß ich durch meine Lässigkeit das Interesse, welches Sie an der Sache nehmen, nicht gänzlich verscherzt habe.

Die oben erwähnte, in diesem Winter begonnene, aber noch nicht vollendete Arbeit, welche ich entweder für das \Name{Borchardt'sche} Journal oder für die Göttinger Abhandlungen bestimmt hatte, würde für den vorliegenden Zweck viel zu ausführlich sein; andererseits würde eine auszugsweise Darstellung in ähnlicher Weise, wie Sie eine solche von Ihren höchst interessanten Untersuchungen über die homogenen Differential-Ausdrücke für das Bulletin ausgearbeitet haben, mir schwerlich gelingen; Sie haben es in sehr glücklicher Weise erreicht, dem Leser ein übersichtliches Bild Ihrer Forschungen vorzuführen und in so verständlicher Weise, daß man allenfalls im Stande wäre, die Original-Abhandlungen danach wiederherzustellen. Bei meinem Gegen\NFolio{N}{466}stande aber, bei der Ihnen ja so genau bekannten Natur der zahlentheoretischen Deduction, scheint mir die wirkliche Begründung durch vollständige Beweise unerläßlich zu sein; ohne diese würde die Mittheilung der Hauptresultate allein schwerlich in verständlicher Weise möglich sein, und jedenfalls würde sie kein Interesse erregen. Es ist auch nicht möglich, die Beweise etwa nur andeutungsweise mitzutheilen; ob der Beweis glückt oder nicht, das hängt meist an einem Haare. Obgleich damals das zu erreichende Ziel stets klar vor mir lag, so ist es mir doch erst nach wirklich unsäglichen Anstrengungen gelungen, Schritt für Schritt vorwärts zu kommen und endlich jede Lücke auszufüllen; ich hatte fortwährend das Gefühl, an einer Leiter zu hängen mit der Furcht, daß es mir nicht mehr gelingen würde, die folgende Sprosse zu abreichen, und wenn ich meine damalige Darstellung dieser Beweise nicht gedruckt oder geschrieben vor mir hätte, so würde es mir jetzt abermals eine große Mühe machen, alle Beweismittelchen, jedes am rechten Orte wieder so zusammenzufügen, daß das Ziel wirklich erreicht würde. Aus diesem Grunde glaube ich fest, daß nur eine in den Beweisen vollständige Darstellung einige Aussicht haben kann, den Leser für die Sache zu interessiren. Wenn die Herausgeber des Bulletin hierauf eingehen und mir sogar zugestehen wollen, daß ich einzelne Puncte etwas weiter ausführe, dagegen alles Überflüssige weglasse, so würde der Inhalt sich etwa so gestalten.

Von \S~159 würde der Theil I beibehalten, II und III gänzlich gestrichen; \S~160 beibehalten etwa mit Weglassung von Nros. 5 und 7; \S~161 beibehalten, sogar noch etwas vervollständigt; \S~162 wesentlich beibehalten; \S~163 in veränderter, ausführlicherer Darstellung beibehalten; \S~164 beibehalten.

Hiermit wäre ein gewisser Abschluß erreicht, mit welchem man sich wohl begnügen könnte, da die eigentliche Grundlage der Theorie dann gewonnen ist. Dies würde etwa 50 Druckseiten, vielleicht auch noch mehr geben. In Wahrheit habe ich meine Untersuchungen, von denen damals nur ein Theil veröffentlicht ist, sowohl im Allgemeinen als auch in ihrer Anwendung auf specielle Körper-Classen weiter fortgeführt, soviel es meine in den letzten Jahren sehr beschränkte Zeit gestattete; ein eigentliches Ende dieses Arbeitsfeldes ist gar nicht zu absehen. Würde mehr gewünscht, so könnte eine Fortsetzung geliefert werden, aber mir scheint die obige Abgrenzung vorläufig eine zweckmäßige, und man könnte der beabsichtigten Darstellung \NFolio{N}{467}mit Recht den Titel Éléments de la théorie des idéaux geben, wenn dieser Plural von idéal richtig ist. Ich würde übrigens nicht mehr im Stande sein, diese Darstellung selbst in französischer Sprache auszuarbeiten, da es mir seit meinem Weggang von Zürich an der erforderlichen Übung gefehlt hat.

Ich bitte Sie nun, hochgeehrter Herr College, meinen Vorschlag zu prüfen und, falls er Ihren Beifall findet, den Herausgebern des Bulletin mitzutheilen; sollten Sie aber von vornherein die Überzeugung haben, daß die von mir vorgeschlagene Darstellungsweise für die eigentlichen Zwecke des Bulletin ungeeignet ist, so bitte ich Sie, mir dies ohne Weiteres zu eröffnen; ich würde dann auf eine Darstellung in dem Bulletin, so leid es mir thun würde, verzichten müssen. Wie aber auch Ihr Urtheil hierüber ausfallen möge, seien Sie überzeugt, daß ich Ihnen von Herzen dankbar bin für die große Freude, die Sie mir durch Ihre freundliche Theilnahme bereitet haben; denn ich bin keineswegs unempfänglich für eine Anerkennung, die von so competenter Seite ausgeht.~\ldots{}

\LDate{Braunschweig, 30 Mai 1876.}

Ihr Schreiben vom 4. d. M. habe ich mit großem Interesse gelesen, und ich sage Ihnen meinen besten Dank für die Theilnahme, die Sie meiner Ideal-Arbeit zu schenken fortfahren; ich bin aber fest überzeugt, daß Sie die Beziehungen zwischen einzelnen Theilen derselben und auch ihre Stellung zu den Untersuchungen anderer Mathematiker in etwas anderem Lichte sehen würden, wenn es mir vergönnt wäre, mich ausführlich darüber mit Ihnen mündlich zu unterhalten. Es ist mir unmöglich, in der Hauptsache den von Ihnen in Vorschlag gebrachten Plan zu befolgen, sowohl hinsichtlich der Anordnung, als dem Inhalte nach. Um hierüber keinen Zweifel übrig zu lassen und um noch nicht gänzlich auf die Ausführung der von Ihnen angeregten Publication verzichten zu müssen, habe ich mich zuletzt entschlossen, die beiliegende \emph{Einleitung} zu verfassen, in welcher ich mich bemühe, den eigentlichen Gegenstand und denjenigen Kernpunct der Ideal-Theorie deutlich zu bezeichnen, auf dessen Darstellung ich mich durchaus beschränken muß, wenn diese nicht eine unpassende und gewiß unerwünschte Länge erhalten soll; selbst bei dieser Beschränkung \NFolio{N}{468}fürchte ich schon zu lang zu werden. Der beiliegenden Einleitung würden drei Abschnitte folgen:

\It{I.}{Hülfssätze aus der \Example{63}Theorie der Moduln (etwas genauere Ausführung von \S~161 der Zahlentheorie von \Name{Dirichlet}, mit dem Beweise des in der letzten Anmerkung daselbst angegebenen Satzes).}

\It{II.}{Der Keim der Theorie der Ideale (Erinnerung an die Lehre von der Theilbarkeit und deren Beweismethoden bei den rationalen und den \Name{Gauß'schen} complexen Zahlen. Abweichendes Verhalten in dem Gebiete der Zahlen von der Form $x+y\sqrt{-5}$, an welchem einfachsten Beispiele die in der nachfolgenden Theorie auftretenden Hauptbegriffe ausführlich erörtert werden).}

\It{III.}{Theorie der \Example{30}ganzen algebraischen Zahlen (in der in der Einleitung angedeuteten Reihenfolge; eine \emph{lange} Kette von Sätzen!).}

Ich hoffe die Einleitung so geschrieben zu haben, daß aus ihr sich eine hinlängliche Rechtfertigung des vorstehenden Planes ergiebt, und es würde mich sehr freuen, wenn es mir gelänge, auch Ihre Zustimmung zu demselben zu gewinnen, da ich auf eine Änderung nicht eingehen könnte und dann ganz auf die Ausführung verzichten müßte.~\ldots{}

\LDate{1876. 6. 10.}

\ldots\ Ich bin weit davon entfernt, die Bemerkungen, welche Sie über meine „Einleitung“ [XLVIII] machen, übel aufzunehmen; im Gegentheil bin ich sehr erfreut über die aufrichtige Mittheilung Ihrer Bedenken und über das Interesse an dem Gegenstande, welches sich in denselben deutlich ausspricht. Aber ich hoffe auch, daß Sie es nicht einem hartnäckigen Eigensinn zuschreiben werden, wenn ich nach einer durch zwanzig Jahre fortgesetzten Beschäftigung mit diesen Gedanken Ihre Bedenken nicht theile und mich auch nicht dazu entschließen kann, durch Abänderungen dieser Einleitung, in welcher ich jedes Wort erst nach der sorgfältigsten Überlegung niedergeschrieben habe, noch weitere Concessionen zu machen; denn es finden sich in derselben wirklich schon mehrere Concessionen. Mein Streben in der Zahlentheorie geht dahin, die Forschung nicht auf zufällige Darstellungsformen oder Ausdrücke sondern auf einfache Grundbegriffe zu stützen und hierdurch~--- wenn diese Vergleichung auch vielleicht anmaßend klingen mag~--- auf diesem Gebiete etwas Ähnliches zu erreichen, \NFolio{N}{469}wie \Name{Riemann} auf dem Gebiete der Functionentheorie, wobei ich die beiläufige Bemerkung nicht unterdrücken kann, daß die \Name{Riemannschen} Principien von den meisten Schriftstellern, z.~B. auch in den neuesten Werken über elliptische Functionen, nach meiner Ansicht nicht in consequenter Weise zur Anwendung gebracht werden; fast immer wird die einfache Theorie verunziert durch unnöthige Einmischung der Darstellungsformen, welche doch eigentlich nur Resultat, nicht Hülfsmittel der Theorie sein sollten. In ähnlicher Weise verunziere ich in der Einleitung den Begriff \Example{27}eines endlichen Körpers $\Omega$ dadurch, daß ich eine Darstellungsform angebe, in welcher alle Zahlen des Körpers enthalten sind und welche ebenso gut durch unendlich viele andere Darstellungsformen ersetzt werden könnte, wenn statt der dortigen Zahl $\theta$ andere Zahlen desselben Körpers als Ausdrucksmittel genommen würden; es bedarf offenbar schon einiger Überlegung oder gar eines wenn auch leichten Beweises, um einzusehen, daß hierbei der gesammte Zahlen-Inhalt des Körpers durchaus unverändert bleibt. Principiell ist daher die in der Zahlentheorie \S~159 [XLVII] gegebene Definition bei Weitem vorzuziehen „ein endlicher Körper ist ein solcher, der nur eine endliche Anzahl von Divisoren besitzt“ oder auch die hiermit abermals äquivalente Definition: „ein endlicher Körper ist ein solcher Körper, welcher nur eine endliche Anzahl von einander unabhängiger Zahlen enthält“. Aber ich habe diese Concession gemacht, um aus der allgemeinen Theorie der Körper möglichst wenig zu entlehnen und um an allgemein bekannte Dinge anzuknüpfen.~\ldots{}

\DotRow

\ldots\ 3$^\circ$. Hinsichtlich meiner auf die irrationalen Zahlen bezüglichen Note schreiben Sie: \ldots\ „Ich muß jetzt gestehen, daß ich die Berechtigung Ihrer Definition nicht leugne, daß ich aber der Meinung bin, dieselbe unterscheide sich nur in der Form des Ausdruckes aber nicht in der Sache von dem, was die Alten festgestellt haben. Ich kann nur sagen, daß die von Euclid V, 5 aufgestellte Definition, welche ich lateinisch anführe
\Quoted{rationem habere inter se magnitudines dicuntur, quae possunt multiplicatae sese mutuo \emph{superare},}
und was folgt, für genau so befriedigend halte, als Ihre Definition. Aus diesem Grunde würde ich wünschen, daß namentlich die Be\NFolio{N}{470}hauptung wegfiele, daß solche Sätze wie $\sqrt{2}\cdot\sqrt{3}=\sqrt{6}$ bisher nicht wirklich bewiesen seien. Ich glaube nämlich, daß insbesondere die französischen Leser mit mir der Überzeugung sein werden, daß das angeführte Buch des \Name{Euklid} die Principien enthalte, die zum Beweise dieser Sätze nothwendig und hinreichend sind. Ich kann übrigens diese Bemerkung nicht schließen, ohne zu sagen, wie schwer es mir wird, Ihnen dieselbe zu schreiben. Diese Fragen berühren, um einen Ausdruck \Name{Jacobi's} zu gebrauchen, ein analytisches Herz auf das tiefste, und ich will nur wünschen, daß Sie mir nicht böse werden.“

Hier bin ich leider gestern (Freitag) Abend durch einen Besuch unterbrochen, und dadurch verzögert sich meine Antwort.~--- Zunächst bitte ich Sie nochmals überzeugt zu sein, daß ich bei dieser Gelegenheit ganz und gar nicht empfindlich bin; ich habe mir nie eingebildet, daß meine Auffassung der irrationalen Zahlen einen besonderen Werth habe, sonst würde ich sie nicht beinahe vierzehn Jahre für mich behalten haben; im Gegentheil bin ich immer überzeugt gewesen, daß jeder gut durchgebildete Mathematiker unserer Zeit, der sich nur einmal ernstlich die Aufgabe stellt, diesen Gegenstand in strenger Weise zu erledigen, auch ganz gewiß zum Ziele kommen wird; zugleich bin ich weit davon entfernt, etwa den Mathematikern, die sich diese Frage überhaupt gar nicht vorlegen, daraus einen Vorwurf zu machen; jeder von ihnen wird mit Recht das untrügliche Gefühl haben, daß er die Sache machen könnte, wenn er nur wollte, und wenn es sich der Mühe verlohnte, die Zeit daran zu wenden. Ich werde daher, obgleich ich durchaus nicht unempfänglich für Lob und Tadel bin, in diesem Falle wirklich gar nicht gekränkt sein, wenn man mir selbst das geringe Verdienst abspricht, was ich an der Sache zu haben glaube. Trotzdem will ich, weil der Gegenstand mich nun einmal sehr interessirt, mir erlauben Ihnen die Gründe vorzutragen, weshalb ich mich Ihrer Ansicht durchaus nicht anschließen kann. Ich setze dabei als Basis, über die man sich natürlich verständigt haben muß, die Arithmetik der rationalen Zahlen als fest begründet voraus und Nichts weiter; in meiner Schrift zeige ich, ohne jede Einmischung fremdartiger Dinge, daß in dem Gebiete der rationalen Zahlen selbst eine Erscheinung sich angeben läßt (der Schnitt), welche dazu benutzt werden kann, dieses Gebiet durch eine einzige Schöpfung von neuen, irrationalen Zahlen zu vervollständigen, und ich beweise, daß das so entstandene Gebiet aller reellen Zahlen die Eigenthümlichkeit besitzt, in welcher \NFolio{N}{471}ich das Wesen der Stetigkeit (\Sec{5}{\S~3}) erblicke (will man keine neuen Zahlen einführen, so habe ich nichts dagegen; der von mir bewiesene Satz (\Sec{7}{\S~5}, IV) lautet dann so: das System aller Schnitte in dem für sich unstetigen Gebiete der rationalen Zahlen bildet eine stetige Mannigfaltigkeit); ich zeige ferner (\Sec{8}{\S~6}), daß die Addition von je zwei reellen Zahlen in aller Schärfe definirbar ist, und behaupte, daß dasselbe von den übrigen Rechnungen gilt, und daß man hierauf gestützt auch die Sätze, aus welchen das Gebäude der Arithmetik besteht, in aller Strenge beweisen könne. Natürlich sind diese letzten Behauptungen obligatorisch für mich in der Weise, daß, wenn Jemand die Beweisbarkeit eines Satzes aus meinen Principien noch bezweifeln sollte, \emph{ich} diesen Beweis wirklich liefern muß. Zugleich behaupte ich, daß diese Sätze der Arithmetik zum größten Theile (eigentlich fast alle) bisher nicht \emph{bewiesen} seien, und um wo möglich den Widerspruch aufs Äußerste zu reizen, sage ich, der Satz: $\sqrt{2}\cdot\sqrt{3}=\sqrt{6}$ sei vorher noch nie bewiesen. Will Jemand mich hierin widerlegen, will man also behaupten, der Satz sei schon bewiesen, so liegt jetzt die Beweislast dem Anderen ob, und er muß mir einen wirklich publicirten Beweis dieses oder eines ihn umfassenden Satzes namhaft machen. Glauben Sie nun wirklich, daß ein solcher Beweis sich in irgend einem Buche findet? Natürlich habe ich eine ganze Menge von Werken der verschiedenen Nationen auf diesen Punct hin geprüft, und was findet man da? Nichts als die rohesten Cirkelschlüsse, etwa so: $\sqrt{a}\sqrt{b}$ ist $=\sqrt{ab}$, weil $(\sqrt{a}\cdot\sqrt{b})^2=(\sqrt{a})^2\cdot(\sqrt{b})^2=ab$ ist; nicht die geringste Erklärung des Productes von zwei irrationalen Zahlen geht voraus, und ohne irgend ein Bedenken wird der für rationale Zahlen $m,n$ bewiesene Satz $(mn)^2=m^2n^2$ auch für irrationale Zahlen in Anspruch genommen. Ist es nun nicht eigentlich empörend, daß der Untericht\Sic{unterr} in der Mathematik auf Schulen als ein besonders ausgezeichnetes Bildungsmittel des Verstandes gilt, während doch in keiner anderen Disciplin (wie z.~B. Grammatik) solche grobe Verstöße gegen die Logik nur einen Augenblick geduldet würden? Man sei, wenn man einmal nicht wissenschaftlich verfahren will oder auch der Zeit wegen nicht kann, wenigstens ehrlich und gestehe dies auch dem Schüler offen ein, der ohnehin sehr geneigt ist, dem Lehrer auf dessen Wort hin an einen Satz zu \emph{glauben}; das ist besser, als durch Scheinbeweise den reinen, edelen Sinn für wahre Beweise zu ertödten.

\NFolio{N}{472}Ich glaube nun eigentlich, daß ich mich durch das Vorstehende schon hinlänglich gerechtfertigt habe; aber ich will so leichten Kaufes gar nicht davon kommen und sehr gern auf die ganz andere Wendung eingehen, die Sie der Frage gegeben haben; Sie behaupten gar nicht, daß ein strenger Beweis des obigen Satzes irgendwo zu finden sei, aber Sie sprechen die Ansicht aus, daß in der berühmten und mit Recht bewunderten \Name{Euklidischen} Definition \Example{90}des Verhältnisses (ratio, λογος) von gleichartigen Größen, sowie in dem übrigen Inhalte des fünften Buches der Elemente die Principien enthalten seien, welche zum Beweise des Satzes nothwendig und hinreichend sind. Abgesehen davon, daß mir wie schon oben bemerkt die Hereinziehung der \emph{Größen} in die reine Zahlenlehre nicht gefällt, muß ich mich bestimmt gegen diese Ansicht erklären; die genannte Basis ist nach meiner Meinung \emph{nicht} ausreichend, wenn nicht zu den \Name{Euklidischen} Principien außerdem noch der darin keineswegs enthaltene Kernpunct meiner Schrift, das Wesen der Stetigkeit (\Sec{5}{\S~3}), hinzugethan wird. Die Definition von \Name{Euklid} lautet in unserer Ausdrucksweise so: die gleichartigen Größen $A,B$ haben dasselbe Verhältniß wie die gleichartigen Größen $A_1,B_1$, wenn für jedes Paar von ganzen rationalen Zahlen $m,n$ entweder gleichzeitig $nA<mB$ und $nA_1<mB_1$, oder gleichzeitig $nA=mB$ und $nA_1=mB_1$, oder gleichzeitig $nA>mB$ und $nA_1>mB_1$ ist. Soll diese Definition überhaupt einen Sinn haben, so wird über die Dinge, die \emph{Größen} genannt werden, zweierlei und \emph{nichts weiter} vorausgesetzt:

\It{1$^\circ$.}{Von je zwei verschiedenen, gleichartigen Größen wird stets eine als die größere, die andere als die kleinere erkannt.}

\It{2$^\circ$.}{Ist $A$ eine Größe, und $n$ eine ganze Zahl, so \emph{giebt} es immer eine mit $A$ gleichartige Größe $nA$, das der Zahl $n$ entsprechende \Example{91}Vielfache von $A$.}

Im Übrigen erfährt man, außer diesen stillschweigend gemachten und den in Ihren lateinischen Worten (ich bitte Sie mir zu schreiben, weshalb unterstreichen Sie das Wort superare so bedeutungsvoll?\Fn{\Ours{Lipschitz antwortete:} „Das Wort superare habe ich deshalb unterstrichen, weil \Name{Euklid} sich mit demselben die Möglichkeit öffnet, die Verhältnisse von solchen Größen zu betrachten, die nicht das Verhältniß von zwei ganzen Zahlen haben.“ \Ours{Darauf folgen die Worte, die Dedekind im nächsten Brief anführt (S.~\Pg{N}{476}).}}) enthaltenen Voraussetzungen, \emph{Nichts} über die Ausdehnung oder \NFolio{N}{473}Mannigfaltigkeit eines Gebietes von gleichartigen Größen, und die Definition sagt \emph{nur}, wann zwei in einem Größengebiete \emph{vorhandenen} Individuen dasselbe Verhältniß haben wie zwei andere. Ich will aber außerdem noch gern zugeben, daß das \emph{Verhältniß} als allgemeine Definition einer \emph{Zahl} gelten soll, obgleich \Name{Euklid} niemals λογος und ἀριθμος als gleichbedeutend gebraucht. Nun bildet z.~B., wenn $A$ eine bestimmte Größe ist, der Inbegriff aller Vielfachen $nA$ ein Größen-Gebiet, welches für sich allein schon den obigen Voraussetzungen genügt, und es findet sich in diesem Buche \Name{Euklids} nicht die geringste Andeutung darüber, daß noch vollständigere Größen-Gebiete existiren können; ein solches Größen-Gebiet würde offenbar durch die Verhältnisse zwischen je zwei dieser Größen zu der Definition aller \emph{rationalen} Zahlen führen; und dieses Zahlgebiet würde auch nicht mehr erweitert werden, wenn man zu den um eine Stufe vollständigeren Größen-Gebieten übergeht, welche aus allen genauen Theilen (Definition 1) einer bestimmten Größe und deren Vielfachen also allen mit einer Größe commensurabeln Größen bestehen. Ein solches Gebiet besitzt schon eine sehr respectabele Mannigfaltigkeit der Größen-Abstufungen, und es würde so leicht kein Mensch darauf kommen, noch vollständigere Gebiete zu verlangen. Der Begriff der Zahl als Verhältniß gleichartiger Größen würde dann niemals über das Rationale hinaus kommen. Nun wird Jeder sagen: wenn \Name{Euklid} weiter Nichts gewollt hätte, als die Betrachtung solcher Größen-Gebiete, dann hätte er nicht nöthig gehabt, seine Verhältniß-Definition so schwerfällig zu machen, er hätte einfach sagen können: das Verhältniß von $A$ zu $B$ ist gleich dem von $A_1$ zu $B_1$, wenn es zwei ganze Zahlen $m,n$ von der Art giebt, daß gleichzeitig $nA=mB$ und $nA_1=mB_1$ ist. Also versteht sich von selbst, daß \Name{Euklid} \emph{vollständigere} Größen-Gebiete im Auge gehabt hat; und in der That wird im Buch X auch von \emph{incommensurabeln} Größen gehandelt, denen mithin neue Verhältnisse, neue, irrationale Zahlen entsprechen. Aber nirgends findet sich bei \Name{Euklid} oder einem späteren Schriftsteller der \emph{Abschluß} solcher Vervollständigung, der Begriff des \emph{stetigen} d.~h. denkbar vollständigsten Größen-Gebietes, dessen Wesen in der Eigenschaft besteht: „zerfallen alle Größen eines stetig abgestuften Größen-Gebietes in zwei Classen von der Art, daß jede Größe der ersten Classe kleiner ist als jede Größe der zweiten Classe, so \emph{existirt} entweder in der ersten Classe eine größte, oder in der \NFolio{N}{474}zweiten Classe eine kleinste Größe“. Wenn diese Eigenschaft nicht \emph{ausdrücklich} in den Begriff des Größen-Gebietes aufgenommen wird, so bleibt auch das zugehörige Zahlen-Gebiet unvollständig, und es sind schon deshalb allgemein-gültige Definitionen der arithmetischen Operationen geradezu \emph{unmöglich}, weil in solchen lückenhaften Zahlen-Gebieten die aus zwei wirklich darin existirenden Zahlen abzuleitende Summe, Differenz u.~s.~w. in demselben Zahlen-Gebiete vielleicht \emph{nicht} existirt. Wenn man freilich auf \emph{allgemeine} Definitionen der Addition, Subtraction, Multiplication, Division verzichtet, so braucht man nur zu sagen: Ich \emph{verstehe} unter dem Producte $\sqrt{2}\cdot\sqrt{3}$ die Zahl $\sqrt{6}$, folglich \emph{ist} $\sqrt{2}\cdot\sqrt{3}=\sqrt{6}$, w.~z.~b.~w.! Es wäre dies nur das äußerste Extrem einer an sich wohl denkbaren aber gewiß nicht empfehlenswerthen Behandlungsweise, bei welcher eine Operation, z.~B. die Multiplication, immer wieder von Neuem definirt würde, sobald ihr neue Zahlen unterworfen werden sollen. Nach allem diesem bleibe ich bei meiner Behauptung, daß die \Name{Euklidischen} Principien allein, ohne Zuziehung des Principes der Stetigkeit, welches in ihnen \emph{nicht} enthalten ist, \emph{unfähig} sind, eine vollständige Lehre von den reellen Zahlen als den Verhältnissen der Größen zu begründen; und ich halte die provocirende Bemerkung, der Satz $\sqrt{2}\cdot\sqrt{3}=\sqrt{6}$ sei nicht bewiesen, nicht blos für wahr, sondern auch für nützlich. Umgekehrt aber wird durch meine Theorie der irrationalen Zahlen das vollkommene Muster eines \emph{stetigen} Gebietes erschaffen, welches eben deshalb fähig ist, jedes Größen-Verhältniß durch ein bestimmtes in ihm enthaltenes Zahl-Individuum zu charakterisiren.~--- Und nun bitte ich Sie, meinem analytischen Herzen auch eine offenherzige Anfrage zu verzeihen: nicht wahr, die von Ihnen unter 3$^\circ$ ausgesprochene Ansicht über das Verhältniß meiner Principien zu \Name{Euklid's} Elementen ist bis jetzt nur eine Vermuthung, deren Triftigkeit Sie selbst nicht bis auf den tiefsten Grund geprüft haben? im entgegengesetzten Falle würden Sie mich zum größten Danke verpflichten, wenn Sie mir eine Begründung Ihrer Ansicht mittheilen wollten.~\ldots{}

\LDate{1876. 7. 27.}

\ldots\ Obgleich ich nun, wie schon gesagt, wenig Hoffnung habe, daß wir uns einigen werden, weil wir uns schwerlich einander etwas Neues zu bieten haben, und obgleich es vielleicht zweckmäßiger wäre, \NFolio{N}{475}die Discussion zu verschieben, bis Ihr Werk vollendet ist, falls dann überhaupt noch eine Veranlassung zur Fortsetzung unserer Verhandlung vorliegen sollte, so bitte ich Sie doch, auf Ihren zweiten Brief mir auch zum zweiten Male das Wort zu gestatten, da ich wünsche, Ihrem Standpuncte gegenüber den meinigen noch einmal möglichst deutlich hervorzuheben. Zunächst möchte ich mich gern gegen eine Äußerung von Ihnen vertheidigen, aus welcher mir hervorzugehen scheint, daß Sie mir noch immer eine unrichtige Meinung über den \emph{Werth} meiner Schrift über die Stetigkeit zuschreiben, während ich doch in meinem letzten Briefe an Sie mich so darüber ausgesprochen habe, daß ich jeden Zweifel zerstreut zu haben glaubte. Nachdem Sie das Beispiel von der $\sqrt{2}$ besprochen haben, fügen Sie die Worte hinzu: „Auch dies haben uns die Alten gelehrt, und hat die Definition Ihres Schnittes einen hievon verschiedenen Inhalt? Ich meine, nein. Was Sie von der Vollständigkeit des Gebietes erwähnen, die aus Ihren Principien abgeleitet wird, so fällt dieselbe in der Sache mit der Grundeigenschaft einer Linie zusammen, ohne die kein Mensch sich eine Linie vorstellen kann.“ Die erste Hälfte dieses Passus, von welcher ich zunächst allein rede, klingt nun genau so, als schrieben Sie mir die Meinung zu, ich hätte zuerst die Erscheinung beobachtet und hervorgehoben, die ich lediglich der \emph{Kürze} wegen, weil sie so oft in meiner Schrift erwähnt wird, mit einem besondern Namen~--- Schnitt~--- bezeichnet habe. Diese Annahme bitte ich Sie gänzlich fallen zu lassen; niemals habe ich geglaubt, in meiner Schrift auch nur eine einzige neue Erscheinung oder irgend ein neues Object der mathematischen Untersuchung zu Tage gefördert zu haben. Die Erscheinung des Schnittes wird ja fast in jedem arithmetischen Lehrbuche angeführt, wenn es sich darum handelt, irrationale Zahlen mit jeder beliebigen Annäherung durch rationale Zahlen darzustellen (wobei freilich immer ein logischer Hauptfehler gemacht wird). Ebenso wenig habe ich gemeint, durch meine Definition der irrationalen Zahlen irgend eine Zahl erschaffen zu haben, die nicht vorher schon in dem Geiste eines jeden Mathematikers mehr oder weniger deutlich aufgefaßt war; dies geht aus meiner ausdrücklichen Erklärung (S.~\Pg{S}{10} und \Pg{S}{30}) hervor, daß die durch meine Definition der irrationalen Zahlen erreichte \Example{93}Vollständigkeit oder Stetigkeit (A) des reellen Zahlgebietes wesentlich äquivalent ist mit dem von allen Mathematikern anerkannten und benutzten Satze (B): \NFolio{N}{476}„Wächst eine Größe beständig, aber nicht über alle Grenzen, so nähert sie sich einem Grenzwerth“. Ebenso habe ich (S.~\Pg{S}{18}) ausdrücklich bemerkt, daß ich keinem Menschen etwas Neues zu sagen glaube durch den Satz (C): „Zerfallen alle Puncte \ldots\ in zwei Stücke hervorbringt“. Ebenso wenig endlich halte ich für neu den in meinem letzten Briefe an Sie angeführten Satz (D): „Zerfallen alle Größen \LongDots{} eine kleinste Größe“. Die ganze Tendenz meiner Schrift, die ich in der Einleitung und in \Sec{5}{\S~3}. deutlich bezeichnet zu haben glaube, geht vielmehr lediglich darauf hinaus, mit Benutzung der allgemein bekannten Schnitt-Erscheinung nachzuweisen (was meines Wissens noch nirgends geschehen war), daß auf der alleinigen Grundlage der Arithmetik der rationalen Zahlen, also ohne jede Zuziehung des ziemlich dunkelen und complicirten Größen-Begriffes, die irrationalen Zahlen mit einem Schlage definirt werden können, und zwar, was das Wichtigste ist, in derjenigen Vollständigkeit (Stetigkeit), welche für einen absolut strengen, wissenschaftlichen Aufbau der Arithmetik der reellen Zahlen ausreichend und zugleich unentbehrlich ist. Daß dies wirklich gelungen ist, stellen Sie, wie ich glaube, nicht in Abrede (dasselbe gilt von der Darstellung der Herrn \Name{Heine} und \Name{Cantor} in Halle, die nur äußerlich von der meinigen verschieden ist); unsere Meinungs-Differenz bezieht sich \emph{ausschließlich} auf die von Ihnen ausgesprochene Ansicht, daß diese Principien, wenn auch in anderem Gewande, doch vollständig in \Name{Euklid's} Elementen enthalten seien, und Sie wiederholen in Ihrem letzten Briefe diesen Ausspruch theils ausdrücklich, theils implicite dadurch, daß Sie in dem zweiten Theile des oben citirten Passus gerade die Vollständigkeit oder Stetigkeit,~--- um die allein sich meine ganze Schrift dreht und drehen mußte, wenn der beabsichtigte Erfolg erreicht werden sollte~---, für etwas Selbstverständliches erklären, theils endlich dadurch, daß Sie schreiben: „Die \,.\,.\ Definition von der Gleichheit zweier Verhältnisse \ldots\ entscheidet Alles mit Einem Schlage. Wenn Sie dies nicht anerkennen, so kann ich es mir nur dadurch erklären, dass Sie nicht erwogen haben, dass \Name{Euklid} bei jener Definition \emph{die Existenz von Verhältnissen, die nicht dem Verhältniss von zwei ganzen Zahlen gleich sind, voraussetzt.} Sie haben die Absicht \emph{von vorne herein nur rationale Zahlen vorauszusetzen und Grössen, die durch rationale Zahlen gemessen werden.} \Name{Euklid} \NFolio{N}{477}verfährt in diesem Stücke anders, und das ist auch der Kern Ihrer Differenz mit \Name{Euklid.} \Name{Euklid} denkt sich eine Grösse durch das Mass einer scharf definirten Linie bestimmt, und unter diesem Gesichtspunkt kann er Linien aufweisen, die zu einer gewissen Linie in einem Verhältnisse stehen, das nicht durch zwei ganze Zahlen ausgedrückt werden kann“. Es folgt dann die Besprechung des \emph{Beispiels} vom Verhältnisse der Diagonale zur Seite des Quadrats, dessen Irrationalität (im modernen Sinne) auch ich in meiner Schrift (S.~\Pg{S}{16}) als etwas den alten Griechen Bekanntes erwähnt habe. Seit meinem dreizehnten oder vierzehnten Jahre kenne ich \Name{Euklid} und bewundere ihn, und ich sehe auch jetzt nicht ein, inwiefern ich mich mit ihm in einer Differenz befinde; auch habe ich in meinem letzten Briefe ausführlich von seiner Behandlung der incommensurabelen Größen gesprochen, ohne jede Einwendung gegen sein Verfahren, so daß ich die im Obigen von Ihnen mir zugeschriebene Absicht wohl mit Recht in Abrede stellen darf. \Name{Euklid} kann seine Definition gleicher Verhältnisse auf alle Größen anwenden, die ihm in seinem System \emph{vorkommen}, d.~h. deren \emph{Existenz} aus guten Gründen ersichtlich ist, und dies reicht für \Name{Euklid} vollständig aus. Für denjenigen Zweck aber, welcher die Arithmetik auf dem Begriffe des Größen-Verhältnisses aufbauen will (was \Name{Euklid's} Absicht nicht gewesen ist), genügt dies durchaus nicht; da vielmehr die Vollständigkeit des Zahlbegriffs bei dieser Begründung der Arithmetik lediglich von der Vollständigkeit des Größen-Begriffs abhängt, und da die stetige Vollständigkeit der reellen Zahlen für den wissenschaftlichen Aufbau der Arithmetik unentbehrlich ist, so ist unerläßlich von vorneherein genau zu \emph{wissen}, wie vollständig das Gebiet der Größen ist, weil Nichts in der Mathematik gefährlicher ist, als ohne genügenden Beweis Existenzen \emph{anzunehmen} und zwar erst dann, wenn die Noth, das augenblickliche Bedürfniß es gebeut. Woran sollen die erlaubten Existenz-Annahmen erkannt und von den unzähligen unerlaubten unterschieden werden, wie z.~B. von der Annahme der Existenz einer Größe $A$, welche das Doppelte von $B$ und zugleich das Dreifache von der Hälfte von $B$ ist? Soll dies nur von dem Erfolge, von dem zufälligen Gewahrwerden eines inneren Widerspruchs abhängig gemacht werden? Wenn nun \Name{Euklid} weitergehende Untersuchungen beabsichtigt hätte, als es in Wahrheit der Fall war, nämlich solche, bei denen die \emph{Stetigkeit} eine wesentliche Rolle spielt, und wenn \NFolio{N}{478}in den Handschriften sich unter den Definitionen oder Axiomen des fünften Buches der obige Passus (D) dem Inhalte nach vorfände, so bin ich der Meinung, es würde Niemand denselben für überflüssig oder selbstverständlich erklären; vielmehr glaube ich, daß dann unter denjenigen, welche die Arithmetik auf dem Begriffe der Zahl als Größen-Verhältniß aufbauen wollen, sich gewiß schon Jemand gefunden hätte, der erkannt und gesagt hätte: „Mit \emph{dieser} präcis definirten Vollständigkeit des Größen-Begriffs ist auch die Vollständigkeit des Zahlbegriffs gegeben, welche zum strengen Aufbau der Arithmetik der reellen Zahlen ausreichend und unentbehrlich ist.“ Und ich glaube, wir besäßen in diesem Falle bessere Lehrbücher der Arithmetik, als die wir wirklich haben. Aber \Name{Euklid} schweigt vollständig über diesen, für die Arithmetik wichtigsten Punct, und deshalb kann ich Ihrer Ansicht nicht zustimmen, daß bei \Name{Euklid} die vollständigen Grundlagen für die Theorie der irrationalen Zahlen zu finden seien. Wenn \Name{Euklid} es nicht für überflüssig hält, in der Erklärung des fünften Buches, die Sie in Ihrem vorletzten Briefe lateinisch angeführt haben, eine so einfache Eigenschaft der Größen namhaft zu machen, so würde er den viel complicirteren Charakter (D) der Stetigkeit ganz gewiß in seiner Art ebenfalls definirt haben, wenn er desselben in seinem System \emph{bedurft} hätte. Sie sagen dagegen, diese Vollständigkeit oder Stetigkeit sei selbstverständlich und brauche also nicht ausgesprochen zu werden, kein Mensch könne sich eine \emph{Linie} ohne dieselbe, also ohne die obige Eigenschaft (C) denken. Obgleich dies Heranziehen der \emph{Geometrie} zur Begründung der reinen Arithmetik, wie Sie im voraus vermutheten, ganz gegen meine Neigung ist, so will ich mich doch jetzt selbst auf diesen Standpunct stellen; aber auch dann kann ich Ihnen nicht beistimmen; ich \emph{kann} mir den ganzen Raum und jede Linie in ihm, wie ich schon am Schlusse des \Sec{5}{\S~3}. meiner Schrift hinter (C) bestimmt ausgesprochen habe, durchweg unstetig vorstellen; ein zweiter Mensch dieser Art wird wohl Herr Prof. \Name{Cantor} in Halle sein, wenigstens scheint dies aus seiner von mir citirten Abhandlung hervorzugehen; und ich sollte meinen, jeder Mensch kann dasselbe. Man wird mir vielleicht entgegnen, daß ich mich über mein räumliches Vorstellungsvermögen täusche, daß nämlich Jeder, der den stetigen Raum zu denken fähig ist, eben deshalb unfähig sein müsse, den Raum sich als unstetig vorzustellen, weil von vorneherein im Raum\NFolio{N}{479}begriffe die Vorstellung von der denkbar größten Vollständigkeit enthalten sei. Dies muß ich aber durchaus bestreiten; vielmehr ist für mich der Raumbegriff gänzlich unabhängig, gänzlich trennbar von der Vorstellung der Stetigkeit, und die Eigenschaft (C) dient nur dazu, aus dem \emph{allgemeinen} Raumbegriff den \emph{speciellen} des stetigen Raums auszusondern. Und wie steht es in dieser Beziehung mit \Name{Euklid?} Man analysire alle Annahmen, sowohl die ausdrücklich als die stillschweigend gemachten, auf welchen das gesammte Gebäude der Geometrie \Name{Euklid's} beruht, man gebe die Wahrheit aller seiner Sätze, die Ausführbarkeit aller seiner Constructionen zu (eine untrügliche Methode einer solchen Analyse besteht für mich darin, alle Kunstausdrücke durch beliebige neu erfundene (bisher sinnlose) Worte zu ersetzen, das Gebäude darf, wenn es richtig construirt ist, dadurch nicht einstürzen, und ich behaupte z.~B., daß meine Theorie der reellen Zahlen diese Probe aushält): \emph{niemals}, so weit ich geforscht habe, gelangt man auf diese Weise zu der \emph{Stetigkeit} des Raums als einer mit \Name{Euklid's} Geometrie untrennbar verbundenen Bedingung; sein ganzes System bleibt bestehen auch ohne die Stetigkeit~--- ein Resultat, was gewiß für Viele überraschend ist und mir deshalb wohl erwähnenswerth schien.

Mit diesen Bemerkungen, die nur weitere Ausführungen von den in meiner Schrift ausgesprochenen Gedanken sind, glaube ich meinen Standpunct so genau bezeichnet zu haben, daß ich nichts Weiteres hinzuzufügen brauche. Vielmehr muß ich Sie sehr um Entschuldigung bitten wegen der Ausführlichkeit meiner Erörterungen; Sie wissen aber, wie tief mein analytisches Herz von diesen Fragen berührt wird, und deshalb hoffe ich auf Ihre Nachsicht.~\ldots{}

\LDate{1876. 9. 28.}

\ldots\ Auch diese Antwort kann nur eine sehr oberflächliche sein, da der Gegenstand, um den es sich handelt, mir einigermaßen fremd geworden ist. Meine Untersuchungen über denselben\Fn{\Ours{Siehe Werke~II, S.~353.}} stammen nämlich aus den Jahren 1866 und 1867 und sind~--- wenigstens der Hauptsache nach~--- in drei Abhandlungen zusammengestellt, die ich dem Collegen \Name{Weber,} als er die Herausgabe der \Name{Riemann'schen} Werke \NFolio{N}{480}auf meinen dringenden Wunsch ganz in seine Hände genommen hatte, zu beliebiger Benutzung überlassen habe; von ihm stammt der in der ersten Note zu der Pariser Preisaufgabe enthaltene Auszug her, gegen dessen Abdruck ich auch Nichts einzuwenden hatte, da das Verständniß des Textes für die meisten Leser dadurch wohl erleichtert wird. Ich ging ursprünglich mit der Absicht um, diese Untersuchungen zu veröffentlichen, aber ich wurde, bevor ich ihnen den wünschenswerthen Abschluß geben konnte, durch andere Arbeiten davon abgezogen, und als bald darauf Ihre Untersuchungen und die von \Name{Christoffel} erschienen, verlohnte es sich nicht mehr der Mühe, die meinigen zu publiciren; seitdem habe ich mich so gut wie gar nicht mehr mit dem Gegenstande beschäftigt und mich begnügt, im Großen und Ganzen den Fortgang Ihrer Arbeiten zu verfolgen. Heute Morgen habe ich meine Papiere, die H. \Name{Weber} mir schon vor einem Jahre zurückgegeben hat, wieder durchgesehen, um sie mit dem Inhalte Ihres Briefes zu vergleichen. Es ist in denselben das Ziel verfolgt (im Anschluß an \Name{Riemann's} Vorschriften), den Covarianten-Charakter der Ausdrücke unmittelbar durch ihre Definition festzustellen und jede wirkliche Transformations-Rechnung durch Einführung neuer Variabeln zu vermeiden. Wird das Quadrat des dem Fortschritte $\partial$ (Differential, Variation) entsprechenden \Example{61}Längenelementes ohne Nennung der Orts-Variabeln mit $(\partial,\partial)$ bezeichnet, und
\[
2(\partial,\partial')=(\partial+\partial',\partial+\partial')-(\partial,\partial)-(\partial',\partial')
\]
gesetzt, so werden die Änderungen $d$ in den \Example{60}kürzesten Linien durch das Gesetz
\[
(d,d)\delta(d,d)+(d,\delta)d(d,d)=2(d,d)d(d,\delta)+2(d,d)(d,\delta')
\]
bestimmt, wo $\delta$ eine willkürliche Änderung, und $\delta'=\delta d-d\delta$ wieder eine Operation bedeutet, welche die Gesetze der totalen Differentiation erster Ordnung befolgt. Der Ausdruck für die Abweichung von der Ebenheit oder für die allgemeinere quadrilineare Form wird dann ohne Schwierigkeit auf den folgenden zurückgeführt
\[
\partial'\partial'''(\partial,\partial'')+\partial\partial''(\partial',\partial''')-\partial'\partial''(\partial,\partial''')-\partial\partial'''(\partial',\partial''),
\]
aus welchem die Differentiale zweiter Ordnung $\partial\partial'$ etc. durch die Gleichungen $\partial(\partial',\partial'')=0$ etc. entfernt werden. Die Covarianten, welche aus den durch die letzten Bedingungen fortfallenden Gliedern bestehen, habe ich nicht untersucht, und es ist mir sehr interessant, aus Ihrem Briefe zu erfahren, daß sie ebenfalls eine so wichtige \NFolio{N}{481}Bedeutung besitzen. In der Note zu der Pariser Preisaufgabe ist die Darstellung mit Benutzung der Central- oder Normal-Variabeln, die sich auch in meinen Papieren findet, von H. \Name{Weber} gewiß deshalb vorgezogen, weil sie die unmittelbare Ausführung der \Name{Riemann'schen} Vorschriften ist (Hypoth. d. Geom. II. 2), während die oben angedeutete, äußerlich variabelnlose Ableitung wohl einige allgemeine Erörterungen nothwendig gemacht hätte. Auch der Nachweis der Übereinstimmung mit dem \Name{Gauß'schen} \Example{59}Krümmungsmaß scheint mir in dieser erläuternden Note nicht überflüssig zu sein, da sie selbst für den Fall $n=2$ nicht ohne Weiteres vorausgesetzt werden konnte. Ihr Beweis, den ich soeben in der Abhandlung (in \Name{Crelle} \textbf{72}) nachgesehen habe, macht denselben allerdings überflüssig, sobald die Übereinstimmung für $n=2$ schon gewiß ist; ich gebe auch zu, daß in Ihren Arbeiten der Inhalt der Note, obgleich sie ganz unabhängig von denselben, lediglich nach den Vorschriften \Name{Riemann's} abgefaßt ist, größten Theils enthalten ist, und ich bedaure, daß wir versäumt haben, dies zu bemerken, was bei einer hoffentlich bald nöthigen neuen Auflage jedenfalls nachgeholt werden soll. Der von Ihnen beabsichtigten neuen Publication über diesen Gegenstand, und namentlich über die Bedeutung der oben erwähnten Covarianten, sehe ich nun, da ich mich in diese Untersuchungen wieder einzudenken anfange, mit großem Interesse entgegen, und ich bitte Sie, ja nicht aus Rücksicht auf mich oder Andere Etwas zu unterdrücken.~\ldots{}

\par\addvspace{14pt plus 3pt}\EdStart \NFolio{N}{482}\Ours{Über seine Göttinger Zeit und über Dirichlet schrieb Dedekind am 23.~Mai 1892 an H.~Seeger, den Direktor des Gymnasiums in Güstrow:}

„Es hat mich sehr gefreut \ldots\ mich dabei wieder~--- was auch sonst sehr häufig geschehen ist~--- in die schöne Zeit des Jahres 1852 zurückzuversetzen, wo Sie in Göttingen erschienen, und wo ich durch den lebhaften, freundschaftlichen Verkehr mit Ihnen so vielfache wissenschaftliche Anregung empfangen habe. \ldots\ Ich hatte damals, als Sie kamen, schon ein wenig Zahlentheorie getrieben, aber den eigentlichen Antrieb, tiefer in dieselbe einzudringen, habe ich durch Sie und durch zwei von Ihnen ausgearbeitete Hefte \Name{Dirichletscher} Vorlesungen erhalten, aus denen ich mir damals mehr oder weniger vollständige Auszüge machte. Das eine ist betitelt: ,Einige Anwendungen der Infinitesimalrechnung auf die Zahlentheorie‘, das andere war eine größere Vorlesung über Zahlentheorie von den Elementen an bis zur Bestimmung der Klassenanzahl der binären quadratischen Formen. Die hierdurch und durch weitere Studien erworbene genaue Bekanntschaft mit den Arbeiten von \Name{Dirichlet} ist später, als dieser unvergleichliche Forscher, Lehrer und Mensch als Nachfolger von \Name{Gauß} nach Göttingen berufen wurde, für mich die Grundlage eines sehr innigen persönlichen Verkehrs mit ihm geworden, den ich leider nur noch wenige Jahre genießen konnte.“\EdEnd

\setcounter{footnote}{0}
\PaperStart{35}{2}{Aus Briefen an H. Weber (1876–1888)}{1}
\NFolio{N}{483}\WTitle{LXVI.}{}{Aus Briefen an H. Weber\Fn{\Ours{P.~Epstein stellte die Briefe für die Werke zur Verfügung.}}.}{}

\LDate{1876.}

\ldots\ Zuvor aber lassen Sie mich Ihnen erklären, daß ich mit herzlichstem Danke Ihre freundschaftliche Einladung annehme, trotz des früher abgeschlossenen Vertrages nun doch neben Ihnen mit meinem Namen auf dem Titel des Werkes zu erscheinen. Sie hätten zwar wirklich nicht nöthig gehabt, sich Gewissensbisse zu machen, als alleiniger Herausgeber aufzutreten, denn Sie haben nicht blos die Hauptarbeit daran gethan, sondern auch das Ganze durch Ihre vollständige Beherrschung der \Name{Riemann'schen} Schöpfungen so geleitet, daß die Welt sagen wird: es ist \emph{gut} geworden. Mir wäre das ganz unmöglich gewesen; unzählige Male habe ich mir das in diesem Winter gesagt, und bei dem wirklichen Fortgange Ihrer Arbeit habe ich erst so recht eingesehen, was Alles dazu gehört, und wie wenig mein Wissen dazu ausgereicht haben würde. Mit dem größten Interesse bin ich Ihrer Arbeit gefolgt, bei der ich sehr viel gelernt habe, und die Freude darüber, mit Ihnen in einen so nahen Verkehr gekommen zu sein, würde allein mir reichliche Belohnung für meinen Arbeitsantheil. Nun habe ich mir aber Ihren erneuten Antrag überlegt, und ich finde es so verlockend und ehrenvoll, gerade in Ihrer Gesellschaft zu erscheinen, daß ich nicht widerstehen kann; nur muß es in einer Form geschehen, die dem Publicum keinen Zweifel darüber läßt, daß Sie der eigentliche Herausgeber sind; ich habe darüber nachgedacht und bin z.~B. auf folgende Titel-Form gekommen: „\Name{Riemann's} gesammelte mathematische Werke. In Verbindung mit R. \Name{Dedekind} herausgegeben von H. \Name{Weber}“ oder: „R. g. m. W. Herausgegeben von H. \Name{Weber} unter Mitwirkung von R. \Name{Dedekind.}“ Vielleicht wird es Ihnen gelingen, eine Form zu finden, die das wirkliche Verhältniß noch besser trifft. Es wird ferner in der Ordnung sein, \NFolio{N}{484}daß Sie die Vorrede allein unterzeichnen. Finden Sie aber bei näherer Überlegung, daß mein Miterscheinen doch einige formelle Schwierigkeiten mit sich bringt (was wird z.~B. Teubner dazu sagen?), so lassen Sie uns zu unserer alten Verabredung zurückkehren, und seien Sie überzeugt, daß die freundschaftliche Gesinnung, aus welcher Ihr Antrag hervorgegangen ist, mich herzlich erfreut und meine Ansprüche vollauf befriedigt hat.

Da ich die Vorrede erwähnt habe, so möchte ich Sie fragen, ob Sie beabsichtigen, mit einigen Worten auch die Geschichte dieser Herausgabe mitzutheilen? es würde dann namentlich \Name{Clebsch} zu nennen sein, der die Sache wirklich mit großem Eifer ergriff, wiewohl ich glaube, daß er den Nachlaß nicht mit solcher großen Sorgfalt durchforscht haben würde, wie Sie es gethan haben.

Dies bringt mich zunächst auf Ihre Frage über den Titel der Biographie; ich bin der Meinung, daß er einfach so lauten möge: „\Name{Bernhard Riemann's} Lebenslauf“ ohne irgend einen Zusatz, und ich würde wünschen, daß Sie in Ihrer Vorrede ganz kurz ungefähr Folgendes bemerkten: „Die biographische Skizze ist auf meinen Wunsch von R. \Name{Dedekind} verfaßt, hauptsächlich nach Mittheilungen der \Name{Riemann'schen} Familie.“ Hierzu bewegt mich Folgendes: ich habe mich einige Male in der dritten Person eingeführt, weil ich ein unbestimmtes Gefühl hatte und auch noch habe, daß das „ich“ oder „mir“ oder „in meiner Gesellschaft“ etwas den sonst ruhigen Ton Störendes für den Leser haben würde, was ich vermeiden wollte. Als \Name{Henle} mein Manuscript in Göttingen gelesen hatte, fragte er sogleich: „Wollen Sie sich in der Überschrift als Verfasser nennen? das geht nicht, wenn Sie von sich in der dritten Person sprechen.“ Das war auch ganz meine Meinung, und ich fragte ihn nur noch, wofür er sich lieber entscheiden würde: dritte Person mit Nennung des Verfassers an einer ganz entfernten Stelle, nämlich in der Vorrede~--- oder erste Person mit Nennung des Verfassers in der Überschrift selbst~--- worauf er sich sofort für die erstere Art erklärte; und mir scheint es ebenfalls so besser zu sein. Mich ganz wegzulassen aus der Erzählung, wäre geradezu unnatürlich; sollte ich mich aber in erster Person einführen, so würde dem Leser wieder auffallen, daß ich z.~B. gar nicht erwähne, wie ich \Name{Riemann} kennen gelernt habe, und Anderes; und ich möchte gern alles Störende vermeiden.~\ldots{}

\NFolio{N}{485}\LDate{Braunschweig, 8. November 1878.}

\ldots\ Dein Apostelthum für die Stetigkeit und Irrationalität freut mich; die Verbindung mit der Darstellung von \Name{Heine} (oder vielmehr \Name{Cantor}) habe ich am Schluß von \Sec{8}{\S.~6} auch empfohlen; die Abkürzung, die man dadurch erreicht, ist aber nicht beträchtlich, und ich glaube jetzt sogar, daß für Schüler, die von Grenzwerthen veränderlicher Größen noch Nichts wissen, meine Definition der Summe, Differenz u.~s.~w. leichter zu begreifen ist und bei gehörigem Vortrage überhaupt gar keine Schwierigkeit darbietet. Ich bin in der That so optimistisch zu glauben, daß auch auf den Gymnasien die Arithmetik streng gelehrt werden kann; denn bisher giebt der betreffende Unterricht eigentlich nur ein ausgezeichnetes Beispiel davon, mit welcher Leichtigkeit man die Schüler betrügen kann, sobald man den Muth hat, auf den Gebrauch der Logik zu verzichten. Ein herrliches Bildungsmittel, um die geistigen Fähigkeiten der Jugend zu entwickeln, diese Arithmetik, wie sie gelehrt wird! \Name{Fick} hat neulich eine Lanze für die Realschulen gebrochen, aber über den Werth des mathematischen Gymnasialunterrichts denke ich anders als er, und vielleicht schreibe ich nächstens mal darüber.~\ldots{}

\LDate{Braunschweig, 19. November 1878.}

\ldots\ Es freut mich sehr, daß das Thema des Arithmetik-Unterrichts auf Gymnasien Dich so sehr interessirt, und ich glaube, daß wir bei mündlicher Unterhaltung darüber uns einigen werden. Das Buch von \Name{Schröder} kenne ich genau; es ist nicht für die Schüler, sondern für den Lehrer bestimmt; es soll kein Lehrbuch sein. Es enthält sehr viel Gutes, aber auch viel Überflüssiges. Ich will den Köpfen der Schüler gewiß nicht mehr zumuthen, sondern weniger. Von Stetigkeit braucht gar nicht die Rede zu sein; aber die Schüler müssen einen deutlichen Überblick über das Gebiet der Zahlen, zunächst der rationalen Zahlen gewinnen; die Unterscheidung nach Größer und Kleiner (durch Subtraction) muß ihnen in Fleisch und Blut übergehen. Dann sind sie vollkommen vorbereitet für das Irrationale. Und hier sind wir, wenn ich Deinen Brief richtig verstehe, vielleicht verschiedener Meinung. Du schreibst: „Ich kann dann auch nichts Falsches darin sehen, wenn man z.~B. sagt $\sqrt 2$ suchen heißt \NFolio{N}{486}eine Zahl suchen, deren Quadrat sich von 2 so wenig unterscheidet als vorgeschrieben ist, und daß $\sqrt 2\cdot\sqrt 3=\sqrt 6$ ist, ist dann auch bewiesen“. Erstens gefällt mir hieran nicht recht, daß mehr die Operation, als das Resultat der Operation definirt wird; ich mag es lieber, wenn z.~B. die Summe als eine durch die Summanden vollständig bestimmte Zahl definirt wird, als wenn das Addiren erklärt wird; dies schon bei den rationalen Zahlen. Nun aber denke Dir genau einen Schüler, der die rationale Arithmetik gut begriffen hat, und dem eben vom Lehrer in aller Strenge bewiesen ist: $\sqrt 2$, $\sqrt 3$, $\sqrt 6$ existiren nicht; wird er nicht verwirrt werden müssen, wenn nun doch von $\sqrt 2$ die Rede ist, zwar nicht von $\sqrt 2$ selbst, sondern nur von dem Suchen der $\sqrt 2$? Er hat ferner in der rationalen Arithmetik gelernt, mit dem Worte Product eine ganz bestimmte Vorstellung zu verbinden; kann er nun das Zeichen $\sqrt 2\cdot\sqrt 3$ verstehen? Mir scheint es, er wird viel leichter das Phänomen eines „Schnittes“ begreifen, bei welchem die ihm wohlbekannten rationalen Zahlen sämmtlich in so entschiedener Weise darauf angesehen werden, ob sie in die eine oder die andere Klasse fallen; einige Beispiele werden das Wesen dieser Erscheinung ihm vollständig deutlich machen; die Schärfe dieses Begriffes ist wohlthätig für sein Denken, und er wird sich auch nicht sehr dagegen sträuben, wenn diese Erscheinung zur Einführung neuer \emph{Zahlen} benutzt wird: soviel Schnitte, soviel Zahlen. Auch die Definitionen der Summen, Differenzen u.~s.~w. der neuen Zahlen sind sehr einfach herzustellen. Du willst doch auch, daß die Schüler mit $\sqrt 2$, $\sqrt 3$ u.~s.~w. umgehen lernen; willst Du nun, daß sie darin immer nur Symbole für Näherungsrechnungen sehen? oder hältst Du es nicht auch für besser, daß sie darin Symbole für neue, mit den alten ganz gleichberechtigte \emph{Zahlen} sehen? welche von beiden Vorstellungen wird das genauere, schärfere Denken befördern, den Geist besser üben? Doch es ist zu schwer, sich hierüber schriftlich zu einigen.

Du fragst auch nach meiner Untersuchung über den Uranfang der Arithmetik: „Was sind und was sollen die Zahlen?“ Sie ruht und ich zweifle, ob ich sie je publiciren werde; sie ist auch nur in rohem Entwurfe aufgeschrieben, mit dem Motto: „Was beweisbar ist, soll in der Wissenschaft nicht ohne Beweis geglaubt werden.“ Die Hauptsache ist die Unterscheidung \Example{97}des Zählbaren vom Unzählbaren, und der Begriff der Anzahl, und die Begründung der sog. vollständigen Induction.~\ldots{}

\NFolio{N}{487}\LDate{19. 1. 80.}

\ldots\ Aber die Theorie der \emph{ganzen} Functionen $\omega$, die Definition von $\Delta(\Omega)$ und vieles Andere macht große Weitläufigkeiten, wie ich glaube, und wenn dies auch nicht wäre, so würde eine solche schattenhafte Behandlung des Wesen-Körpers $\Omega$\Fn{Wenn eine irreductibele \emph{Function} $f(t)=t^n+a_1t^{n-1}+\cdots+a_n$ mit Coefficienten $a$ gegeben ist, die rationale Functionen von $z$ sind, so kann man ein System $\Omega$ von Wesen (Functionen) $\omega$ erschaffen, deren jedes durch $n$ rationale Functionen $x_0,x_1,\ldots x_{n-1}$ völlig bestimmt ist. \ldots\ Man kann der Einfachheit halber festsetzen, daß unter $\omega$ die Function $x_0$ selbst verstanden werden soll, wenn alle folgenden $x_1,x_2\ldots$ identisch verschwinden; versteht man dann unter $\vartheta$ das Wesen, welches dem $x_1=1$, $x_0=x_2=\cdot\cdot=x_{n-1}=0$ entspricht, dann ist schon in aller Strenge $\omega=x_0+x_1\vartheta+x_2\vartheta^2+\cdot\cdot x_{n-1}\vartheta^{n-1}$ zufolge dieser Definitionen.} jeden anderen, als mich (und Dich?), im höchsten Grade zurückschrecken, und er würde auch durch die nachträgliche Beseelung dieser Schattenwesen $\omega$ nicht mehr zu versöhnen sein; ich für mein Theil habe aber gegen diese Auffassung an sich gar nichts einzuwenden als die Weitläufigkeit, und ich muß Dir sogar gestehen, daß die furchtbare Abgeschlossenheit, in welcher der Körper $\Omega$ so erscheint, und die vollständige starre Bestimmtheit jedes einzelnen in ihm enthaltenen Wesen-Individuum $\omega$ mir sehr wohl gefällt; und schön ist es doch, wenn diese Welt durch einen Zauberschlag plötzlich zum Zahlen-Leben erweckt wird! Ich habe aber gar nichts dagegen, wenn Du mich ordentlich auslachst wegen meiner Begeisterung.

Will man nun also in diesen Hades nicht mit hinabsteigen, sondern stets in der Sonnenhelle des Zahlenlebens bleiben (--- so sehr haben wir uns schon an die \emph{complexen} Zahlen \emph{gewöhnt}, daß wir als Sonnenhelle empfinden, was unseren Vorfahren als nächtliches Dunkel erschien ---), so kann man, um auch die Conjugirten genießen zu dürfen, wohl so verfahren, daß man Anfangs nur ein beliebig kleines Stück der $z$-Ebene betrachtet, über welchem die Blätter der \Name{Riemann'schen} Fläche sämmtlich von einander gesondert verlaufen, und lediglich \emph{für dieses Stück} die Functionen $\omega$ untersucht; nimmt man für $\vartheta$ ein beliebiges, aber bestimmtes dieser $n$ Blätter, so erhält man einen \emph{bestimmten} zugehörigen Functionenkörper $\Omega$, in welchem jede Function $\omega$ \emph{einwerthig} ist; jede Beziehung zwischen den in ihm enthaltenen Functionen $\omega$, die sich durch rationale Gleichungen \NFolio{N}{488}ausdrücken läßt, kommt schon in diesem Stück zur Geltung, und später wird sich zeigen, daß alle Erscheinungen, die in der fernsten Ferne auftreten, schon durch die Erscheinungen innerhalb dieses kleinen Stückes vollständig „bestimmt und entschieden“ sind.~\ldots{}

\LDate{30. 10. 1880.}

\ldots\ Ich benutze die Gelegenheit, um Dir nochmals meinen innigsten Dank für die ganze, beinahe zweijährige Arbeit zu sagen, von der Du so unendlich viel Mühe gehabt hast, und an der Theil zu nehmen mir die größte Freude und eine bedeutende Bereicherung an Wissen gebracht hat; es ist ein ganz besonderes schönes Gefühl, sich so bei der Erforschung der Wahrheit zu begegnen, was \Name{Pascal} in seinem ersten Brief an \Name{Fermat} so trefflich ausdrückt: Car je voudrais désormais vous ouvrir mon cœur, s'il se pouvait, tant j'ai de joie de voir notre rencontre. Je vois bien que la vérité est la même à Toulouse et à Paris. Oft habe ich an diese Stelle denken müssen bei den Fortschritten unserer Arbeit, die nach mancherlei Oscillationen doch immer mehr den Charakter innerer Nothwendigkeit angenommen haben. Es soll mich nun auch herzlich freuen, wenn die Sache einigen Beifall finden wird, worauf ich aber vorläufig nicht allzu sehr baue, weil die langweiligen Moduln gewiß manchen zurückschrecken werden.~\ldots{}

\LDate{Braunschweig, 24. Januar 1888.}

\ldots\ Daß Du solches Interesse an meiner Zahlen-Schrift nimmst, erfreut mich sehr; es werden sehr Wenige sein, die das thun. \Name{Cantor} hat mich darauf aufmerksam gemacht, daß er den Unterschied zwischen dem Endlichen und Unendlichen schon 1877 (\Name{Crelle} Bd. 84, S.~242) hervorgehoben habe, daß er aber keine Reclamation wegen Priorität beabsichtige. Darüber ließe sich Vieles sagen; in gewissem Sinne hat er ja Recht, und doch bezweifelte er 1882 die Möglichkeit einer einfachen Definition und war sehr überrascht, als ich ihm, durch seinen Zweifel veranlaßt, und auf seinen Wunsch die meinige mittheilte; man besitzt bisweilen Etwas, ohne dessen Werth und Bedeutung gehörig zu würdigen. Zu einem Prioritätsstreit habe ich aber auch nicht die geringste Lust.~--- Deine Bemerkungen und Vorschläge habe ich wiederholt durchgelesen und durchdacht; ob aber durch sie eine wesentliche Vereinfachung und Abkürzung erzielt würde, läßt sich \NFolio{N}{489}schwer beurtheilen, ehe man nicht das Neue in vollständiger Ausführung vor sich sieht. Außerdem muß ich Dir gestehen, daß ich bis jetzt immer noch die Ordinalzahl, nicht die Cardinalzahl (Anzahl) als den ursprünglichen Zahlbegriff ansehe. Ich hätte vielleicht besser gethan, diese Namen (Ordinal, Cardinal) in meiner Schrift gar nicht zu erwähnen, da sie in der gewöhnlichen Grammatik in anderem Sinne gebraucht werden. Meine Ordinalzahlen, die abstracten Elemente des geordneten einfach unendlichen Systems, haben natürlich gar Nichts zu thun mit der adjectivischen Form der in der Grammatik \emph{sogenannten} Ordinalzahlen, aus welcher Form etwa ein Grund für die begriffliche Priorität der Cardinalzahlen (Anzahlen) hergenommen werden könnte; diese adjectivische Form wird auch gebraucht, wo von einer Anordnung (also von \emph{meinen} Ordinalzahlen) gar keine Rede ist, z.~B. wenn man von dem \emph{fünften} Theile einer Strecke spricht. Die Cardinalzahl (Anzahl) halte ich nur für eine \emph{Anwendung} der Ordinalzahl, und auch in unserem ἀριθμητίζειν gelangt man zum Begriff fünf nur durch den Begriff vier. Will man aber Deinen Weg einschlagen~--- und ich würde sehr empfehlen, ihn einmal ganz durchzuführen~---, so möchte ich doch rathen, unter der Zahl (Anzahl, Cardinalzahl) lieber nicht die \emph{Classe} (das System aller einander ähnlichen endlichen Systeme) selbst zu verstehen, sondern etwas \emph{Neues} (dieser Classe Entsprechendes), was der Geist \emph{erschafft}. Wir sind göttlichen Geschlechtes und besitzen ohne jeden Zweifel schöpferische Kraft nicht blos in materiellen Dingen (Eisenbahnen, Telegraphen), sondern ganz besonders in geistigen Dingen. Es ist dies ganz dieselbe Frage, von der Du am Schlusse Deines Briefes bezüglich meiner Irrational-Theorie sprichst, wo Du sagst, die Irrationalzahl sei überhaupt Nichts anderes als der Schnitt selbst, während ich es vorziehe, etwas \emph{Neues} (vom Schnitte Verschiedenes) zu erschaffen, was dem Schnitte entspricht, und wovon ich sage, daß \emph{es den} Schnitt hervorbringe, erzeuge. Wir haben das Recht, uns eine solche Schöpfungskraft zuzusprechen, und außerdem ist es der Gleichartigkeit aller Zahlen wegen viel zweckmäßiger, so zu verfahren. Die rationalen Zahlen erzeugen doch auch Schnitte, aber ich werde die rationale Zahl gewiß nicht für identisch ausgeben mit dem von ihr erzeugten Schnitte; und auch nach Einführung der irrationalen Zahlen wird man von Schnitt-Erscheinungen oft mit solchen Ausdrücken sprechen, ihnen solche Attribute zuerkennen, die auf die entsprechenden Zahlen selbst angewendet gar \NFolio{N}{490}seltsam klingen würden. Etwas ganz Ähnliches gilt auch von der Definition der Cardinalzahl (Anzahl) als \emph{Classe}; man wird Vieles von der Classe sagen (z.~B. daß sie ein System von \emph{unendlich vielen} Elementen, nämlich \emph{allen} ähnlichen Systemen ist), was man der Zahl selbst doch gewiß höchst ungern (als Schwergewicht) anhängen würde; denkt irgend Jemand daran, oder wird er es nicht gern bald vergessen, daß die Zahl vier ein System von unendlich vielen Elementen \emph{ist}? (Daß aber die Zahl 4 das Kind der Zahl 3 und die Mutter der Zahl 5 ist, wird Jedem stets gegenwärtig bleiben). Aus demselben Grunde habe ich auch \Name{Kummer's} \emph{Schöpfung} der Idealzahlen stets für durchaus berechtigt gehalten, wenn sie nur mit Strenge durchgeführt wird. Ob ferner die Zeichensprache ausreicht, um alle neu zu schaffenden Individuen einzeln zu bezeichnen, fällt nicht ins Gewicht; sie reicht immer dazu aus, um die in irgend einer (begrenzten) Untersuchung auftretenden Individuen zu bezeichnen.~\ldots{}

\EdStart \Ours{Dedekind hat die Grundlagen auch einem Studenten und einem Lehrer erklärt. Mit zweiundachtzig Jahren zeigte er Lachmann, wie durch Zahlenpaare aus den natürlichen Zahlen die ganzen entstehen. Dem Hamburger Oberlehrer Keferstein schrieb er, wozu die Theorie der Ketten nötig war: um das} „System $S$ von fremden, alle Ordnung störenden Eindringlingen zu reinigen und auf $N$ zu beschränken“. „Dies war einer der schwierigsten Punkte meiner Analyse, und seine Überwindung hat ein langes Nachdenken erfordert.“\EdEnd

\clearpage\bookmark[dest=Dedekind-Zahlen-de-41,level=1]{Elliptische Modulfunktionen}\setcounter{footnote}{0}
\PaperStart{41}{2}{Schreiben an Borchardt über die Theorie der elliptischen Modulfunktionen (1877)}{1}
\NFolio{M}{265}\WTitle{}{}{Schreiben an Herrn Borchardt über die Theorie der elliptischen Modul-Functionen.}{(Von Herrn R.~Dedekind in Braunschweig.)}

Sie haben mich aufgefordert, eine etwas ausführlichere Darstellung der Untersuchungen auszuarbeiten, von welchen ich, durch das Erscheinen der Abhandlung von \Name{Fuchs}\Fn{Im ersten Hefte dieses Bandes S.~13.} veranlasst, mir neulich erlaubt habe Ihnen eine kurze Uebersicht mitzutheilen; indem ich Ihrer Einladung hiermit Folge leiste, beschränke ich mich im Wesentlichen auf den Theil dieser Untersuchungen, welcher mit der eben genannten Abhandlung zusammenhängt, und ich bitte Sie auch, die Uebergehung einiger Nebenpunkte entschuldigen zu wollen, da es mir im Augenblick an Zeit fehlt, alle Einzelheiten auszuführen. Die in Rede stehenden Untersuchungen habe ich schon vor einer Reihe von Jahren angestellt, als ich erkannte, dass die Bestimmung der Anzahl der Idealclassen in kubischen Körpern (d.~h. in Gebieten von Zahlen, welche aus Wurzeln von Gleichungen dritten Grades gebildet sind) innig zusammenhängt mit der Theorie der \Example{79}singulären Moduln der elliptischen Functionen, für welche die \Example{16}complexe Multiplication stattfindet. Bei meinen Versuchen, tiefer in diese mir unentbehrliche Theorie einzudringen und mir einen einfachen Weg zu den ausgezeichnet schönen Resultaten von \Name{Kronecker} zu bahnen, die leider noch immer so schwer zugänglich sind, erkannte ich sogleich die fundamentale Wichtigkeit des Punktes, auf welchen auch \Name{Hermite} neulich in einer Anmerkung zu der Abhandlung von \Name{Fuchs} (Seite 29) aufmerksam gemacht hat, und welcher in der That zur Grundlage für meine Theorie geworden ist. Es handelt sich um Folgendes. Bedeutet
\[
\omega=\frac{K'i}{K}
\]
das \Example{69}Periodenverhältniss der elliptischen Functionen ($=Hi$ nach der Bezeichnung von \Name{Fuchs}), so ist das Quadrat $k=\varkappa^2$ des Integralmoduls $\varkappa$ eine \Example{24}einwerthige Function von $\omega$, welche \Name{Hermite} mit $\varphi(\omega)^8$ bezeichnet, und aus \NFolio{M}{266}der Transformation erster Ordnung folgt leicht, dass $k$ unverändert bleibt, wenn $\omega$ durch
\[
\omega_1=\frac{\gamma+\delta\omega}{\alpha+\beta\omega}
\]
ersetzt wird, wo $\alpha$, $\beta$, $\gamma$, $\delta$ vier ganze rationale Zahlen bedeuten, welche der Bedingung
\[
\alpha\delta-\beta\gamma=1
\]
genügen, und von denen $\beta$, $\gamma$ gerade sind. Der zu beweisende Satz besteht nun darin, dass ausser diesen Zahlen $\omega_1$ keine andere existirt, welche denselben Werth $k=\varphi(\omega)^8=\varphi(\omega_1)^8$ hervorbringt. Bevor ich zur Darstellung meiner Theorie übergehe, will ich zunächst zeigen, dass dieser Satz sich auch aus der gewöhnlichen Theorie der elliptischen Functionen ohne Schwierigkeit ableiten lässt.

Bedeutet $\omega$ eine complexe Grösse mit positiv-imaginärem Bestandtheil, ferner $z$ eine willkürliche Variable, und bedient man sich der folgenden Bezeichnungen
\begin{align*}
1^z&=e^{2\pi iz},\\
\vartheta(z,\omega)&=\sum 1^{s^2\frac{\omega}{2}+s(z-\frac12)},\\
\vartheta_1(z,\omega)&=\sum 1^{(s+\frac12)^2\frac{\omega}{2}+(s+\frac12)(z-\frac12)},\\
\vartheta_2(z,\omega)&=\sum 1^{(s+\frac12)^2\frac{\omega}{2}+(s+\frac12)z},\\
\vartheta_3(z,\omega)&=\sum 1^{s^2\frac{\omega}{2}+sz},
\end{align*}
wo $s$ alle ganzen Zahlen von $-\infty$ bis $+\infty$ durchläuft, ferner
\[
\sqrt{\varkappa}=\frac{\vartheta_2(0,\omega)}{\vartheta_3(0,\omega)}=\varphi(\omega)^2;\quad
\sqrt{\varkappa'}=\frac{\vartheta(0,\omega)}{\vartheta_3(0,\omega)}=\psi(\omega)^2,
\]
so ist
\[
\varkappa^2+\varkappa'^2=1,
\]
und man kann
\begin{align*}
\sqrt{x}&=\frac{1}{\sqrt{\varkappa}}\,\frac{\vartheta_1(z,\omega)}{\vartheta(z,\omega)}=\operatorname{sin\,am}(2Kz,\varkappa),\\
\sqrt{1-x}&=\frac{\sqrt{\varkappa'}}{\sqrt{\varkappa}}\,\frac{\vartheta_2(z,\omega)}{\vartheta(z,\omega)}=\operatorname{cos\,am}(2Kz,\varkappa),\\
\sqrt{1-\varkappa^2x}&=\sqrt{\varkappa'}\,\frac{\vartheta_3(z,\omega)}{\vartheta(z,\omega)}=\varDelta\operatorname{am}(2Kz,\varkappa),\\
\frac{d\sqrt{x}}{dz}&=2K\sqrt{1-x}\,\sqrt{1-\varkappa^2x}
\end{align*}
\NFolio{M}{267}setzen, wo
\[
2K=\frac{\vartheta_3(0,\omega)\,\vartheta_1'(0,\omega)}{\vartheta(0,\omega)\,\vartheta_2(0,\omega)}=\pi\vartheta_3(0,\omega)^2
\]
ist. Wenn nun die Grösse $\omega_1$ ebenfalls einen positiv-imaginären Bestandtheil hat und denselben Werth
\[
\frac{\vartheta_2(0,\omega_1)^4}{\vartheta_3(0,\omega_1)^4}=\varkappa_1^2=\varkappa^2=k
\]
hervorbringt, wie $\omega$, so setze man
\[
2K_1=\pi\vartheta_3(0,\omega_1)^2
\]
und führe eine neue Variable $z_1$ durch die Gleichung
\[
K_1z_1=Kz
\]
ein; wenn ferner mit $\sqrt{x_1}$, $\sqrt{1-x_1}$, $\sqrt{1-kx_1}$ die Grössen bezeichnet werden, welche ebenso von $z_1$, $\omega_1$ abhängen, wie $\sqrt{x}$, $\sqrt{1-x}$, $\sqrt{1-kx}$ von $z$, $\omega$, so ergiebt sich
\[
\frac{d\sqrt{x}}{\sqrt{1-x}\,\sqrt{1-kx}}=\frac{d\sqrt{x_1}}{\sqrt{1-x_1}\,\sqrt{1-kx_1}},
\]
und hieraus durch Integration
\[
\sqrt{x}\,\sqrt{1-x_1}\,\sqrt{1-kx_1}-\sqrt{x_1}\,\sqrt{1-x}\,\sqrt{1-kx}=C(1-kxx_1);
\]
die Constante $C$ muss aber gleich Null sein, weil für $z=0$ auch $z_1=0$ ist, also $\sqrt{x}$ und $\sqrt{x_1}$ gleichzeitig verschwinden. Hieraus folgt, dass identisch $x=x_1$ ist (ja sogar $\sqrt{x}=\sqrt{x_1}$, $\sqrt{1-x}=\sqrt{1-x_1}$, $\sqrt{1-kx}=\sqrt{1-kx_1}$); mithin wird jede der vier Functionen
\[
\vartheta(z,\omega),\quad\vartheta_1(z,\omega),\quad\vartheta_2(z,\omega),\quad\vartheta_3(z,\omega)
\]
stets und nur dann verschwinden, wenn die entsprechende der vier Functionen
\[
\vartheta(z_1,\omega_1),\quad\vartheta_1(z_1,\omega_1),\quad\vartheta_2(z_1,\omega_1),\quad\vartheta_3(z_1,\omega_1)
\]
verschwindet. Die Function $\vartheta_1(z,\omega)$ verschwindet aber für alle Werthe $z=r+s\omega$ und nur\Fn{Dies folgt aus der Darstellung von $\vartheta_1(z,\omega)$ als unendliches Product, oder auch aus dem Satze $\displaystyle\int d\log\vartheta_1(z,\omega)=2\pi i$, wo die Integration durch die Begrenzung eines elementaren Parallelogramms erstreckt ist.} für diese, wo $r$, $s$ willkürliche ganze Zahlen bedeuten; setzt man daher
\[
\begin{array}{@{}l@{\quad}l@{\quad}l@{}}
z_1=1,&\text{so wird}&z=\dfrac{K_1}{K}\phantom{\omega_1}=\alpha+\beta\omega,\\[2.5ex]
z_1=\omega_1,&\text{so wird}&z=\dfrac{K_1}{K}\omega_1=\gamma+\delta\omega,
\end{array}
\]
\NFolio{M}{268}wo $\alpha$, $\beta$, $\gamma$, $\delta$ ganze rationale Zahlen bedeuten; mithin ist
\[
\tag*{(1.)}\omega_1=\frac{\gamma+\delta\omega}{\alpha+\beta\omega},\quad(\alpha+\beta\omega)z_1=z.
\]
Setzt man umgekehrt
\[
\begin{array}{@{}l@{\quad}l@{\quad}l@{}}
z=1,&\text{so wird}&z_1=\alpha_1+\beta_1\omega_1,\\[.6ex]
z=\omega,&\text{so wird}&z_1=\gamma_1+\delta_1\omega_1,
\end{array}
\]
wo $\alpha_1$, $\beta_1$, $\gamma_1$, $\delta_1$ ebenfalls ganze Zahlen bedeuten; es wird daher
\begin{align*}
(\alpha+\beta\omega)\alpha_1+(\gamma+\delta\omega)\beta_1&=1,\\
(\alpha+\beta\omega)\gamma_1+(\gamma+\delta\omega)\delta_1&=\omega,
\end{align*}
woraus, weil $\omega$ nicht reell ist,
\begin{align*}
\alpha\alpha_1+\gamma\beta_1&=1,&\beta\alpha_1+\delta\beta_1&=0,\\
\alpha\gamma_1+\gamma\delta_1&=0,&\beta\gamma_1+\delta\delta_1&=1,
\end{align*}
also
\[
(\alpha\delta-\beta\gamma)(\alpha_1\delta_1-\beta_1\gamma_1)=1,
\]
mithin
\[
\alpha\delta-\beta\gamma=\alpha_1\delta_1-\beta_1\gamma_1=\pm1
\]
folgt.\Fn{Dies ist nur ein specieller Fall eines allgemeinen Satzes aus der Theorie der Zahlensysteme, welche ich \emph{endliche Moduln} genannt habe.} Hierin darf aber zufolge (1.)\ nur das obere Zeichen genommen werden, weil der Coefficient von $i$ in beiden Grössen $\omega$ und $\omega_1$ dasselbe (positive) Vorzeichen hat; also ist
\[
\tag*{(2.)}\alpha\delta-\beta\gamma=+1.
\]
Da ferner die Werthe von $z_1$, für welche $\vartheta(z_1,\omega_1)$ verschwindet, mit den Werthen $r+(s+\frac12)\omega_1$ zusammen fallen, so wird gleichzeitig
\[
z=\frac{\omega}{2},\quad z_1=r+(s+\tfrac12)\omega_1;
\]
mithin ist zufolge (1.)
\begin{gather*}
(\alpha+\beta\omega)r+(\gamma+\delta\omega)(s+\tfrac12)=\frac{\omega}{2},\\
\alpha r+\gamma(s+\tfrac12)=0,
\end{gather*}
also
\[
\tag*{(3.)}\gamma\equiv0\Mod{2}.
\]
Auf dieselbe Weise ergiebt sich aus dem gleichzeitigen Verschwinden der Functionen $\vartheta_2(z,\omega)$, $\vartheta_2(z_1,\omega_1)$ für $z=\frac12$ auch
\[
\tag*{(4.)}\beta\equiv0\Mod{2},
\]
womit der in Rede stehende Satz vollständig bewiesen ist.

\NFolio{M}{269}Dieser Beweis beruht offenbar darauf, dass die elliptischen Functionen $\operatorname{sin\,am}(u,\varkappa)$, $\operatorname{cos\,am}(u,\varkappa)$, $\varDelta\operatorname{am}(u,\varkappa)$ einwerthige Functionen auch von $k=\varkappa^2$ sind. Der Satz selbst reizte mich aber bald, den Zusammenhang zwischen den Grössen $\omega$, $k$, $K$ ganz unabhängig von der Theorie der elliptischen Functionen zu erforschen, und in diesem Streben bestärkte mich eine Bemerkung von \Name{Hermite}, welcher an einer Stelle seiner kurzen Uebersicht über die Theorie der elliptischen Functionen hervorhebt, dass noch kein anderer Weg zu diesen \Example{65}Modul-Functionen führe, als der, welchen die Gründer der Theorie der elliptischen Functionen eingeschlagen haben. Ich erlaube mir nun, Ihnen meine damals entstandene Theorie in ihren Grundzügen zu entwickeln; die Anwendung auf die Theorie der singulären Moduln, derentwegen die ganze Untersuchung angestellt ist, darf ich Ihnen vielleicht ein anderes Mal vorlegen.

\ParTitle{1}{\OwnSec{1}Aequivalente Zahlen.}

Zwei Zahlen $\omega$, $\omega_1$ sollen im Folgenden \Example{8}\emph{aequivalent} heissen, wenn es vier ganze (rationale) Zahlen $\alpha$, $\beta$, $\gamma$, $\delta$ giebt, welche den beiden Bedingungen
\[
\omega_1=\frac{\gamma+\delta\omega}{\alpha+\beta\omega},\quad\alpha\delta-\beta\gamma=1
\]
genügen; offenbar ist die hierdurch ausgedrückte Beziehung zwischen $\omega$, $\omega_1$ eine gegenseitige, da zugleich die vier Zahlen $\delta$, $-\beta$, $-\gamma$, $\alpha$ den Bedingungen
\[
\omega=\frac{(-\gamma)+\alpha\omega_1}{\delta+(-\beta)\omega_1},\quad\delta\alpha-(-\beta)(-\gamma)=1
\]
genügen. Ist nun $\omega_2$ ebenfalls aequivalent mit $\omega$, giebt es also vier ganze Zahlen $\alpha_1$, $\beta_1$, $\gamma_1$, $\delta_1$, welche den Bedingungen
\[
\omega=\frac{\gamma_1+\delta_1\omega_2}{\alpha_1+\beta_1\omega_2},\quad\alpha_1\delta_1-\beta_1\gamma_1=1
\]
genügen, so setze man in üblicher Weise
\[
\begin{pmatrix}\alpha,\,\beta\\\gamma,\,\delta\end{pmatrix}
\begin{pmatrix}\alpha_1,\,\beta_1\\\gamma_1,\,\delta_1\end{pmatrix}
=\begin{pmatrix}\alpha',\,\beta'\\\gamma',\,\delta'\end{pmatrix},
\]
d.~h.
\begin{align*}
\alpha'&=\alpha\alpha_1+\beta\gamma_1,&\beta'&=\alpha\beta_1+\beta\delta_1,\\
\gamma'&=\gamma\alpha_1+\delta\gamma_1,&\delta'&=\gamma\beta_1+\delta\delta_1;
\end{align*}
da diese Zahlen $\alpha'$, $\beta'$, $\gamma'$, $\delta'$ den beiden Bedingungen
\[
\omega_1=\frac{\gamma'+\delta'\omega_2}{\alpha'+\beta'\omega_2},\quad\alpha'\delta'-\beta'\gamma'=1
\]
\NFolio{M}{270}genügen, so folgt, dass je zwei mit einer und derselben Zahl $\omega$ aequivalente Zahlen $\omega_1$, $\omega_2$ auch mit einander aequivalent sind. Aus diesem Grunde wird man das gesammte Zahlengebiet in \emph{Classen} eintheilen können, indem man je zwei Zahlen in dieselbe oder in zwei verschiedene Classen aufnimmt, je nachdem sie aequivalent sind oder nicht. Jede Zahl $\omega$ kann als \emph{Repraesentant} derjenigen Classe angesehen werden, welche aus allen mit $\omega$ aequivalenten Zahlen besteht.

Nennt man die reellen Zahlen $x$, $y$ die Coordinaten, und zwar $x$ die Abscisse, $y$ die Ordinate der aus ihnen gebildeten complexen Zahl $\omega=x+yi$, so ergiebt sich leicht, dass die Ordinaten von je zwei aequivalenten Zahlen $\omega$, $\omega_1$ dasselbe Vorzeichen haben, oder beide verschwinden. Wir werden im Folgenden das Gebiet $S$ derjenigen Zahlen $\omega$ betrachten, deren Ordinaten \emph{positiv} sind, und ausserdem nur noch die \emph{rationalen} reellen Zahlen, welche letzteren offenbar eine einzige Classe $R$ bilden, weil sie sämmtlich mit der Zahl $0$ aequivalent sind; es wird sich zeigen, dass diese Classe $R$, welche zugleich die Zahl $\infty$ enthält, als die vollständige \Example{10}\emph{Begrenzung} des Gebietes $S$ anzusehen ist.

\ParTitle{2}{\OwnSec{2}Vollständiges Repraesentanten-System.}

Es kommt nun darauf an, ein \Example{76}vollständiges System von Repraesentanten $\omega_0$ aller Classen aufzustellen, aus welchen das Gebiet $S$ besteht, in der Weise, dass jede Zahl $\omega$ dieses Gebietes mit einem, und im Allgemeinen auch nur mit einem dieser Repraesentanten $\omega_0$ aequivalent ist. Dies geschieht durch den folgenden Satz, in welchem das Zeichen $N(x+yi)$ die Norm $(x^2+y^2)$ der complexen Zahl $x+yi$ bedeutet:

\emph{In jeder Classe des Gebietes $S$ einschl.\ $R$ giebt es einen, und im Allgemeinen auch nur einen Repraesentanten $\omega_0$, welcher den drei Bedingungen}
\begin{gather*}
\tag*{(1.)}N(\omega_0-1)\geqq N(\omega_0),\\
\tag*{(2.)}N(\omega_0+1)\geqq N(\omega_0),\\
\tag*{(3.)}N(\omega_0)\geqq1
\end{gather*}
\emph{genügt.}

Der Beweis kann mit denselben Mitteln geführt werden, durch welche in der Theorie der binären quadratischen Formen von negativer Determinante bewiesen wird, dass jede solche Form einer, und im Allgemeinen auch nur einer \emph{reducirten} Form aequivalent ist. Ich will mich hier begnügen, den ersten Theil des Satzes durch die folgende Betrachtung zu erledigen. Ist
\NFolio{M}{271}$\omega$ eine bestimmte Zahl des Gebietes $S$, so giebt es, weil $\omega$ nicht reell ist, unter allen Paaren von relativen Primzahlen $\alpha$, $\beta$ mindestens eins, für welches $N(\alpha+\beta\omega)$ so klein wie möglich wird; nachdem $\alpha$, $\beta$ so gewählt sind, erhält man alle Lösungen der Gleichung $\alpha\delta-\beta\gamma=1$ in ganzen Zahlen $\gamma$, $\delta$ aus einer einzigen Lösung $\gamma'$, $\delta'$, indem man $\gamma=\gamma'-m\alpha$, $\delta=\delta'-m\beta$ setzt und $m$ alle ganzen Zahlen von $-\infty$ bis $+\infty$ durchlaufen lässt; wählt man $m$ so, dass
\[
N\Bigl(\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\Bigr)=N\Bigl(\frac{\gamma'+\delta'\omega}{\alpha+\beta\omega}-m\Bigr)
\]
möglichst klein wird, so hat die mit $\omega$ aequivalente Zahl
\[
\omega_0=\frac{\gamma+\delta\omega}{\alpha+\beta\omega},
\]
die in (1.), (2.), (3.)\ ausgedrückten Eigenschaften. Denn aus der Definition von $\alpha$, $\beta$ folgt, dass $\omega_0$ der Bedingung (3.)\ genügt, und ebenso aus der Definition von $m$, dass $\omega_0$ den Bedingungen (1.)\ und (2.)\ genügt.

Geometrisch wird der Inbegriff aller dieser Zahlen $\omega_0$ durch ein Stück der Halbebene $S$ dargestellt, welches \Example{47}das Hauptfeld heissen und mit $(\omega_0)$ bezeichnet werden soll. Dasselbe ist begrenzt durch drei Linien, welche den Gleichheitszeichen in den Bedingungen (1.), (2.), (3.)\ entsprechen; setzt man $\omega_0=x_0+y_0i$, so nehmen die letzteren die folgende Gestalt an:
\begin{gather*}
\tag*{(1.)}x_0\leqq\tfrac12,\\
\tag*{(2.)}x_0\geqq-\tfrac12,\\
\tag*{(3.)}x_0^2+y_0^2\geqq1;
\end{gather*}
\Example{28}das Feld $(\omega_0)$ liegt daher zwischen den beiden Geraden, welche in den Abständen $\pm\frac12$ parallel mit der Ordinatenaxe laufen, und zugleich ausserhalb des Halbkreises, welcher mit dem Radius Eins aus dem Nullpunkte beschrieben ist. Dieses Feld wird offenbar durch die Ordinatenaxe in zwei symmetrische Hälften zerlegt. Die beiden Parallelen (2.)\ und (1.)\ schneiden sich im Punkte $\infty$, dem Repraesentanten der Classe $R$ der rationalen Zahlen, und sie schneiden den Kreis in den Punkten
\[
\varrho=\frac{-1+i\sqrt3}{2}\quad\text{und}\quad-\varrho^2=1+\varrho=\frac{-1}{\varrho},
\]
während die Symmetrieaxe den Kreis im Punkte
\[
i=\frac{-1}{i}
\]
schneidet.

\NFolio{M}{272}Wenn nun $\omega_0$ der Grenzlinie (2.)\ angehört, d.~h.\ wenn $x_0=-\frac12$ ist, so leuchtet ein, dass die aequivalente Zahl $1+\omega_0$ der Grenzlinie (1.)\ angehört, und diese beiden Punkte $\omega_0$, $1+\omega_0$ liegen symmetrisch zu beiden Seiten der Ordinatenaxe. Wenn ferner $\omega_0$ der Kreislinie (3.)\ angehört, so gilt dasselbe von der aequivalenten Zahl $\dfrac{-1}{\omega_0}=-x_0+y_0i$, und diese beiden Punkte $\omega_0$, $\dfrac{-1}{\omega_0}$ liegen ebenfalls symmetrisch zu beiden Seiten der Ordinatenaxe. Je zwei symmetrische Punkte der Begrenzung von $(\omega_0)$ sind daher Repraesentanten einer und derselben Classe. Es liesse sich nun auch leicht zeigen, dass ausser diesen Fällen niemals zwei verschiedene Punkte oder Zahlen des Feldes $(\omega_0)$ derselben Classe angehören können, mögen sie im Innern oder auf der Begrenzung von $(\omega_0)$ liegen. Der Kürze halber unterdrücke ich diesen Beweis, welcher, wie schon oben bemerkt, genau ebenso lautet, wie der Beweis des Satzes, dass zwei verschiedene reducirte binäre quadratische Formen von negativer Determinante nur in gewissen Ausnahmefällen aequivalent sein können (vergl.\ Zahlentheorie von \Name{Dirichlet}, zweite Auflage, \S.~65); es wird genügen zu bemerken, dass, wenn $x$, $y$ willkürliche Variable bedeuten, die binäre quadratische Form
\[
N(x+y\omega_0)=(1,x_0,x_0^2+y_0^2),
\]
deren Determinante $=-y_0^2$, immer eine \emph{reducirte} ist, wenn dieser Begriff auf Formen mit gebrochenen oder irrationalen reellen Coefficienten übertragen wird.

Sind nun $\alpha$, $\beta$, $\gamma$, $\delta$ vier bestimmte ganze Zahlen, welche der Bedingung $\alpha\delta-\beta\gamma=1$ genügen, und setzt man
\[
\omega_0=\frac{\gamma+\delta\omega}{\alpha+\beta\omega},\quad\omega=\frac{-\gamma+\alpha\omega_0}{\delta-\beta\omega_0},
\]
so entspricht, wie man leicht erkennt, dem Hauptfelde $(\omega_0)$ ein Feld $(\omega)$, welches von drei Kreisbogen begrenzt wird, deren Mittelpunkte stets in der Abscissenaxe liegen, und welche in gerade Linien ausarten können; die den Eckpunkten
\[
\varrho,\quad-\varrho^2,\quad\infty
\]
des Hauptfeldes entsprechenden Eckpunkte des Feldes $(\omega)$ sind
\[
\frac{-\gamma+\alpha\varrho}{\delta-\beta\varrho},\quad\frac{-\gamma-\alpha\varrho^2}{\delta+\beta\varrho^2},\quad\frac{-\alpha}{\beta},
\]
deren letzter der Classe $R$ angehört. Offenbar entspricht den vier Zahlen
\NFolio{M}{273}$-\alpha$, $-\beta$, $-\gamma$, $-\delta$ dasselbe Feld $(\omega)$; sonst aber entsprechen, wie die genaue Untersuchung zeigt, zwei verschiedenen Systemen von vier Zahlen $\alpha$, $\beta$, $\gamma$, $\delta$ immer zwei verschiedene Felder $(\omega)$, welche ganz ausserhalb einander liegen und höchstens eine Grenzlinie oder auch nur einen Eckpunkt gemeinsam haben können. Die ganze Halbebene $S$ einschliesslich $R$ besteht aus unendlich vielen solchen, den verschiedenen Systemen oder \Example{82}Substitutionen $\pm\alpha$, $\pm\beta$, $\pm\gamma$, $\pm\delta$ entsprechenden Kreisbogendreiecken $(\omega)$, welche sich in unendlicher Anzahl und Verkleinerung an die Abscissenaxe andrängen.

Niemals enthält aber ein solches Feld $(\omega)$ einen \emph{irrationalen} reellen Werth, und in diesem Sinne sage ich, dass bei unserer Untersuchung die Classe $R$ der \emph{rationalen} Zahlen die vollständige Begrenzung des Gebietes $S$ bildet. Ist $r$ eine bestimmte rationale Zahl, so giebt es unendlich viele Felder $(\omega)$, welche diesen Werth $r$ gemeinschaftlich haben (vergl.\ \Sec{m-4}{\S.~4}, III.); das aus allen diesen Feldern bestehende Gebiet $G(r)$ ist durch unendlich viele solche Kreisbogen begrenzt, welche der Linie (3.)\ entsprechen. Ist nun $x$ ein constanter reeller, aber irrationaler Werth, und nimmt $y$ von $+\infty$ bis $0$ ab, so durchläuft $\omega=x+yi$ unendlich viele solche Gebiete $G(r)$, und die Zahlen $r$, deren Nenner immer grösser werden, nähern sich dem Werthe $x$ unendlich an. So lange $\omega$ einem und demselben Gebiete $G(r)$ angehört, beschreibt die aequivalente Zahl $\omega_0$ im Hauptfelde Kreisbogen, welche immer nach einer bestimmten der beiden Linien (1.), (2.)\ hinführen, von hier zu dem symmetrischen Punkte springen und sich durch Verschiebung zu einem einzigen Kreise zusammensetzen lassen; endlich aber muss ein letzter solcher Kreisbogen in die Linie (3.)\ führen; dann tritt $\omega$ in das folgende Gebiet $G(r')$, und nun beginnt $\omega_0$ von dem symmetrischen Punkte der Linie (3.)\ aus, eine neue Kreisbogenbewegung in $(\omega_0)$, welche dem Durchgange der Variablen $\omega$ durch eine endliche Anzahl von Feldern des Gebietes $G(r')$ entspricht (vergl.\ den Schluss von \Sec{m-6}{\S.~6}.). Die Annäherung der Zahlen $r$, $r'\,\ldots$ an den Werth $x$ ist nicht ohne Interesse, und ich verspreche mir (vielleicht mit Unrecht) von der näheren Untersuchung derselben noch ein brauchbares Resultat, wenigstens für den Fall, dass $x$ die Wurzel einer quadratischen Gleichung mit rationalen Coefficienten ist.

\ParTitle{3}{\OwnSec{3}Die Valenz.}

Nach diesen Vorbereitungen gehe ich zu dem Fundamentalsatze meiner Untersuchung über, welcher folgendermaassen lautet:

\NFolio{M}{274}\emph{Es giebt eine Function $v$ der Variablen $\omega$ im Gebiete $S$ und auf dessen Begrenzung $R$, welche für alle aequivalenten Werthe $\omega$ Einen bestimmten Werth besitzt, und zwar so, dass umgekehrt Jedem Werthe der unbeschränkten complexen Variablen $v$ Eine bestimmte Classe von aequivalenten Werthen $\omega$ entspricht.}

Der Beweis ergiebt sich aus den Principien von \Name{Riemann} (Art.~21 der Inaugural-Dissertation). Man bilde die eine der beiden symmetrischen Hälften des Hauptfeldes $(\omega_0)$ auf einer der beiden Hälften der $v$-Ebene ab, in welche dieselbe durch die Axe der \emph{reellen} $v$ zerfällt; hierbei bleiben drei reelle Constanten willkürlich, da zu einem inneren und zu einem Begrenzungspunkte des Originals die entsprechenden Bildpunkte willkürlich gewählt werden dürfen. Hierauf setze man die Abbildung durch die Symmetrieaxe des Feldes $(\omega_0)$ hindurch in die andere Hälfte in der Weise fort, dass je zwei zur Axe symmetrischen Punkten $\omega_0$ zwei conjugirte complexe Werthe $v$ entsprechen; hiermit ist das ganze Feld $(\omega_0)$ so auf der ganzen $v$-Ebene abgebildet, dass je zwei aequivalenten Werthen $\omega_0$, d.~h.\ je zwei symmetrischen Punkten der Begrenzung von $(\omega_0)$ ein und derselbe (reelle) Werth $v$ entspricht; je zwei nicht aequivalenten Werthen $\omega_0$ entsprechen zwei verschiedene Werthe $v$, und umgekehrt entspricht jedem Werthe $v$ ein einziger Werth $\omega_0$, oder es entsprechen ihm zwei aequivalente Werthe $\omega_0$, welche der Begrenzung von $(\omega_0)$ angehören. Man kann daher die Abbildung von $(\omega_0)$ auf alle Felder $(\omega)$ der ganzen Halbebene $S$ und deren Begrenzung $R$ so ausdehnen, dass je zwei aequivalenten Werthen $\omega$ ein und derselbe Werth $v$ entspricht, und es leuchtet ein, dass bei dem Uebergange von einem Felde $(\omega)$ durch die Begrenzung desselben zu einem benachbarten Felde die Function $v$ sich stetig ändert.

Sind nun $A$, $B$, $C$, $D$ beliebige reelle Constanten, so hat die Function
\[
\frac{C+Dv}{A+Bv}
\]
dieselben Eigenschaften wie $v$, und sie nimmt ebenfalls jeden reellen Werth einmal an, wenn $\omega_0$ die ganze Begrenzung der einen symmetrischen Hälfte des Feldes $(\omega_0)$ durchläuft; die drei verfügbaren Constanten sollen nun so gewählt werden, dass
\[
\begin{array}{@{}c@{\quad}c@{\quad}l@{\quad}c@{\quad}c@{\quad}l@{}}
\text{dem}&\text{Werthe}&\omega_0=\varrho&\text{der}&\text{Werth}&v=0,\\[.6ex]
\text{-}&\text{-}&\omega_0=i&\text{-}&\text{-}&v=1,\\[.6ex]
\text{-}&\text{-}&\omega_0=\infty&\text{-}&\text{-}&v=\infty
\end{array}
\]
\NFolio{M}{275}entspricht. Die hierdurch völlig bestimmte Function $v$ will ich die \Example{88}\emph{Valenz} von $\omega$ nennen und mit $\operatorname{val}(\omega)$ bezeichnen. Aequivalente Zahlen $\omega$ sind demnach Zahlen von gleicher Valenz.

\ParTitle{4}{\OwnSec{4}Windungspunkte.}

Um von dieser Definition der Function $v$ zu ihrer analytischen Bestimmung zu gelangen, betrachten wir zunächst die umgekehrte Function; ist $\omega$ ein Zweig derselben, so ist jeder andere von der Form
\[
\omega_1=\frac{\gamma+\delta\omega}{\alpha+\beta\omega},
\]
wo $\alpha$, $\beta$, $\gamma$, $\delta$ vier ganze Zahlen bedeuten, welche der Bedingung $\alpha\delta-\beta\gamma=1$ genügen, und es fragt sich, ob zwei solche im Allgemeinen verschiedene Zweige in \Example{94}einem Windungspunkte $v$, für welchen $\omega=\omega_1=\tau$ wird, zusammenhängen können. Hierzu ist erforderlich, dass $\tau$ eine Wurzel der Gleichung
\[
\beta\tau^2+(\alpha-\delta)\tau-\gamma=0,
\]
also
\[
(2\beta\tau+\alpha-\delta)^2=(\alpha+\delta)^2-4
\]
ist, und da $\tau$ entweder rational ist oder eine positive Ordinate hat, so sind nur folgende drei Fälle möglich.

\CaseHead{(I.)}{\alpha+\delta=0.}

Da $\alpha^2+1=(\alpha+i)(\alpha-i)=-\beta\gamma$ ist, und $\beta$ positiv angenommen werden darf, so ergiebt sich aus der Theorie der ganzen complexen Zahlen von \Name{Gauss} mit Leichtigkeit, dass man
\begin{align*}
-\alpha+i&=(\alpha'-\beta'i)(\gamma'+\delta'i);&\gamma&=-(\gamma'+\delta'i)(\gamma'-\delta'i),\\
\beta&=(\alpha'+\beta'i)(\alpha'-\beta'i);&\alpha+i&=-(\alpha'+\beta'i)(\gamma'-\delta'i)
\end{align*}
setzen kann, wo $\alpha'$, $\beta'$, $\gamma'$, $\delta'$ vier ganze rationale Zahlen bedeuten, welche offenbar der Bedingung $\alpha'\delta'-\beta'\gamma'=1$ genügen müssen; die ganzen complexen Zahlen $\alpha'+\beta'i$, $\gamma'+\delta'i$ sind relative Primzahlen, und man erhält
\[
\tau=\frac{-\alpha+i}{\beta}=\frac{\gamma}{\alpha+i}=\frac{\gamma'+\delta'i}{\alpha'+\beta'i},
\]
d.~h.\ $\tau$ ist aequivalent mit $i$, und folglich ist $v=1$. Nimmt man nun z.~B.\ $\tau=i$, so ist
\[
\alpha=0,\quad\beta=1,\quad\gamma=-1,\quad\delta=0,
\]
und die beiden in Rede stehenden Zweige sind
\[
\omega_0\quad\text{und}\quad\frac{-1}{\omega_0}.
\]

\NFolio{M}{276}Diese hängen aber wirklich an der Stelle $v=1$, $\omega=i$ zusammen; denn wenn $v$, von Werthen mit positiver Ordinate ausgehend, einen \Example{87}positiven Umlauf um $v=1$ macht, also die Axe der reellen $v$ zuerst zwischen $0$ und $1$, und nachher zwischen $1$ und $+\infty$ kreuzt, so geht $\omega_0$ aus derjenigen Hälfte des Hauptfeldes $(\omega_0)$, in welcher die Abscissen negativ sind, durch den Kreisbogen (3.)\ zwischen $\varrho$ und $i$ zunächst in die Hälfte des Feldes $\Bigl(\dfrac{-1}{\omega_0}\Bigr)$ über, in welcher die Abscissen negativ sind, und dann durch die Ordinatenaxe hindurch in die andere Hälfte desselben Feldes $\Bigl(\dfrac{-1}{\omega_0}\Bigr)$, in in\Sic{inin} welcher die Abscissen positiv sind. Hieraus ergiebt sich, dass $(1-v)$ unendlich klein wie $(\omega-i)^2$ wird, und folglich bleibt in diesem Windungspunkte das Product
\[
(1-v)^{-\frac12}\frac{dv}{d\omega}
\]
endlich und von $0$ verschieden. Dasselbe gilt für je zwei Zweige
\[
\omega=\frac{\gamma'+\delta'\omega_0}{\alpha'+\beta'\omega_0}\quad\text{und}\quad\omega_1=\frac{-\delta'+\gamma'\omega_0}{-\beta'+\alpha'\omega_0},
\]
welche sich für $v=1$ in irgend einem mit $i$ aequivalenten Werthe
\[
\tau=\frac{\gamma'+\delta'i}{\alpha'+\beta'i}
\]
vereinigen, und zwischen welchen die Relation
\[
\omega_1=\frac{\gamma-\alpha\omega}{\alpha+\beta\omega}=\frac{-(\gamma'^2+\delta'^2)+(\alpha'\gamma'+\beta'\delta')\omega}{-(\alpha'\gamma'+\beta'\delta')+(\alpha'^2+\beta'^2)\omega}
\]
besteht.

\CaseHead{(II.)}{\alpha+\delta=\pm1.}

Setzt man zur Abkürzung
\[
\varepsilon=\frac{1-\alpha+\delta}{2},
\]
so ist, je nachdem das obere oder untere Zeichen gilt,
\[
\varepsilon=1-\alpha=\delta\quad\text{oder}\quad\varepsilon=-\alpha=1+\delta,
\]
folglich in beiden Fällen
\[
(\varepsilon+\alpha-1)(\varepsilon+\alpha)=0,
\]
also
\[
\alpha\delta=\alpha(2\varepsilon+\alpha-1)=\varepsilon-\varepsilon^2;
\]
mithin ist
\[
-\beta\gamma=\varepsilon^2-\varepsilon+1=(\varepsilon+\varrho)(\varepsilon+\varrho^2),
\]
\NFolio{M}{277}und da $\beta$ positiv angenommen werden darf, so ergiebt sich hieraus zufolge der Theorie der aus $\varrho$ gebildeten ganzen complexen Zahlen, dass man
\begin{align*}
\varepsilon+\varrho&=(\alpha'+\beta'\varrho^2)(\gamma'+\delta'\varrho);&\gamma&=-(\gamma'+\delta'\varrho)(\gamma'+\delta'\varrho^2),\\
\beta&=(\alpha'+\beta'\varrho)(\alpha'+\beta'\varrho^2);&\varepsilon+\varrho^2&=\phantom{-}(\alpha'+\beta'\varrho)(\gamma'+\delta'\varrho^2)
\end{align*}
setzen kann, wo $\alpha'$, $\beta'$, $\gamma'$, $\delta'$ vier ganze rationale Zahlen bedeuten, welche offenbar der Bedingung $\alpha'\delta'-\beta'\gamma'=1$ genügen müssen; die ganzen complexen Zahlen $\alpha'+\beta'\varrho$, $\gamma'+\delta'\varrho$ sind relative Primzahlen, und man erhält
\[
\tau=\frac{\varepsilon+\varrho}{\beta}=\frac{-\gamma}{\varepsilon+\varrho^2}=\frac{\gamma'+\delta'\varrho}{\alpha'+\beta'\varrho},
\]
d.~h.\ $\tau$ ist aequivalent mit $\varrho$, und folglich ist $v=0$. Nimmt man nun z.~B.\ $\tau=\varrho$, so ist $\varepsilon=0$, $\beta=1$, also entweder
\[
\alpha=1,\quad\beta=1,\quad\gamma=-1,\quad\delta=0,
\]
oder
\[
\alpha=0,\quad\beta=1,\quad\gamma=-1,\quad\delta=-1,
\]
und in der That geht, wenn $v$ aus einem Werthe mit positiver Ordinate einen positiven Umlauf um $v=0$ macht, von den drei Zweigen
\[
\omega_0,\quad\frac{-1-\omega_0}{\omega_0},\quad\frac{-1}{1+\omega_0}
\]
der erste in den zweiten, dieser in den dritten, und dieser wieder in den ersten über. (Macht $v$ denselben Umlauf aus einem Werthe mit negativer Ordinate, so gehen die drei Zweige
\[
\frac{-1}{\omega_0},\quad-1+\omega_0,\quad\frac{-\omega_0}{-1+\omega_0},
\]
welche ebenfalls den Eckpunkt $\varrho$ gemeinschaftlich haben, cyklisch in einander über). Hieraus folgt, dass in diesem Windungspunkte das Product
\[
v^{-\frac23}\frac{dv}{d\omega}
\]
endlich und von Null verschieden bleibt. Aehnlich verhält es sich für alle anderen mit $\varrho$ aequivalenten Werthe $\tau$.

\CaseHead{(III.)}{(\alpha+\delta)^2=4.}

In diesem und nur in diesem Falle wird $\tau$ rational, also ein Repräsentant der Begrenzung $R$, und folglich wird $v=\infty$. Setzt man (was erlaubt ist) $\alpha+\delta=+2$, und
\[
\tau=\frac{1-\alpha}{\beta}=\frac{-\gamma}{1-\alpha}=\frac{m}{n},
\]
\NFolio{M}{278}wo $m$, $n$ relative Primzahlen, so ergiebt sich
\[
\alpha=1+gmn,\quad\beta=-gn^2,\quad\gamma=+gm^2,\quad\delta=1-gmn,
\]
wo $g$ eine \emph{willkürliche} ganze Zahl bedeutet. Nimmt man z.~B.\ $m=1$, $n=0$, also $\tau=\infty$, so erkennt man leicht, dass jeder der unendlich vielen Zweige $(g+\omega_0)$ durch einen positiven Umlauf von $v$ um $v=\infty$ in den folgenden Zweig $(g+1+\omega_0)$ übergeht. Für unendlich grosse Werthe von $\omega$ ist daher die unendlich kleine Grösse
\[
q^2=1^\omega
\]
eine \Example{21}einändrige Function von $v$, und da umgekehrt $v$ überall eine einwerthige Function von $1^\omega$ ist, so bleibt für $\omega=\infty$ das Product
\[
v1^\omega
\]
endlich und von Null verschieden, und zugleich wird
\[
v^{-1}\frac{dv}{d\omega}=\frac{d\log v}{d\omega}=-2\pi i.
\]
Hieraus lässt sich leicht das Verhalten von $v$ für alle anderen rationalen Werthe $\omega=\dfrac{m}{n}$ ableiten.

\ParTitle{5}{\OwnSec{5}Differentialgleichungen.}

Bedeuten $u$, $v$ zwei beliebige von einander abhängige Variable, so wollen wir zur Abkürzung den Differentialausdruck dritter Ordnung
\[
\tag*{(1.)}\frac{-4}{\sqrt{\dfrac{dv}{du}}}\,\frac{d}{dv}\,\frac{d}{dv}\sqrt{\frac{dv}{du}}=[v,u]
\]
setzen; man findet leicht, dass derselbe die beiden Eigenschaften
\begin{gather*}
\tag*{(2.)}[u,v]=-[v,u]\Bigl(\frac{dv}{du}\Bigr)^2,\\
\tag*{(3.)}[v,u]\,dv^2+[w,v]\,dw^2+[u,w]\,du^2=0
\end{gather*}
besitzt, wo $w$ ebenfalls eine beliebige Function von $u$, also auch von $v$ bedeutet. Sind ferner $u$, $w$ \Example{14}\emph{collineare} Variable, womit ausgedrückt sein soll, dass
\[
\tag*{(4.)}w=\frac{C+Du}{A+Bu}
\]
ist, wo $A$, $B$, $C$, $D$ Constanten bedeuten, so ist
\[
\tag*{(5.)}[u,w]=[w,u]=0,
\]
\NFolio{M}{279}und folglich, was auch $v$ sein mag,
\[
\tag*{(6.)}[v,u]=[v,w];
\]
und umgekehrt, wenn $[u,w]=0$ ist, so sind $u$, $w$ collinear, d.~h.\ die Gleichung (4.)\ ist das allgemeine Integral der Differentialgleichung (5.).

Diese allgemeinen Sätze wenden wir auf folgendes Beispiel an. Es sei wieder $v=\operatorname{val}(\omega)$, so ist offenbar
\[
[v,\omega]=f(\omega)
\]
eine einwerthige Function von $\omega$, da sie auf rationale Weise aus den Derivirten erster, zweiter und dritter Ordnnng\Sic{ordn} von $v$ in Bezug auf $\omega$ gebildet ist; wir wollen nun beweisen, dass sie auch eine einwerthige Function von $v$ ist. In der That, setzt man $v_1=\operatorname{val}(\omega_1)$, wo $\omega_1$ eine neue Variable bedeutet, so ist $f(\omega_1)=[v_1,\omega_1]$; und wenn $\omega_1$ mit $\omega$ durch die Gleichung
\[
\omega_1=\frac{\gamma+\delta\omega}{\alpha+\beta\omega}
\]
verbunden wird, wo $\alpha$, $\beta$, $\gamma$, $\delta$ ganze Zahlen bedeuten, welche der Bedingung $\alpha\delta-\beta\gamma=1$ genügen, so ist $v_1=v$, also $f(\omega_1)=[v,\omega_1]$; da ausserdem $\omega$, $\omega_1$ collinear sind, so folgt aus (6.), dass $[v,\omega]=[v,\omega_1]$, also $f(\omega)=f(\omega_1)$ ist; mithin entspricht jedem Werthe $v$ nur ein einziger Werth $f(\omega)$. Wir können daher
\[
\tag*{(7.)}[v,\omega]=F(v)
\]
setzen, wo $F(v)$ eine einwerthige Function von $v$ bedeutet. Aus ihrer Bildung geht hervor, dass sie für alle Werthe $v$, mit Ausnahme von $1$, $0$, $\infty$ endlich bleibt, und da für diese Werthe von $v$, denen man die Werthe $i$, $\varrho$, $\infty$ von $\omega$ entsprechen lassen darf, respective das Product
\[
(1-v)^{-\frac12}\frac{dv}{d\omega},\quad v^{-\frac23}\frac{dv}{d\omega},\quad v^{-1}\frac{dv}{d\omega}
\]
endlich und von Null verschieden bleibt, so ergiebt sich, dass entsprechend
\[
(1-v)^2F(v)=\tfrac34,\quad v^2F(v)=\tfrac89,\quad v^2F(v)=1
\]
wird; da folglich die einwerthige Function $v^2(1-v)^2F(v)$ für alle endlichen Werthe von $v$ endlich bleibt und für $v=\infty$ unendlich gross von zweiter Ordnung wird, so ist sie \Example{31}eine ganze Function zweiten Grades, deren Coefficienten aus den vorstehenden drei Gleichungen sich unmittelbar ergeben; auf diese Weise findet man
\NFolio{M}{280}\[
\tag*{(8.)}\left\{\begin{aligned}
F(v)&=\frac{36v^2-41v+32}{36v^2(1-v)^2}\\
&=\frac{8}{9v^2}+\frac{23}{36v}+\frac{3}{4(1-v)^2}+\frac{23}{36(1-v)}.
\end{aligned}\right.
\]

Die Function $v=\operatorname{val}(\omega)$ ist daher eine Lösung $v'$ der Differentialgleichung dritter Ordnung
\[
\tag*{(9.)}[v',\omega]=F(v');
\]
um ihr allgemeines Integral $v'$ zu finden, setze man $v'=\operatorname{val}(\omega')$, wo $\omega'$ eine neue Variable bedeutet; dann ist $[v',\omega']=F(v')$, also $[v',\omega']=[v',\omega]$, woraus mit Rücksicht auf (2.)\ und (3.)\ folgt, dass $[\omega,\omega']=0$, also
\[
\tag*{(10.)}\omega'=\frac{C+D\omega}{A+B\omega},\quad v'=\operatorname{val}\Bigl(\frac{C+D\omega}{A+B\omega}\Bigr)
\]
ist, wo $A$, $B$, $C$, $D$ willkürliche Constanten bedeuten. Zugleich ergiebt sich aus (3.), dass das System der beiden Gleichungen
\[
\tag*{(11.)}v=\operatorname{val}(\omega),\quad v'=\operatorname{val}\Bigl(\frac{C+D\omega}{A+B\omega}\Bigr)
\]
das allgemeine Integral der Differentialgleichung dritter Ordnung
\[
\tag*{(12.)}[v,v']\,dv^2=F(v)\,dv^2-F(v')\,dv'^2
\]
bildet (Vergl.\ Fund.\ nova \S\S.~32, 33).

\ParTitle{6}{\OwnSec{6}Die elliptischen Modul-Functionen.}

Aus der Bildung des Ausdrucks $[v,\omega]$ geht hervor, dass $\sqrt{\dfrac{dv}{d\omega}}$ einer linearen Differentialgleichung zweiter Ordnung in Bezug auf $v$ genügt; allein es ist offenbar zweckmässiger, die Grösse
\[
\tag*{(1.)}w=\text{const.}\,v^{-\frac13}(1-v)^{-\frac14}\Bigl(\frac{dv}{d\omega}\Bigr)^{\frac12}
\]
einzuführen, welche für alle Werthe von $\omega$ innerhalb $S$ endlich und von Null verschieden bleibt, während sie in der Begrenzung $R$ stets unendlich klein wird; mithin ist $\log w$ und jede Potenz von $w$, sobald ihr Werth an einer Stelle des einfach zusammenhängenden Gebietes $S$ gegeben ist, eine völlig bestimmte, durchaus einwerthige Function von $\omega$. Aus der obigen Differentialgleichung dritter Ordnung (7.)\ in \Sec{m-5}{\S.~5}.\ folgt nun, dass $w$ der \Example{49}hypergeometrischen Differentialgleichung
\[
\tag*{(2.)}v(1-v)\frac{d^2w}{dv^2}+(\tfrac23-\tfrac76v)\frac{dw}{dv}-\tfrac{1}{144}w=0
\]
\NFolio{M}{281}genügt, deren allgemeines Integral $(\text{const.}+\text{const.}\,\omega)w$ in der Form
\[
\text{const.}\,F(\tfrac1{12},\tfrac1{12},\tfrac23,v)+\text{const.}\,F(\tfrac1{12},\tfrac1{12},\tfrac12,1-v)
\]
enthalten ist, wo $F$ die Reihe von \Name{Gauss} bedeutet. Dasselbe hätte man auch durch directe Untersuchung der Grösse $w$ als einer \Name{Riemann}schen $P$-Function erhalten, und noch einfacher würde man, wie mein Freund \Name{Heinrich Weber} in Königsberg mir vor einem Jahre mitgetheilt hat, durch die Betrachtungen zum Ziele gelangen können, welche den Gegenstand der Abhandlung XXV in \Name{Riemann}s Werken bilden. Endlich bemerke ich, dass das in \Sec{m-3}{\S.~3}.\ behandelte Abbildungsproblem sich auch durch die Untersuchungen von \Name{Weierstrass} und \Name{Schwarz} erledigen lässt.

Von besonderem Interesse ist nun die Quadratwurzel der Grösse $w$, und ich will dieselbe durch
\[
\tag*{(3.)}\eta(\omega)=\text{const.}\,v^{-\frac16}(1-v)^{-\frac18}\Bigl(\frac{dv}{d\omega}\Bigr)^{\frac14}
\]
bezeichnen; sie ist, wie schon bemerkt, eine einwerthige Function von $\omega$, welche für alle Werthe von $\omega$ innerhalb $S$ endlich und von Null verschieden bleibt; für $\omega=\infty$ wird sie unendlich klein wie $v^{-\frac1{24}}$, also wie $1^{\frac{\omega}{24}}$; ich wähle die Constante so, dass für $\omega=\infty$ das Product
\[
\tag*{(4.)}1^{-\frac{\omega}{24}}\eta(\omega)=1
\]
wird, und hierdurch ist $\eta(\omega)$ für das ganze Gebiet $S$ vollständig bestimmt. Bedeuten $\alpha$, $\beta$, $\gamma$, $\delta$ wieder vier ganze Zahlen, welche der Bedingung $\alpha\delta-\beta\gamma=1$ genügen, so folgt aus
\[
\operatorname{val}\Bigl(\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\Bigr)=\operatorname{val}(\omega)
\]
die Eigenschaft
\[
\tag*{(5.)}\eta\Bigl(\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\Bigr)=c(\alpha+\beta\omega)^{\frac12}\eta(\omega),
\]
wo $c^{24}=1$ ist; speciell ergiebt sich leicht
\[
\tag*{(6.)}\eta(1+\omega)=1^{\frac1{24}}\eta(\omega);\quad\eta\Bigl(\frac{-1}{\omega}\Bigr)=1^{-\frac18}\omega^{\frac12}\eta(\omega),
\]
wo $\omega^{\frac12}=1^{\frac18}$ wird, wenn $\omega=1^{\frac14}=i$ ist. Die Function ist durch die genannten Eigenschaften vollständig bestimmt; denn wenn $f(\omega)$ ebenso beschaffen ist, so ist der Quotient $f(\omega):\eta(\omega)$ zufolge (6.)\ eine einwerthige Function von $v=\operatorname{val}(\omega)$, welche für alle endlichen Werthe von $v$ endlich \NFolio{M}{282}bleibt und zufolge (4.)\ für $v=\infty$ den Werth Eins annimmt, und folglich constant $=1$ ist.

Um nun den Zusammenhang zwischen dieser Function $\eta(\omega)$ und dem Modul der elliptischen Integrale oder dessen Quadrat $k$ herzustellen, betrachte ich die der Transformation zweiter Ordnung entsprechenden Functionen
\[
\tag*{(7.)}\eta_1(\omega)=\eta(2\omega);\quad\eta_2(\omega)=\eta\Bigl(\frac{\omega}{2}\Bigr);\quad\eta_3(\omega)=\eta\Bigl(\frac{1+\omega}{2}\Bigr),
\]
welche folgende Eigenschaften besitzen. Aus (6.)\ folgt
\begin{align*}
\eta_1(1+\omega)&=1^{\frac1{12}}\eta_1(\omega);&\eta_1\Bigl(\frac{-1}{\omega}\Bigr)&=1^{-\frac18}\Bigl(\frac{\omega}{2}\Bigr)^{\frac12}\eta_2(\omega),\\
\eta_2(1+\omega)&=\eta_3(\omega);&\eta_2\Bigl(\frac{-1}{\omega}\Bigr)&=1^{-\frac18}(2\omega)^{\frac12}\eta_1(\omega),\\
\eta_3(1+\omega)&=1^{\frac1{24}}\eta_2(\omega);&\eta_3\Bigl(\frac{-1}{\omega}\Bigr)&=1^{-\frac18}\omega^{\frac12}\eta_3(\omega),
\end{align*}
und für $\omega=\infty$ folgt aus (4.)
\[
1^{-\frac{\omega}{12}}\eta_1(\omega)=1;\quad1^{-\frac{\omega}{48}}\eta_2(\omega)=1;\quad1^{-\frac{\omega}{48}}\eta_3(\omega)=1^{\frac1{48}}.
\]
Hieraus ergiebt sich, dass die Function
\[
f(\omega)=\frac{\eta_1(\omega)\eta_2(\omega)\eta_3(\omega)}{\eta(\omega)^3}
\]
die Eigenschaften
\[
f(1+\omega)=f(\omega),\quad f\Bigl(\frac{-1}{\omega}\Bigr)=f(\omega)
\]
besitzt und folglich eine einwerthige Function von $v=\operatorname{val}(\omega)$ ist, weil alle Substitutionen $\Bigl(\begin{smallmatrix}\alpha,\,\beta\\\gamma,\,\delta\end{smallmatrix}\Bigr)$ sich aus den beiden Substitutionen $\Bigl(\begin{smallmatrix}1,\,0\\1,\,1\end{smallmatrix}\Bigr)$ und $\Bigl(\begin{smallmatrix}\phantom{-}0,\,1\\-1,\,0\end{smallmatrix}\Bigr)$ zusammensetzen lassen; sie bleibt vermöge ihrer Definition endlich für alle endlichen Werthe $v$ und wird $=1^{\frac1{48}}$ für $\omega=\infty$, $v=\infty$, folglich ist sie eine Constante. Es ist daher
\[
\tag*{(8.)}\eta_1(\omega)\eta_2(\omega)\eta_3(\omega)=1^{\frac1{48}}\eta(\omega)^3,
\]
und ein ähnlicher Satz gilt für Transformationen von beliebiger Ordnung. Ebenso ergiebt sich, dass die Function
\[
f_1(\omega)=\frac{2^4\eta_1(\omega)^8+\eta_2(\omega)^8+1^{\frac13}\eta_3(\omega)^8}{\eta(\omega)^8}
\]
die Eigenschaften
\[
f_1(1+\omega)=1^{\frac13}f_1(\omega),\quad f_1\Bigl(\frac{-1}{\omega}\Bigr)=f_1(\omega)
\]
\NFolio{M}{283}besitzt, woraus folgt, dass $f_1(\omega)^3$ eine einwerthige Function von $v=\operatorname{val}(\omega)$ ist, welche für jeden endlichen Werth von $v$ endlich ist; für $\omega=\infty$, $v=\infty$ wird ferner $f_1(\omega)1^{\frac{\omega}{6}}=0$, also auch $f_1(\omega)^3v^{-\frac12}=0$; also kann $f_1(\omega)^3$ nicht einmal von der Ordnung $v^{\frac12}$ unendlich gross werden, und folglich ist $f_1(\omega)^3$, also auch $f_1(\omega)$ eine Constante, und zwar $=0$, wie sich aus $f_1(1+\omega)=1^{\frac13}f_1(\omega)$ ergiebt. Es ist daher
\[
\tag*{(9.)}2^4\eta_1(\omega)^8+\eta_2(\omega)^8+1^{\frac13}\eta_3(\omega)^8=0.
\]

Führt man nun die folgenden Bezeichnungen ein (welche mit denen von \Name{Hermite} übereinstimmen)
\[
\tag*{(10.)}\left\{\begin{aligned}
\varphi(\omega)&=1^{\frac1{48}}\sqrt2\cdot\frac{\eta_1(\omega)}{\eta_3(\omega)}=\sqrt[4]{\varkappa}=\sqrt[8]{k},\\
\psi(\omega)&=1^{\frac1{48}}\frac{\eta_2(\omega)}{\eta_3(\omega)}=\sqrt[4]{\varkappa'}=\varphi\Bigl(\frac{-1}{\omega}\Bigr),\\
\chi(\omega)&=1^{\frac1{48}}\sqrt[6]2\cdot\frac{\eta(\omega)}{\eta_3(\omega)},
\end{aligned}\right.
\]
so folgt aus (9.)
\[
\tag*{(11.)}\varphi(\omega)^8+\psi(\omega)^8=1,\quad\varkappa^2+\varkappa'^2=1
\]
und aus (8.)
\[
\tag*{(12.)}\varphi(\omega)\psi(\omega)=\chi(\omega)^3;
\]
ausserdem kann man die Grössen $K$, $K'$ durch die Gleichungen
\[
\tag*{(13.)}\sqrt{\frac{2K}{\pi}}=1^{-\frac1{24}}\frac{\eta_3(\omega)^2}{\eta(\omega)},\quad K'i=K\omega
\]
definiren.

Für die Function $k=\varkappa^2=\varphi(\omega)^8$ ergeben sich nun aus dem Obigen die Eigenschaften
\begin{gather*}
\tag*{(14.)}\varphi(1+\omega)^8=-2^4\frac{\eta_1(\omega)^8}{\eta_2(\omega)^8}=\frac{k}{k-1},\\
\tag*{(15.)}\varphi\Bigl(\frac{-1}{\omega}\Bigr)^8=1^{\frac16}\frac{\eta_2(\omega)^8}{\eta_3(\omega)^8}=\varkappa'^2=1-k,
\end{gather*}
und ausserdem ist
\[
\tag*{(16.)}k1^{-\frac{\omega}{2}}=2^4\quad\text{für}\quad\omega=\infty.
\]
Hieraus folgt, dass die Function
\[
f_2(\omega)=\frac{(k+\varrho)^3(k+\varrho^2)^3}{k^2(1-k)^2}
\]
\NFolio{M}{284}die Eigenschaften
\[
f_2(1+\omega)=f_2(\omega),\quad f_2\Bigl(\frac{-1}{\omega}\Bigr)=f_2(\omega)
\]
besitzt, mithin eine einwerthige Function von $v=\operatorname{val}(\omega)$ ist; sie kann nur dann unendlich werden, wenn $k=0$, $1$, $\infty$ wird; da aber $k$ und $(1-k)$ Quotienten von $\eta$-Functionen sind, so kann dies nur dann geschehen, wenn $v=\infty$ wird, also z.~B.\ für $\omega=\infty$; in diesem Fall wird aber $k$ zufolge (16.)\ unendlich klein wie $1^{\frac{\omega}{2}}$, also wie $v^{-\frac12}$, und folglich $f_2(\omega)$ unendlich gross wie $v$; mithin ist $f_2(\omega)$ eine ganze Function ersten Grades von $v$, also
\[
\frac{(k+\varrho)^3(k+\varrho^2)^3}{k^2(1-k)^2}=av+b.
\]
Um die Constante $b$ zu bestimmen, setze man $\omega=\varrho$, also $v=0$; da nun
\[
\eta_3(\varrho)=\eta\Bigl(\frac{1+\varrho}{2}\Bigr)=\eta\Bigl(\frac{-1}{2\varrho}\Bigr),
\]
und folglich
\[
\eta_3(\varrho)^8=\eta\Bigl(\frac{-1}{2\varrho}\Bigr)^8=(2\varrho)^4\eta(2\varrho)^8=(2\varrho)^4\eta_1(\varrho)^8
\]
ist, so ergiebt sich für $k$ der Werth
\[
\tag*{(17.)}\varphi(\varrho)^8=1^{\frac16}2^4\frac{\eta_1(\varrho)^8}{\eta_3(\varrho)^8}=-\varrho,
\]
und folglich ist $b=0$. Um $a$ zu bestimmen, setze man $\omega=i$, also $v=1$; dann ergiebt sich für $k$ der Werth
\[
\tag*{(18.)}\varphi(i)^8=\varphi\Bigl(\frac{-1}{i}\Bigr)^8=1-\varphi(i)^8=\tfrac12,
\]
woraus $a=\frac{27}{4}$ folgt. Auf diese Weise erhalten wir das Resultat
\[
\tag*{(19.)}v=\operatorname{val}(\omega)=\tfrac{4}{27}\frac{(k+\varrho)^3(k+\varrho^2)^3}{k^2(1-k)^2}.
\]
In dieser Form erscheint die Function $v$ an mehreren Stellen der berühmten Abhandlung von \Name{Hermite} über die Theorie der \Example{64}Modulargleichungen; ich bemerke zugleich, dass auch \Name{Gauss} (Werke III.\ S.~386) die Absicht gehabt hat, eine solche Function einzuführen.

Man kann, in ähnlicher Weise wie dies oben für $\eta(\omega)$ geschehen ist, beweisen, dass die Function $k=\varphi(\omega)^8$ durch die angegebenen Eigenschaften vollständig bestimmt ist; die Principien, auf welche sich der Nachweis der Existenz der Function $v$ gestützt hat, führen auch ebenso leicht
\NFolio{M}{285}zur \emph{unmittelbaren} Bestimmung der Function $k$; dieselbe erfordert, wie aus der Combination von (14.)\ und (15.)\ hervorgeht, zu ihrer vollen Ausbreitung im Gebiete $S$ sechs ganze oder zwölf halbe Felder $(\omega)$, welche letzteren so gewählt werden können, dass sie symmetrisch zu beiden Seiten der rein imaginären $\omega$ liegen. Man erhält auf diese Weise die Differentialgleichung dritter Ordnung
\[
\tag*{(20.)}[k,\omega]=\frac{(k+\varrho)(k+\varrho^2)}{k^2(1-k)^2},
\]
und ebenso wie wir oben zu einer linearen Differentialgleichung zweiter Ordnung für $w=\text{const.}\,\eta(\omega)^2$ gelangt sind, ergiebt sich hier, wenn man
\[
\tag*{(21.)}\frac{dk}{d\omega}=\frac{-4}{\pi i}k(1-k)K^2
\]
setzt, die bekannte lineare Differentialgleichung
\[
\tag*{(22.)}\frac{d}{dk}\Bigl(k(1-k)\frac{dK}{dk}\Bigr)=\tfrac14K,
\]
welche den Ausgangspunkt der Abhandlung von \Name{Fuchs} bildet. Natürlich würde man dieselben Resultate auch aus dem Zusammenhang zwischen $k$ und $v$ finden, welcher in (19.)\ ausgedrückt ist.

Da $k$ durch die obigen Eigenschaften als Function von $\omega$ vollständig bestimmt ist, und da die in der Theorie der elliptischen oder $\vartheta$-Functionen auftretende Function
\[
\frac{\vartheta_2(0,\omega)^4}{\vartheta_3(0,\omega)^4}
\]
wirklich dieselben Eigenschaften besitzt, so ergiebt sich aus dieser Identität beider Functionen leicht, dass
\[
\tag*{(23.)}\left\{\begin{aligned}
\vartheta(0,\omega)&=\frac{\eta_2(\omega)^2}{\eta(\omega)};&\vartheta_1'(0,\omega)&=2\pi\eta(\omega)^3,\\
\vartheta_2(0,\omega)&=2\frac{\eta_1(\omega)^2}{\eta(\omega)};&\vartheta_3(0,\omega)&=1^{-\frac1{24}}\frac{\eta_3(\omega)^2}{\eta(\omega)},
\end{aligned}\right.
\]
und folglich
\[
\tag*{(24.)}\eta(\omega)=1^{\frac{\omega}{24}}\prod(1-1^{\omega\nu})=q^{\frac1{12}}\prod(1-q^{2\nu})
\]
ist, wo $\nu$ alle positiven ganzen Zahlen durchläuft, und
\[
\tag*{(25.)}q=1^{\frac{\omega}{2}}
\]
gesetzt ist. Allein es ist mir bisher nicht geglückt, diese \emph{Darstellung} von \NFolio{M}{286}$\eta(\omega)$ als explicite Function von $\omega$ lediglich aus ihrer obigen Definition, also ohne die Hülfe der Theorie der $\vartheta$-Functionen abzuleiten.

Die eingehende Beschäftigung mit dieser Function $\eta(\omega)$, zu welcher mich zuerst die Untersuchung über die Anzahl der Idealclassen in kubischen Körpern veranlasst hatte, ist mir später von grossem Nutzen bei der Bearbeitung des zweiten Fragmentes XXVII aus dem Nachlasse von \Name{Riemann} gewesen. Die Zahlen $(m,n)$, auf welche ich durch das Studium desselben geführt bin, besitzen in der That sehr interessante Eigenschaften; ist z.~B.\ $n$ eine positive ungerade Zahl, und $m$ relative Primzahl zu $n$, so ist
\[
\Bigl(\frac{m}{n}\Bigr)\equiv\frac{n+1}{2}-(m,n)\Mod{4},
\]
wo $\Bigl(\dfrac{m}{n}\Bigr)$ das Zeichen von \Name{Legendre} und \Name{Jacobi} aus der Theorie der quadratischen Reste bedeutet; ist $m$ ebenfalls positiv und ungerade, so ergiebt sich hieraus unter Zuziehung des Satzes
\[
2m(m,n)+2n(n,m)=1+m^2+n^2-3mn,
\]
sofort der verallgemeinerte \Example{73}Reciprocitätssatz in der Form
\[
\Bigl(\frac{m}{n}\Bigr)+\Bigl(\frac{n}{m}\Bigr)\equiv2\Bigl(1+\frac{m-1}{2}\cdot\frac{n-1}{2}\Bigr)\Mod{4}.
\]

Ich erlaube mir hier auf eine Stelle der Abhandlung von \Name{Fuchs} aufmerksam zu machen, in welche, wie mir scheint, sich ein Irrthum eingeschlichen hat. Sind $m$, $n$ relative Primzahlen, und nähert sich $\omega=x+yi$ dem rationalen Werthe $\dfrac mn$ so an, dass $x$ constant $=\dfrac mn$ bleibt, und $y$ positiv unendlich klein wird, so nähert sich $k$, wie aus dem Fragmente von \Name{Riemann} oder auch aus der obigen Theorie folgt, dem Werthe
\[
\begin{array}{@{}l@{\quad}c@{\quad}l@{\quad}l@{\quad}c@{}}
k=\infty,&\text{wenn}&m\equiv1,&n\equiv1&(\text{mod. }2),\\[.6ex]
k=1,&\text{-}&m\equiv0,&n\equiv1&\text{-}\\[.6ex]
k=0,&\text{-}&m\equiv1,&n\equiv0&\text{-}
\end{array}
\]
ist; wenn dagegen $\omega=x+yi$ sich auf dieselbe Weise einem \emph{irrationalen} reellen Werth $x$ nähert, so ergiebt sich aus der obigen Theorie (vergl.\ den Schluss von \Sec{m-2}{\S.~2}.), dass $k$ sich \emph{keinem} bestimmten Werthe nähert, sondern unaufhörliche Schwankungen erleidet. Dies steht im Widerspruch mit dem Satze II.\ auf Seite~27 der genannten Abhandlung, in welchem behauptet wird, dass die Grösse $u$ ($=k^{-1}$ nach meiner Bezeichnung) sich immer einem der beiden Werthe Null oder Eins annähern müsse, und mir scheint, als
\NFolio{M}{287}sei der Beweis dieser Behauptung gerechten Bedenken unterworfen, namentlich in dem Theile, welcher auf die Worte „ou n'y parvînt pas“ (S.~26) folgt. Doch ist diese Abweichung von keiner wesentlichen Bedeutung für den Hauptgegenstand der sehr interessanten Abhandlung.

\ParTitle{7}{\OwnSec{7}Transformation.}

Ich will nun noch zum Schluss die Theorie der algebraischen Gleichungen zwischen Valenzen begründen, welche den Modulargleichungen in der Theorie der Transformation der elliptischen oder $\vartheta$-Functionen entsprechen. Es sei wieder $v=\operatorname{val}(\omega)$, und
\[
v_n=\operatorname{val}\Bigl(\frac{C+D\omega}{A+B\omega}\Bigr),
\]
wo $A$, $B$, $C$, $D$ vier beliebige \emph{ganze} Zahlen ohne gemeinschaftlichen Theiler und von positiver Determinante
\[
AD-BC=n
\]
bedeuten. Die Anzahl aller möglichen solchen Functionen $v_n$, welche einer gegebenen positiven ganzen Zahl $n$ entsprechen, ist endlich und leicht zu bestimmen. Es sei nämlich, wenn $A$, $B$, $C$, $D$ gegeben sind, $\partial$ der grösste positive gemeinschaftliche Theiler der beiden Zahlen
\[
B=\partial\beta,\quad D=\partial\delta,
\]
so ist
\[
n=a\partial,\quad\text{wo}\quad a=A\delta-C\beta;
\]
nun kann man, da $\beta$, $\delta$ relative Primzahlen sind, die beiden ganzen Zahlen $\alpha$, $\gamma$ stets und nur auf eine einzige Art so bestimmen, dass $\alpha\delta-\beta\gamma=1$ wird, und dass zugleich die Zahl
\[
c=C\alpha-A\gamma
\]
der Bedingung
\[
0\leqq c<a
\]
genügt; dann ist
\[
\begin{pmatrix}A,\,B\\C,\,D\end{pmatrix}
=\begin{pmatrix}\alpha,\,\beta\\\gamma,\,\delta\end{pmatrix}
\begin{pmatrix}a,\,0\\c,\,\partial\end{pmatrix},
\]
mithin
\[
v_n=\operatorname{val}\Bigl(\frac{C+D\omega}{A+B\omega}\Bigr)=\operatorname{val}\Bigl(\frac{c+\partial\omega}{a}\Bigr),
\]
und da $A$, $B$, $C$, $D$ keinen gemeinschaftlichen Theiler haben, so gilt dasselbe auch von den drei Zahlen $a$, $c$, $\partial$. Um daher für eine gegebene \NFolio{M}{288}Zahl $n$ alle möglichen Functionen $v_n$ zu erhalten, braucht man nur $a$ alle positiven Divisoren von $n$ durchlaufen zu lassen; für jeden solchen Divisor $a$ bestimmt sich $\partial$ durch die Gleichung $a\partial=n$; ist nun $e$ der grösste gemeinschaftliche Theiler von $a$ und $\partial$ so darf, wenn $\varphi(e)$ die Anzahl derjenigen Zahlen $0$, $1$, $2$, $\ldots$ $(e-1)$ bedeutet, welche relative Primzahlen zu $e$ sind, die Zahl $c$ alle diejenigen $\dfrac ae\varphi(e)$ Zahlen durchlaufen, welche relative Primzahlen zu $e$ sind und zugleich der Bedingung $0\leqq c<a$ genügen. Es lässt sich ferner leicht zeigen, dass je zwei verschiedenen Systemen von drei solchen Zahlen $a$, $c$, $\partial$ auch zwei nichtidentische Functionen
\[
v_n=\operatorname{val}\Bigl(\frac{c+\partial\omega}{a}\Bigr)
\]
entsprechen, und folglich ist die Anzahl aller wirklich verschiedenen Functionen $v_n$ gleich
\[
\sum\frac ae\varphi(e)=\psi(n),
\]
wo $a$ alle Divisoren von $n$ durchläuft, und $e$ jedesmal die oben angegebene Bedeutung hat. Aus dieser Form folgt sofort, wenn $n$, $n'$ relative Primzahlen sind, der Satz
\[
\psi(nn')=\psi(n)\psi(n');
\]
der Fall einer Primzahlpotenz ist leicht zu erledigen, und hieraus ergiebt sich allgemein
\[
\psi(n)=n\prod\Bigl(1+\frac1p\Bigr),
\]
wo $p$ alle verschiedenen in $n$ aufgehenden Primzahlen durchläuft.

Setzt man zur Abkürzung $\psi(n)=\nu$, und bezeichnet mit
\[
f_1(\omega),\quad f_2(\omega),\quad\ldots\quad f_\nu(\omega)
\]
die sämmtlichen verschiedenen in der Form
\[
\operatorname{val}\Bigl(\frac{C+D\omega}{A+B\omega}\Bigr)
\]
enthaltenen Functionen $v_n$, so sind, wenn $\alpha$, $\beta$, $\gamma$, $\delta$ vier bestimmte ganze Zahlen bedeuten, welche der Bedingung $\alpha\delta-\beta\gamma=1$ genügen, auch die $\nu$ Functionen
\[
f_1\Bigl(\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\Bigr),\quad f_2\Bigl(\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\Bigr),\quad\ldots\quad f_\nu\Bigl(\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\Bigr)
\]
\NFolio{M}{289}von einander verschieden; da ferner jedes System von vier ganzen Zahlen $A$, $B$, $C$, $D$ ohne gemeinschaftlichen Theiler, welche die Bedingung $AD-BC=n$ befriedigen, durch die Zusammensetzung
\[
\begin{pmatrix}A,\,B\\C,\,D\end{pmatrix}
\begin{pmatrix}\alpha,\,\beta\\\gamma,\,\delta\end{pmatrix}
=\begin{pmatrix}A',\,B'\\C',\,D'\end{pmatrix},
\]
wieder ein System von vier ganzen Zahlen $A'$, $B'$, $C'$, $D'$ liefert, welche keinen gemeinschaftlichen Theiler haben und der Bedingung $A'D'-B'C'=n$ genügen, so ist jede dieser Functionen identisch mit einer der $\nu$ Functionen $v_n$, und folglich ist ihr Complex identisch mit dem der Functionen $v_n$. Bedeutet daher $\sigma$ eine willkürliche, von $\omega$ unabhängige Grösse, so ist das über alle $\nu$ Functionen $v_n$ ausgedehnte Product
\[
\prod(\sigma-v_n)
\]
eine einwerthige Function von $\omega$, welche ungeändert bleibt, wenn $\omega$ durch eine beliebige aequivalente Grösse
\[
\frac{\gamma+\delta\omega}{\alpha+\beta\omega}
\]
ersetzt wird, und folglich kann man
\[
\prod(\sigma-v_n)=F_n(\sigma,v)
\]
setzen, wo $F_n(\sigma,v)$ eine ganze Function $\nu^{\text{ten}}$ Grades von $\sigma$ bedeutet, deren Coefficienten einwerthige Functionen von $v=\operatorname{val}(\omega)$ sind. Ist $v$ endlich, so gehört $\omega$ dem Innern des Gebietes $S$ an, und folglich ist jeder der $\nu$ Werthe $v_n$, also auch $F_n(\sigma,v)$ endlich. Wird aber $v=\infty$, so darf man annehmen, dass auch $\omega=\infty$ wird; da nun in diesem Falle
\[
1^\omega\operatorname{val}(\omega)=m,
\]
also
\[
1^{\frac{\partial}{a}\omega}\operatorname{val}\Bigl(\frac{c+\partial\omega}{a}\Bigr)=m1^{-\frac ca}
\]
wird, wo $m$ endlich und von Null verschieden ist (nämlich $=2^{-6}3^{-3}$, wie sich aus (16.)\ und (19.)\ in \Sec{m-6}{\S.~6}.\ ergiebt), so folgt, dass $F_n(\sigma,v)$ gleichzeitig mit $v$ unendlich gross wird, und zwar von der Ordnung
\[
\sum\frac{\partial}{a}\cdot\frac ae\varphi(e)=\sum\frac{\partial}{e}\varphi(e)=\sum\frac ae\varphi(e)=\nu;
\]
mithin ist
\[
F_n(\sigma,v)=\sigma^\nu+V_1\sigma^{\nu-1}+V_2\sigma^{\nu-2}+\cdots+V_\nu
\]
\NFolio{M}{290}auch eine ganze Function $\nu^{\text{ten}}$ Grades von $v$, und es ist z.~B.
\[
-V_1=\sum v_n=\frac{1}{m^{n-1}}v^n+\cdots
\]
eine ganze Function $n^{\text{ten}}$ Grades von $v$. Die $\nu$ Functionen $v_n$ sind daher algebraische Functionen von $v$, nämlich die Wurzeln der Gleichung
\[
F_n(v_n,v)=0.
\]

Diese \Example{89}Valenzgleichung ist irreductibel. Genügt nämlich die Function $v_n'=\operatorname{val}(n\omega)$ einer Gleichung von der Form
\[
G(v_n',v)=0,
\]
wo $G(\sigma,v)$ eine ganze rationale Function der beiden Grössen $\sigma$, $v$ bedeutet, so ist identisch
\[
G(\operatorname{val}(n\omega),\,\operatorname{val}(\omega))=0,
\]
folglich auch, wenn die vier ganzen Zahlen $\alpha$, $\beta$, $\gamma$, $\delta$ der Bedingung $\alpha\delta-\beta\gamma=1$ genügen,
\[
G\Bigl(\operatorname{val}\Bigl(\frac{n\gamma+n\delta\omega}{\alpha+\beta\omega}\Bigr),\,\operatorname{val}(\omega)\Bigr)=0;
\]
lässt sich nun zeigen, wie gleich geschehen soll, dass die Function
\[
\operatorname{val}\Bigl(\frac{n\gamma+n\delta\omega}{\alpha+\beta\omega}\Bigr)
\]
durch geeignete Wahl der vier Zahlen $\alpha$, $\beta$, $\gamma$, $\delta$ zur Uebereinstimmung mit jeder der $\nu$ Functionen
\[
v_n=\operatorname{val}\Bigl(\frac{c+\partial\omega}{a}\Bigr)
\]
gebracht werden kann, so genügt jede Function $v_n$ der Gleichung $G(v_n,v)=0$, mithin ist $G(\sigma,v)$ theilbar durch $F_n(\sigma,v)$, woraus die Irreductibilität dieser letzteren Function folgt. Es ist also nur noch zu beweisen, dass, wenn drei Zahlen $a$, $c$, $\partial$ ohne gemeinschaftlichen Theiler gegeben sind, welche der Bedingung $a\partial=n$ genügen, man immer acht ganze Zahlen $\alpha$, $\beta$, $\gamma$, $\delta$, $\alpha'$, $\beta'$, $\gamma'$, $\delta'$ so wählen kann, dass $\alpha\delta-\beta\gamma=\alpha'\delta'-\beta'\gamma'=1$ und
\[
\begin{pmatrix}1,\,0\\0,\,n\end{pmatrix}
\begin{pmatrix}\alpha,\,\beta\\\gamma,\,\delta\end{pmatrix}
=\begin{pmatrix}\alpha',\,\beta'\\\gamma',\,\delta'\end{pmatrix}
\begin{pmatrix}a,\,0\\c,\,\partial\end{pmatrix}
\]
wird. Die allgemeinste Art, solche Zahlen zu finden, ist die folgende (vergl.\ die zu Anfang dieses Paragraphen ausgeführte Reduction). Man wähle für $\delta$ eine beliebige Zahl, welche relative Primzahl zu $\partial$ ist, und setze
\[
\delta'=a\delta,
\]
\NFolio{M}{291}so kann man $\gamma$ so wählen, dass die Zahl
\[
\gamma'=\partial\gamma-c\delta
\]
relative Primzahl zu $\delta'$ wird; denn wie man auch $\gamma$ wählen mag, so ist $\gamma'$ jedenfalls untheilbar durch diejenigen Primzahlen, welche gleichzeitig in $a$ und in $\partial$, also in $e$ aufgehen, weil $a$, $c$, $\partial$ keinen gemeinschaftlichen Theiler haben, und weil $\delta$ relative Primzahl zu $\partial$ ist; bezeichnet man ferner mit $p$ das Product aller übrigen in $a$ aufgehenden Primzahlen (oder die Einheit, falls keine solche vorhanden sind), so ist $\partial$ relative Primzahl zu $p$, also auch zu $p\delta$, und folglich durchläuft $\gamma'$ gleichzeitig mit $\gamma$ ein \Example{77}vollständiges Restsystem (mod.~$p\delta$); mithin giebt es unendlich viele Werthe von $\gamma$, für welche $\gamma'$ relative Primzahl zu $p\delta$ und folglich auch zu $\delta'=a\delta$ wird. Nachdem $\delta$, $\gamma$ so gewählt sind, dass $\delta'$, $\gamma'$ relative Primzahlen werden, wähle man eine beliebige Lösung $\alpha'$, $\beta'$ der Gleichung
\[
\alpha'\delta'-\beta'\gamma'=1,
\]
und setze
\[
\alpha=a\alpha'+c\beta',\quad\beta=\partial\beta',
\]
so wird
\[
\alpha\delta-\beta\gamma=(a\alpha'+c\beta')\delta-\partial\beta'\gamma=\alpha'\delta'-\beta'\gamma'=1,
\]
und die gefundenen acht Zahlen erfüllen die obigen Forderungen, weil
\[
n\gamma=a\gamma'+c\delta',\quad n\delta=\partial\delta'
\]
ist.

Die Function $F_n(\sigma,v)$ ist symmetrisch in Bezug auf $\sigma$ und $v$, wenn $n>1$ ist. Denn aus der Identität
\[
F_n(\operatorname{val}(n\omega),\,\operatorname{val}(\omega))=0
\]
folgt, wenn man $\omega$ durch $\dfrac{\omega}{n}$ ersetzt, die Gleichung
\[
F_n\Bigl(v,\,\operatorname{val}\Bigl(\frac{\omega}{n}\Bigr)\Bigr)=0,
\]
und da $\operatorname{val}\Bigl(\dfrac{\omega}{n}\Bigr)$ eine der $\nu$ Functionen $v_n$ ist, so ergiebt sich aus der eben bewiesenen Irreductibilität, dass $F_n(v,\sigma)$ durch $F_n(\sigma,v)$ theilbar und folglich $=\pm F_n(\sigma,v)$ sein muss; da aber im Falle des unteren Zeichens die irreductible Function $F_n(\sigma,v)$ den Factor $(\sigma-v)$ enthalten würde, so muss, wenn $n>1$ ist, das obere Zeichen gelten.

Da die sämmtlichen Functionen $v_n$ nur specielle Fälle der in der Gleichung (11.)\ des \Sec{m-5}{\S.~5}.\ mit $v'$ bezeichneten Function bilden, so besitzt \NFolio{M}{292}die dortige Differentialgleichung (12.)\ unendlich viele particuläre Lösungen $v'=v_n$, welche algebraische Functionen von $v$ sind. Es lässt sich auch zeigen, dass sie keine anderen algebraischen Lösungen besitzen kann, und hieraus kann man, wie ich glaube, den Satz ableiten, dass alle Coefficienten der Function $F_n(\sigma,v)$ \emph{rationale} Zahlen sind. Ich bemerke schliesslich, dass man durch die Untersuchung der ganzen Function $F_n(v,v)$ oder auch der Discriminante der Function $F_n(\sigma,v)$ zur Theorie der singulären Moduln geführt wird, für welche die complexe Multiplication der elliptischen Functionen Statt findet; eine nähere Ausführung dieser Untersuchung, in welcher die Composition der quadratischen Formen eine wesentliche Rolle spielt, muss ich mir aber für eine andere Gelegenheit versparen.

\Dated{Braunschweig, den 12.~Juni 1877.}

\setcounter{footnote}{0}
\PaperStart{40}{2}{Erläuterungen zu zwei Fragmenten von Riemann (1892)}{1}
\NFolio{R}{466}\WTitle{}{}{Erläuterungen zu den Fragmenten XXVIII.}{Von R.~\Name{Dedekind}.}

Die Entstehungszeit (September 1852) des ersten der beiden Fragmente macht es wahrscheinlich, dass \Name{Riemann} darauf ausging, für die Abhandlung über die trigonometrischen Reihen (XII) Beispiele von Functionen zu finden, die unendlich oft in jedem Intervall unstetig werden, und vielleicht sollte die zweite Untersuchung, welche sich auf einem kaum leserlichen Blatte findet, demselben Zwecke dienen. Die hier von \Name{Riemann} benutzte Methode zur Bestimmung des Verhaltens der in der Theorie der elliptischen Functionen auftretenden Modulfunctionen für den Fall, dass das complexe Periodenverhältniss
\[
\omega = \frac{K'i}{K} = \frac{\log q}{\pi i}
\tag*{(1)}
\]
sich einem rationalen Werthe nähert, gestattet aber zugleich eine sehr interessante Anwendung auf die sogenannte Theorie der unendlich vielen Formen der $\vartheta$-Functionen, nämlich auf die Bestimmung der bei der Transformation erster Ordnung auftretenden Constanten, welche bekanntlich von \Name{Jacobi} und \Name{Hermite} auf die \Name{Gauss}'schen Summen, also auf die Theorie der quadratischen Reste zurückgeführt ist. Die Darstellung dieses Zusammenhangs bildet den Gegenstand der folgenden Erläuterungen.

Den Mittelpunkt der Theorie dieser Modulfunctionen, welche man auch ganz unabhängig von der der elliptischen Functionen aufstellen kann, und welche seit dem Erscheinen der ersten Auflage von \Name{Riemann's} Werken der Gegenstand zahlreicher Untersuchungen geworden ist, bildet in gewissem Sinne die Function
\[
\eta(\omega) = 1^{\frac{\omega}{24}}\,\prod(1-1^{\omega\nu}) = q^{\frac{1}{12}}\,\prod(1-q^{2\nu}),
\tag*{(2)}
\]
wo zur Abkürzung
\[
e^{2\pi iz} = 1^{z}, \quad \text{also}\ \ q = 1^{\frac{\omega}{2}}
\tag*{(3)}
\]
gesetzt ist, und wo das Productzeichen sich auf alle natürlichen Zahlen $\nu$ erstreckt. Da diese Function der complexen Variablen $\omega = x + yi$, deren Ordinate $y$ stets positiv ist, im Innern des
\NFolio{R}{467}hierdurch begrenzten, einfach zusammenhängenden Gebietes nirgends Null oder unendlich gross wird, so sind auch alle Potenzen von $\eta(\omega)$ mit beliebigen Exponenten, und ebenso $\log\eta(\omega)$ durchaus einwerthige Functionen von $\omega$, sobald ihr Werth an einer bestimmten Stelle festgesetzt ist. Die Function $\log\eta(\omega)$ soll dadurch definirt werden, dass, wenn $y$ über alle Grenzen wächst, also $q$ verschwindet, die Grösse
\[
\log\eta(\omega) - \frac{\omega\pi i}{12} = 0
\tag*{(4)}
\]
wird; dann ist $\log\eta(\omega)$ conjugirt mit $\log\eta(-\omega')$, wo $\omega'$, wie immer im Folgenden, die mit $\omega$ conjugirte Grösse bedeutet. Nun ist bekanntlich (Fundam. nova \S.~36)
\begin{align*}
&\eta(2\omega)\,\eta\Bigl(\frac{\omega}{2}\Bigr)\eta\Bigl(\frac{1+\omega}{2}\Bigr) = 1^{\frac{1}{48}}\,\eta(\omega)^3,\\
&\sqrt[4]{k} = 1^{\frac{1}{48}}\sqrt{2}\,\frac{\eta(2\omega)}{\eta\Bigl(\frac{1+\omega}{2}\Bigr)},\\
&\sqrt[4]{k'} = 1^{\frac{1}{48}}\,\frac{\eta\Bigl(\frac{\omega}{2}\Bigr)}{\eta\Bigl(\frac{1+\omega}{2}\Bigr)},\\
&\sqrt{\frac{2K}{\pi}} = 1^{-\frac{1}{24}}\,\frac{\eta\Bigl(\frac{1+\omega}{2}\Bigr)^2}{\eta(\omega)},
\end{align*}
also nach der obigen Festsetzung:
\[
\begin{aligned}
&\log\eta(2\omega) + \log\eta\Bigl(\frac{\omega}{2}\Bigr) + \log\eta\Bigl(\frac{1+\omega}{2}\Bigr) = \frac{\pi i}{24} + 3\log\eta(\omega)\\
&\log k = \log 4 + \frac{\pi i}{6} + 4\log\eta(2\omega) - 4\log\eta\Bigl(\frac{1+\omega}{2}\Bigr)\\
&\log k' = \frac{\pi i}{6} + 4\log\eta\Bigl(\frac{\omega}{2}\Bigr) - 4\log\eta\Bigl(\frac{1+\omega}{2}\Bigr)\\
&\log\frac{2K}{\pi} = -\frac{\pi i}{6} + 4\log\eta\Bigl(\frac{1+\omega}{2}\Bigr) - 2\log\eta(\omega),
\end{aligned}
\tag*{(5)}
\]
wo die Logarithmen linker Hand (wie in den Fund. nova \S.~40) als einwerthige Functionen von $\omega$ so definirt sind, dass die drei Grössen
\begin{gather*}
\log k - \log 4 - \frac{\omega\pi i}{2} = \log k - \log 4\sqrt{q},\\
\log k' \quad\text{und}\quad \log\frac{2K}{\pi}
\end{gather*}
mit $q$ unendlich klein werden.

Aus diesem Verhalten der Functionen ergiebt sich nun mit Hülfe der Transformation erster Ordnung der $\vartheta$-Functionen das von \Name{Riemann} untersuchte Verhalten bei Annäherung von $\omega$ an einen reellen
\NFolio{R}{468}rationalen Werth, wobei $q$ sich zugleich einer bestimmten \Example{23}Einheitswurzel $q_0$ nähert. Setzt man
\begin{align*}
\vartheta_1(z,\omega) &= \sum 1^{(s+\frac12)^2\frac{\omega}{2}+(s+\frac12)(z-\frac12)}\\
&= 2\eta(\omega)\,1^{\frac{\omega}{12}}\sin z\pi\,\prod(1-1^{\omega\nu+z})(1-1^{\omega\nu-z}),
\end{align*}
wo die Summation auf alle ganzen Zahlen $s$ auszudehnen ist, so wird, wenn man die nach $z$ genommene Derivirte durch einen Accent bezeichnet,
\[
\vartheta'_1(0,\omega) = 2\pi\eta(\omega)^3.
\]

Sind nun $\alpha, \beta, \gamma, \delta$ vier der Bedingung
\[
\alpha\delta - \beta\gamma = 1
\tag*{(6)}
\]
genügende ganze Zahlen, so ist bekanntlich
\[
\vartheta_1\Bigl(z,\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\Bigr) = c\sqrt{\alpha+\beta\omega}\;1^{\frac12\beta(\alpha+\beta\omega)z^2}\,\vartheta_1\bigl((\alpha+\beta\omega)z,\omega\bigr),
\]
wo $c$ eine von $\alpha, \beta, \gamma, \delta$ und der Wahl der Quadratwurzel abhängige achte Einheitswurzel bedeutet, deren Bestimmung von \Name{Hermite} auf die \Name{Gauss}'schen Summen zurückgeführt ist (\Name{Liouville's} Journal, Serie II. T. III. 1858). Für $z = 0$ ergiebt sich hieraus
\[
\vartheta'_1\Bigl(0,\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\Bigr) = c(\alpha+\beta\omega)^{\frac{3}{2}}\,\vartheta'_1(0,\omega),
\]
also
\[
\eta\Bigl(\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\Bigr) = c^{\frac13}(\alpha+\beta\omega)^{\frac12}\,\eta(\omega),
\tag*{(7)}
\]
und aus dieser Transformation von $\eta(\omega)$ ist diejenige von $\log\eta(\omega)$ abzuleiten.

Der Fall $\beta = 0$ erledigt sich unmittelbar durch die Definitionen (2) und (4) von $\eta(\omega)$, $\log\eta(\omega)$ und giebt
\[
\log\eta(1+\omega) = \log\eta(\omega) + \frac{\pi i}{12},
\tag*{(8)}
\]
oder allgemeiner, wenn $n$ irgend eine ganze Zahl ist,
\[
\log\eta(n+\omega) = \log\eta(\omega) + \frac{n\pi i}{12}.
\tag*{(9)}
\]

Ist aber $\beta$ von Null verschieden, so wird die Grösse $\mu = -(\alpha+\beta\omega)^2$ nirgends negativ, und man kann folglich $\log\mu$ eindeutig so definiren, dass der imaginäre Bestandtheil stets zwischen $\pm\pi i$ bleibt, und folglich conjugirten Werthen von $\mu$ auch conjugirte Werthe von $\log\mu$ entsprechen; dann wird zufolge (7)
\[
\log\eta\Bigl(\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\Bigr) = \log\eta(\omega) + \frac14\log\Bigl\{-(\alpha+\beta\omega)^2\Bigr\} + (\alpha, \beta, \gamma, \delta)\,\frac{\pi i}{12},
\tag*{(10)}
\]
\NFolio{R}{469}wo $(\alpha, \beta, \gamma, \delta)$ eine durch $\alpha, \beta, \gamma, \delta$ vollständig bestimmte \emph{ganze} Zahl bedeutet, welche dieselbe bleibt, wenn diese vier Zahlen mit $(-1)$ multiplicirt werden. Die vollständige Bestimmung dieser Zahl leistet offenbar noch sehr viel mehr, als die der obigen Einheitswurzel $c$, und bildet den eigentlichen Gegenstand der folgenden Untersuchung.

Zunächst lässt sich $(\alpha, \beta, \gamma, \delta)$ auf eine nur von $\alpha, \beta$ abhängige Zahl zurückführen. Genügen nämlich die Zahlen $\gamma', \delta'$ ebenfalls der Bedingung $\alpha\delta' - \beta\gamma' = 1$, so ist bekanntlich $\gamma' = \gamma + n\alpha$, $\delta' = \delta + n\beta$, wo $n$ jede ganze Zahl bedeutet; mithin wird nach (9)
\[
\log\eta\Bigl(\frac{\gamma'+\delta'\omega}{\alpha+\beta\omega}\Bigr) = \log\eta\Bigl(n+\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\Bigr) = \log\eta\Bigl(\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\Bigr) + \frac{n\pi i}{12},
\]
und hieraus folgt nach (10), dass
\[
(\alpha, \beta, \gamma', \delta') - \frac{\delta'}{\beta} = (\alpha, \beta, \gamma, \delta) - \frac{\delta}{\beta}
\]
nur von den beiden Zahlen $\alpha, \beta$ abhängt; man kann daher
\[
\beta(\alpha, \beta, \gamma, \delta) = \alpha + \delta - 2(\alpha, \beta),
\tag*{(11)}
\]
also
\[
\log\eta\Bigl(\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\Bigr) = \log\eta(\omega) + \frac14\log\Bigl\{-(\alpha+\beta\omega)^2\Bigr\} + \frac{\alpha+\delta-2(\alpha,\beta)}{12\beta}\,\pi i
\tag*{(12)}
\]
setzen, wo $2(\alpha, \beta)$ und, wie sich später ergiebt, auch $(\alpha, \beta)$ selbst eine \emph{ganze}, lediglich von den beiden relativen Primzahlen $\alpha, \beta$ abhängende Zahl bedeutet; zugleich ergiebt sich
\[
(-\alpha, -\beta) = -(\alpha, \beta).
\tag*{(13)}
\]
Ersetzt man ferner alle Glieder der Gleichung (12) durch die zugehörigen conjugirten Grössen, so erhält man nach den obigen Bemerkungen
\[
\log\eta\Bigl(-\frac{\gamma+\delta\omega'}{\alpha+\beta\omega'}\Bigr) = \log\eta(-\omega') + \frac14\log\Bigl\{-(\alpha+\beta\omega')^2\Bigr\} - \frac{\alpha+\delta-2(\alpha,\beta)}{12\beta}\,\pi i,
\]
und da die linke Seite nach (12) auch in der Form
\[
\log\eta\Bigl(\frac{-\gamma+\delta(-\omega')}{\alpha-\beta(-\omega')}\Bigr) = \log\eta(-\omega') + \frac14\log\Bigl\{-(\alpha+\beta\omega')^2\Bigr\} + \frac{\alpha+\delta-2(\alpha,-\beta)}{12(-\beta)}\,\pi i
\]
dargestellt werden kann, so ergiebt sich
\[
(\alpha, -\beta) = (\alpha, \beta)
\tag*{(14)}
\]
und zufolge (13) auch
\[
(-\alpha, \beta) = -(\alpha, \beta).
\tag*{(15)}
\]

\NFolio{R}{470}Soll ferner der Satz (12) auch noch für den Fall $\beta = 0$, $\alpha = \delta = \pm 1$ gelten, so ist die Definition des Symbols $(\alpha, \beta)$ durch die Festsetzung
\[
(\pm 1, 0) = \pm 1
\tag*{(16)}
\]
zu vervollständigen, welche auch mit (13), (14), (15) harmonirt.

Aus (15) folgt $(0, \pm 1) = 0$; setzt man daher $\alpha = 0$, $\beta = 1$, $\gamma = -1$, $\delta = 0$, so geht der Satz (12) über in den speciellen Fall der \Example{15}complementären Transformation
\[
\log\eta\Bigl(\frac{-1}{\omega}\Bigr) = \log\eta(\omega) + \frac14\log(-\omega^2).
\tag*{(17)}
\]
Ersetzt man nun in dem Satze (12) die Grösse $\omega$ durch $1 + \omega$ und durch $\frac{-1}{\omega}$, und drückt die Grössen
\[
\log\eta\Bigl(\frac{\gamma+\delta+\delta\omega}{\alpha+\beta+\beta\omega}\Bigr) \quad\text{und}\quad \log\eta\Bigl(\frac{\delta-\gamma\omega}{\beta-\alpha\omega}\Bigr)
\]
wieder nach dem Satze (12) durch $\log\eta(\omega)$ aus, so erhält man mit Rücksicht auf (8) und (17) leicht die beiden folgenden, für \emph{jedes} Paar von relativen Primzahlen $\alpha, \beta$ geltenden Sätze
\begin{gather*}
(\alpha+\beta, \beta) = (\alpha, \beta) \tag*{(18)}\\
2\alpha(\alpha, \beta) + 2\beta(\beta, \alpha) = 1 + \alpha^2 + \beta^2 - 3(\alpha\beta), \tag*{(19)}
\end{gather*}
wo $(\alpha\beta)$ den absoluten Werth von $\alpha\beta$ bedeutet. Mit Zuziehung des letzteren Satzes, welcher in naher Beziehung zu dem Reciprocitätssatze in der Theorie der quadratischen Reste steht, kann man der Gleichung (11) auch die Form
\[
(\alpha, \beta, \gamma, \delta) = 2\gamma(\alpha, \beta) + 2\delta(\beta, \alpha) - (\alpha\gamma + \beta\delta) \pm 3\alpha\delta
\tag*{(20)}
\]
geben, wo das Vorzeichen $\pm$ so zu wählen ist, dass $\pm\alpha\beta$ der absolute Werth von $\alpha\beta$ wird; hierdurch erscheint die zuerst in (10) auftretende Zahl $(\alpha, \beta, \gamma, \delta)$ wieder in Form einer ganzen Zahl.

Es leuchtet nun ein, dass die beiden Sätze (18) und (19) nicht nur die früheren Eigenschaften (13) bis (16) in sich schliessen, sondern auch ausreichen, um in jedem Falle den Werth des Symbols $(\alpha, \beta)$ durch eine Kettenbruch-Entwicklung vollständig und zwar als \emph{ganze} Zahl zu bestimmen. Dies geht schon aus dem Satze
\[
(\alpha, \alpha+\beta) = (\alpha, \beta) - (\beta, \alpha) + \beta - \alpha, \quad \text{wenn}\ \alpha\beta \geqq 0,
\tag*{(21)}
\]
hervor, welcher leicht aus (18) und (19) abgeleitet wird; und umgekehrt leuchtet ein, dass dieser Satz (21) in Verbindung mit (18), d. h. mit dem Satze
\[
(\alpha', \beta) = (\alpha, \beta), \quad \text{wenn}\ \alpha' \equiv \alpha\Mod{\beta},
\tag*{(22)}
\]
ebenfalls die vollständige Bestimmung des Symbols $(\alpha, \beta)$ enthält und
\NFolio{R}{471}eine sehr bequeme Berechnung einer Tabelle liefert. Es ist endlich sehr zweckmässig, dem Symbol $(\alpha, \beta)$ auch dann eine bestimmte Bedeutung beizulegen, wenn die ganzen Zahlen $\alpha, \beta$ nicht relative Primzahlen sind, sondern einen beliebigen (positiven) grössten gemeinsamen Theiler $p$ haben; in diesem Falle setzen wir
\[
(\alpha, \beta) = p\Bigl(\frac{\alpha}{p},\ \frac{\beta}{p}\Bigr),
\tag*{(23)}
\]
weil dann offenbar die beiden Sätze (21), (22) ungeändert bestehen bleiben, während freilich das erste Glied 1 auf der rechten Seite des Satzes (19) durch $p^2$ zu ersetzen ist; aber in den beiden Sätzen (21), (22) ist jetzt auch ohne Zuziehung von (23) die vollständige Bestimmung von $(\alpha, \beta)$ enthalten, und sie gelten sogar für den Fall $\alpha = \beta = 0$, wenn
\[
(0, 0) = 0
\tag*{(24)}
\]
gesetzt wird. Durch diese Erweiterung des Symbols $(\alpha, \beta)$ gelingt es oft, solche Sätze, die sonst in verschiedene Fälle zerfallen würden, in einem einzigen Ausspruch zu vereinigen (vergl. die in (28), (34) enthaltenen Sätze).

Obgleich nun das Symbol $(\alpha, \beta)$ durch die Eigenschaften (21), (22) für jedes Paar von ganzen rationalen Zahlen $\alpha, \beta$ vollständig bestimmt ist, so würde es doch schwer sein, aus ihnen einen allgemeinen Ausdruck für dasselbe abzuleiten. Mit Hülfe der von \Name{Riemann} in dem zweiten Fragmente angewandten Methode gelingt es aber, einen solchen Ausdruck in Form einer endlichen Summe aufzustellen. Diese Methode besteht in der Untersuchung des Verhaltens der Modulfunctionen, wenn $\omega = x + yi$ sich einem rationalen, in den kleinsten Zahlen ausgedrückten Bruche $\dfrac{-\alpha}{\beta}$ annähert. Geschieht diese Annäherung in der Weise, dass $\alpha + \beta x$ unendlich klein von höherer Ordnung wird als $\sqrt{y}$, so wird die Ordinate der in dem Satze (12) auftretenden Grösse
\[
\omega_1 = \frac{\gamma + \delta\omega}{\alpha + \beta\omega} = \frac{\delta}{\beta} - \frac{1}{\beta(\alpha + \beta\omega)}
\]
positiv unendlich gross, mithin nach (4)
\[
\log\eta(\omega_1) - \frac{\omega_1\pi i}{12} = 0,
\]
also
\[
\log\eta(\omega) + \frac{\pi i}{12\beta(\alpha + \beta\omega)} + \frac14\log\Bigl\{-(\alpha + \beta\omega)^2\Bigr\} = \frac{2(\alpha, \beta) - \alpha}{12\beta}\pi i;
\]
ersetzt man, um sich der Bezeichnung von \Name{Riemann} zu nähern, $\alpha, \beta$ durch $-m, n$, so kann man diesen Satz so aussprechen: nähert sich
\NFolio{R}{472}die Variable $\omega = x + yi$ dem \emph{irreducibelen} Bruche $m:n$ so an, dass $nx - m$ von höherer Ordnung unendlich klein wird als $\sqrt{y}$, so wird zuletzt
\[
\log\eta(\omega) + \frac{\pi i}{12n(n\omega - m)} + \frac14\log\Bigl\{-(n\omega - m)^2\Bigr\} = \frac{m - 2(m, n)}{12n}\pi i.
\tag*{(25)}
\]
Unterwirft man aber die Annäherung der schärferen Bedingung, dass $nx - m$ von höherer Ordnung unendlich klein wird als $y^2$, so verschwinden gleichzeitig die imaginären Bestandtheile des zweiten und dritten Gliedes links, und folglich ergiebt sich durch Subtraction der conjugirten Grössen \Example{6}der Annäherungssatz
\[
\log\eta(\omega) - \log\eta(-\omega') = \frac{m - 2(m, n)}{6n}\pi i,
\tag*{(26)}
\]
welcher zufolge der obigen Erweiterung des Symbols $(m, n)$ auch dann gilt, wenn die ganzen Zahlen $m, n$ irgend welchen \emph{gemeinsamen Theiler} haben.

Bevor wir denselben benutzen, um unsere Aufgabe zu lösen, bemerken wir noch Folgendes. Sind $a, \partial$ positive ganze Zahlen und $c$ eine beliebige ganze Zahl, und genügt die Annäherung von $\omega$ an ihren rationalen Grenzwerth der letzten, schärferen Bedingung, so gilt dasselbe offenbar auch für die Annäherung der Grösse
\[
\frac{c + \partial\omega}{a} \text{ an den Werth } \frac{cn + \partial m}{an},
\]
und folglich wird gleichzeitig mit (26) auch die Annäherung
\[
\log\eta\Bigl(\frac{c + \partial\omega}{a}\Bigr) - \log\eta\Bigl(-\frac{c + \partial\omega'}{a}\Bigr) = \frac{cn + \partial m - 2(cn + \partial m, an)}{6an}\pi i
\]
eintreten. Nun besteht, wenn $p$ eine \emph{Primzahl} ist, der aus der Transformation $p$ter Ordnung oder aus (2) leicht abzuleitende Satz
\[
\log\eta(p\omega) + \sum\log\eta\Bigl(\frac{s + \omega}{p}\Bigr) = \frac{(p - 1)\pi i}{24} + (p + 1)\log\eta(\omega),
\tag*{(27)}
\]
wo $s$ in der Summe die $p$ Zahlen $0, 1, 2 \ldots (p - 1)$ zu durchlaufen hat; zieht man hiervon die durch den Uebergang zu den conjugirten Grössen entstehende Gleichung ab, so ergiebt sich durch die Grenzannäherung der Satz
\[
p(pm, n) + \sum(m + ns, np) = p(p + 1)(m, n),
\tag*{(28)}
\]
wo $s$ ein beliebiges vollständiges Restsystem (mod.~$p$) durchlaufen muss. Aus dem Satze (27) lassen sich auf verschiedene Weise allgemeinere Sätze ableiten, die für beliebige zusammengesetzte Zahlen $p$ gelten, und aus jedem dieser Sätze entspringt wieder ein ähnlicher Satz über
\NFolio{R}{473}das Symbol $(m, n)$; doch dürfen wir auf diese, an sich sehr interessanten Eigenschaften der Function $\log\eta(\omega)$ und des Symbols $(m, n)$ hier nicht eingehen.

Indem wir uns nun unserer Aufgabe zuwenden, benutzen wir die aus (2) und (4) folgende Darstellung
\[
\log\eta(\omega) = \frac{\omega\pi i}{12} + \sum\log(1 - 1^{\omega\nu}),
\tag*{(29)}
\]
wo $\nu$ alle natürlichen Zahlen durchläuft, und die Logarithmen rechts zugleich mit $1^{\omega}$ verschwinden; es wird daher
\[
\log(1 - 1^{\omega\nu}) = -\sum\frac{1^{\omega\nu\mu}}{\mu},
\]
wo auch $\mu$ alle natürlichen Zahlen durchläuft, und wenn man die Summation nach $\nu$ ausführt, so erhält man die Umformung von Jacobi (Fund. nova \S.~39)
\[
\log\eta(\omega) = \frac{\omega\pi i}{12} - \sum\frac{1}{\mu}\cdot\frac{1^{\omega\mu}}{1 - 1^{\omega\mu}},
\tag*{(30)}
\]
mithin
\[
\log\eta(\omega) - \log\eta(-\omega') = \frac{(\omega + \omega')\pi i}{12} - \sum\frac{a_\mu}{\mu},
\]
wo zur Abkürzung
\[
a_\mu = \frac{1}{1 - 1^{\omega\mu}} - \frac{1}{1 - 1^{-\omega'\mu}}
\]
gesetzt ist.

Jetzt lassen wir die positive Ordinate $y$ der Grösse $\omega = x + yi$ unendlich klein werden, während die Abscisse $x$ von vornherein den \emph{constanten rationalen} Werth $m:n$ besitzen soll, wodurch die obige, schärfere Bedingung offenbar erfüllt ist. Die ganzen Zahlen $m, n$ dürfen im Folgenden einen beliebigen gemeinsamen Theiler haben, doch nehmen wir den Nenner $n$ als \emph{positiv} an. Setzen wir zur Abkürzung
\[
1^x = 1^{\frac{m}{n}} = e^{\frac{2m\pi i}{n}} = \theta;\quad 1^{yi} = e^{-2\pi y} = r,
\]
so genügt die Constante $\theta$ der Bedingung $\theta^n = 1$, und $r$ bedeutet einen variablen positiven echten Bruch, der wachsend sich dem Werthe 1 annähert; zugleich ist
\[
a_\mu = \frac{1}{1 - \theta^\mu r^\mu} - \frac{1}{1 - \theta^{-\mu} r^\mu},
\]
und es handelt sich um die Bestimmung des Grenzwerthes von
\[
\log\eta(\omega) - \log\eta(-\omega') = \frac{m\pi i}{6n} - \sum\frac{a_\mu}{\mu}.
\]

\NFolio{R}{474}Durch Vereinigung von je zwei Zählern $a_\mu$, welche den Zahlen $\mu = sn + \nu$ und $\mu = (s + 1)n - \nu$ entsprechen, wo $0 < \nu < \frac12n$, ergiebt sich nun leicht, dass der absolute Betrag der Summe
\[
A_\mu = a_1 + a_2 + \cdots + a_\mu
\]
für alle Werthe von $r$ einschliesslich $r = 1$ unterhalb einer von $r$ und $\mu$ unabhängigen, endlichen Constanten bleibt, und hieraus folgt nach einem allgemeinen Satze\Fn{Dirichlet, Vorlesungen über Zahlentheorie, Aufl.~2. \S.~143.}, dass die Reihe
\[
\sum\frac{a_\mu}{\mu} = \sum A_\mu\Bigl(\frac{1}{\mu} - \frac{1}{\mu + 1}\Bigr),
\]
\emph{wenn ihre Glieder nach wachsenden} $\mu$ \emph{geordnet werden}, auch noch für $r = 1$ convergirt und an dieser Stelle stetig ist; mit Rücksicht auf den Satz (26) ergiebt sich daher
\[
\frac{(m, n)\pi i}{3n} = \sum\frac{b_\mu}{\mu},
\]
wo
\[
b_\mu = \lim a_\mu = 0 \text{ oder } = \frac{1}{1 - \theta^\mu} - \frac{1}{1 - \theta^{-\mu}},
\]
je nachdem $\theta^\mu = 1$ ist oder nicht; durch Anwendung der Transformation
\[
\frac{1}{1 - \theta^\mu} = -\frac{1}{n}\sum\sigma\theta^{\mu\sigma},
\]
wo $\sigma$ die Werthe $1, 2 \ldots (n - 1)$ durchläuft, erhält man aber die für \emph{alle} $\mu$ geltende Darstellung
\[
b_\mu = \frac{1}{n}\sum\sigma(\theta^{-\mu\sigma} - \theta^{\mu\sigma}),
\]
aus welcher sich die Summe unserer unendlichen Reihe auch ohne Benutzung bestimmter Integrale sehr leicht ergiebt.

Ist $z$ irgend ein reeller Werth, so wollen wir den von $z$ um eine ganze Zahl abstehenden, zwischen $\pm\frac12$ liegenden Werth der Deutlichkeit halber nicht mit $(z)$, sondern mit $\Saw{z}$ bezeichnen; für solche Werthe von $z$ aber, welche in der Mitte zwischen zwei ganzen Zahlen liegen, soll nach \Name{Riemann} (S.~242 und 457) die hier unstetige periodische Function $\Saw{z} = 0$, also gleich dem arithmetischen Mittel aus den beiden unendlich nahe benachbarten Werthen $\Saw{z + 0} = -\frac12$ und $\Saw{z - 0} = +\frac12$ gesetzt werden. Nach einem sehr bekannten
\NFolio{R}{475}Satze aus der Theorie der trigonometrischen Reihen, der sich auch unmittelbar aus der Logarithmen-Reihe ergiebt, gilt dann stets die Darstellung
\[
2\pi i\Saw{z}=\sum\frac{(-1)^{\mu}(1^{-z\mu}-1^{z\mu})}{\mu},
\]
wo $\mu$ die natürlichen Zahlen wachsend durchläuft, also auch
\[
2\pi i\SAW{z-\frac12}=\sum\frac{1^{-z\mu}-1^{z\mu}}{\mu}.
\tag*{(31)}
\]
Hieraus folgt
\[
\sum\frac{\theta^{-\mu\sigma}-\theta^{\mu\sigma}}{\mu}=2\pi i\SAW{\frac{\sigma m}{n}-\frac12},
\]
mithin
\[
\frac{(m,n)}{6n}=\sum\frac{\sigma}{n}\SAW{\frac{\sigma m}{n}-\frac12};
\]
da aber, wie sich durch Verwandlung von $\sigma$ in $n-\sigma$ ergiebt,
\[
\frac12\sum\SAW{\frac{\sigma m}{n}-\frac12}=0
\]
ist, so erhält man hieraus leicht durch Subtraction den folgenden Ausdruck
\[
(m,n)=6n\sum\SAW{\frac{s}{n}-\frac12}\SAW{\frac{ms}{n}-\frac12},
\tag*{(32)}
\]
wo $n$ positiv angenommen ist, und $s$ ein beliebiges vollständiges Restsystem (mod.~$n$) durchläuft. Dieser Ausdruck für das Symbol $(m,n)$ in Form einer endlichen Summe gestattet noch manche Umformungen und Vereinfachungen, auf welche wir unten noch näher eingehen wollen. Dass derselbe auch dann gilt, wenn die Zahlen $m$, $n$ einen beliebigen (positiven) gemeinschaftlichen Theiler $p$ haben, lässt sich mit Rücksicht auf (23) nachträglich mit Hülfe des auch sonst wichtigen Satzes
\[
\sum\SAW{\frac{x+p'}{p}-\frac12}=\SAW{x-\frac12}
\tag*{(33)}
\]
leicht bestätigen, in welchem $x$ eine beliebige reelle Zahl bedeutet und $p'$ ein vollständiges Restsystem (mod.~$p$) durchläuft.

Machen wir jetzt die Voraussetzung, dass $m$, $n$ \emph{relative Primzahlen} sind, und setzen wir zur Abkürzung
\[
\begin{aligned}
&B=\frac{\pi i}{24n(n\omega-m)},\quad C=\frac14\log\Bigl\{-(n\omega-m)^2\Bigr\},\\
&\mu=\frac{1-(-1)^{m}}{2},\quad \nu=\frac{1-(-1)^{n}}{2},
\end{aligned}
\]
so ist $(1-\mu)(1-\nu)=0$, $m\equiv\mu$, $n\equiv\nu\Mod{2}$, und aus dem Annäherungs-Satze (25)
\[
\log\eta(\omega)=\frac{m-2(m,n)}{12n}\,\pi i-2B-C
\]
\NFolio{R}{476}folgt gleichzeitig
\[
\begin{aligned}
&\log\eta(2\omega)=\frac{m-(2m,n)}{6n}\,\pi i-(4-3\nu)\,B-C+\frac{\nu}{2}\log 2\Sic{nu2}\\
&\log\eta\Bigl(\frac{\omega}{2}\Bigr)=\frac{m-2(m,2n)}{24n}\,\pi i-(4-3\mu)\,B-C+\frac{1-\mu}{2}\log 2\\
&\log\eta\Bigl(\frac{1+\omega}{2}\Bigr)=\frac{m+n-2(m+n,2n)}{24n}\pi i+(2-3\mu-3\nu)B-C+\frac{\mu+\nu-1}{2}\log 2;
\end{aligned}
\]
die hier auftretenden Symbole sind zufolge (28) durch die stets geltende Relation
\[
2(2m,n)+(m,2n)+(m+n,2n)=6(m,n)
\tag*{(34)}
\]
mit einander verbunden. Gleichzeitig ergeben sich hieraus zufolge (5) die Annäherungen
\[
\begin{aligned}
\log k\;\; &=\frac{3m+2(m+n,2n)-4(2m,n)}{6n}\pi i+(\mu+2\nu-2)(12B-2\log 2)\\
\log k'\;\; &=\frac{(m+n,2n)-(m,2n)}{3n}\,\pi i+(2\mu+\nu-2)(12B-2\log 2)\\
\log\frac{2K}{\pi} &=\frac{(m,n)-(m+n,2n)}{3n}\,\pi i+(1-\mu-\nu)(12B-2\log 2)-2C.
\end{aligned}
\tag*{(35)}
\]

Die Vergleichung dieser Sätze mit den acht Formeln des zweiten Fragmentes ergiebt, dass \Name{Riemann} auf die Bestimmung der unendlich grossen \emph{reellen} Bestandtheile, welche in den Gliedern mit $B$, $C$ enthalten sind, weniger Werth gelegt hat; sie sind zum Theil ungenau dargestellt, zum Theil ganz weggelassen. Auch in den \emph{imaginären} Bestandtheilen fanden sich (bei der dritten, vierten und fünften Formel) einige kleine Versehen, die sich aber ohne Zwang schon in der ersten Auflage berichtigen liessen, während die reellen Theile auch jetzt ungeändert abgedruckt werden. Dass die \Name{Riemann}'schen Formeln in den imaginären Bestandtheilen mit den vorstehenden Sätzen (35) übereinstimmen, ist nicht überall auf den ersten Blick zu erkennen, und es würde zu weit führen, diese Uebereinstimmung hier vollständig nachzuweisen; doch wollen wir, weil der Gegenstand wichtig genug ist, zur Erleichterung noch folgende Bemerkungen hinzufügen.

Unter dem Nenner einer rationalen Zahl $x$ verstehen wir immer die kleinste positive ganze Zahl $n$, für welche das Product $nx$ ebenfalls eine ganze Zahl $m$ wird, und diese nennen wir den Zähler von $x$. Es giebt dann immer unendlich viele Zahlen $x'$, welche denselben Nenner $n$ haben, und deren Zähler $m'$ der Congruenz $mm'\equiv 1\Mod{n}$ genügen, und jede solche Zahl $x'$ soll \Example{34}ein Gefährte (socius) von $x$ heissen (vergl. Art. 77 der Disqu. Arithm.). Nennt man zwei Zahlen $x$, $y$ schlechthin congruent, wenn ihre Differenz eine ganze Zahl ist,
\NFolio{R}{477}und bezeichnet dies durch $x\equiv y$, so entspricht jeder Classe von congruenten Zahlen $x$ eine und nur eine Classe von Zahlen $x'$, und wenn $p$ eine ganze Zahl und zwar relative Primzahl zu $n$ bedeutet, so ist $p(px')'\equiv x$. Setzen wir nun zur Abkürzung
\[
D(x)=\frac{(m,n)}{u}\Sic{u36}=6\sum\SAW{\frac{s}{n}-\frac12}\SAW{\frac{ms}{n}-\frac12},
\tag*{(36)}
\]
so hat diese Function, wie sich aus dem vorstehenden Ausdrucke, oder auch aus (18), (15), (12), (34) leicht ergiebt, die Eigenschaften
\[
\begin{aligned}
&D(x)=D(x+1)=-D(-x)=D(x'),\\
&D(2x)+D\Bigl(\frac{x}{2}\Bigr)+D\Bigl(\frac{x+1}{2}\Bigr)=3D(x).
\end{aligned}
\tag*{(37)}
\]

Ersetzt man die in den \Name{Riemann}'schen Formeln bisweilen benutzte Function $E(x)$, welche die grösste in $x$ enthaltene ganze Zahl bedeutet, durch den Ausdruck
\[
E(x)=x-\frac12-\SAW{x-\frac12},
\tag*{(38)}
\]
in welchem nur, wenn $x$ selbst eine ganze Zahl ist, statt $E(x)$ wieder das arithmetische Mittel $x-\frac12$ aus $E(x+0)$ und $E(x-0)$ zu nehmen ist, so treten in den meisten dieser Formeln zuletzt nur noch Functionen von der Form
\[
R(x)=\sum\Saw{\nu x},\quad S(x)=\sum\SAW{\nu x-\frac12}
\tag*{(39)}
\]
auf, wo die Summationen sich auf alle diejenigen, nicht negativen ganzen Zahlen $\nu$ beziehen, welche kleiner als der halbe Nenner von $x$ sind; diese Functionen haben die Eigenschaften
\[
\begin{aligned}
&R(x)=R(x+1)=-R(-x)\\
&S(x)=S(x+1)=-S(-x)\\
&R(x)-S(x)=R(x')-S(x')=\frac12h,
\end{aligned}
\tag*{(40)}
\]
wo $h$ den Ueberschuss der Anzahl der positiven Glieder $\Saw{\nu x}$ über die der negativen bedeutet, und stehen in folgenden Beziehungen zu der Function $D(x)$. Allgemein ist nach (36)
\[
6\,S(x')=D(2x)-2\,D(x).
\tag*{(41)}
\]

Hat die Zahl $x$ einen \emph{geraden} Nenner $n$, so ist
\[
\begin{aligned}
&R(x)=-S(x)=\frac14\,h=\frac13\,D(x)-\frac16\,D(2x),\\
&R\Bigl(\frac{x}{2}\Bigr)+R\Bigl(\frac{x+1}{2}\Bigr)=2\,R(x).
\end{aligned}
\tag*{(42)}
\]

\NFolio{R}{478}Hat aber die Zahl $x$ einen \emph{ungeraden} Nenner $n$, so zerfallen die Zahlen $y$, welche der Bedingung $2y\equiv x$ genügen, also $\equiv\frac12x$ oder $\equiv\frac12(x+1)$ sind, in zwei Classen von Zahlen, von denen diejenigen, welche denselben Nenner $n$ haben, mit $x_1$, die übrigen mit $x_2$ bezeichnet werden sollen; die letzteren haben den Nenner $2n$. Dann ist
\[
R(x_2)=R(x)-S(x)=2R(x)-S(2x)
\tag*{(43)}
\]
und
\[
\begin{aligned}
D(x)\;\; &=6R(x_2)-4R(x)-4R(x')\\
D(2x) &=6R(x_2)-8R(x)-2R(x')\\
D(x_1)\; &=6R(x_2)-2R(x)-8R(x')\\
D(x_2) &=6R(x_2)-2R(x)-2R(x'),
\end{aligned}
\tag*{(44)}
\]
wodurch wieder die obige Bedingung
\[
D(2x)+D(x_1)+D(x_2)=3D(x)
\tag*{(45)}
\]
erfüllt wird. Die Uebereinstimmung der drei ersten Darstellungen in (44) ergiebt sich aus den früheren Eigenschaften von $R(x)$ mit Rücksicht auf die Beziehungen
\[
x_1\equiv x_2+\frac12\equiv(2x')';\quad \Bigl(x+\frac12\Bigr)'\equiv(4x)'+\frac12;\quad (x_2)'\equiv(x')_2;
\]
und umgekehrt ist
\[
\begin{aligned}
6R(x) &=3D(x)-2D(2x)-D(x_1) &&=\;\;D(x_2)-D(2x)\\
6R(x') &=3D(x)-D(2x)\;\,-2D(x_1) &&=\;\;D(x_2)-D(x_1)\\
6R(x_2) &=5D(x)-2D(2x)-2D(x_1) &&=2D(x_2)-D(x).
\end{aligned}
\tag*{(46)}
\]
Die Herleitung dieser und zahlreicher anderer Relationen, welche alle in naher Beziehung zu der Theorie der quadratischen Reste stehen, müssen wir uns aber für eine andere Gelegenheit versparen.

\clearpage\endgroup
\begingroup\EnterLanguage{en}{de}{English}{German}
\bookmark[dest=Dedekind-Zahlen-en-1,level=0]{English AI translation}
\selectlanguage{english}\frenchspacing
\clearpage\bookmark[dest=Dedekind-Zahlen-en-1,level=1]{Continuity and Irrational Numbers}\setcounter{footnote}{0}
\PaperStart{1}{2}{Title, dedication, contents}{1}
\NFolio{S}{3}\BookTitle{Continuity\\{\normalsize and}\\Irrational Numbers.}{By}{Richard Dedekind,}{Professor of higher mathematics at the Collegium Carolinum in Braunschweig.}{}{Braunschweig,\\Printed and published by Friedrich Vieweg and Son.}{1872.}

\Verso{The right to publish a translation into French and English, and into other modern languages, is reserved.}

\NFolio{S}{5}\Dedication{\DL{To his beloved father,}\DL{the}\DL{Privy Court Councillor, Professor, Dr. jur.}\DN{Julius Levin Ulrich Dedekind}\DL{in}\DL{Braunschweig}\DL{on}\DL{the occasion of his jubilee of fifty years in office}\DL{on 26 April 1872}\DL{dedicated.}}

\NFolio{S}{7}\TocHead{Contents.}{Page}
\TocEntry{2}{S-9}{Preface}{1}
\TocEntry{3}{S-12}{\Sec{3}{\S~1}. Properties of the rational numbers}{4}
\TocEntry{4}{S-14}{\Sec{4}{\S~2}. Comparison of the rational numbers with the points of a straight line}{6}
\TocEntry{5}{S-16}{\Sec{5}{\S~3}. Continuity of the straight line}{8}
\TocEntry{6}{S-19}{\Sec{6}{\S~4}. Creation of the irrational numbers}{11}
\TocEntry{7}{S-24}{\Sec{7}{\S~5}. Continuity of the domain of the real numbers}{16}
\TocEntry{8}{S-26}{\Sec{8}{\S~6}. Calculations with real numbers}{18}
\TocEntry{9}{S-29}{\Sec{9}{\S~7}. Infinitesimal analysis}{21}

\PaperStart{2}{2}{Preface}{1}
\NFolio{S}{9}\PTitle{Preface}

The reflections in this little book go back to the autumn of 1858. I was a professor at the Federal Polytechnic in Zurich at the time, and for the first time I found myself having to lecture on the elements of the differential calculus. As I did so I felt, more keenly than ever before, the lack of a truly scientific foundation for arithmetic. For the concept of a \Example{43}variable magnitude approaching a fixed \Example{42}limiting value, and especially for the proof of the theorem that every magnitude that grows continually, but not beyond all limits, must certainly approach a limiting value, I took refuge in what is geometrically evident. Even now I consider it extraordinarily useful, from a teacher's point of view, to call on geometric intuition like this in a first course on the differential calculus, indeed indispensable, if one does not want to lose far too much time. But nobody, I think, will deny that this way into the differential calculus can make no claim to being scientific. For me, back then, this feeling of dissatisfaction was so overpowering that I firmly \NFolio{S}{10}resolved to keep on thinking until I had found a purely arithmetical and completely rigorous foundation for the principles of \Example{53}infinitesimal analysis. People say so often that the differential calculus deals with continuous magnitudes, and yet nowhere is an explanation of this continuity given; even the most rigorous accounts of the differential calculus do not base their proofs on continuity. Either they appeal, more or less consciously, to ideas that are geometric or were suggested by geometry, or they rely on theorems that have themselves never been proved purely arithmetically. The theorem mentioned above, for example, is one of these, and a closer look convinced me that this theorem, or any other equivalent to it, can in a way be taken as a sufficient foundation for infinitesimal analysis. All that remained was to discover its true origin in the elements of arithmetic, and with that to gain a real definition of the essence of continuity. I succeeded on 24 November 1858, and a few days later I told my dear friend \Name{Durège} the result of my thinking, which led to a long and lively conversation. Later I did explain these ideas about a scientific foundation of arithmetic to one or another of my students, and here in Braunschweig I also gave a talk on the subject in the professors' scientific society, but I could not quite make up my mind to actually publish them, first because they are not altogether easy to present, and also because the matter itself bears so little fruit. Still, I already had half a mind to make this the subject of the present piece, which is written for an occasion, when a few days ago, on 14 March, the paper “Die Elemente der Functionenlehre” by E.~\Name{Heine} (\Name{Crelle's} Journal, vol.~74) came into my hands through the kindness of its highly esteemed author and strengthened my \NFolio{S}{11}resolve. In substance I agree completely with what this paper says, and of course it could not be otherwise; but I will frankly admit that my own presentation seems to me to be simpler in form and to bring out the real heart of the matter more precisely. And while I am writing this preface (20 March 1872), I receive the interesting paper “Ueber die Ausdehnung eines Satzes aus der Theorie der trigonometrischen Reihen” by G.~\Name{Cantor} (Math. Annalen of \Name{Clebsch} and \Name{Neumann}, vol.~5), for which I offer its sharp-minded author my best thanks. On a quick reading I find that the axiom in \S~2 of that paper, apart from its outward dress, agrees completely with what I describe in \Sec{5}{\S~3} below as the essence of continuity. But what use it will be to distinguish real number-magnitudes of a still higher kind, even if only in concept, I cannot yet see, precisely because I conceive of the domain of real numbers as complete in itself.

\PaperStart{3}{2}{§ 1. Properties of the rational numbers}{1}
\NFolio{S}{12}\ParTitle{1}{Properties of the rational numbers.}

The development of the arithmetic of the rational numbers is taken for granted here, but I think it good to bring out a few main points without discussion, simply to mark from the start the standpoint I take in what follows. I see the whole of arithmetic as a necessary, or at least natural, consequence of the simplest arithmetical act, counting, and counting itself is nothing other than the successive creation of the infinite sequence of positive whole numbers, in which each individual is defined by the one immediately before it; the simplest act is the step from an individual already created to the next one, which is still to be created. The chain of these numbers is already in itself an extremely useful tool for the human mind, and it offers an inexhaustible wealth of remarkable laws, which we reach by introducing the four basic operations of arithmetic. Addition gathers any number of repetitions of this simplest act into a single act, and out of addition, in the same way, comes multiplication. While these two operations can always be carried out, the inverse operations, subtraction and division, turn out to be admissible only within limits. What \NFolio{S}{13}the immediate occasion may have been, what comparisons or analogies with experience or intuition may have led to it, can be left open. Enough: it is precisely this limitation, that the indirect operations cannot always be carried out, which has each time become the real cause of a new act of creation; this is how the negative and the fractional numbers were created by the human mind, and in the system of all rational numbers an instrument of infinitely greater perfection has been gained. This system, which I will denote by $R$, has above all a completeness and closedness that I have described elsewhere\Fn{\Latin{Vorlesungen über Zahlentheorie} by P.~G. \Name{Lejeune Dirichlet}. Second edition. \S~159.} as the characteristic of a \Example{101}\emph{number field}, and which consists in this: the four basic operations can always be carried out with any two individuals in $R$, that is, the result is always again a definite individual in $R$, if we except the one case of division by the number zero.

But for our immediate purpose another property of the system $R$ is even more important. It can be put like this: the system $R$ forms a \Example{96}well-arranged \Example{33}domain of one dimension, infinite in two opposite directions. What this is supposed to mean is indicated well enough by the choice of words, which are borrowed from geometric ideas; that makes it all the more necessary to bring out the corresponding purely arithmetical features, so that it does not even look as if arithmetic needed such ideas, which are foreign to it.

To express that the signs $a$ and $b$ stand for one and the same rational number, we write both $a=b$ and $b=a$. That two rational numbers $a,b$ are different shows in the fact that the difference $a-b$ has either a positive or a negative value. In the first case $a$ is called \emph{greater} than $b$, and $b$ \emph{less} than $a$, which is also \NFolio{S}{14}indicated by the signs $a>b$, $b<a$.\Fn{So in what follows being greater and being less are always meant in the so-called “algebraic” sense, unless the word “absolute” is added.} Since in the second case $b-a$ has a positive value, $b>a$, $a<b$. For these two possible ways of being different the following laws hold.

I. If $a>b$, and $b>c$, then $a>c$. Whenever $a,c$ are two different (or unequal) numbers, and $b$ is greater than the one and less than the other, we will say for short, without being shy of the echo of geometric ideas: $b$ lies between the two numbers $a,c$.

II. If $a,c$ are two different numbers, there are always infinitely many different numbers $b$ that lie between $a,c$.

III. If $a$ is a definite number, then all numbers of the system $R$ fall \Example{13}into two classes, $A_1$ and $A_2$, each of which contains infinitely many individuals; the first class $A_1$ comprises all numbers $a_1$ that are $<a$, the second class $A_2$ comprises all numbers $a_2$ that are $>a$; the number $a$ itself can be assigned to the first or to the second class, as we please, and it is then the greatest number of the first class or the least number of the second class. In either case \Example{102}the partition of the system $R$ into the two classes $A_1,A_2$ is such that every number of the first class $A_1$ is less than every number of the second class $A_2$.

\PaperStart{4}{2}{§ 2. Comparison of the rational numbers with the points of a straight line}{0}
\ParTitle{2}{Comparison of the rational numbers with the points of a straight line.}

The properties of the rational numbers that we have just brought out remind us of how the \Example{72}points of a straight line $L$ lie in relation to one another. If the two opposite directions that exist in it are \NFolio{S}{15}distinguished as “right” and “left”, and if $p,q$ are two different points, then either $p$ lies to the right of $q$, and at the same time $q$ to the left of $p$, or the other way round, $q$ lies to the right of $p$, and at the same time $p$ to the left of $q$. A third case is impossible if $p,q$ really are different points. For this difference in position the following laws hold.

I. If $p$ lies to the right of $q$, and $q$ in turn to the right of $r$, then $p$ also lies to the right of $r$; and we say that $q$ lies between the points $p$ and $r$.

II. If $p,r$ are two different points, there are always infinitely many points $q$ that lie between $p$ and~$r$.

III. If $p$ is a definite point in $L$, then all points in $L$ fall into two classes, $P_1,P_2$, each of which contains infinitely many individuals; the first class $P_1$ comprises all the points $p_1$ that lie to the left of $p$, and the second class $P_2$ comprises all the points $p_2$ that lie to the right of $p$; the point $p$ itself can be assigned to the first or to the second class, as we please. In either case the partition of the straight line $L$ into the two classes or pieces $P_1,P_2$ is such that every point of the first class $P_1$ lies to the left of every point of the second class $P_2$.

This analogy between the rational numbers and the points of a straight line becomes, as is well known, a real connection once we choose on the line a definite origin or zero point $o$ and a definite unit of length for measuring segments. With the help of this unit we can construct a corresponding length for every rational number $a$, and if we lay it off on the line from the point $o$, to the right or to the left depending on whether $a$ is positive or negative, we get a definite end point $p$, which can be called the point corresponding to the number $a$; the point $o$ corresponds to the rational number zero. In this way, to every rational number $a$, that is, to every individual in $R$, there corresponds one and only one point $p$, that is, an individual in $L$. If the two numbers $a,b$ have the two corresponding \NFolio{S}{16}points $p,q$, and if $a>b$, then $p$ lies to the right of $q$. To the laws I, II, III of the last section there correspond completely the laws I, II, III of this one.

\PaperStart{5}{2}{§ 3. Continuity of the straight line}{0}
\ParTitle{3}{Continuity of the straight line.}

Of the greatest importance, however, is the fact that there are infinitely many points in the straight line $L$ that correspond to no rational number. For if the point $p$ corresponds to the rational number $a$, then, as is well known, the length $op$ is commensurable with the fixed unit of length used in the construction, that is, there is a third length, a so-called common measure, of which these two lengths are whole multiples. But the ancient Greeks already knew, and proved, that there are lengths that are incommensurable with a given unit of length, for example the diagonal of the square whose side is the unit of length. If we lay off such a length on the line from the point $o$, we get an end point that corresponds to no rational number. And since it is also easy to prove that there are infinitely many lengths that are incommensurable with the unit of length, we can assert: the straight line $L$ is infinitely richer in point-individuals than the domain $R$ of the rational numbers is in number-individuals.

If we now want, as of course we do, to follow all the phenomena in the straight line arithmetically as well, the rational numbers are not enough, and so it becomes absolutely necessary to refine the instrument $R$, which was constructed by creating the rational numbers, and to refine it essentially, by creating new numbers of such a kind that the domain of numbers gains the same completeness or, as we will say right away, the \Example{80}same \emph{continuity} as the straight line.

\NFolio{S}{17}Everything so far is so well known and so familiar to everyone that many will find it highly superfluous to repeat it. Still, I thought this recapitulation necessary to prepare the main question properly. For the usual way of introducing the irrational numbers has been to start directly from the concept of extensive magnitudes~--- which is itself, however, nowhere rigorously defined~--- and to explain number as the result of measuring one such magnitude by a second one of the same kind.\Fn{The apparent advantage of this definition of number, its generality, vanishes the moment we think of the complex numbers. As I see it, it is the other way round: the concept of the ratio between two \Example{39}magnitudes of the same kind can be clearly developed only once the irrational numbers have been introduced.} Instead of this I demand that arithmetic develop out of itself. That such links with non-arithmetical ideas gave the immediate occasion for extending the concept of number may be granted in general (though with the introduction of the complex numbers this was decidedly not the case); but that is certainly no reason to take these foreign considerations themselves into arithmetic, into the science of numbers. Just as the negative and fractional rational numbers must and can be produced by a free creation, and just as the laws of calculating with these numbers must and can be reduced to the laws of calculating with positive whole numbers, so we have to strive to define the irrational numbers, too, completely by means of the rational numbers alone. Only one question remains: how?

The comparison above of the domain $R$ of the rational numbers with a straight line has shown us that the former has gaps, that it is incomplete or discontinuous, while to the straight line we ascribe completeness, freedom from gaps, or continuity. So what does this continuity actually consist in? Everything must lie in the answer to this question, and only through it \NFolio{S}{18}will we gain a scientific foundation for the investigation of \emph{all} continuous domains. Vague talk about an unbroken connection in the smallest parts achieves nothing, of course; what matters is to state a precise characteristic of continuity that can be used as a basis for actual deductions. For a long time I thought about this in vain, but finally I found what I was looking for. Different people will perhaps judge this find differently, but I believe most will think what it says very trivial. It consists in the following. In the last section it was pointed out that every point $p$ of the line produces a partition of it into two pieces such that every point of the one piece lies to the left of every point of the other. Now I find the essence of continuity in the converse, that is, in the following principle:

“If all points of the line fall into two classes such that every point of the first class lies to the left of every point of the second class, then there exists one and only one point that produces this division of all points into two classes, this cutting of the line into two pieces.”

As I said, I do not think I am wrong to assume that everyone will immediately grant the truth of this statement; most of my readers will be very disappointed to hear that this triviality is supposed to reveal the secret of continuity. To this I have the following to say. I am very glad if everyone finds the principle above so obvious and so much in agreement with their own ideas of a line; for I am not able to give any proof whatsoever that it is correct, and nobody is. The assumption that the line has this property is nothing but an axiom; it is only through this axiom that we grant the line its continuity, that we think continuity into the line. If space has a real existence at all, \NFolio{S}{19}it still does \emph{not} necessarily have to be continuous; countless properties of it would stay the same even if it were discontinuous. And if we knew for certain that space was discontinuous, still nothing could stop us, if it so pleased us, from filling in its gaps in thought and so making it continuous; but this filling in would consist in creating new point-individuals, and it would have to be carried out according to the principle above.

\PaperStart{6}{2}{§ 4. Creation of the irrational numbers}{0}
\ParTitle{4}{Creation of the irrational numbers.}

These last words already indicate well enough how the discontinuous domain $R$ of the rational numbers has to be completed into a continuous one. In \Sec{3}{\S~1} it was pointed out (III) that every rational number $a$ produces a partition of the system $R$ into two classes $A_1,A_2$ such that every number $a_1$ of the first class $A_1$ is less than every number $a_2$ of the second class $A_2$; the number $a$ is either the greatest number of the class $A_1$ or the least number of the class $A_2$. Now if any division of the system $R$ into two classes $A_1,A_2$ is given that has only \emph{this} characteristic property, that every number $a_1$ in $A_1$ is less than every number $a_2$ in $A_2$, then for short we will call such a division a \Example{78}\emph{cut} and denote it by $(A_1,A_2)$. We can then say that every rational number $a$ produces one cut, or strictly speaking two cuts, which we will not, however, regard as essentially different; this cut has \emph{in addition} the property that either there is a greatest among the numbers of the first class, or there is a least among the numbers of the second class. And conversely, if a cut also has this property, it is produced by this greatest or least rational number.

\NFolio{S}{20}But it is easy to convince oneself that there are also infinitely many cuts that are not produced by rational numbers. The example closest at hand is this.

Let $D$ be a positive whole number, but not the square of a whole number; then there is a positive whole number $\lambda$ such that
\[
\lambda^2<D<(\lambda+1)^2.
\]

If we put into the second class $A_2$ every positive rational number $a_2$ whose square is $>D$, and into the first class $A_1$ all other rational numbers $a_1$, then this division forms a cut $(A_1,A_2)$, that is, every number $a_1$ is less than every number $a_2$. For if $a_1=0$ or is negative, then for that reason alone $a_1$ is less than every number $a_2$, since $a_2$ is by definition positive; but if $a_1$ is positive, then its square is $\leqq D$, and so $a_1$ is less than every positive number $a_2$ whose square is $>D$.

But this cut is produced by no rational number. To prove this, we must first of all show that there is no rational number whose square is $=D$. Although this is known from the first elements of number theory, the following indirect proof may still find its place here. If there is a rational number whose square is $=D$, then there are also two positive whole numbers $t,u$ that satisfy the equation
\[
t^2-Du^2=0,
\]
and we may assume that $u$ is the \emph{least} positive whole number with the property that its square, multiplied by $D$, turns into the square of a whole number $t$. Since obviously
\[
\lambda u<t<(\lambda+1)u,
\]
the number
\[
u'=t-\lambda u
\]
is a positive whole number, and it is \emph{less} than $u$. If we also set \NFolio{S}{21}
\[
t'=Du-\lambda t,
\]
then $t'$ is likewise a positive whole number, and we get
\[
t'^2-Du'^2=(\lambda^2-D)(t^2-Du^2)=0,
\]
which contradicts the assumption about $u$.

Hence the square of every rational number $x$ is either $<D$ or $>D$. From this it now follows easily that there is neither a greatest number in the class $A_1$ nor a least number in the class $A_2$. For if we set
\[
y=\frac{x(x^2+3D)}{3x^2+D},
\]
then
\[
y-x=\frac{2x(D-x^2)}{3x^2+D}
\]
and
\[
y^2-D=\frac{(x^2-D)^3}{(3x^2+D)^2}.
\]
If here we take for $x$ a positive number from the class $A_1$, then $x^2<D$, and so $y>x$ and $y^2<D$, so that $y$ also belongs to the class $A_1$. But if we take for $x$ a number from the class $A_2$, then $x^2>D$, and so $y<x$, $y>0$, and $y^2>D$, so that $y$ also belongs to the class $A_2$. This cut is therefore produced by no rational number.

In this property, that not all cuts are produced by rational numbers, lies the incompleteness or discontinuity of the domain $R$ of all rational numbers.

Now every time we have a cut $(A_1,A_2)$ that is produced by no rational number, we \emph{create} a new number, an \Example{55}\emph{irrational} number $\alpha$, which we regard as completely defined by this cut $(A_1,A_2)$; we will say that the number $\alpha$ corresponds to this cut, or that it produces this cut. From now on, then, to every definite cut there corresponds one and only one definite number, rational or irrational, and \NFolio{S}{22}we regard two numbers as \emph{different} or \emph{unequal} if and only if they correspond to essentially different cuts.

To gain a foundation for the arrangement of all \Example{74}\emph{real} numbers, that is, of all rational and irrational numbers, we first have to investigate the relations between any two cuts $(A_1,A_2)$ and $(B_1,B_2)$ that are produced by any two numbers $\alpha$ and $\beta$. Obviously a cut $(A_1,A_2)$ is already completely given if we know one of the two classes, e.g. the first, $A_1$, because the second, $A_2$, consists of all rational numbers not contained in $A_1$; and what characterizes such a first class $A_1$ is that, if it contains the number $a_1$, it also contains all numbers less than $a_1$. If we now compare two such first classes $A_1,B_1$ with each other, it may be 1) that they are completely identical, that is, that every number $a_1$ contained in $A_1$ is also contained in $B_1$, and that every number $b_1$ contained in $B_1$ is also contained in $A_1$. In this case $A_2$ is necessarily identical with $B_2$ as well; the two cuts are completely identical, which we indicate in signs by $\alpha=\beta$ or $\beta=\alpha$.

But if the two classes $A_1,B_1$ are not identical, then one of them, e.g. $A_1$, contains a number $a_1'=b_2'$ that is not contained in the other, $B_1$, and that is therefore found in $B_2$; so all numbers $b_1$ contained in $B_1$ are certainly less than this number $a_1'=b_2'$, and therefore all numbers $b_1$ are also contained in $A_1$.

Now if 2) this number $a_1'$ is the only one in $A_1$ that is not contained in $B_1$, then every other number $a_1$ contained in $A_1$ is contained in $B_1$ and is therefore less than $a_1'$, that is, $a_1'$ is the greatest of all the numbers $a_1$; hence the cut $(A_1,A_2)$ is produced by the rational number $\alpha=a_1'=b_2'$. About the other cut $(B_1,B_2)$ we already know that all numbers $b_1$ in $B_1$ are also contained in $A_1$ and are less than the number $a_1'=b_2'$, which is contained in $B_2$; but every other number $b_2$ contained in $B_2$ must be greater \NFolio{S}{23}than $b_2'$, because otherwise it would also be less than $a_1'$, so it would be contained in $A_1$ and therefore also in $B_1$; hence $b_2'$ is the least of all the numbers contained in $B_2$, and therefore the cut $(B_1,B_2)$ is also produced by the same rational number $\beta=b_2'=a_1'=\alpha$. The two cuts are therefore only inessentially different.

But if 3) there are at least two different numbers $a_1'=b_2'$ and $a_1''=b_2''$ in $A_1$ that are not contained in $B_1$, then there are also infinitely many of them, because all the infinitely many numbers that lie between $a_1'$ and $a_1''$ (\Sec{3}{\S~1}. II.) are obviously contained in $A_1$ but not in $B_1$. In this case we also call the numbers $\alpha$ and $\beta$ that correspond to these two essentially different cuts $(A_1,A_2)$ and $(B_1,B_2)$ \emph{different} from each other, and we say that $\alpha$ is \emph{greater} than $\beta$, that $\beta$ is \emph{less} than $\alpha$, which we express in signs both by $\alpha>\beta$ and by $\beta<\alpha$. It should be pointed out that this definition coincides completely with the earlier one when both numbers $\alpha,\beta$ are rational.

The possible cases that still remain are these. If 4) there is in $B_1$ one and only one number $b_1'=a_2'$ that is not contained in $A_1$, then the two cuts $(A_1,A_2)$ and $(B_1,B_2)$ are only inessentially different, and they are produced by one and the same rational number $\alpha=a_2'=b_1'=\beta$. But if 5) there are in $B_1$ at least two different numbers that are not contained in $A_1$, then $\beta>\alpha$, $\alpha<\beta$.

Since this exhausts all cases, it follows that of two different numbers one must necessarily be the greater and the other the less, which leaves two possibilities. A third case is impossible. True, this was already implied when we chose the \emph{comparative} (greater, less) for the relation between $\alpha,\beta$; but only now, after the fact, is that choice justified. In investigations of just this kind we have to take the greatest care, even with the best will in the world \NFolio{S}{24}to be honest, not to be tempted by a hasty choice of expressions, borrowed from other ideas already developed, into making illicit transfers from the one domain to the other.

If we now look closely once more at the case $\alpha>\beta$, it follows that the lesser number $\beta$, if it is rational, certainly belongs to the class $A_1$; for since there is in $A_1$ a number $a_1'=b_2'$ that belongs to the class $B_2$, the number $\beta$, whether it is the greatest number in $B_1$ or the least number in $B_2$, is certainly $\leqq a_1'$ and is therefore contained in $A_1$. In the same way it follows from $\alpha>\beta$ that the greater number $\alpha$, if it is rational, certainly belongs to the class $B_2$, because $\alpha\geqq a_1'$. Putting the two together, we get the following result: If a cut $(A_1,A_2)$ is produced by the number $\alpha$, then any rational number belongs to the class $A_1$ or to the class $A_2$ depending on whether it is less or greater than $\alpha$; if the number $\alpha$ is itself rational, it can belong to the one class or to the other.

From this, finally, one more thing follows. If $\alpha>\beta$, so that there are infinitely many numbers in $A_1$ that are not contained in $B_1$, then there are also infinitely many such numbers that are different from $\alpha$ and from $\beta$ at the same time; every such rational number $c$ is $<\alpha$, because it is contained in $A_1$, and at the same time it is $>\beta$, because it is contained in $B_2$.

\PaperStart{7}{2}{§ 5. Continuity of the domain of the real numbers}{0}
\ParTitle{5}{Continuity of the domain of the real numbers.}

With the distinctions we have just laid down, the system $\mathfrak{R}$ of all real numbers now forms a well-arranged domain of one dimension; this is meant to say no more than that the following laws hold.

\NFolio{S}{25}I. If $\alpha>\beta$, and $\beta>\gamma$, then also $\alpha>\gamma$. We will say that the number $\beta$ lies between the numbers $\alpha,\gamma$.

II. If $\alpha,\gamma$ are two different numbers, there are always infinitely many different numbers $\beta$ that lie between $\alpha,\gamma$.

III. If $\alpha$ is a definite number, then all numbers of the system $\mathfrak{R}$ fall into two classes $\mathfrak{A}_1$ and $\mathfrak{A}_2$, each of which contains infinitely many individuals; the first class $\mathfrak{A}_1$ comprises all the numbers $\alpha_1$ that are $<\alpha$, the second class $\mathfrak{A}_2$ comprises all the numbers $\alpha_2$ that are $>\alpha$; the number $\alpha$ itself can be assigned to the first or to the second class, as we please, and it is then the greatest number of the first class or the least number of the second. In either case the partition of the system $\mathfrak{R}$ into the two classes $\mathfrak{A}_1,\mathfrak{A}_2$ is such that every number of the first class $\mathfrak{A}_1$ is less than every number of the second class $\mathfrak{A}_2$, and we say that this partition is produced by the number $\alpha$.

To be brief, and so as not to tire the reader, I suppress the proofs of these theorems, which follow immediately from the definitions of the last section.

But besides these properties the domain $\mathfrak{R}$ also has \emph{continuity}, that is, the following theorem holds:

IV. If the system $\mathfrak{R}$ of all real numbers falls into two classes $\mathfrak{A}_1,\mathfrak{A}_2$ such that every number $\alpha_1$ of the class $\mathfrak{A}_1$ is less than every number $\alpha_2$ of the class $\mathfrak{A}_2$, then there exists one and only one number $\alpha$ that produces this partition.

\emph{Proof.} The partition or cut of $\mathfrak{R}$ into $\mathfrak{A}_1$ and $\mathfrak{A}_2$ also gives us a cut $(A_1,A_2)$ of the system $R$ of all rational numbers, which is defined by letting $A_1$ contain all rational numbers of the class $\mathfrak{A}_1$, and $A_2$ all other rational numbers, that is, all rational numbers of the class $\mathfrak{A}_2$. Let $\alpha$ be the completely definite number that produces this cut $(A_1,A_2)$. Now if $\beta$ is any number different from $\alpha$, there are always infinitely many rational numbers $c$ that lie between $\alpha$ and \NFolio{S}{26}$\beta$. If $\beta<\alpha$, then $c<\alpha$; so $c$ belongs to the class $A_1$ and therefore also to the class $\mathfrak{A}_1$, and since at the same time $\beta<c$, $\beta$ too belongs to the same class $\mathfrak{A}_1$, because every number in $\mathfrak{A}_2$ is greater than every number $c$ in $\mathfrak{A}_1$. But if $\beta>\alpha$, then $c>\alpha$; so $c$ belongs to the class $A_2$ and therefore also to the class $\mathfrak{A}_2$, and since at the same time $\beta>c$, $\beta$ too belongs to the same class $\mathfrak{A}_2$, because every number in $\mathfrak{A}_1$ is less than every number $c$ in $\mathfrak{A}_2$. Hence every number $\beta$ different from $\alpha$ belongs to the class $\mathfrak{A}_1$ or to the class $\mathfrak{A}_2$ depending on whether $\beta<\alpha$ or $\beta>\alpha$; so $\alpha$ itself is either the greatest number in $\mathfrak{A}_1$ or the least number in $\mathfrak{A}_2$, that is, $\alpha$ is a number, and obviously the only one, that produces the partition of $\mathfrak{R}$ into the classes $\mathfrak{A}_1,\mathfrak{A}_2$. Which was to be proved.

\PaperStart{8}{2}{§ 6. Calculations with real numbers}{0}
\ParTitle{6}{Calculations with real numbers.}

To reduce any calculation with two real numbers $\alpha,\beta$ to calculations with rational numbers, all we have to do is define, from the cuts $(A_1,A_2)$ and $(B_1,B_2)$ that the numbers $\alpha$ and $\beta$ produce in the system $R$, the cut $(C_1,C_2)$ that is to correspond to the result $\gamma$ of the calculation. I limit myself here to carrying out the simplest example, addition.

If $c$ is any rational number, put it into the class $C_1$ if there is a number $a_1$ in $A_1$ and a number $b_1$ in $B_1$ such that their sum $a_1+b_1\geqq c$; put all other rational numbers $c$ into the class $C_2$. This division of all rational numbers into the two classes $C_1,C_2$ obviously forms a cut, because every number $c_1$ in $C_1$ is less than every number $c_2$ in $C_2$. Now if both numbers $\alpha,\beta$ are rational, then every \NFolio{S}{27}number $c_1$ contained in $C_1$ is $\leqq\alpha+\beta$, because $a_1\leqq\alpha$, $b_1\leqq\beta$, and so also $a_1+b_1\leqq\alpha+\beta$; and if a number $c_2$ contained in $C_2$ were $<\alpha+\beta$, that is, $\alpha+\beta=c_2+p$, where $p$ stands for a positive rational number, then we would have
\[
c_2=(\alpha-\tfrac12 p)+(\beta-\tfrac12 p),
\]
which contradicts the definition of the number $c_2$, because $\alpha-\tfrac12 p$ is a number in $A_1$, and $\beta-\tfrac12 p$ a number in $B_1$; so every number $c_2$ contained in $C_2$ is $\geqq\alpha+\beta$. Hence in this case the cut $(C_1,C_2)$ is produced by the sum $\alpha+\beta$. So we do not violate the definition that holds in the arithmetic of the rational numbers if in all cases we understand by the \emph{sum} $\alpha+\beta$ of any two real numbers $\alpha,\beta$ the number $\gamma$ that produces the cut $(C_1,C_2)$. And if only one of the two numbers $\alpha,\beta$ is rational, e.g. $\alpha$, it is easy to convince oneself that it makes no difference to the sum $\gamma=\alpha+\beta$ whether we put the number $\alpha$ into the class $A_1$ or into the class $A_2$.

Just like addition, the other operations of so-called elementary arithmetic can also be defined, namely forming differences, products, quotients, powers, roots, logarithms, and in this way we arrive at real proofs of theorems (such as $\sqrt{2}\cdot\sqrt{3}=\sqrt{6}$) that to my knowledge have never been proved before. The long-windedness we have to fear in the definitions of the more complicated operations lies partly in the nature of the matter, but for the most part it can be avoided. Very useful here is the concept of \Example{54}an \emph{interval}, that is, of a system $A$ of rational numbers that has the following characteristic property: if $a$ and $a'$ are numbers of the system $A$, then all rational numbers lying between $a$ and $a'$ are also contained in $A$. The system $R$ of all rational numbers is an interval, and so are the two classes of every cut. But if there is a rational number $a_1$ that is less, \NFolio{S}{28}and a rational number $a_2$ that is greater, than every number of the interval $A$, we will call $A$ a finite interval; then there are obviously infinitely many numbers of the same kind as $a_1$, and infinitely many numbers of the same kind as $a_2$; the whole domain $R$ falls into three pieces, $A_1,A,A_2$, and two completely definite rational or irrational numbers $\alpha_1,\alpha_2$ appear, which can be called the lower and the upper (or the lesser and the greater) \Example{41}\emph{limit} of the interval $A$; the lower limit $\alpha_1$ is determined by the cut in which the system $A_1$ forms the first class, and the upper limit $\alpha_2$ by the cut in which $A_2$ forms the second class. Of every rational or irrational number $\alpha$ that lies between $\alpha_1$ and $\alpha_2$ we will say that it lies \emph{inside} the interval $A$. If all numbers of an interval $A$ are also numbers of an interval $B$, we will call $A$ a piece of $B$.

Even greater long-windedness seems to lie in store when we set about carrying over the countless theorems of the arithmetic of the rational numbers (such as the theorem $(a+b)c=ac+bc$) to arbitrary real numbers. But that is not so; one soon sees that everything here depends on proving that the arithmetical operations themselves have a certain continuity. What I mean by this I will put in the form of a general theorem:

“If the number $\lambda$ is the result of a calculation carried out with the numbers $\alpha,\beta,\gamma\ldots$, and if $\lambda$ lies inside the interval $L$, then intervals $A,B,C\ldots$ can be given inside which the numbers $\alpha,\beta,\gamma\ldots$ lie, and which are such that the result of the same calculation, in which the numbers $\alpha,\beta,\gamma\ldots$ are replaced by arbitrary numbers of the intervals $A,B,C\ldots$, is each time a number lying inside the interval $L$.” But the forbidding clumsiness that clings to such a theorem when we put it into words convinces us that something has to be done here to come to the \NFolio{S}{29}aid of language; and this is in fact achieved in the most perfect way if we introduce the concepts of \emph{variable magnitudes}, of \Example{29}\emph{functions}, of \emph{limiting values}. In fact it will be best to base even the definitions of the simplest arithmetical operations on these concepts, but that cannot be carried out any further here.

\PaperStart{9}{2}{§ 7. Infinitesimal analysis}{0}
\ParTitle{7}{Infinitesimal analysis.}

All that remains is to throw some light, in conclusion, on the connection between our considerations so far and certain main theorems of infinitesimal analysis.

We say that a variable magnitude $x$ that runs through successive definite numerical values approaches a fixed \emph{limiting value} $\alpha$ if in the course of the process $x$ comes to lie permanently between any two numbers between which $\alpha$ itself lies, or, what amounts to the same thing, if the difference $x-\alpha$, taken absolutely, sinks permanently below every given value different from zero.

One of the most important theorems is the following: “If a magnitude $x$ grows continually, but not beyond all limits, it approaches a limiting value.”

I prove it like this. By hypothesis there is one number $\alpha_2$, and therefore there are infinitely many, such that always $x<\alpha_2$; I denote by $\mathfrak{A}_2$ the system of all these numbers $\alpha_2$, by $\mathfrak{A}_1$ the system of all other numbers $\alpha_1$; each of the latter has the property that in the course of the process $x\geqq\alpha_1$ comes to hold permanently, so every number $\alpha_1$ is less than every number $\alpha_2$, and therefore there exists a number $\alpha$ that is either the greatest in $\mathfrak{A}_1$ or the least in $\mathfrak{A}_2$ (\Sec{7}{\S~5}. IV.). The former cannot be the case, because $x$ never stops growing; so $\alpha$ is the least number in $\mathfrak{A}_2$. \NFolio{S}{30}Now whatever number $\alpha_1$ we take, in the end we will permanently have $\alpha_1<x<\alpha$, that is, $x$ approaches the limiting value $\alpha$.

This theorem is equivalent to the principle of continuity, that is, it ceases to hold as soon as we regard even a single real number in the domain $\mathfrak{R}$ as not being there; or, to put it differently: if this theorem is correct, then theorem IV in \Sec{7}{\S~5} is correct too.

Another theorem of infinitesimal analysis, which is also equivalent to this one and is used even more often, is the following: “If, in the process by which a magnitude $x$ changes, we can give for every given positive magnitude $\delta$ a corresponding place from which on $x$ changes by less than $\delta$, then $x$ approaches a limiting value.”

This converse of the easily proved theorem that every variable magnitude that approaches a limiting value changes in the end by less than any given positive magnitude can be derived from the preceding theorem just as well as directly from the principle of continuity. I take the second route. Let $\delta$ be any positive magnitude (that is, $\delta>0$); then by assumption a moment will come from which on $x$ will change by less than $\delta$, that is, if $x$ has the value $a$ at this moment, then from then on we will always have $x>a-\delta$ and $x<a+\delta$. I now drop the original assumption for the time being and hold on only to the fact just proved, that all later values of the variable $x$ lie between two finite values that can be given. On this I base a double division of all real numbers. Into the system $\mathfrak{A}_2$ I put a number $\alpha_2$ (e.g. $a+\delta$) if in the course of the process $x\leqq\alpha_2$ comes to hold permanently; into the system $\mathfrak{A}_1$ I put every number not contained in $\mathfrak{A}_2$; if $\alpha_1$ is such a number, then, however far the process may have advanced, it will still happen infinitely often that $x>\alpha_1$. Since every number $\alpha_1$ is less than every number $\alpha_2$, there is a completely definite number $\alpha$ that produces this \NFolio{S}{31}cut $(\mathfrak{A}_1,\mathfrak{A}_2)$ of the system $\mathfrak{R}$, and that I will call the upper limiting value of the variable $x$, which always remains finite. In the same way the behavior of the variable $x$ produces a second cut $(\mathfrak{B}_1,\mathfrak{B}_2)$ of the system $\mathfrak{R}$: a number $\beta_1$ (e.g. $a-\delta$) is put into $\mathfrak{B}_1$ if in the course of the process $x\geqq\beta_1$ comes to hold permanently; every other number $\beta_2$, which is to be put into $\mathfrak{B}_2$, has the property that it is never permanently the case that $x\geqq\beta_2$, so that still infinitely often $x<\beta_2$; the number $\beta$ that produces this cut will be called the lower limiting value of the variable $x$. The two numbers $\alpha,\beta$ are obviously also characterized by the following property: if $\varepsilon$ is an arbitrarily small positive magnitude, then $x<\alpha+\varepsilon$ and $x>\beta-\varepsilon$ always come to hold permanently, but $x<\alpha-\varepsilon$ never comes to hold permanently, and neither does $x>\beta+\varepsilon$. Now two cases are possible. If $\alpha$ and $\beta$ are different from each other, then necessarily $\alpha>\beta$, because always $\alpha_2\geqq\beta_1$; the variable $x$ oscillates and, however far the process may have advanced, still undergoes changes whose size exceeds the value $(\alpha-\beta)-2\varepsilon$, where $\varepsilon$ stands for an arbitrarily small positive magnitude. But the original assumption, to which I return only now, contradicts this consequence; so only the second case $\alpha=\beta$ remains, and since it has already been proved that, however small the positive magnitude $\varepsilon$ may be, $x<\alpha+\varepsilon$ and $x>\beta-\varepsilon$ always come to hold permanently, $x$ approaches the limiting value $\alpha$, which was to be proved.

Let these examples be enough to show the connection between the principle of continuity and infinitesimal analysis.

\clearpage\bookmark[dest=Dedekind-Zahlen-en-10,level=1]{What are numbers and what should they be?}\setcounter{footnote}{0}
\PaperStart{10}{2}{Title, dedication, contents}{1}
\NFolio{W}{III}\BookTitle{What are numbers\\{\normalsize and}\\what should they be?}{By}{Richard Dedekind,}{Professor at the Technische Hochschule in Braunschweig.}{Ἀεὶ ὁ ἄνθρωπος ἀριθμητίζει.\\{\upshape[Human beings are always doing arithmetic.]}}{Braunschweig,\\Printed and published by Friedrich Vieweg and Son.}{1888.}

\Verso{All rights reserved.}

\NFolio{W}{V}\Dedication{\DL{To my sister}\DN{Julie}\DL{and my brother}\DN{Adolf,}\DL{Dr. jur., Councillor of the Higher Regional Court at Braunschweig}\DL{in}\DL{heartfelt love}\DL{dedicated.}}

\TocHead{Contents.}{Page}
\TocEntry{11}{W-VII}{Preface}{VII~--- XV}
\TocEntry{14}{W-1}{\Sec{3}{\S~1}. Systems of elements}{1}
\TocEntry{15}{W-6}{\Sec{4}{\S~2}. Mapping of a system}{6}
\TocEntry{16}{W-8}{\Sec{5}{\S~3}. Similarity of a mapping. Similar systems}{8}
\TocEntry{17}{W-11}{\Sec{6}{\S~4}. Mapping of a system into itself}{11}
\TocEntry{18}{W-17}{\Sec{7}{\S~5}. The finite and the infinite}{17}
\TocEntry{19}{W-20}{\Sec{8}{\S~6}. Simply infinite systems. Sequence of the natural numbers}{20}
\TocEntry{20}{W-22}{\Sec{9}{\S~7}. Greater and lesser numbers}{22}
\TocEntry{21}{W-31}{\S~8. Finite and infinite parts of the number sequence}{31}
\TocEntry{22}{W-33}{\S~9. Definition of a mapping of the number sequence by induction}{33}
\TocEntry{23}{W-40}{\S~10. The class of simply infinite systems}{40}
\TocEntry{24}{W-43}{\S~11. Addition of numbers}{43}
\TocEntry{25}{W-47}{\S~12. Multiplication of numbers}{47}
\TocEntry{26}{W-49}{\S~13. Exponentiation of numbers}{49}
\TocEntry{27}{W-51}{\S~14. Number of the elements of a finite system}{51}

\PaperStart{11}{2}{Preface to the first edition (1888)}{1}
\NFolio{W}{VII}\PTitle{Preface}

What can be proved shall not, in science, be believed without proof. Obvious as this demand seems, even in laying the foundation of the simplest science, the part of logic that deals with numbers, and even after the most recent accounts of it,\Fn{Of the writings that have come to my attention I mention the valuable \Latin{Lehrbuch der Arithmetik und Algebra} by E. Schröder (Leipzig, 1873), where one also finds a bibliography, and the papers by Kronecker and by Helmholtz on the concept of number and on counting and measuring (in the collection of philosophical essays dedicated to E. Zeller, Leipzig 1887). It is the appearance of these papers that has moved me to come forward now with my own view as well, which is similar in some respects but essentially different in the way it is founded, and which I have formed for myself over many years and without any influence whatsoever from anyone.} it has, I believe, by no means been met. When I call arithmetic (algebra, analysis) just a part of logic, I am already saying that I consider the concept of number to be entirely independent of our ideas or intuitions of space and time, that I consider it, rather, to flow directly from the pure laws of thought. My main answer to the question in the title of this essay is: numbers are free creations \NFolio{W}{VIII}of the human mind; they serve as a means of grasping the difference between things more easily and more sharply. Only the purely logical construction of the science of numbers, and the continuous realm of numbers gained in it, put us in a position to investigate our ideas of space and time exactly, by relating them to this realm of numbers created in our mind.\Fn{See \Sec{5}{\S~3} of my essay \Latin{Stetigkeit und irrationale Zahlen} (Braunschweig, 1872).} If we follow closely what we do when we count the quantity or number of things, we are led to consider the ability of the mind to relate things to things, to let a thing correspond to a thing, or to map a thing to a thing, an ability without which no thinking at all is possible. On this one foundation, which we cannot do without anyway, the whole science of numbers must in my view be built, as I already said when I announced this essay.\Fn{Dirichlet's \Latin{Vorlesungen über Zahlentheorie}, third edition, 1879, \S~163, note on p. 470.} I had the intention of giving such an account even before I published my essay on continuity, but only after it had appeared, and with many interruptions caused by increased official duties and other necessary work, did I write down, in the years 1872 to 1878, on a few sheets of paper, a first draft, which several mathematicians then looked at and in part discussed with me. It has the same title and contains, though not in the best order, all the essential basic ideas of the present essay, which only works them out with care; the main points I mention here are the sharp distinction between the finite and the infinite (\R{64}), the concept of the number of things (\R{161}), the demonstration that the kind of proof known by the name of complete \NFolio{W}{IX}induction (or of the inference from $n$ to $n+1$) really is conclusive (\R{59}, \R{60}, \R{80}), and that definition by induction (or recursion), too, is determinate and free from contradiction (\R{126}).

This essay can be understood by anyone who has what people call common sense; no schooling in philosophy or mathematics is needed for it in the least. But I know very well that many readers will hardly recognize, in the shadowy figures I bring before them, their own numbers, which have been with them all their lives as true and trusted friends. They will be put off by the long series of simple inferences, which suits the nature of our staircase understanding, by the sober dissection of the trains of thought on which the laws of numbers rest, and they will grow impatient at having to follow proofs of truths that their supposed inner intuition makes seem obvious and certain from the start. I, on the other hand, see in the very possibility of reducing such truths to other, simpler ones, however long and seemingly artificial the series of inferences may be, a convincing proof that the possession of them, or the belief in them, is never given immediately by inner intuition, but is always acquired only through a more or less complete repetition of the individual inferences. I would like to compare this activity of thought, which is hard to follow because it goes so fast, with what a fully practiced reader does in reading. This reading, too, always remains a more or less complete repetition of the individual steps that a beginner has to go through in laboriously spelling out the words; but a very small part of them, and so a very small amount of work or mental effort, is enough for the practiced reader to recognize the right, the true word, though only, admittedly, with very great probability; for, as we all know, \NFolio{W}{X}it happens from time to time even to the most practiced proofreader to let a misprint stand, that is, to read wrongly, which would be impossible if the chain of thoughts that belongs to spelling out a word were repeated in full. In the same way, from the moment we are born, we are led, constantly and to an ever greater degree, to relate things to things, and so to exercise the very ability of the mind on which the creation of the numbers also rests. Through this practice, which goes on even in the first years of our life, without a pause though without intention, and through the judgments and series of inferences that form along with it, we also acquire a treasure of truly arithmetical truths, to which our first teachers later appeal as to something simple, self-evident, given in inner intuition; and that is how some concepts that are really very complex (such as that of the number of things) are wrongly thought to be simple. In this sense, which I express in the words ἀεὶ ὁ ἄνθρωπος ἀριθμητίζει, modeled on a well-known saying, may the following pages be kindly received, as an attempt to build the science of numbers on a unified foundation, and may they prompt other mathematicians to bring the long series of inferences down to a more modest, more pleasant size.

In keeping with the purpose of this essay I limit myself to the sequence of the so-called natural numbers. How the concept of number is later to be extended step by step, how zero and the negative, fractional, irrational and complex numbers are to be created, always by going back to the earlier concepts, and without any mixing in of foreign ideas (such as that of measurable magnitudes), which in my view can only be made completely clear by the science of numbers itself~--- this I have shown, at least for the example of the irrational numbers, in my earlier essay \NFolio{W}{XI}on continuity (1872); the other extensions can easily be treated in much the same way, as I also said there (\Sec{5}{\S~3}), and I may yet devote a connected account to this subject. It is precisely on this view that it seems self-evident, and not new at all, that every theorem of algebra and higher analysis, however remote, can be stated as a theorem about the natural numbers, a claim I also heard repeatedly from Dirichlet's own lips. But I see no merit whatsoever~--- and that was completely foreign to Dirichlet, too~--- in actually going through with this laborious rewriting and in wanting to use and recognize no other numbers than the natural ones. On the contrary, the greatest and most fruitful advances in mathematics and other sciences have been made above all by creating and introducing new concepts, after the frequent return of complex phenomena, which the old concepts can master only with great labor, had pressed us to do so. In the summer of 1854, on the occasion of my habilitation as \Latin{Privatdocent} in Göttingen, I had to give a lecture on this subject before the philosophical faculty, and Gauss, too, approved of its purpose; but this is not the place to go into that.

Instead I take the opportunity to make a few more remarks, about my earlier essay on continuity and irrational numbers, mentioned above. The theory of irrational numbers presented there, which I thought of in the autumn of 1858, is founded on a phenomenon in the domain of the rational numbers (\Sec{6}{\S~4}) to which I gave the name of a cut, and which I was the first to investigate exactly, and it culminates in the proof of the continuity of the new domain of the real numbers (\Sec{7}{\S~5}. IV). It seems to me somewhat simpler, I might say calmer, \NFolio{W}{XII}than the two theories, different from it and from each other, that Messrs. Weierstrass and G. Cantor have put forward, and that are likewise completely rigorous. It was later adopted, without essential change, by Mr. U. Dini in the \Latin{Fondamenti per la teorica delle funzioni di variabili reali} (Pisa, 1878); but the fact that in the course of that account my name is mentioned, not where the purely arithmetical phenomenon of the cut is described, but, as it happens, just where the existence of a measurable magnitude corresponding to the cut comes up, could easily lead people to suppose that my theory rests on the consideration of such magnitudes. Nothing could be more wrong. On the contrary, in \Sec{5}{\S~3} of my essay I gave various reasons why I completely reject the mixing in of measurable magnitudes, and at the end in particular I remarked, about their existence, that for a large part of the science of space the continuity of its structures is not even a necessary assumption, quite apart from the fact that in works on geometry it may well be mentioned by name in passing, but is never clearly explained, and so is never made available for proofs either. To explain this more closely, let me give an example. If we choose any three points $A,B,C$ that do not lie in a straight line, with the one restriction that the ratios of their distances $AB, AC, BC$ are algebraic\Fn{Dirichlet's \Latin{Vorlesungen über Zahlentheorie}, \S~159 of the second, \S~160 of the third edition.} numbers, and if we regard as existing in space only those points $M$ for which the ratios of $AM, BM, CM$ to $AB$ are also algebraic numbers, then the space made up of these points $M$ is, as is easy to see, discontinuous everywhere. But in spite of the discontinuity of this space, in spite of its gaps, all \NFolio{W}{XIII}the constructions that occur in Euclid's Elements can, as far as I can see, be carried out in it exactly as well as in perfectly continuous space; so the discontinuity of this space would not be noticed in Euclid's science at all, it would not be felt at all. But if someone tells me that we simply cannot think of space as anything but continuous, I am inclined to doubt that, and would like to point out how advanced, how refined a scientific education it takes just to see clearly what the essence of continuity is, and to understand that besides rational ratios of magnitudes irrational ones are also conceivable, and besides algebraic ones transcendental ones. It seems to me all the more beautiful that human beings, without any idea of measurable magnitudes, by a finite system of simple steps of thought, can soar to the creation of the pure, continuous realm of numbers; and only with this aid, in my view, does it become possible for them to form a clear idea of continuous space.

The same theory of irrational numbers, founded on the phenomenon of the cut, is also presented in the \Latin{Introduction à la théorie des fonctions d'une variable} by J. Tannery (Paris, 1886). If I understand a passage in the preface of this work correctly, the author thought of this theory on his own, that is, at a time when he did not yet know either my essay or the \Latin{Fondamenti} by Dini mentioned in the same preface; this agreement seems to me a welcome proof that my view fits the nature of the matter, as other mathematicians have also recognized, e.g. Mr. M. Pasch in his \Latin{Einleitung in die Differential- und Integralrechnung} (Leipzig, 1883). But I cannot simply agree with Mr. Tannery when he calls this theory the development of an idea that comes from Mr. J. Bertrand, an idea said to be contained in the latter's \NFolio{W}{XIV}\Latin{Traité d'arithmétique} and to consist in defining an irrational number by specifying all the rational numbers that are less and all those that are greater than the number to be defined. On this statement, which Mr. O. Stolz has repeated~--- without closer examination, it seems~--- in the preface to the second part of his \Latin{Vorlesungen über allgemeine Arithmetik} (Leipzig, 1886), I allow myself the following remarks. That an irrational number is in fact completely determined by being specified in the way just described is a conviction that, even before Mr. Bertrand, all mathematicians who have concerned themselves with the concept of the irrational have without doubt always shared; everyone who calculates an irrational root of an equation by approximation has exactly this way of determining it in mind; and if, as Mr. Bertrand does exclusively in his book (I have before me the eighth edition, of 1885), one takes an irrational number to be a ratio of measurable magnitudes, then this way in which it is determined has already been expressed with the greatest clarity in the famous definition that Euclid (Elements V. 5) gives for the equality of ratios. Now precisely this age-old conviction has certainly been the source of my theory, just as it has of Mr. Bertrand's and of many other attempts, more or less carried through, to give the introduction of the irrational numbers into arithmetic a foundation. But though everyone will agree completely with Mr. Tannery so far, anyone who actually examines the matter is bound to notice immediately that Mr. Bertrand's account, in which the phenomenon of the cut in its logical purity is not even mentioned, has no resemblance whatsoever to mine, since it at once takes refuge in the existence of a measurable magnitude, which for the reasons discussed above I completely reject; and apart from this, his account also seems to me, in the \NFolio{W}{XV}definitions and proofs that follow, based on the assumption of this existence, to have some gaps so essential that with regard to this work too, which is excellent in many other respects and which I did not yet know at the time, I consider justified what I said in my essay (\Sec{8}{\S~6}): that the theorem $\sqrt{2}\cdot\sqrt{3}=\sqrt{6}$ has nowhere yet been rigorously proved.

\Dated{Harzburg, 5 October 1887.}
\Signed{R.~Dedekind.}

\PaperStart{12}{2}{Preface to the second edition (1893)}{0}
\NFolio{W}{XVI}\PTitle{Preface to the second edition}

Soon after it appeared, the present essay met with unfavorable judgments as well as favorable ones; in fact it was accused of grave errors. I have not been able to convince myself that these accusations are right, and I am now having the essay, which has recently gone out of print and which I lack the time to defend in public, printed again without any change, adding only the following remarks to the first preface.

The property that I used as the definition (\R{64}) of an infinite system had already been pointed out before my essay appeared, by G. Cantor (\Latin{Ein Beitrag zur Mannigfaltigkeitslehre}, Crelle's Journal, vol. 84; 1878), and even by Bolzano (\Latin{Paradoxien des Unendlichen}, \S~20; 1851). But neither of these writers made the attempt to raise this property to the definition of the infinite and to build up the science of numbers on this foundation in a strictly logical way, and this is exactly what my laborious work consists of, which in all essentials I had finished several years before G. Cantor's paper appeared, and at a time when Bolzano's work was completely unknown to me, even by name. For those who have an interest in the difficulties of such an investigation, and an understanding of them, I add \NFolio{W}{XVII}this. One can set up a completely different definition of the finite and the infinite, which looks even simpler, since it does not even presuppose the concept of the similarity of a mapping (\R{26}), namely:

“A system $S$ is called finite if it can be mapped into itself (\R{36}) in such a way that no proper part (\R{6}) of $S$ is mapped into itself; in the opposite case $S$ is called an infinite system.”

Now just try to erect the building on this new foundation! You will run into great difficulties right away, and I believe I can say that even the proof that this definition agrees completely with the earlier one succeeds only (and then easily) if you may regard the sequence of the natural numbers as already developed, and may also call on the final argument in (\R{131}) for help; and yet neither the one definition nor the other says a word about any of these things! You will see from this how very many steps of thought are needed to recast a definition in this way.

About a year after my essay was published I came to know the \Latin{Grundlagen der Arithmetik} by G. Frege, which had already appeared in 1884. However different the view of the essence of number set down in that work may be from mine, it does contain, particularly from \S~79 on, points of very close contact with my essay, especially with my definition (\R{44}). Admittedly, the agreement is not easy to recognize, because the author expresses himself differently; but the very definiteness with which he speaks about the inference from $n$ to $n+1$ (at the bottom of p. 93) shows clearly that here he stands on the same ground as I do.

In the meantime the \Latin{Vorlesungen über die Algebra der Logik} by E. Schröder have appeared (1890--1891), almost complete. \NFolio{W}{XVIII}It is impossible to go further here into the importance of this most stimulating work, to which I pay the greatest tribute; I would only like to apologize for having kept, in spite of the remark made on p. 253 of the first part, my somewhat clumsy notations (\R{8}) and (\R{17}) after all; they make no claim to be generally adopted, but are modestly content just to serve the purposes of this arithmetical essay, for which in my view they are better suited than signs for sum and product.

\Dated{Harzburg, 24 August 1893.}
\Signed{R.~Dedekind.}

\PaperStart{13}{2}{Preface to the third edition (1911)}{0}
\PTitle{Preface to the third edition}

When I was asked, about eight years ago, to replace the second edition of this essay, which was already out of print by then, with a third, I hesitated to agree, because in the meantime doubts had arisen about whether important foundations of my view are secure. Even today I do not fail to see the importance of these doubts, and that in part they are justified. But my trust in the inner harmony of our logic has not been shaken by them; I believe that a rigorous investigation of the creative power of the mind, its power to create out of determinate elements something new and determinate, their system, which is necessarily different from each of these elements, will certainly lead to a form of the foundations of my essay that is beyond objection. Other work, however, keeps me from carrying so difficult an investigation through to the end, and so I ask for indulgence if the essay now appears for the third time after all in unchanged form, which can be justified only by the fact that interest in it, as the continuing demand shows, has not yet died out.

\Dated{Braunschweig, 30 September 1911.}
\Signed{R.~Dedekind.}

\PaperStart{14}{2}{§ 1. Systems of elements}{1}
\NFolio{W}{1}\ParTitle{1}{Systems of elements.}

\Art{1}{} In what follows I understand by a \Example{18}\emph{thing} any object of our thought. To be able to speak of things conveniently, we designate them by signs, e.g. by letters, and allow ourselves to speak briefly of the thing $a$, or even just of $a$, when in truth we mean the thing designated by $a$ and by no means the letter $a$ itself. A thing is completely determined by everything that can be said or thought of it. A thing $a$ is the same as $b$ (identical with $b$), and $b$ the same as $a$, if everything that can be thought of $a$ can also be thought of $b$, and if everything that holds of $b$ can also be thought of $a$. That $a$ and $b$ are only signs or names for one and the same thing is indicated by the sign $a=b$, and likewise by $b=a$. If in addition $b=c$, so that $c$, like $a$, is also a sign for the thing designated by $b$, then also $a=c$. If this agreement between the thing designated by $a$ and the thing designated by $b$ is not there, then these things $a,b$ are called different; $a$ is a different thing from $b$, $b$ a different thing from $a$; there is some property that the one has and the other does not have.

\Gap
\Art{2}{} It happens very often that different things $a,b,c\ldots$ are for some reason looked at from a common \NFolio{W}{2}point of view, put together in the mind, and we then say that they form \Example{84}a \emph{system} $S$; we call the things $a,b,c\ldots$ \Example{25}the \emph{elements} of the system $S$, they are \emph{contained} in $S$; conversely, $S$ \emph{consists} of these elements. Such a system $S$ (\Example{52}or a collection, \Example{62}a manifold, \Example{38}a totality) is, as an object of our thought, also a thing (\R{1}); it is completely determined if for every thing it is determined whether it is an element of $S$ or not.\Fn{How this comes to be determined, and whether we know a way of deciding it, makes no difference whatsoever to anything that follows; the general laws to be developed do not depend on it at all, they hold under all circumstances. I mention this expressly because Mr. Kronecker recently (in volume 99 of the Journal für Mathematik, pp. 334 to 336) wanted to impose certain restrictions on the free formation of concepts in mathematics, which I do not recognize as justified; but there seems to be a need to go into this more closely only when the distinguished mathematician has published his reasons why these restrictions are necessary, or even just expedient.} The system $S$ is therefore the same as the system $T$, in signs $S=T$, if every element of $S$ is also an element of $T$, and every element of $T$ is also an element of $S$. To keep our way of speaking uniform it is useful to allow also the special case that a system $S$ consists of a \emph{single} element $a$ (of one and only one), that is, that the thing $a$ is an element of $S$, but no thing different from $a$ is an element of $S$. The empty system, on the other hand, which contains no element at all, we will exclude here altogether, for certain reasons, although for other investigations it may be convenient to make one up.

\Gap
\Art{3}{Definition.} A system $A$ \Example{85}is called \emph{part} of a system $S$ if every element of $A$ is also an element of $S$. Since this relation between a system $A$ and a system $S$ will come up again and again in what follows, we will express it for short by the sign $A\partof S$. The \NFolio{W}{3}inverted sign $S\wholeof A$, which could be used for the same fact, I will avoid altogether, for the sake of clarity and simplicity, but for want of a better word I will sometimes say that $S$ is a \Example{32}\emph{whole} of $A$, meaning that among the elements of $S$ there are also all the elements of $A$. Since, moreover, every element $s$ of a system $S$ can by \R{2} itself be regarded as a system, we can use the notation $s\partof S$ for this as well.

\Gap
\Art{4}{Theorem.} By \R{3}, $A\partof A$.

\Gap
\Art{5}{Theorem.} If $A\partof B$ and $B\partof A$, then $A=B$.

The proof follows from \R{3}, \R{2}.

\Gap
\Art{6}{Definition.} A system $A$ is called a \Example{20}\emph{proper} part of $S$ if $A$ is part of $S$, but different from $S$. By \R{5}, $S$ is then not a part of $A$, that is (\R{3}), there is in $S$ an element that is not an element of $A$.

\Gap
\Art{7}{Theorem.} If $A\partof B$, and $B\partof C$, which can also be written briefly as $A\partof B\partof C$, then $A\partof C$, and $A$ is certainly a proper part of $C$ if $A$ is a proper part of $B$, or if $B$ is a proper part of $C$.

The proof follows from \R{3}, \R{6}.

\Gap
\Art{8}{Definition.} By the system \Example{104}\emph{compounded} out of any systems $A,B,C\ldots$, which is to be denoted by $\Mf(A,B,C\ldots)$, we understand the system whose elements are determined by the following rule: a thing counts as an element of $\Mf(A,B,C\ldots)$ if and only if it is an element of some one of the systems $A,B,C\ldots$, that is, an element of $A$ \emph{or} $B$ \emph{or} $C\ldots$ We also allow the case that only a single system $A$ is given; then obviously $\Mf(A)=A$. We remark further that the system $\Mf(A,B,C\ldots)$ compounded out of $A,B,C\ldots$ must be carefully distinguished from the system whose elements are the systems $A,B,C\ldots$ themselves.

\Gap
\NFolio{W}{4}\Art{9}{Theorem.} The systems $A,B,C\ldots$ are parts of
\[
\Mf(A,B,C\ldots).
\]

The proof follows from \R{8}, \R{3}.

\Gap
\Art{10}{Theorem.} If $A,B,C\ldots$ are parts of a system $S$, then $\Mf(A,B,C\ldots)\partof S$.

The proof follows from \R{8}, \R{3}.

\Gap
\Art{11}{Theorem.} If $P$ is part of one of the systems $A,B,C\ldots$, then $P\partof \Mf(A,B,C\ldots)$.

The proof follows from \R{9}, \R{7}.

\Gap
\Art{12}{Theorem.} If each of the systems $P,Q\ldots$ is part of one of the systems $A,B,C\ldots$, then $\Mf(P,Q\ldots)\partof \Mf(A,B,C\ldots)$.

The proof follows from \R{11}, \R{10}.

\Gap
\Art{13}{Theorem.} If $A$ is compounded out of some of the systems $P,Q\ldots$, then $A\partof \Mf(P,Q\ldots)$.

Proof. For every element of $A$ is by \R{8} an element of one of the systems $P,Q\ldots$, and so by \R{8} also an element of $\Mf(P,Q\ldots)$, from which by \R{3} the theorem follows.

\Gap
\Art{14}{Theorem.} If each of the systems $A,B,C\ldots$ is compounded out of some of the systems $P,Q\ldots$, then
\[
\Mf(A,B,C\ldots)\partof\Mf(P,Q\ldots).
\]

The proof follows from \R{13}, \R{10}.

\Gap
\Art{15}{Theorem.} If each of the systems $P,Q\ldots$ is part of one of the systems $A,B,C\ldots$, and if each of the latter is compounded out of some of the former, then
\[
\Mf(P,Q\ldots)=\Mf(A,B,C\ldots).
\]

The proof follows from \R{12}, \R{14}, \R{5}.

\Gap
\Art{16}{Theorem.} If $A=\Mf(P,Q)$, and $B=\Mf(Q,R)$, then $\Mf(A,R)=\Mf(P,B)$.

Proof. For by the preceding theorem \R{15} both $\Mf(A,R)$ and $\Mf(P,B)$ are $=\Mf(P,Q,R)$.

\Gap
\Art{17}{Definition.} A thing $g$ is called a \emph{common} element of the systems $A,B,C\ldots$ if it is contained in each of these systems (that is, \NFolio{W}{5}in $A$ \emph{and} in $B$ \emph{and} in $C\ldots$). In the same way a system $T$ is called a \Example{36}\emph{common part} of $A,B,C\ldots$ if $T$ is part of each of these systems, and by \Example{35}the \emph{community} of the systems $A,B,C\ldots$ we understand the completely determined system $\Gf(A,B,C\ldots)$ that consists of all the common elements $g$ of $A,B,C\ldots$ and is therefore also a common part of the same systems. Here, too, we allow the case that only a single system $A$ is given; then we have to put $\Gf(A)=A$. But it can also happen that the systems $A,B,C\ldots$ have no common element at all, and so no common part, no community; they are then called systems \emph{without} common part, and the sign $\Gf(A,B,C\ldots)$ is meaningless (see the end of \R{2}). In theorems about communities, however, we will almost always leave it to the reader to add in thought the condition that they exist, and to find the right interpretation of these theorems also for the case that the communities do not exist.

\Gap
\Art{18}{Theorem.} Every common part of $A,B,C\ldots$ is part of $\Gf(A,B,C\ldots)$.

The proof follows from \R{17}.

\Gap
\Art{19}{Theorem.} Every part of $\Gf(A,B,C\ldots)$ is a common part of $A,B,C\ldots$

The proof follows from \R{17}, \R{7}.

\Gap
\Art{20}{Theorem.} If each of the systems $A,B,C\ldots$ is a whole (\R{3}) of one of the systems $P,Q\ldots$, then
\[
\Gf(P,Q\ldots)\partof\Gf(A,B,C\ldots).
\]

Proof. For every element of $\Gf(P,Q\ldots)$ is a common element of $P,Q\ldots$, and so also a common element of $A,B,C\ldots$, which was to be proved.

\PaperStart{15}{2}{§ 2. Mapping of a system}{0}
\NFolio{W}{6}\ParTitle{2}{Mapping of a system.}

\Art{21}{Definition.} \Fn{See Dirichlet's \Latin{Vorlesungen über Zahlentheorie}, third edition, 1879, \S~163.} \Example{1}By a \emph{mapping} $\varphi$ of a system $S$ we understand a law by which to every determinate element $s$ of $S$ there \emph{belongs} a determinate thing, which is called \Example{11}the \emph{image} of $s$ and is denoted by $\varphi(s)$; we also say that $\varphi(s)$ \emph{corresponds} to the element $s$, that $\varphi(s)$ \emph{arises} or is \emph{produced} from $s$ by the mapping $\varphi$, that $s$ \emph{passes over} into $\varphi(s)$ by the mapping $\varphi$. Now if $T$ is any part of $S$, then the mapping $\varphi$ of $S$ also contains a determinate mapping of $T$, which for simplicity can well be denoted by the same sign $\varphi$, and in which to every element $t$ of the system $T$ there corresponds the same image $\varphi(t)$ that $t$ has as an element of $S$; at the same time the system that consists of all the images $\varphi(t)$ will be called the \emph{image} of $T$ and denoted by $\varphi(T)$, which also explains the meaning of $\varphi(S)$. Giving the elements of a system determinate signs or names can already be regarded as an example of a mapping. The simplest mapping of a system is the one by which each of its elements passes over into itself; it will be called the \Example{51}\emph{identical} mapping of the system. For convenience, in the following theorems \R{22}, \R{23}, \R{24}, which are about an arbitrary mapping $\varphi$ of an arbitrary system $S$, we will denote the images of elements $s$ and parts $T$ by $s'$ and $T'$; we also agree that small and capital Latin letters without an accent will always stand for elements and parts of this system $S$.

\Gap
\NFolio{W}{7}\Art{22}{Theorem.} \Fn{See theorem \R{27}.} If $A\partof B$, then $A'\partof B'$.

Proof. For every element of $A'$ is the image of an element contained in $A$, and so also in $B$, and is therefore an element of $B'$, which was to be proved.

\Gap
\Art{23}{Theorem.} The image of $\Mf(A,B,C\ldots)$ is $\Mf(A',B',C'\ldots)$.

Proof. If we denote the system $\Mf(A,B,C\ldots)$, which by \R{10} is also part of $S$, by $M$, then every element of its image $M'$ is the image $m'$ of an element $m$ of $M$; now since by \R{8} $m$ is also an element of one of the systems $A,B,C\ldots$, and so $m'$ is an element of one of the systems $A',B',C'\ldots$, and therefore by \R{8} also an element of $\Mf(A',B',C'\ldots)$, we have by \R{3}
\[
M'\partof\Mf(A',B',C'\ldots).
\]
On the other hand, since $A,B,C\ldots$ are by \R{9} parts of $M$, and so $A',B',C'\ldots$ are by \R{22} parts of $M'$, we also have by \R{10}
\[
\Mf(A',B',C'\ldots)\partof M',
\]
and from this, together with the above, follows by \R{5} the theorem to be proved
\[
M'=\Mf(A',B',C'\ldots).
\]

\Gap
\Art{24}{Theorem.} \Fn{See theorem \R{29}.} The image of every common part of $A,B,C\ldots$, and so also that of the community $\Gf(A,B,C\ldots)$, is part of $\Gf(A',B',C'\ldots)$.

Proof. For by \R{22} it is a common part of $A',B',C'\ldots$, from which the theorem follows by \R{18}.

\Gap
\Art{25}{Definition and theorem.} If $\varphi$ is a mapping of a system $S$, and $\psi$ a mapping of the image $S'=\varphi(S)$, then from these there always arises a mapping $\theta$ of $S$ that is \Example{103}\emph{compounded}\Fn{There is hardly any danger of confusing this composition of mappings with that of systems of elements (\R{8}).} out of $\varphi$ and $\psi$, and in which to every element $s$ of $S$ there corresponds the image
\[
\theta(s)=\psi(s')=\psi(\varphi(s)),
\]
\NFolio{W}{8}where again we have put $\varphi(s)=s'$. This mapping $\theta$ can be denoted briefly by the symbol $\psi\cdot\varphi$ or $\psi\varphi$, the image $\theta(s)$ by $\psi\varphi(s)$, and here the position of the signs $\varphi,\psi$ must be watched carefully, because the sign $\varphi\psi$ is in general meaningless and only has a meaning if $\psi(S')\partof S$. Now if $\chi$ is a mapping of the system $\psi(S')=\psi\varphi(S)$, and $\eta$ the mapping $\chi\psi$, compounded out of $\psi$ and $\chi$, of the system $S'$, then $\chi\theta(s)=\chi\psi(s')=\eta(s')=\eta\varphi(s)$, so the compounded mappings $\chi\theta$ and $\eta\varphi$ agree with each other for every element $s$ of $S$, that is, $\chi\theta=\eta\varphi$. By the meaning of $\theta$ and $\eta$ this theorem can fittingly be expressed by
\[
\chi\cdot\psi\varphi=\chi\psi\cdot\varphi
\]
and this mapping compounded out of $\varphi,\psi,\chi$ can be denoted briefly by $\chi\psi\varphi$.

\PaperStart{16}{2}{§ 3. Similarity of a mapping. Similar systems}{0}
\ParTitle{3}{Similarity of a mapping. Similar systems.}

\Art{26}{Definition.} A mapping $\varphi$ of a system $S$ \Example{3}is called \emph{similar} (or \emph{distinct}) if to different elements $a,b$ of the system $S$ there always correspond different images $a'=\varphi(a)$, $b'=\varphi(b)$. Since in this case, conversely, $s=t$ always follows from $s'=t'$, every element of the system $S'=\varphi(S)$ is the image $s'$ of a single, completely determined element $s$ of the system $S$, and so we can set against the mapping $\varphi$ of $S$ an \Example{86}\emph{inverse} mapping of the system $S'$, to be denoted, say, by $\overline{\varphi}$, in which to every element $s'$ of $S'$ there corresponds the image $\overline{\varphi}(s')=s$, and which is obviously also similar. It is clear that $\overline{\varphi}(S')=S$, that $\varphi$ is in turn the inverse mapping belonging to $\overline{\varphi}$, and that the \NFolio{W}{9}mapping $\overline{\varphi}\varphi$ compounded by \R{25} out of $\varphi$ and $\overline{\varphi}$ is the identical mapping of $S$ (\R{21}). At the same time we get the following additions to \Sec{15}{\S~2}, where we keep the notations used there.

\Gap
\Art{27}{Theorem.} \Fn{See theorem \R{22}.} If $A'\partof B'$, then $A\partof B$.

Proof. For if $a$ is an element of $A$, then $a'$ is an element of $A'$, and so also of $B'$, and therefore $=b'$, where $b$ is an element of $B$; but since $a=b$ always follows from $a'=b'$, every element $a$ of $A$ is also an element of $B$, which was to be proved.

\Gap
\Art{28}{Theorem.} If $A'=B'$, then $A=B$.

The proof follows from \R{27}, \R{4}, \R{5}.

\Gap
\Art{29}{Theorem.} \Fn{See theorem \R{24}.} If $G=\Gf(A,B,C\ldots)$, then
\[
G'=\Gf(A',B',C'\ldots).
\]

Proof. Every element of $\Gf(A',B',C'\ldots)$ is in any case contained in $S'$, and so is the image $g'$ of an element $g$ contained in $S$; but since $g'$ is a common element of $A',B',C'\ldots$, $g$ must by \R{27} be a common element of $A,B,C\ldots$, and so also an element of $G$; therefore every element of $\Gf(A',B',C'\ldots)$ is the image of an element $g$ of $G$, and so an element of $G'$, that is, $\Gf(A',B',C'\ldots)\partof G'$, and from this our theorem follows by \R{24}, \R{5}.

\Gap
\Art{30}{Theorem.} The identical mapping of a system is always a similar mapping.

\Gap
\Art{31}{Theorem.} If $\varphi$ is a similar mapping of $S$, and $\psi$ a similar mapping of $\varphi(S)$, then the mapping $\psi\varphi$ of $S$ compounded out of $\varphi$ and $\psi$ is also a similar one, and the inverse mapping $\overline{\psi\varphi}$ belonging to it is $=\overline{\varphi}\,\overline{\psi}$.

Proof. For to different elements $a,b$ of $S$ there correspond different images $a'=\varphi(a)$, $b'=\varphi(b)$, and to these again different images $\psi(a')=\psi\varphi(a)$, $\psi(b')=\psi\varphi(b)$; so \NFolio{W}{10}$\psi\varphi$ is a similar mapping. Moreover every element $\psi\varphi(s)=\psi(s')$ of the system $\psi\varphi(S)$ passes over by $\overline{\psi}$ into $s'=\varphi(s)$, and this by $\overline{\varphi}$ into $s$; so $\psi\varphi(s)$ passes over by $\overline{\varphi}\,\overline{\psi}$ into $s$, which was to be proved.

\Gap
\Art{32}{Definition.} The systems $R,S$ \Example{4}are called \emph{similar} if there is a similar mapping $\varphi$ of $S$ such that $\varphi(S)=R$, and so also $\overline{\varphi}(R)=S$. Obviously by \R{30} every system is similar to itself.

\Gap
\Art{33}{Theorem.} If $R,S$ are similar systems, then every system $Q$ similar to $R$ is also similar to $S$.

Proof. For if $\varphi,\psi$ are similar mappings of $S,R$ such that $\varphi(S)=R$, $\psi(R)=Q$, then (by \R{31}) $\psi\varphi$ is a similar mapping of $S$ such that $\psi\varphi(S)=Q$, which was to be proved.

\Gap
\Art{34}{Definition.} So we can divide all systems into \emph{classes}, by putting into a determinate class all those systems, and only those systems, $Q,R,S\ldots$ that are similar to a determinate system $R$, the \Example{75}\emph{representative} of the class; by the preceding theorem \R{33} the class does not change if any other system $S$ belonging to it is chosen as representative.

\Gap
\Art{35}{Theorem.} If $R,S$ are similar systems, then every part of $S$ is also similar to a part of $R$, and every proper part of $S$ is also similar to a proper part of $R$.

Proof. For if $\varphi$ is a similar mapping of $S$, $\varphi(S)=R$, and $T\partof S$, then by \R{22} the system $\varphi(T)$, similar to $T$, is $\partof R$; if moreover $T$ is a proper part of $S$, and $s$ an element of $S$ not contained in $T$, then the element $\varphi(s)$ contained in $R$ cannot by \R{27} be contained in $\varphi(T)$; so $\varphi(T)$ is a proper part of $R$, which was to be proved.

\PaperStart{17}{2}{§ 4. Mapping of a system into itself}{0}
\NFolio{W}{11}\ParTitle{4}{Mapping of a system into itself.}

\Art{36}{Definition.} If $\varphi$ is a similar or dissimilar mapping of a system $S$, and $\varphi(S)$ part of a system $Z$, we call $\varphi$ a mapping of $S$ \emph{into} $Z$, and we say that $S$ is mapped into $Z$ by $\varphi$. So we call $\varphi$ a mapping of the system $S$ \Example{2}\emph{into itself} if $\varphi(S)\partof S$, and in this section we want to investigate the general laws of such a mapping $\varphi$. We use the same notations as in \Sec{15}{\S~2}, again putting $\varphi(s)=s'$, $\varphi(T)=T'$. By \R{22}, \R{7} these images $s',T'$ are now themselves elements or parts of $S$ again, like all things denoted by Latin letters.

\Gap
\Art{37}{Definition.} $K$ \Example{56}is called a \emph{chain} if $K'\partof K$. We point out expressly that this name does not belong to the part $K$ of the system $S$ in itself, but is given to it only in relation to the determinate mapping $\varphi$; in relation to another mapping of the system $S$ into itself, $K$ may very well not be a chain.

\Gap
\Art{38}{Theorem.} $S$ is a chain.

\Gap
\Art{39}{Theorem.} The image $K'$ of a chain $K$ is a chain.

Proof. For from $K'\partof K$ it also follows, by \R{22}, that $(K')'\partof K'$, which was to be proved.

\Gap
\Art{40}{Theorem.} If $A$ is part of a chain $K$, then also $A'\partof K$.

Proof. For from $A\partof K$ it follows (by \R{22}) that $A'\partof K'$, and since (by \R{37}) $K'\partof K$, it follows (by \R{7}) that $A'\partof K$, which was to be proved.

\Gap
\Art{41}{Theorem.} If the image $A'$ is part of a chain $L$, then there is a chain $K$ that satisfies the conditions $A\partof K$, $K'\partof L$; in fact $\Mf(A,L)$ is such a chain $K$.

\NFolio{W}{12}Proof. If we actually put $K=\Mf(A,L)$, then by \R{9} the one condition $A\partof K$ is fulfilled. Since moreover by \R{23} $K'=\Mf(A',L')$, and by assumption $A'\partof L$, $L'\partof L$, it follows by \R{10} that the other condition $K'\partof L$ is fulfilled too, and from this, because (by \R{9}) $L\partof K$, it also follows that $K'\partof K$, that is, $K$ is a chain, which was to be proved.

\Gap
\Art{42}{Theorem.} A system $M$ compounded out of nothing but chains $A,B,C\ldots$ is a chain.

Proof. Since (by \R{23}) $M'=\Mf(A',B',C'\ldots)$, and by assumption $A'\partof A$, $B'\partof B$, $C'\partof C\ldots$, it follows (by \R{12}) that $M'\partof M$, which was to be proved.

\Gap
\Art{43}{Theorem.} The community $G$ of nothing but chains $A,B,C\ldots$ is a chain.

Proof. Since by \R{17} $G$ is a common part of $A,B,C\ldots$, and so by \R{22} $G'$ a common part of $A',B',C'\ldots$, and by assumption $A'\partof A$, $B'\partof B$, $C'\partof C\ldots$, it follows (by \R{7}) that $G'$ is also a common part of $A,B,C\ldots$ and therefore by \R{18} also part of $G$, which was to be proved.

\Gap
\Art{44}{Definition.} If $A$ is any part of $S$, we will denote by $A_0$ the community of all those chains (e.g. $S$) of which $A$ is part; this community $A_0$ exists (see \R{17}), because $A$ itself is, after all, a common part of all these chains. Since moreover by \R{43} $A_0$ is a chain, we will call $A_0$ the \Example{57}\emph{chain of the system} $A$, or for short the chain of $A$. This definition, too, refers entirely to the determinate mapping $\varphi$ of the system $S$ into itself on which it is based, and if it becomes necessary later for the sake of clarity, we will prefer to write the sign $\varphi_0(A)$ instead of $A_0$, and in the same way we will denote the chain of $A$ that corresponds to another mapping $\omega$ by $\omega_0(A)$. For this very important concept the following theorems hold.

\Gap
\Art{45}{Theorem.} $A\partof A_0$.

Proof. For $A$ is a common part of all those chains whose community is $A_0$, from which the theorem follows by \R{18}.

\Gap
\NFolio{W}{13}\Art{46}{Theorem.} $(A_0)'\partof A_0$.

Proof. For by \R{44} $A_0$ is a chain (\R{37}).

\Gap
\Art{47}{Theorem.} If $A$ is part of a chain $K$, then also $A_0\partof K$.

Proof. For $A_0$ is the community, and so also a common part, of all the chains $K$ of which $A$ is part.

\Gap
\Art{48}{Remark.} It is easy to convince oneself that the concept of the chain $A_0$ defined in \R{44} is completely characterized by the preceding theorems \R{45}, \R{46}, \R{47}.

\Gap
\Art{49}{Theorem.} $A'\partof (A_0)'$.

The proof follows from \R{45}, \R{22}.

\Gap
\Art{50}{Theorem.} $A'\partof A_0$.

The proof follows from \R{49}, \R{46}, \R{7}.

\Gap
\Art{51}{Theorem.} If $A$ is a chain, then $A_0=A$.

Proof. Since $A$ is part of the chain $A$, it follows by \R{47} that also $A_0\partof A$, from which by \R{45}, \R{5} the theorem follows.

\Gap
\Art{52}{Theorem.} If $B\partof A$, then $B\partof A_0$.

The proof follows from \R{45}, \R{7}.

\Gap
\Art{53}{Theorem.} If $B\partof A_0$, then $B_0\partof A_0$, and conversely.

Proof. Because $A_0$ is a chain, it follows by \R{47} from $B\partof A_0$ that also $B_0\partof A_0$; conversely, if $B_0\partof A_0$, it follows by \R{7} that also $B\partof A_0$, because (by \R{45}) $B\partof B_0$.

\Gap
\Art{54}{Theorem.} If $B\partof A$, then $B_0\partof A_0$.

The proof follows from \R{52}, \R{53}.

\Gap
\Art{55}{Theorem.} If $B\partof A_0$, then also $B'\partof A_0$.

Proof. For by \R{53} $B_0\partof A_0$, and since (by \R{50}) $B'\partof B_0$, the theorem to be proved follows from \R{7}. As is easy to see, we also get the same from \R{22}, \R{46}, \R{7}, or from \R{40}.

\Gap
\Art{56}{Theorem.} If $B\partof A_0$, then $(B_0)'\partof (A_0)'$.

The proof follows from \R{53}, \R{22}.

\Gap
\Art{57}{Theorem and definition.} $(A_0)'=(A')_0$, that is, the image of the chain of $A$ is at the same time the chain of the image of $A$. So we can denote this system briefly by $A'_0$ and call it, as we \NFolio{W}{14}please, the \Example{58}\emph{chain-image} or the \emph{image-chain} of $A$. In the clearer notation given in \R{44} the theorem would have to be expressed by $\varphi(\varphi_0(A))=\varphi_0(\varphi(A))$.

Proof. If for short we put $(A')_0=L$, then $L$ is a chain (\R{44}), and by \R{45} $A'\partof L$; so by \R{41} there is a chain $K$ that satisfies the conditions $A\partof K$, $K'\partof L$; from this it also follows by \R{47} that $A_0\partof K$, so $(A_0)'\partof K'$, and therefore by \R{7} also $(A_0)'\partof L$, that is,
\[
(A_0)'\partof(A')_0.
\]
Since moreover by \R{49} $A'\partof (A_0)'$, and $(A_0)'$ is by \R{44}, \R{39} a chain, it follows by \R{47} that also
\[
(A')_0\partof(A_0)',
\]
from which, together with the result above, the theorem to be proved follows (\R{5}).

\Gap
\Art{58}{Theorem.} $A_0=\Mf(A,A'_0)$, that is, the chain of $A$ is compounded out of $A$ and the image-chain of $A$.

Proof. If for short we again put
\[
L=A'_0=(A_0)'=(A')_0 \quad\text{and}\quad K=\Mf(A,L),
\]
then (by \R{45}) $A'\partof L$, and since $L$ is a chain, it follows by \R{41} that the same holds of $K$; since moreover $A\partof K$ (\R{9}), it also follows by \R{47} that
\[
A_0\partof K.
\]
On the other hand, since (by \R{45}) $A\partof A_0$, and by \R{46} also $L\partof A_0$, it follows by \R{10} that also
\[
K\partof A_0,
\]
from which, together with the result above, the theorem to be proved, $A_0=K$, follows (\R{5}).

\Gap
\Art{59}{Theorem of \Example{92}complete induction.} To prove that the chain $A_0$ is part of any given system $\Sigma$~--- whether or not this system is part of $S$~--- it is enough to show

$\varrho$. that $A\partof \Sigma$, and

$\sigma$. that the image of every common element of $A_0$ and $\Sigma$ is also an element of $\Sigma$.

\NFolio{W}{15}Proof. For if $\varrho$ is true, then by \R{45} the community $G=\Gf(A_0,\Sigma)$ exists in any case, and (by \R{18}) $A\partof G$; since besides by \R{17}
\[
G\partof A_0,
\]
$G$ is also part of our system $S$, which is mapped into itself by $\varphi$, and at the same time it follows by \R{55} that also $G'\partof A_0$. Now if $\sigma$ is true as well, that is, if $G'\partof \Sigma$, then $G'$, as a common part of the systems $A_0,\Sigma$, must by \R{18} be part of their community $G$, that is, $G$ is a chain (\R{37}), and since, as already remarked above, $A\partof G$, it also follows by \R{47} that
\[
A_0\partof G,
\]
and from this, together with the result above, it follows that $G=A_0$, and so by \R{17} also $A_0\partof \Sigma$, which was to be proved.

\Gap
\Art{60}{} The preceding theorem is, as will be shown later, the scientific foundation of the kind of proof known by the name of \emph{complete induction} (the inference from $n$ to $n+1$), and it can also be put in the following way: To prove that all elements of the chain $A_0$ have a certain property $\mathbffrak{E}$ (or that a theorem $\mathbffrak{S}$ which speaks of an undetermined thing $n$ really holds for all elements $n$ of the chain $A_0$), it is enough to show

$\varrho$. that all elements $a$ of the system $A$ have the property $\mathbffrak{E}$ (or that $\mathbffrak{S}$ holds for all $a$), and

$\sigma$. that if an element $n$ of $A_0$ has the property $\mathbffrak{E}$, its image $n'$ has the same property $\mathbffrak{E}$ (or that the theorem $\mathbffrak{S}$, as soon as it holds for an element $n$ of $A_0$, must certainly also hold for its image $n'$).

In fact, if we denote by $\Sigma$ the system of all things that have the property $\mathbffrak{E}$ (or for which the theorem $\mathbffrak{S}$ holds), it is clear at once that the way the theorem is put now agrees completely with the way it was put in \R{59}.

\Gap
\Art{61}{Theorem.} The chain of $\Mf(A,B,C\ldots)$ is $\Mf(A_0,B_0,C_0\ldots)$.

\NFolio{W}{16}Proof. If we denote the former system by $M$, the latter by $K$, then by \R{42} $K$ is a chain. Now since by \R{45} each of the systems $A,B,C\ldots$ is part of one of the systems $A_0,B_0,C_0\ldots$, and so (by \R{12}) $M\partof K$, it also follows by \R{47} that
\[
M_0\partof K.
\]
On the other hand, since by \R{9} each of the systems $A,B,C\ldots$ is part of $M$, and so by \R{45}, \R{7} also part of the chain $M_0$, it follows by \R{47} that each of the systems $A_0,B_0,C_0\ldots$ must also be part of $M_0$, and so by \R{10}
\[
K\partof M_0,
\]
from which, together with the above, the theorem to be proved, $M_0=K$, follows (\R{5}).

\Gap
\Art{62}{Theorem.} The chain of $\Gf(A,B,C\ldots)$ is part of $\Gf(A_0,B_0,C_0\ldots)$.

Proof. If we denote the former system by $G$, the latter by $K$, then by \R{43} $K$ is a chain. Now since by \R{45} each of the systems $A_0,B_0,C_0\ldots$ is a whole of one of the systems $A,B,C\ldots$, and so (by \R{20}) $G\partof K$, from \R{47} follows the theorem to be proved, $G_0\partof K$.

\Gap
\Art{63}{Theorem.} If $K'\partof L\partof K$, so that $K$ is a chain, then $L$ is also a chain. If this chain is a proper part of $K$, and $U$ the system of all those elements of $K$ that are not contained in $L$, and if moreover the chain $U_0$ is a proper part of $K$, and $V$ the system of all those elements of $K$ that are not contained in $U_0$, then $K=\Mf(U_0,V)$ and $L=\Mf(U'_0,V)$. If, finally, $L=K'$, then $V\partof V'$.

The proof of this theorem, of which (as of the two before it) we will make no use, may be left to the reader.

\PaperStart{18}{2}{§ 5. The finite and the infinite}{0}
\NFolio{W}{17}\ParTitle{5}{The finite and the infinite.}

\Art{64}{Definition.} \Fn{If you do not want to use the concept of similar systems (\R{32}), you have to say: $S$ is called infinite if there is a proper part of $S$ (\R{6}) into which $S$ can be distinctly (similarly) mapped (\R{26}, \R{36}). In this form I told Mr. G. Cantor the definition of the infinite, which is the core of my whole investigation, in September 1882, and Messrs. Schwarz and Weber too, several years earlier already. All other attempts I know of to distinguish the infinite from the finite seem to me to have succeeded so little that I believe I may do without criticizing them.} A system $S$ \Example{26}is called \emph{infinite} if it is similar to a proper part of itself (\R{32}); in the opposite case $S$ is called a \emph{finite} system.

\Gap
\Art{65}{Theorem.} Every system consisting of a single element is finite.

Proof. For such a system has no proper part at all (\R{2}, \R{6}).

\Gap
\Art{66}{Theorem.} There are infinite systems.

Proof.\Fn{A similar consideration is found in \S~13 of the \Latin{Paradoxien des Unendlichen} by Bolzano (Leipzig, 1851).} My world of thoughts, that is, the totality $S$ of all things that can be an object of my thought, is infinite. For if $s$ is an element of $S$, then the thought $s'$, that $s$ can be an object of my thought, is itself an element of $S$. If we regard this as the image $\varphi(s)$ of the element $s$, the mapping $\varphi$ of $S$ determined in this way therefore has the property that the image $S'$ is part of $S$; and $S'$ is in fact a proper part of $S$, because there are elements in $S$ (e.g. my own self) that are different from every such thought $s'$ and are therefore not contained in $S'$. Finally it is clear that, if \NFolio{W}{18}$a,b$ are different elements of $S$, their images $a',b'$ are different too, so that the mapping $\varphi$ is a distinct (similar) one (\R{26}). So $S$ is infinite, which was to be proved.

\Gap
\Art{67}{Theorem.} If $R,S$ are similar systems, then $R$ is finite or infinite depending on whether $S$ is finite or infinite.

Proof. If $S$ is infinite, and so similar to a proper part $S'$ of itself, then, if $R$ and $S$ are similar, $S'$ must by \R{33} be similar to $R$ and by \R{35} at the same time similar to a proper part of $R$, which therefore by \R{33} is itself similar to $R$; so $R$ is infinite, which was to be proved.

\Gap
\Art{68}{Theorem.} Every system $S$ that has an infinite part $T$ is also infinite; or, in other words, every part of a finite system is finite.

Proof. If $T$ is infinite, so that there is a similar mapping $\psi$ of $T$ for which $\psi(T)$ is a proper part of $T$, then, if $T$ is part of $S$, we can extend this mapping $\psi$ to a mapping $\varphi$ of $S$ by putting, for any element $s$ of $S$, $\varphi(s)=\psi(s)$ or $\varphi(s)=s$, depending on whether $s$ is an element of $T$ or not. This mapping $\varphi$ is a similar one; for if $a,b$ are different elements of $S$, then, if they are both contained in $T$, the image $\varphi(a)=\psi(a)$ is different from the image $\varphi(b)=\psi(b)$, because $\psi$ is a similar mapping; if $a$ is contained in $T$, but $b$ is not contained in $T$, then $\varphi(a)=\psi(a)$ is different from $\varphi(b)=b$, because $\psi(a)$ is contained in $T$; if, finally, neither $a$ nor $b$ is contained in $T$, then again $\varphi(a)=a$ is different from $\varphi(b)=b$, which was to be shown. Since moreover $\psi(T)$ is part of $T$, and so by \R{7} also part of $S$, it is clear that also $\varphi(S)\partof S$. Since, finally, $\psi(T)$ is a proper part of $T$, there is in $T$, and so also in $S$, an element $t$ that is not contained in $\psi(T)=\varphi(T)$; now since the image $\varphi(s)$ of every element $s$ not contained in $T$ is itself $=s$, and so also different from $t$, $t$ cannot be contained in $\varphi(S)$ \NFolio{W}{19}at all; so $\varphi(S)$ is a proper part of $S$, and therefore $S$ is infinite, which was to be proved.

\Gap
\Art{69}{Theorem.} Every system that is similar to a part of a finite system is itself finite.

The proof follows from \R{67}, \R{68}.

\Gap
\Art{70}{Theorem.} If $a$ is an element of $S$, and if the collection $T$ of all the elements of $S$ different from $a$ is finite, then $S$ is also finite.

Proof. We have (by \R{64}) to show that, if $\varphi$ is any similar mapping of $S$ into itself, the image $\varphi(S)$ or $S'$ is never a proper part of $S$, but is always $=S$. Obviously $S=\Mf(a,T)$, and so by \R{23}, if the images are again denoted by accents, $S'=\Mf(a',T')$, and because of the similarity of the mapping $\varphi$, $a'$ is not contained in $T'$ (\R{26}). Since moreover by assumption $S'\partof S$, $a'$, like every element of $T'$, must either be $=a$ or be an element of $T$. So if~--- we will deal with this case first~--- $a$ is not contained in $T'$, then we must have $T'\partof T$ and therefore $T'=T$, because $\varphi$ is a similar mapping, and because $T$ is a finite system; and since $a'$, as remarked, is not contained in $T'$, that is, not in $T$, we must have $a'=a$, and so in this case we really do have $S'=S$, as was claimed. In the opposite case, when $a$ is contained in $T'$ and is therefore the image $b'$ of an element $b$ contained in $T$, we will denote by $U$ the collection of all those elements $u$ of $T$ that are different from $b$; then $T=\Mf(b,U)$, and (by \R{15}) $S=\Mf(a,b,U)$, so $S'=\Mf(a',a,U')$. We now determine a new mapping $\psi$ of $T$ by putting $\psi(b)=a'$ and in general $\psi(u)=u'$, which (by \R{23}) makes $\psi(T)=\Mf(a',U')$. Obviously $\psi$ is a similar mapping, because $\varphi$ was one, and because $a$ is not contained in $U$, and so $a'$ is not contained in $U'$ either. Since moreover $a$ and every element $u$ are different from $b$, \NFolio{W}{20}it follows (because of the similarity of $\varphi$) that $a'$ and every element $u'$ must also be different from $a$ and therefore be contained in $T$; so $\psi(T)\partof T$, and since $T$ is finite, we must have $\psi(T)=T$, and so $\Mf(a',U')=T$. But from this it follows (by \R{15}) that
\[
\Mf(a',a,U')=\Mf(a,T),
\]
that is, by the above, $S'=S$. So in this case, too, the required proof has been given.

\PaperStart{19}{2}{§ 6. Simply infinite systems. Sequence of the natural numbers}{0}
\ParTitle{6}{Simply infinite systems. Sequence of the natural numbers.}

\Art{71}{Definition.} A system $N$ is called \Example{22}\emph{simply infinite} if there is a similar mapping $\varphi$ of $N$ into itself such that $N$ appears as the chain (\R{44}) of an element that is not contained in $\varphi(N)$. We call this element, which we will denote in what follows by the symbol $1$, the \Example{44}\emph{base element} of $N$, and we also say that the simply infinite system $N$ is \Example{37}\emph{ordered} by this mapping $\varphi$. If we keep the earlier convenient notations for the images and chains (\Sec{17}{\S~4}), then the essence of a simply infinite system $N$ consists in the existence of a mapping $\varphi$ of $N$ and an element $1$ that satisfy the following conditions $\alpha,\beta,\gamma,\delta$:

$\alpha$. $N'\partof N$.

$\beta$. $N=1_0$.

$\gamma$. The element $1$ is not contained in $N'$.

$\delta$. The mapping $\varphi$ is similar.

Obviously it follows from $\alpha,\gamma,\delta$ that every simply infinite system $N$ really is an infinite system (\R{64}), because it is similar to a proper part $N'$ of itself.

\Gap
\Art{72}{Theorem.} Every infinite system $S$ contains a simply infinite system $N$ as a part.

\NFolio{W}{21}Proof. By \R{64} there is a similar mapping $\varphi$ of $S$ for which $\varphi(S)$ or $S'$ is a proper part of $S$; so there is an element $1$ in $S$ that is not contained in $S'$. The chain $N=1_0$ that corresponds to this mapping $\varphi$ of the system $S$ into itself (\R{44}) is a simply infinite system ordered by $\varphi$; for the characteristic conditions $\alpha,\beta,\gamma,\delta$ in \R{71} are obviously all fulfilled.

\Gap
\Art{73}{Definition.} If, in looking at a simply infinite system $N$ ordered by a mapping $\varphi$, we disregard entirely the particular nature of the elements, hold on only to the fact that they can be told apart, and take in only the relations in which they are put to one another by the ordering mapping $\varphi$, then these elements are called \Example{67}\emph{natural numbers} or \Example{68}\emph{ordinal numbers} or simply \emph{numbers}, and the base element $1$ is called the \Example{45}\emph{base number} of the \Example{100}\emph{number sequence} $N$. In view of this freeing of the elements from every other content (abstraction) we can rightly call the numbers a free creation of the human mind. The relations or laws that are derived solely from the conditions $\alpha,\beta,\gamma,\delta$ in \R{71}, and that are therefore always the same in all ordered simply infinite systems, whatever names may happen to have been given to the individual elements (see \R{134}), form the first subject of the \Example{95}\emph{science of numbers} or of \emph{arithmetic}. From the general concepts and theorems of \Sec{17}{\S~4} on the mapping of a system into itself we take over at once, to begin with, the following basic theorems, where $a,b\ldots m,n\ldots$ always stand for elements of $N$, that is, for numbers, $A,B,C\ldots$ for parts of $N$, and $a',b'\ldots m',n'\ldots A',B',C'\ldots$ for the corresponding images, which are produced by the ordering mapping $\varphi$ and are always again elements or parts of $N$; the image $n'$ of a number $n$ is also called the number \emph{following} $n$.

\Gap
\NFolio{W}{22}\Art{74}{Theorem.} Every number $n$ is by \R{45} contained in its chain $n_0$, and by \R{53} the condition $n\partof m_0$ is equivalent to $n_0\partof m_0$.

\Gap
\Art{75}{Theorem.} By \R{57}, $n'_0=(n_0)'=(n')_0$.

\Gap
\Art{76}{Theorem.} By \R{46}, $n'_0\partof n_0$.

\Gap
\Art{77}{Theorem.} By \R{58}, $n_0=\Mf(n,n'_0)$.

\Gap
\Art{78}{Theorem.} $N=\Mf(1,N')$, so every number different from the base number $1$ is an element of $N'$, that is, the image of a number.

The proof follows from \R{77} and \R{71}.

\Gap
\Art{79}{Theorem.} $N$ is the only \Example{99}number chain that contains the base number $1$.

Proof. For if $1$ is an element of a number chain $K$, then for the chain belonging to this element we have by \R{47} $N\partof K$, and so $N=K$, because it goes without saying that $K\partof N$.

\Gap
\Art{80}{Theorem of complete induction (inference from $n$ to $n'$).} To prove that a theorem holds for all numbers $n$ of a chain $m_0$, it is enough to show

$\varrho$. that it holds for $n=m$, and

$\sigma$. that if the theorem holds for a number $n$ of the chain $m_0$, it always follows that it also holds for the following number $n'$.

This follows immediately from the more general theorem \R{59} or \R{60}. The case that will come up most often is the one where $m=1$, so that $m_0$ is the full number sequence $N$.

\PaperStart{20}{2}{§ 7. Greater and lesser numbers}{0}
\ParTitle{7}{Greater and lesser numbers.}

\Art{81}{Theorem.} Every number $n$ is different from the number $n'$ following it.

Proof by complete induction (\R{80}). For

\NFolio{W}{23}$\varrho$. the theorem is true for the number $n=1$, because this number is not contained in $N'$ (\R{71}), while the following number $1'$, as the image of the number $1$ contained in $N$, is an element of $N'$.

$\sigma$. If the theorem is true for a number $n$, and if we put the following number $n'=p$, then $n$ is different from $p$, from which by \R{26}, because of the similarity (\R{71}) of the ordering mapping $\varphi$, it follows that $n'$, that is, $p$, is different from $p'$. So the theorem also holds for the number $p$ following $n$, which was to be proved.

\Gap
\Art{82}{Theorem.} The image-chain $n'_0$ of a number $n$ does contain (by \R{74}, \R{75}) its image $n'$, but not the number $n$ itself.

Proof by complete induction (\R{80}). For

$\varrho$. the theorem is true for $n=1$, because $1'_0=N'$, and because by \R{71} the base number $1$ is not contained in $N'$.

$\sigma$. If the theorem is true for a number $n$, and if we again put $n'=p$, then $n$ is not contained in $p_0$, and so is different from every number $q$ contained in $p_0$, from which, because of the similarity of $\varphi$, it follows that $n'$, that is, $p$, is different from every number $q'$ contained in $p'_0$, and so is not contained in $p'_0$. So the theorem also holds for the number $p$ following $n$, which was to be proved.

\Gap
\Art{83}{Theorem.} The image-chain $n'_0$ is a proper part of the chain $n_0$.

The proof follows from \R{76}, \R{74}, \R{82}.

\Gap
\Art{84}{Theorem.} From $m_0=n_0$ follows $m=n$.

Proof. Since (by \R{74}) $m$ is contained in $m_0$, and
\[
m_0=n_0=\Mf(n,n'_0)
\]
(\R{77}), $m$ would, if the theorem were false, that is, if $m$ were different from $n$, have to be contained in the chain $n'_0$, and so by \R{74} also $m_0\partof n'_0$, that is, $n_0\partof n'_0$; since this contradicts theorem \R{83}, our theorem is proved.

\Gap
\Art{85}{Theorem.} If the number $n$ is not contained in the number chain $K$, then $K\partof n'_0$.

Proof by complete induction (\R{80}). For

$\varrho$. the theorem is by \R{78} true for $n=1$.

\NFolio{W}{24}$\sigma$. If the theorem is true for a number $n$, then it also holds for the following number $p=n'$; for if $p$ is not contained in the number chain $K$, then by \R{40} $n$ cannot be contained in $K$ either, and so by our assumption $K\partof n'_0$; now since (by \R{77}) $n'_0=p_0=\Mf(p,p'_0)$, so that $K\partof \Mf(p,p'_0)$, and $p$ is not contained in $K$, we must have $K\partof p'_0$, which was to be proved.

\Gap
\Art{86}{Theorem.} If the number $n$ is not contained in the number chain $K$, but its image $n'$ is, then $K=n'_0$.

Proof. Since $n$ is not contained in $K$, it follows (by \R{85}) that $K\partof n'_0$, and since $n'\partof K$, it follows by \R{47} that also $n'_0\partof K$, and so $K=n'_0$, which was to be proved.

\Gap
\Art{87}{Theorem.} In every number chain $K$ there is one and (by \R{84}) only one number $k$ whose chain $k_0=K$.

Proof. If the base number $1$ is contained in $K$, then (by \R{79}) $K=N=1_0$. In the opposite case let $Z$ be the system of all numbers not contained in $K$; since the base number $1$ is contained in $Z$, but $Z$ is only a proper part of the number sequence $N$, it follows (by \R{79}) that $Z$ cannot be a chain, that is, $Z'$ cannot be part of $Z$; so there is in $Z$ a number $n$ whose image $n'$ is not contained in $Z$, and so is certainly contained in $K$; since moreover $n$ is contained in $Z$, and so not in $K$, we have (by \R{86}) $K=n'_0$, and so $k=n'$, which was to be proved.

\Gap
\Art{88}{Theorem.} If $m,n$ are different numbers, then one and (by \R{83}, \R{84}) only one of the chains $m_0,n_0$ is a proper part of the other; more precisely, either $n_0\partof m'_0$ or $m_0\partof n'_0$.

Proof. If $n$ is contained in $m_0$, so that by \R{74} also $n_0\partof m_0$, then $m$ cannot be contained in the chain $n_0$ (because otherwise by \R{74} also $m_0\partof n_0$, so $m_0=n_0$, and therefore by \R{84} also $m=n$), and from this it follows by \R{85} that $n_0\partof m'_0$. In the opposite case, when $n$ is not contained in the chain $m_0$, we must have (by \R{85}) $m_0\partof n'_0$, which was to be proved.

\Gap
\NFolio{W}{25}\Art{89}{Definition.} The number $m$ is called \emph{less} than the number $n$, and at the same time $n$ is called \emph{greater} than $m$, in signs
\[
m<n \quad\text{and}\quad n>m,
\]
if the condition
\[
n_0\partof m'_0
\]
is fulfilled, which by \R{74} can also be expressed by
\[
n\partof m'_0.
\]

\Gap
\Art{90}{Theorem.} If $m,n$ are any numbers, then one and only one of the following cases $\lambda,\mu,\nu$ always occurs:
\begin{align*}
\lambda.\quad& m=n,\quad n=m,\quad \text{i.e. } m_0=n_0\\
\mu.\quad& m<n,\quad n>m,\quad \text{i.e. } n_0\partof m'_0\\
\nu.\quad& m>n,\quad n<m,\quad \text{i.e. } m_0\partof n'_0.
\end{align*}

Proof. For if $\lambda$ occurs (\R{84}), then neither $\mu$ nor $\nu$ can occur, because by \R{83} we never have $n_0\partof n'_0$. But if $\lambda$ does not occur, then by \R{88} one and only one of the cases $\mu,\nu$ occurs, which was to be proved.

\Gap
\Art{91}{Theorem.} $n<n'$.

Proof. For the condition for the case $\nu$ in \R{90} is fulfilled by $m=n'$.

\Gap
\Art{92}{Definition.} To express that $m$ is either $=n$ or $<n$, and so not $>n$ (\R{90}), we use the notation
\[
m\leqq n \quad\text{or also}\quad n\geqq m,
\]
and we say that $m$ is \emph{at most equal} to $n$, and that $n$ is \emph{at least equal} to $m$.

\Gap
\Art{93}{Theorem.} Each of the conditions
\[
m\leqq n,\qquad m<n',\qquad n_0\partof m_0
\]
is equivalent to each of the others.

Proof. For if $m\leqq n$, then from $\lambda,\mu$ in \R{90} it always follows that $n_0\partof m_0$, because (by \R{76}) $m'_0\partof m_0$. Conversely, if $n_0\partof m_0$, and so by \R{74} also $n\partof m_0$, then it follows from $m_0=\Mf(m,m'_0)$ that \NFolio{W}{26}either $n=m$, or $n\partof m'_0$, that is, $n>m$. So the condition $m\leqq n$ is equivalent to $n_0\partof m_0$. Besides, it follows from \R{22}, \R{27}, \R{75} that this condition $n_0\partof m_0$ is in turn equivalent to $n'_0\partof m'_0$, that is (by $\mu$ in \R{90}), to $m<n'$, which was to be proved.

\Gap
\Art{94}{Theorem.} Each of the conditions
\[
m'\leqq n,\qquad m'<n',\qquad m<n
\]
is equivalent to each of the others.

The proof follows immediately from \R{93}, if we replace $m$ by $m'$ there, and from $\mu$ in \R{90}.

\Gap
\Art{95}{Theorem.} If $l<m$ and $m\leqq n$, or if $l\leqq m$ and $m<n$, then $l<n$. But if $l\leqq m$ and $m\leqq n$, then $l\leqq n$.

Proof. For from the conditions $m_0\partof l'_0$ and $n_0\partof m_0$ that correspond to these (by \R{89}, \R{93}) it follows (by \R{7}) that $n_0\partof l'_0$, and the same also follows from the conditions $m_0\partof l_0$ and $n_0\partof m'_0$, because by the former also $m'_0\partof l'_0$. Finally, from $m_0\partof l_0$ and $n_0\partof m_0$ it also follows that $n_0\partof l_0$, which was to be proved.

\Gap
\Art{96}{Theorem.} In every part $T$ of $N$ there is one and only one \emph{least} number $k$, that is, a number $k$ that is less than every other number contained in $T$. If $T$ consists of a single number, then this is also the least number in $T$.

Proof. Since $T_0$ is a chain (\R{44}), there is by \R{87} a number $k$ whose chain $k_0=T_0$. Since from this it follows (by \R{45}, \R{77}) that $T\partof \Mf(k,k'_0)$, first of all $k$ itself must be contained in $T$ (because otherwise $T\partof k'_0$, and so by \R{47} also $T_0\partof k'_0$, that is, $k_0\partof k'_0$, which by \R{83} is impossible), and besides, every number of the system $T$ different from $k$ must be contained in $k'_0$, that is, be $>k$ (\R{89}), from which it also follows by \R{90} that there is only one least number in $T$, which was to be proved.

\Gap
\Art{97}{Theorem.} The least number of the chain $n_0$ is $n$, and the base number $1$ is the least of all numbers.

\NFolio{W}{27}Proof. For by \R{74}, \R{93} the condition $m\partof n_0$ is equivalent to $m\geqq n$. Or our theorem also follows immediately from the proof of the preceding theorem, because, if we take $T=n_0$ there, obviously $k=n$ (\R{51}).

\Gap
\Art{98}{Definition.} If $n$ is any number, we will denote by $Z_n$ the system of all numbers that are \emph{not greater} than $n$, that is, \emph{not} contained in $n'_0$. The condition
\[
m\partof Z_n
\]
is by \R{92}, \R{93} obviously equivalent to each of the following conditions:
\[
m\leqq n,\qquad m<n',\qquad n_0\partof m_0.
\]

\Gap
\Art{99}{Theorem.} $1\partof Z_n$ and $n\partof Z_n$.

The proof follows from \R{98}, or from \R{71} and \R{82}.

\Gap
\Art{100}{Theorem.} Each of the conditions, equivalent by \R{98},
\[
m\partof Z_n,\qquad m\leqq n,\qquad m<n',\qquad n_0\partof m_0
\]
is also equivalent to the condition
\[
Z_m\partof Z_n.
\]

Proof. For if $m\partof Z_n$, that is, $m\leqq n$, and if $l\partof Z_m$, that is, $l\leqq m$, then by \R{95} also $l\leqq n$, that is, $l\partof Z_n$; so if $m\partof Z_n$, then every element $l$ of the system $Z_m$ is also an element of $Z_n$, that is, $Z_m\partof Z_n$. Conversely, if $Z_m\partof Z_n$, then by \R{7} we must also have $m\partof Z_n$, because (by \R{99}) $m\partof Z_m$, which was to be proved.

\Gap
\Art{101}{Theorem.} The conditions for the cases $\lambda,\mu,\nu$ in \R{90} can also be put in the following way:
\begin{align*}
\lambda.\quad& m=n,\quad n=m,\quad Z_m=Z_n\\
\mu.\quad& m<n,\quad n>m,\quad Z_{m'}\partof Z_n\\
\nu.\quad& m>n,\quad n<m,\quad Z_{n'}\partof Z_m.
\end{align*}
The proof follows immediately from \R{90}, if we bear in mind that by \R{100} the conditions $n_0\partof m_0$ and $Z_m\partof Z_n$ are equivalent.

\Gap
\Art{102}{Theorem.} $Z_1=1$.

Proof. For the base number $1$ is by \R{99} contained in $Z_1$, \NFolio{W}{28}and every number different from $1$ is by \R{78} contained in $1'_0$, and so by \R{98} not in $Z_1$, which was to be proved.

\Gap
\Art{103}{Theorem.} By \R{98}, $N=\Mf(Z_n,n'_0)$.

\Gap
\Art{104}{Theorem.} $n=\Gf(Z_n,n_0)$, that is, $n$ is the only common element of the systems $Z_n$ and $n_0$.

Proof. From \R{99} and \R{74} it follows that $n$ is contained in $Z_n$ and $n_0$; but every element of the chain $n_0$ different from $n$ is by \R{77} contained in $n'_0$, and so by \R{98} not in $Z_n$, which was to be proved.

\Gap
\Art{105}{Theorem.} By \R{91}, \R{98} the number $n'$ is not contained in $Z_n$.

\Gap
\Art{106}{Theorem.} If $m<n$, then $Z_m$ is a proper part of $Z_n$, and conversely.

Proof. If $m<n$, then (by \R{100}) $Z_m\partof Z_n$, and since the number $n$, by \R{99} contained in $Z_n$, cannot by \R{98} be contained in $Z_m$, because $n>m$, it follows that $Z_m$ is a proper part of $Z_n$. Conversely, if $Z_m$ is a proper part of $Z_n$, then (by \R{100}) $m\leqq n$, and since $m$ cannot be $=n$, because otherwise also $Z_m=Z_n$, we must have $m<n$, which was to be proved.

\Gap
\Art{107}{Theorem.} $Z_n$ is a proper part of $Z_{n'}$.

The proof follows from \R{106}, because (by \R{91}) $n<n'$.

\Gap
\Art{108}{Theorem.} $Z_{n'}=\Mf(Z_n,n')$.

Proof. For every number contained in $Z_{n'}$ is (by \R{98}) $\leqq n'$, and so either $=n'$, or $<n'$ and therefore by \R{98} an element of $Z_n$; so certainly $Z_{n'}\partof \Mf(Z_n,n')$. Since conversely (by \R{107}) $Z_n\partof Z_{n'}$ and (by \R{99}) $n'\partof Z_{n'}$, it follows (by \R{10}) that
\[
\Mf(Z_n,n')\partof Z_{n'},
\]
from which we get our theorem by \R{5}.

\Gap
\Art{109}{Theorem.} The image $Z'_n$ of the system $Z_n$ is a proper part of the system $Z_{n'}$.

Proof. For every number contained in $Z'_n$ is the image $m'$ of a number $m$ contained in $Z_n$, and since $m\leqq n$, and so (by \R{94}) $m'\leqq n'$, it follows (by \R{98}) that $Z'_n\partof Z_{n'}$. Since moreover the number $1$ \NFolio{W}{29}is by \R{99} contained in $Z_{n'}$, but by \R{71} cannot be contained in the image $Z'_n$, it follows that $Z'_n$ is a proper part of $Z_{n'}$, which was to be proved.

\Gap
\Art{110}{Theorem.} $Z_{n'}=\Mf(1,Z'_n)$.

Proof. Every number of the system $Z_{n'}$ different from $1$ is by \R{78} the image $m'$ of a number $m$, and this number must be $\leqq n$, and so by \R{98} contained in $Z_n$ (because otherwise $m>n$, so by \R{94} also $m'>n'$, and therefore $m'$ would by \R{98} not be contained in $Z_{n'}$); but from $m\partof Z_n$ follows $m'\partof Z'_n$, and so certainly
\[
Z_{n'}\partof\Mf(1,Z'_n).
\]
Since conversely (by \R{99}) $1\partof Z_{n'}$ and (by \R{109}) $Z'_n\partof Z_{n'}$, it follows (by \R{10}) that $\Mf(1,Z'_n)\partof Z_{n'}$, and from this we get our theorem by \R{5}.

\Gap
\Art{111}{Definition.} If in a system $E$ of numbers there is an element $g$ that is greater than every other number contained in $E$, then $g$ is called the \emph{greatest} number of the system $E$, and obviously by \R{90} there can be only one such greatest number in $E$. If a system consists of a single number, then this number is itself the greatest number of the system.

\Gap
\Art{112}{Theorem.} By \R{98}, $n$ is the greatest number of the system $Z_n$.

\Gap
\Art{113}{Theorem.} If there is in $E$ a greatest number $g$, then $E\partof Z_g$.

Proof. For every number contained in $E$ is $\leqq g$, and so by \R{98} contained in $Z_g$, which was to be proved.

\Gap
\Art{114}{Theorem.} If $E$ is part of a system $Z_n$, or, which says the same thing, if there is a number $n$ such that all numbers contained in $E$ are $\leqq n$, then $E$ has a greatest number $g$.

Proof. The system of all numbers $p$ that satisfy the condition $E\partof Z_p$~--- and by our assumption there are such numbers~--- is a chain (\R{37}), because by \R{107}, \R{7} it also follows that $E\partof Z_{p'}$, and so it is (by \R{87}) $=g_0$, where $g$ is the least of these numbers (\R{96}, \R{97}). Therefore also $E\partof Z_g$, so (\R{98}) every number contained in $E$ is $\leqq g$, and all we still have to show is that the \NFolio{W}{30}number $g$ is itself contained in $E$. This is immediately clear if $g=1$, because then (by \R{102}) $Z_g$, and so also $E$, consists of the single number $1$. But if $g$ is different from $1$ and therefore by \R{78} the image $f'$ of a number $f$, then (by \R{108}) $E\partof \Mf(Z_f,g)$; now if $g$ were not contained in $E$, we would have to have $E\partof Z_f$, and so there would be among the numbers $p$ a number $f$ that (by \R{91}) is $<g$, which contradicts the above; so $g$ is contained in $E$, which was to be proved.

\Gap
\Art{115}{Definition.} If $l<m$ and $m<n$, we say that the number $m$ \emph{lies between} $l$ and $n$ (and also between $n$ and $l$).

\Gap
\Art{116}{Theorem.} There is no number that lies between $n$ and $n'$.

Proof. For as soon as $m<n'$, and so (by \R{93}) $m\leqq n$, we cannot by \R{90} have $n<m$, which was to be proved.

\Gap
\Art{117}{Theorem.} If $t$ is a number in $T$, but not the least (\R{96}), then there is in $T$ one and only one \Example{66}\emph{next less} number $s$, that is, a number $s$ such that $s<t$ and that there is no number in $T$ lying between $s$ and $t$. In the same way, unless $t$ happens to be the greatest number in $T$ (\R{111}), there is always in $T$ one and only one \emph{next greater} number $u$, that is, a number $u$ such that $t<u$ and that there is no number in $T$ lying between $t$ and $u$. At the same time $t$ is, in $T$, next greater than $s$ and next less than $u$.

Proof. If $t$ is not the least number in $T$, let $E$ be the system of all those numbers of $T$ that are $<t$; then (by \R{98}) $E\partof Z_t$, and so (\R{114}) there is in $E$ a greatest number $s$, which obviously has the properties stated in the theorem, and is also the only such number. If moreover $t$ is not the greatest number in $T$, then by \R{96} there is among all the numbers of $T$ that are $>t$ certainly a least, $u$, which has the properties stated in the theorem, and is the only one to have them. That the closing remark of the theorem is correct is just as clear.

\Gap
\NFolio{W}{31}\Art{118}{Theorem.} In $N$ the number $n'$ is next greater than $n$, and $n$ next less than $n'$.

The proof follows from \R{116}, \R{117}.

\PaperStart{21}{2}{§ 8. Finite and infinite parts of the number sequence}{0}
\ParTitle{8}{Finite and infinite parts of the number sequence.}

\Art{119}{Theorem.} Every system $Z_n$ in \R{98} is finite.

Proof by complete induction (\R{80}). For

$\varrho$. the theorem is true for $n=1$ by \R{65}, \R{102}.

$\sigma$. If $Z_n$ is finite, then it follows from \R{108} and \R{70} that $Z_{n'}$ is also finite, which was to be proved.

\Gap
\Art{120}{Theorem.} If $m,n$ are different numbers, then $Z_m,Z_n$ are dissimilar systems.

Proof. Because of the symmetry we may by \R{90} assume that $m<n$; then by \R{106} $Z_m$ is a proper part of $Z_n$, and since by \R{119} $Z_n$ is finite, it follows (by \R{64}) that $Z_m$ and $Z_n$ cannot be similar, which was to be proved.

\Gap
\Art{121}{Theorem.} Every part $E$ of the number sequence $N$ that has a greatest number (\R{111}) is finite.

The proof follows from \R{113}, \R{119}, \R{68}.

\Gap
\Art{122}{Theorem.} Every part $U$ of the number sequence $N$ that has no greatest number is simply infinite (\R{71}).

Proof. If $u$ is any number in $U$, then by \R{117} there is in $U$ one and only one number next greater than $u$, which we will denote by $\psi(u)$ and regard as the image of $u$. The mapping $\psi$ of the system $U$, which is completely determined by this, obviously has the property
\[
\alpha.\quad \psi(U)\partof U,
\]
that is, $U$ is mapped into itself by $\psi$. If moreover $u,v$ are different numbers in $U$, then because of the symmetry we may by \R{90} assume that $u<v$; then by \R{117} it follows from the \NFolio{W}{32}definition of $\psi$ that $\psi(u)\leqq v$ and $v<\psi(v)$, and so (by \R{95}) $\psi(u)<\psi(v)$; therefore by \R{90} the images $\psi(u)$, $\psi(v)$ are different, that is,
\[
\delta.\quad \text{the mapping }\psi\text{ is similar.}
\]
If moreover $u_1$ is the least number (\R{96}) of the system $U$, then every number $u$ contained in $U$ is $\geqq u_1$, and since in general $u<\psi(u)$, it follows (by \R{95}) that $u_1<\psi(u)$, and so by \R{90} $u_1$ is different from $\psi(u)$, that is,
\[
\gamma.\quad \text{the element }u_1\text{ of }U\text{ is not contained in }\psi(U)\text{.}
\]
So $\psi(U)$ is a proper part of $U$, and therefore by \R{64} $U$ is an infinite system. If now, in agreement with \R{44}, for any part $V$ of $U$ we denote by $\psi_0(V)$ the chain of $V$ that corresponds to the mapping $\psi$, we finally want to show as well that
\[
\beta.\quad U=\psi_0(u_1).
\]
In fact, since every such chain $\psi_0(V)$ is by its definition (\R{44}) a part of the system $U$, which is mapped into itself by $\psi$, it goes without saying that $\psi_0(u_1)\partof U$; conversely, it is clear from \R{45}, first of all, that the element $u_1$ contained in $U$ is certainly contained in $\psi_0(u_1)$; but if we assume that there are elements of $U$ that are not contained in $\psi_0(u_1)$, then there must be among them by \R{96} a least number $w$, and since by what has just been said this number is different from the least number $u_1$ of the system $U$, there must by \R{117} also be in $U$ a number $v$ that is next less than $w$, from which it also follows that $w=\psi(v)$; now since $v<w$, $v$ must, by the definition of $w$, certainly be contained in $\psi_0(u_1)$; but from this it follows by \R{55} that $\psi(v)$, that is, $w$, must also be contained in $\psi_0(u_1)$, and since this contradicts the definition of $w$, our assumption above is not admissible; so $U\partof \psi_0(u_1)$ and therefore also $U=\psi_0(u_1)$, as was claimed. From $\alpha,\beta,\gamma,\delta$ it now follows by \R{71} that $U$ is a simply infinite system ordered by $\psi$, which was to be proved.

\Gap
\NFolio{W}{33}\Art{123}{Theorem.} By \R{121}, \R{122} any part $T$ of the number sequence $N$ is finite or simply infinite, depending on whether or not there is a greatest number in $T$.

\PaperStart{22}{2}{§ 9. Definition of a mapping of the number sequence by induction}{0}
\ParTitle{9}{Definition of a mapping of the number sequence by induction.}

\Art{124}{} In what follows, too, we denote numbers by small Latin letters and generally keep all the notations of the preceding \Sec{19}{\S\S~6} to 8, while $\Omega$ stands for an arbitrary system, whose elements do not necessarily have to be contained in $N$.

\Gap
\Art{125}{Theorem.} If an arbitrary (similar or dissimilar) mapping $\theta$ of a system $\Omega$ into itself is given, and also a determinate element $\omega$ in $\Omega$, then to every number $n$ there corresponds one and only one mapping $\psi_n$ of the system of numbers $Z_n$ belonging to it, defined in \R{98}, that satisfies the conditions\Fn{For the sake of clarity I have listed condition I separately here and in the following theorem \R{126}, although strictly speaking it is already a consequence of II and III.}
\begin{align*}
\text{I.}\quad& \psi_n(Z_n)\partof\Omega\\
\text{II.}\quad& \psi_n(1)=\omega\\
\text{III.}\quad& \psi_n(t')=\theta\psi_n(t),\quad \text{if }t<n,
\end{align*}
where the sign $\theta\psi_n$ has the meaning given in \R{25}.

Proof by complete induction (\R{80}). For

$\varrho$. the theorem is true for $n=1$. For in this case, by \R{102}, the system $Z_n$ consists of the single number $1$, and so the mapping $\psi_1$ is already completely defined by II, and in such a way that I is fulfilled, while III drops out altogether.

$\sigma$. If the theorem is true for a number $n$, we show that it also holds for the following number $p=n'$, and we begin \NFolio{W}{34}by showing that there can be only one corresponding mapping $\psi_p$ of the system $Z_p$. In fact, if a mapping $\psi_p$ satisfies the conditions
\begin{align*}
\mathrm{I}'.\quad& \psi_p(Z_p)\partof\Omega\\
\mathrm{II}'.\quad& \psi_p(1)=\omega\\
\mathrm{III}'.\quad& \psi_p(m')=\theta\psi_p(m),\quad \text{if }m<p,
\end{align*}
then by \R{21}, because $Z_n\partof Z_p$ (\R{107}), it also contains a mapping of $Z_n$ that obviously satisfies the same conditions I, II, III as $\psi_n$, and therefore agrees with $\psi_n$ throughout; so for all numbers contained in $Z_n$, that is (\R{98}), for all numbers $m$ that are $<p$, that is, $\leqq n$, we must have
\[
\psi_p(m)=\psi_n(m) \tag{$m$},
\]
from which, as a special case, it also follows that
\[
\psi_p(n)=\psi_n(n) \tag{$n$};
\]
since moreover by \R{105}, \R{108} $p$ is the only number of the system $Z_p$ not contained in $Z_n$, and since by $\mathrm{III}'$ and $(n)$ we must also have
\[
\psi_p(p)=\theta\psi_n(n) \tag{$p$},
\]
we see that what we claimed above is correct, that there can be only one mapping $\psi_p$ of the system $Z_p$ satisfying the conditions $\mathrm{I}'$, $\mathrm{II}'$, $\mathrm{III}'$, because by the conditions $(m)$ and $(p)$ just derived $\psi_p$ is completely reduced to $\psi_n$. We now have to show that, conversely, this mapping $\psi_p$ of the system $Z_p$, completely determined by $(m)$ and $(p)$, really does satisfy the conditions $\mathrm{I}'$, $\mathrm{II}'$, $\mathrm{III}'$. Obviously we get $\mathrm{I}'$ from $(m)$ and $(p)$, taking into account I and the fact that $\theta(\Omega)\partof \Omega$. In the same way $\mathrm{II}'$ follows from $(m)$ and II, because by \R{99} the number $1$ is contained in $Z_n$. That $\mathrm{III}'$ is correct follows, first for those numbers $m$ that are $<n$, from $(m)$ and III, and for the only number still left, $m=n$, we get it from $(p)$ and $(n)$. This shows completely that, if our theorem holds for the number $n$, it always follows that it also holds for the following number $p$, which was to be proved.

\Gap
\NFolio{W}{35}\Art{126}{Theorem of \Example{17}definition by induction.} If an arbitrary (similar or dissimilar) mapping $\theta$ of a system $\Omega$ into itself is given, and also a determinate element $\omega$ in $\Omega$, then there is one and only one mapping $\psi$ of the number sequence $N$ that satisfies the conditions
\begin{align*}
\text{I.}\quad& \psi(N)\partof\Omega\\
\text{II.}\quad& \psi(1)=\omega\\
\text{III.}\quad& \psi(n')=\theta\psi(n),
\end{align*}
where $n$ stands for every number.

Proof. If there really is such a mapping $\psi$, then by \R{21} it also contains a mapping $\psi_n$ of the system $Z_n$ that satisfies the conditions I, II, III given in \R{125}, and so, because there is always one and only one such mapping $\psi_n$, we must necessarily have
\[
\psi(n)=\psi_n(n) \tag{$n$}.
\]
Since $\psi$ is completely determined by this, it follows that there can also be only one such mapping $\psi$ (see the end of \R{130}). That, conversely, the mapping $\psi$ determined by $(n)$ also satisfies our conditions I, II, III follows easily from $(n)$, if we take into account the properties I, II and $(p)$ proved in \R{125}, which was to be proved.

\Gap
\Art{127}{Theorem.} Under the assumptions made in the preceding theorem,
\[
\psi(T')=\theta\psi(T),
\]
where $T$ is any part of the number sequence $N$.

Proof. For if $t$ stands for every number of the system $T$, then $\psi(T')$ consists of all elements $\psi(t')$, and $\theta\psi(T)$ of all elements $\theta\psi(t)$; from this our theorem follows, because (by III in \R{126}) $\psi(t')=\theta\psi(t)$.

\Gap
\Art{128}{Theorem.} If we keep the same assumptions and denote by $\theta_0$ the chains (\R{44}) that correspond to the mapping $\theta$ of the system $\Omega$ into itself, then
\[
\psi(N)=\theta_0(\omega).
\]

\NFolio{W}{36}Proof. We first show by complete induction (\R{80}) that
\[
\psi(N)\partof\theta_0(\omega),
\]
that is, that every image $\psi(n)$ is also an element of $\theta_0(\omega)$. In fact,

$\varrho$. this theorem is true for $n=1$, because (by \R{126}. II) $\psi(1)=\omega$, and because (by \R{45}) $\omega\partof \theta_0(\omega)$.

$\sigma$. If the theorem is true for a number $n$, that is, if $\psi(n)\partof \theta_0(\omega)$, then by \R{55} also $\theta(\psi(n))\partof \theta_0(\omega)$, that is (by \R{126}. III), $\psi(n')\partof \theta_0(\omega)$, so the theorem also holds for the following number $n'$, which was to be proved.

To prove further that every element $\nu$ of the chain $\theta_0(\omega)$ is contained in $\psi(N)$, that is, that
\[
\theta_0(\omega)\partof\psi(N),
\]
we again use complete induction, namely theorem \R{59}, carried over to $\Omega$ and the mapping $\theta$. In fact,

$\varrho$. the element $\omega$ is $=\psi(1)$, and so contained in $\psi(N)$.

$\sigma$. If $\nu$ is a common element of the chain $\theta_0(\omega)$ and the system $\psi(N)$, then $\nu=\psi(n)$, where $n$ is a number, and from this follows (by \R{126}. III) $\theta(\nu)=\theta\psi(n)=\psi(n')$; so $\theta(\nu)$ is also contained in $\psi(N)$, which was to be proved.

From the theorems proved, $\psi(N)\partof \theta_0(\omega)$ and $\theta_0(\omega)\partof \psi(N)$, it follows (by \R{5}) that $\psi(N)=\theta_0(\omega)$, which was to be proved.

\Gap
\Art{129}{Theorem.} Under the same assumptions we have in general
\[
\psi(n_0)=\theta_0(\psi(n)).
\]

Proof by complete induction (\R{80}). For

$\varrho$. By \R{128} the theorem holds for $n=1$, because $1_0=N$ and $\psi(1)=\omega$.

$\sigma$. If the theorem is true for a number $n$, it follows that
\[
\theta(\psi(n_0))=\theta(\theta_0(\psi(n)));
\]
now since by \R{127}, \R{75}
\[
\theta(\psi(n_0))=\psi(n'_0),
\]
\NFolio{W}{37}and by \R{57}, \R{126}. III
\[
\theta(\theta_0(\psi(n)))=\theta_0(\theta(\psi(n)))=\theta_0(\psi(n')),
\]
we get
\[
\psi(n'_0)=\theta_0(\psi(n')),
\]
that is, the theorem also holds for the number $n'$ following $n$, which was to be proved.

\Gap
\Art{130}{Remark.} Before we go on to the most important applications of the theorem of definition by induction proved in \R{126} (\Sec{23}{\S\S~10} to 14), it is worth the trouble to draw attention to a circumstance in which it differs essentially from the theorem of demonstration by induction proved in \R{80}, or rather already in \R{59}, \R{60}, however closely the two seem to be related. For while theorem \R{59} holds quite generally for every chain $A_0$, where $A$ is any part of a system $S$ mapped into itself by an arbitrary mapping $\varphi$ (\Sec{17}{\S~4}), things are quite different with theorem \R{126}, which claims only that there is a mapping $\psi$, free from contradiction (or one-valued), of the simply infinite system $1_0$. Suppose that in the latter theorem (keeping the assumptions about $\Omega$ and $\theta$) we wanted to put an arbitrary chain $A_0$ from such a system $S$ in place of the number sequence $1_0$, and to define, say, a mapping $\psi$ of $A_0$ into $\Omega$, in much the same way as in \R{126}. II, III, by requiring

$\varrho$. that to every element $a$ of $A$ there corresponds a determinate element $\psi(a)$ chosen from $\Omega$, and

$\sigma$. that for every element $n$ contained in $A_0$ and its image $n'=\varphi(n)$ the condition $\psi(n')=\theta\psi(n)$ holds;

\noindent then it would very often happen that there is no such mapping $\psi$ at all, because these conditions $\varrho$, $\sigma$ can come into contradiction with each other even if we restrict the freedom of choice contained in $\varrho$ from the outset in accordance with the condition $\sigma$. One example will be enough to \NFolio{W}{38}convince us of this. If the system $S$ consisting of the different elements $a$ and $b$ is mapped into itself by $\varphi$ in such a way that $a'=b$, $b'=a$, then obviously $a_0=b_0=S$; let the system $\Omega$ consisting of the different elements $\alpha,\beta$ and $\gamma$ be mapped into itself by $\theta$ in such a way that $\theta(\alpha)=\beta$, $\theta(\beta)=\gamma$, $\theta(\gamma)=\alpha$; if we now ask for a mapping $\psi$ of $a_0$ into $\Omega$ such that $\psi(a)=\alpha$, and also for every element $n$ contained in $a_0$ always $\psi(n')=\theta\psi(n)$, we run into a contradiction; for with $n=a$ we get $\psi(b)=\theta(\alpha)=\beta$, and from this it follows for $n=b$ that we would have to have $\psi(a)=\theta(\beta)=\gamma$, whereas after all we had $\psi(a)=\alpha$.

But if there is a mapping $\psi$ of $A_0$ into $\Omega$ that satisfies the above conditions $\varrho,\sigma$ without contradiction, it follows easily from \R{60} that it is completely determined; for if the mapping $\chi$ satisfies the same conditions, then in general $\chi(n)=\psi(n)$, because by $\varrho$ this theorem holds for all elements $n=a$ contained in $A$, and because, if it holds for an element $n$ of $A_0$, it must by $\sigma$ also hold for its image $n'$.

\Gap
\Art{131}{} To bring out how far our theorem \R{126} reaches, we want to insert here a consideration that is also useful for other investigations, e.g. for so-called group theory.

We consider a system $\Omega$ whose elements can be combined in a certain way, such that from an element $\nu$, by the action of an element $\omega$, there always arises again a determinate element of the same system $\Omega$, which may be denoted by $\omega\cdot\nu$ or $\omega\nu$ and is in general to be distinguished from $\nu\omega$. We can also think of it like this: to every determinate element $\omega$ there corresponds a determinate mapping of the system $\Omega$ into itself, to be denoted, say, by $\dot\omega$, in that every element $\nu$ yields the determinate image $\dot\omega(\nu)=\omega\nu$. If we apply theorem \R{126} to this system $\Omega$ and its element $\omega$, and \NFolio{W}{39}at the same time replace the mapping denoted there by $\theta$ with $\dot\omega$, then to every number $n$ there corresponds a determinate element $\psi(n)$ contained in $\Omega$, which may now be denoted by the symbol $\omega^n$ and is sometimes called the $n$th power of $\omega$; this concept is completely defined by the conditions imposed on it
\begin{align*}
\text{II.}\quad& \omega^1=\omega\\
\text{III.}\quad& \omega^{n'}=\omega\omega^n,
\end{align*}
and its existence is secured by the proof of theorem \R{126}.

If the above combination of the elements also has the property that for arbitrary elements $\mu,\nu,\omega$ always $\omega(\nu\mu)=(\omega\nu)\mu$, then the theorems
\[
\omega^{n'}=\omega^n\omega,
\qquad
\omega^m\omega^n=\omega^n\omega^m,
\]
hold as well; their proofs are easy to carry out by complete induction (\R{80}) and may be left to the reader.

This general consideration can be applied immediately to the following example. If $S$ is a system of arbitrary elements, and $\Omega$ the system belonging to it whose elements are all the mappings $\nu$ of $S$ into itself (\R{36}), then by \R{25} these elements can always be compounded, because $\nu(S)\partof S$, and the mapping $\omega\nu$ compounded out of such mappings $\nu$ and $\omega$ is itself again an element of $\Omega$. Then all elements $\omega^n$ are also mappings of $S$ into itself, and we say that they arise by repetition of the mapping $\omega$. We now want to bring out a simple connection between this concept and the concept of the chain $\omega_0(A)$ defined in \R{44}, where $A$ is again any part of $S$. If for short we denote by $A_n$ the image $\omega^n(A)$ produced by the mapping $\omega^n$, it follows from III and \R{25} that $\omega(A_n)=A_{n'}$. From this we easily see by complete induction (\R{80}) that all these systems $A_n$ are parts of the chain $\omega_0(A)$; for

$\varrho$. by \R{50} this claim holds for $n=1$, and

\NFolio{W}{40}$\sigma$. if it holds for a number $n$, it follows from \R{55} and from $A_{n'}=\omega(A_n)$ that it also holds for the following number $n'$, which was to be proved. Since moreover by \R{45} also $A\partof \omega_0(A)$, it follows from \R{10} that the system $K$ compounded out of $A$ and all the images $A_n$ is also part of $\omega_0(A)$. Conversely, since (by \R{23}) $\omega(K)$ is compounded out of $\omega(A)=A_1$ and all the systems $\omega(A_n)=A_{n'}$, that is (by \R{78}), out of all the systems $A_n$, which by \R{9} are parts of $K$, we have (by \R{10}) $\omega(K)\partof K$, that is, $K$ is a chain (\R{37}), and since (by \R{9}) $A\partof K$, it follows by \R{47} that also $\omega_0(A)\partof K$. So $\omega_0(A)=K$, that is, the following theorem holds: If $\omega$ is a mapping of a system $S$ into itself, and $A$ any part of $S$, then the chain of $A$ that corresponds to the mapping $\omega$ is compounded out of $A$ and all the images $\omega^n(A)$ that arise by repetition of $\omega$. We recommend that the reader go back, with this view of a chain, to the earlier theorems \R{57}, \R{58}.

\PaperStart{23}{2}{§ 10. The class of simply infinite systems}{0}
\ParTitle{10}{The class of simply infinite systems.}

\Art{132}{Theorem.} All simply infinite systems are similar to the number sequence $N$ and therefore (by \R{33}) also to one another.

Proof. Let the simply infinite system $\Omega$ be ordered by the mapping $\theta$ (\R{71}), and let $\omega$ be the base element of $\Omega$ that occurs here; if we again denote by $\theta_0$ the chains that correspond to the mapping $\theta$ (\R{44}), then by \R{71} the following holds:

$\alpha$. $\theta(\Omega)\partof \Omega$.

$\beta$. $\Omega=\theta_0(\omega)$.

$\gamma$. $\omega$ is not contained in $\theta(\Omega)$.

$\delta$. The mapping $\theta$ is a similar one.

\NFolio{W}{41}Now if $\psi$ is the mapping of the number sequence $N$ defined in \R{126}, it follows first of all from $\beta$ and \R{128} that
\[
\psi(N)=\Omega,
\]
and so by \R{32} all we still have to show is that $\psi$ is a similar mapping, that is (\R{26}), that to different numbers $m,n$ there also correspond different images $\psi(m),\psi(n)$. Because of the symmetry we may by \R{90} assume that $m>n$, and so $m\partof n'_0$, and the theorem to be proved comes down to this: $\psi(n)$ is not contained in $\psi(n'_0)$, and so (by \R{127}) not in $\theta\psi(n_0)$. We prove this for every number $n$ by complete induction (\R{80}). In fact,

$\varrho$. this theorem holds by $\gamma$ for $n=1$, because $\psi(1)=\omega$ and $\psi(1_0)=\psi(N)=\Omega$.

$\sigma$. If the theorem is true for a number $n$, then it also holds for the following number $n'$; for if $\psi(n')$, that is, $\theta\psi(n)$, were contained in $\theta\psi(n'_0)$, then (by $\delta$ and \R{27}) $\psi(n)$ would also have to be contained in $\psi(n'_0)$, whereas our assumption says exactly the opposite, which was to be proved.

\Gap
\Art{133}{Theorem.} Every system that is similar to a simply infinite system, and therefore (by \R{132}, \R{33}) also to the number sequence $N$, is simply infinite.

Proof. If $\Omega$ is a system similar to the number sequence $N$, then by \R{32} there is a similar mapping $\psi$ of $N$ such that
\[
\text{I.}\quad \psi(N)=\Omega;
\]
then we put
\[
\text{II.}\quad \psi(1)=\omega.
\]
If, following \R{26}, we denote by $\overline{\psi}$ the inverse mapping of $\Omega$, which is also similar, then to every element $\nu$ of $\Omega$ there corresponds a determinate number $\overline{\psi}(\nu)=n$, namely the one whose image $\psi(n)=\nu$. Now since to this number $n$ there corresponds a determinate following number $\varphi(n)=n'$, and to this again a determinate element $\psi(n')$ in $\Omega$, there also belongs to every element $\nu$ of the system $\Omega$ a determinate \NFolio{W}{42}element $\psi(n')$ of the same system, which, as the image of $\nu$, we will denote by $\theta(\nu)$. This completely determines a mapping $\theta$ of $\Omega$ into itself,\Fn{Obviously $\theta$ is the mapping $\psi\varphi\overline{\psi}$ compounded by \R{25} out of $\overline{\psi}$, $\varphi$, $\psi$.} and to prove our theorem we will show that $\Omega$ is ordered by $\theta$ as a simply infinite system (\R{71}), that is, that the conditions $\alpha,\beta,\gamma,\delta$ given in the proof of \R{132} are all fulfilled. First of all, $\alpha$ is immediately clear from the definition of $\theta$. Since moreover to every number $n$ there corresponds an element $\nu=\psi(n)$ for which $\theta(\nu)=\psi(n')$, we have in general
\[
\text{III.}\quad \psi(n')=\theta\psi(n),
\]
and from this, together with I, II, $\alpha$, it follows that the mappings $\theta,\psi$ fulfill all the conditions of theorem \R{126}; so $\beta$ follows from \R{128} and I. By \R{127} and I we also have
\[
\psi(N')=\theta\psi(N)=\theta(\Omega),
\]
and from this, together with II and the similarity of the mapping $\psi$, follows $\gamma$, because otherwise $\psi(1)$ would have to be contained in $\psi(N')$, and so (by \R{27}) the number $1$ in $N'$, which (by \R{71}. $\gamma$) is not the case. If, finally, $\mu,\nu$ are elements of $\Omega$, and $m,n$ the corresponding numbers, whose images are $\psi(m)=\mu$, $\psi(n)=\nu$, then from the assumption $\theta(\mu)=\theta(\nu)$ it follows by the above that $\psi(m')=\psi(n')$, and from this, because of the similarity of $\psi,\varphi$, that $m'=n'$, $m=n$, and so also $\mu=\nu$; so $\delta$ holds as well, which was to be proved.

\Gap
\Art{134}{Remark.} By the two preceding theorems \R{132}, \R{133} all simply infinite systems form a class in the sense of \R{34}. At the same time, in view of \R{71}, \R{73}, it is clear that every theorem about the numbers, that is, about the elements $n$ of the simply infinite system $N$ ordered by the mapping $\varphi$~--- every theorem, that is, which disregards entirely the particular nature of the elements $n$ and speaks only of \NFolio{W}{43}concepts that arise from the arrangement $\varphi$~--- also holds quite generally for every other simply infinite system $\Omega$ ordered by a mapping $\theta$ and for its elements $\nu$, and that the transfer from $N$ to $\Omega$ (and this includes, e.g., translating an arithmetical theorem from one language into another) is made by the mapping $\psi$ considered in \R{132}, \R{133}, which transforms every element $n$ of $N$ into an element $\nu$ of $\Omega$, namely into $\psi(n)$. This element $\nu$ can be called the $n$th element of $\Omega$, and so the number $n$ is itself the $n$th number of the number sequence $N$. The same significance that the mapping $\varphi$ has for the laws in the domain $N$, in that every element $n$ is followed by a determinate element $\varphi(n)=n'$, belongs, after the transformation brought about by $\psi$, to the mapping $\theta$ for the same laws in the domain $\Omega$, in that the element $\nu=\psi(n)$, which came from the transformation of $n$, is followed by the element $\theta(\nu)=\psi(n')$, which came from the transformation of $n'$; so we can rightly say that $\varphi$ is transformed into $\theta$ by $\psi$, which is expressed symbolically by $\theta=\psi\varphi\overline{\psi}$, $\varphi=\overline{\psi}\theta\psi$. These remarks, I believe, completely justify the definition of the concept of numbers given in \R{73}. We now go on to further applications of theorem \R{126}.

\PaperStart{24}{2}{§ 11. Addition of numbers}{0}
\ParTitle{11}{Addition of numbers.}

\Art{135}{Definition.} It is natural to apply the definition, presented in theorem \R{126}, of a mapping $\psi$ of the number sequence $N$, or of the \emph{function} $\psi(n)$ determined by it, to the case where the system denoted there by $\Omega$, which is to contain the image $\psi(N)$, is the number sequence $N$ itself, because for this system $\Omega$ we already have a mapping $\theta$ of $\Omega$ into itself \NFolio{W}{44}at hand, namely the mapping $\varphi$ by which $N$ is ordered as a simply infinite system (\R{71}, \R{73}). Then we have $\Omega=N$, $\theta(n)=\varphi(n)=n'$, and so
\[
\text{I.}\quad \psi(N)\partof N,
\]
and to determine $\psi$ completely it only remains to choose the element $\omega$ from $\Omega$, that is, from $N$, as we please. If we take $\omega=1$, then $\psi$ obviously becomes the identical mapping (\R{21}) of $N$, because the conditions
\[
\psi(1)=1,\qquad \psi(n')=(\psi(n))'
\]
are in general satisfied by $\psi(n)=n$. So if we want to produce another mapping $\psi$ of $N$, we must choose for $\omega$ a number $m'$ different from $1$, which by \R{78} is contained in $N'$, where $m$ itself is any number; since the mapping $\psi$ obviously depends on the choice of this number $m$, we denote the corresponding image $\psi(n)$ of an arbitrary number $n$ by the symbol $m+n$, and call this number \Example{83}the \emph{sum} that arises from the number $m$ by \emph{addition} of the number $n$, or for short the sum of the numbers $m,n$. By \R{126} it is therefore completely determined by the conditions\Fn{This definition of addition, based directly on theorem \R{126}, seems to me the simplest. But if we call on the concept developed in \R{131}, we can also define the sum $m+n$ by $\varphi^n(m)$ or by $\varphi^m(n)$, where $\varphi$ again has the above meaning. To prove that these definitions agree completely with the one above, by \R{126} all we need to show is that, if $\varphi^n(m)$ or $\varphi^m(n)$ is denoted by $\psi(n)$, the conditions $\psi(1)=m'$, $\psi(n')=\varphi\psi(n)$ are fulfilled, which is easy to do by complete induction (\R{80}) with the help of \R{131}.}
\begin{align*}
\text{II.}\quad& m+1=m'\\
\text{III.}\quad& m+n'=(m+n)'.
\end{align*}

\Gap
\Art{136}{Theorem.} $m'+n=m+n'$.

Proof by complete induction (\R{80}). For

$\varrho$. the theorem is true for $n=1$, because (by \R{135}. II) \NFolio{W}{45}
\[
m'+1=(m')'=(m+1)',
\]
and (by \R{135}. III) $(m+1)'=m+1'$.

$\sigma$. If the theorem is true for a number $n$, and if we put the following number $n'=p$, then $m'+n=m+p$, so also $(m'+n)'=(m+p)'$, from which follows (by \R{135}. III) $m'+p=m+p'$; so the theorem also holds for the following number $p$, which was to be proved.

\Gap
\Art{137}{Theorem.} $m'+n=(m+n)'$.

The proof follows from \R{136} and \R{135}. III.

\Gap
\Art{138}{Theorem.} $1+n=n'$.

Proof by complete induction (\R{80}). For

$\varrho$. by \R{135}. II the theorem is true for $n=1$.

$\sigma$. If the theorem holds for a number $n$, and if we put $n'=p$, then $1+n=p$, so also $(1+n)'=p'$, and therefore (by \R{135}. III) $1+p=p'$, that is, the theorem also holds for the following number $p$, which was to be proved.

\Gap
\Art{139}{Theorem.} $1+n=n+1$.

The proof follows from \R{138} and \R{135}. II.

\Gap
\Art{140}{Theorem.} $m+n=n+m$.

Proof by complete induction (\R{80}). For

$\varrho$. by \R{139} the theorem is true for $n=1$.

$\sigma$. If the theorem holds for a number $n$, it also follows that $(m+n)'=(n+m)'$, that is (by \R{135}. III), $m+n'=n+m'$, and therefore (by \R{136}) $m+n'=n'+m$; so the theorem also holds for the following number $n'$, which was to be proved.

\Gap
\Art{141}{Theorem.} $(l+m)+n=l+(m+n)$.

Proof by complete induction (\R{80}). For

$\varrho$. the theorem is true for $n=1$, because (by \R{135}. II, III, II) $(l+m)+1=(l+m)'=l+m'=l+(m+1)$.

$\sigma$. If the theorem holds for a number $n$, it also follows that $((l+m)+n)'=(l+(m+n))'$, that is (by \R{135}. III),
\[
(l+m)+n'=l+(m+n)'=l+(m+n'),
\]
so the theorem also holds for the following number $n'$, which was to be proved.

\Gap
\NFolio{W}{46}\Art{142}{Theorem.} $m+n>m$.

Proof by complete induction (\R{80}). For

$\varrho$. by \R{135}. II and \R{91} the theorem is true for $n=1$.

$\sigma$. If the theorem holds for a number $n$, then by \R{95} it also holds for the following number $n'$, because (by \R{135}. III and \R{91})
\[
m+n'=(m+n)'>m+n,
\]
which was to be proved.

\Gap
\Art{143}{Theorem.} The conditions $m>a$ and $m+n>a+n$ are equivalent.

Proof by complete induction (\R{80}). For

$\varrho$. by \R{135}. II and \R{94} the theorem holds for $n=1$.

$\sigma$. If the theorem holds for a number $n$, then it also holds for the following number $n'$, because by \R{94} the condition $m+n>a+n$ is equivalent to $(m+n)'>(a+n)'$, and so by \R{135}. III also to
\[
m+n'>a+n',
\]
which was to be proved.

\Gap
\Art{144}{Theorem.} If $m>a$ and $n>b$, then also
\[
m+n>a+b.
\]

Proof. For from our assumptions it follows (by \R{143}) that $m+n>a+n$ and $n+a>b+a$ or, which by \R{140} is the same, $a+n>a+b$, from which we get the theorem by \R{95}.

\Gap
\Art{145}{Theorem.} If $m+n=a+n$, then $m=a$.

Proof. For if $m$ is not $=a$, so that by \R{90} either $m>a$ or $m<a$, then by \R{143}, correspondingly, $m+n>a+n$ or $m+n<a+n$, and so (by \R{90}) $m+n$ certainly cannot be $=a+n$, which was to be proved.

\Gap
\Art{146}{Theorem.} If $l>n$, then there is one and (by \R{145}) only one number $m$ that satisfies the condition $m+n=l$.

Proof by complete induction (\R{80}). For

$\varrho$. the theorem is true for $n=1$. In fact, if $l>1$, that is (\R{89}), if $l$ is contained in $N'$ and so is the image $m'$ of a number $m$, then it follows from \R{135}. II that $l=m+1$, which was to be proved.

\NFolio{W}{47}$\sigma$. If the theorem holds for a number $n$, we show that it also holds for the following number $n'$. In fact, if $l>n'$, then by \R{91}, \R{95} also $l>n$, and so there is a number $k$ that satisfies the condition $l=k+n$; since by \R{138} this number is different from $1$ (because otherwise we would have $l=n'$), it is by \R{78} the image $m'$ of a number $m$, and so $l=m'+n$, and therefore by \R{136} also $l=m+n'$, which was to be proved.

\PaperStart{25}{2}{§ 12. Multiplication of numbers}{0}
\ParTitle{12}{Multiplication of numbers.}

\Art{147}{Definition.} Now that an infinite system of new mappings of the number sequence $N$ into itself has been found in the preceding \Sec{24}{\S~11}, we can by \R{126} use each of these again to produce yet more new mappings $\psi$ of $N$. If we put $\Omega=N$ there, and $\theta(n)=m+n=n+m$, where $m$ is a determinate number, then in any case we again have
\[
\text{I.}\quad \psi(N)\partof N,
\]
and to determine $\psi$ completely it only remains to choose the element $\omega$ from $N$ as we please. The simplest case occurs when we bring this choice into a certain agreement with the choice of $\theta$, by putting $\omega=m$. Since the mapping $\psi$, which is completely determined by this, depends on this number $m$, we denote the corresponding image $\psi(n)$ of an arbitrary number $n$ by the symbol $m\times n$ or $m\cdot n$ or $mn$, and call this number the \Example{71}\emph{product} that arises from the number $m$ by \emph{multiplication} by the number $n$, or for short the product of the numbers $m,n$. By \R{126} it is therefore completely determined by the conditions
\begin{align*}
\text{II.}\quad& m\cdot1=m\\
\text{III.}\quad& mn'=mn+m.
\end{align*}

\Gap
\NFolio{W}{48}\Art{148}{Theorem.} $m'n=mn+n$.

Proof by complete induction (\R{80}). For

$\varrho$. by \R{147}. II and \R{135}. II the theorem is true for $n=1$.

$\sigma$. If the theorem holds for a number $n$, it follows that
\[
m'n+m'=(mn+n)+m'
\]
and from this (by \R{147}. III, \R{141}, \R{140}, \R{136}, \R{141}, \R{147}. III)
\begin{align*}
m'n'&=mn+(n+m')=mn+(m'+n)\\
&=mn+(m+n')=(mn+m)+n'=mn'+n';
\end{align*}
so the theorem also holds for the following number $n'$, which was to be proved.

\Gap
\Art{149}{Theorem.} $1\cdot n=n$.

Proof by complete induction (\R{80}). For

$\varrho$. by \R{147}. II the theorem is true for $n=1$.

$\sigma$. If the theorem holds for a number $n$, it follows that $1\cdot n+1=n+1$, that is (by \R{147}. III, \R{135}. II), $1\cdot n'=n'$, so the theorem also holds for the following number $n'$, which was to be proved.

\Gap
\Art{150}{Theorem.} $mn=nm$.

Proof by complete induction (\R{80}). For

$\varrho$. by \R{147}. II, \R{149} the theorem holds for $n=1$.

$\sigma$. If the theorem holds for a number $n$, it follows that
\[
mn+m=nm+m,
\]
that is (by \R{147}. III, \R{148}), $mn'=n'm$, so the theorem also holds for the following number $n'$, which was to be proved.

\Gap
\Art{151}{Theorem.} $l(m+n)=lm+ln$.

Proof by complete induction (\R{80}). For

$\varrho$. by \R{135}. II, \R{147}. III, \R{147}. II the theorem is true for $n=1$.

$\sigma$. If the theorem holds for a number $n$, it follows that
\[
l(m+n)+l=(lm+ln)+l;
\]
but by \R{147}. III, \R{135}. III
\[
l(m+n)+l=l(m+n)'=l(m+n'),
\]
and by \R{141}, \R{147}. III
\[
(lm+ln)+l=lm+(ln+l)=lm+ln',
\]
\NFolio{W}{49}so $l(m+n')=lm+ln'$, that is, the theorem also holds for the following number $n'$, which was to be proved.

\Gap
\Art{152}{Theorem.} $(m+n)l=ml+nl$.

The proof follows from \R{151}, \R{150}.

\Gap
\Art{153}{Theorem.} $(lm)n=l(mn)$.

Proof by complete induction (\R{80}). For

$\varrho$. by \R{147}. II the theorem holds for $n=1$.

$\sigma$. If the theorem holds for a number $n$, it follows that
\[
(lm)n+lm=l(mn)+lm,
\]
that is (by \R{147}. III, \R{151}, \R{147}. III),
\[
(lm)n'=l(mn+m)=l(mn'),
\]
so the theorem also holds for the following number $n'$, which was to be proved.

\Gap
\Art{154}{Remark.} If in \R{147} we had assumed no relation between $\omega$ and $\theta$, but had put $\omega=k$, $\theta(n)=m+n$, then by \R{126} a less simple mapping $\psi$ of the number sequence $N$ would have come out of this; for the number $1$ we would have $\psi(1)=k$, and for every other number, that is, for every number contained in the form $n'$, we would have $\psi(n')=mn+k$; for this, as it is easy to convince oneself with the help of the preceding theorems, fulfills the condition $\psi(n')=\theta\psi(n)$, that is, $\psi(n')=m+\psi(n)$, for all numbers $n$.

\PaperStart{26}{2}{§ 13. Exponentiation of numbers}{0}
\ParTitle{13}{Exponentiation of numbers.}

\Art{155}{Definition.} If in theorem \R{126} we again put $\Omega=N$, and further $\omega=a$, $\theta(n)=an=na$, we get a mapping $\psi$ of $N$ that once more satisfies the condition
\[
\text{I.}\quad \psi(N)\partof N;
\]
we denote the corresponding image $\psi(n)$ of an arbitrary number $n$ by the symbol $a^n$, and call this number \Example{70}a \emph{power} of the \Example{9}\emph{base} $a$, while $n$ is called the \emph{exponent} of this power \NFolio{W}{50}of $a$. So this concept is completely determined by the conditions
\begin{align*}
\text{II.}\quad& a^1=a\\
\text{III.}\quad& a^{n'}=a\cdot a^n=a^n\cdot a.
\end{align*}

\Gap
\Art{156}{Theorem.} $a^{m+n}=a^m\cdot a^n$.

Proof by complete induction (\R{80}). For

$\varrho$. by \R{135}. II, \R{155}. III, \R{155}. II the theorem holds for $n=1$.

$\sigma$. If the theorem holds for a number $n$, it follows that
\[
a^{m+n}\cdot a=(a^m\cdot a^n)a;
\]
but by \R{155}. III, \R{135}. III $a^{m+n}\cdot a=a^{(m+n)'}=a^{m+n'}$, and by \R{153}, \R{155}. III $(a^m\cdot a^n)a=a^m(a^n\cdot a)=a^m\cdot a^{n'}$; so $a^{m+n'}=a^m\cdot a^{n'}$, that is, the theorem also holds for the following number $n'$, which was to be proved.

\Gap
\Art{157}{Theorem.} $(a^m)^n=a^{mn}$.

Proof by complete induction (\R{80}). For

$\varrho$. by \R{155}. II, \R{147}. II the theorem holds for $n=1$.

$\sigma$. If the theorem holds for a number $n$, it follows that
\[
(a^m)^n\cdot a^m=a^{mn}\cdot a^m;
\]
but by \R{155}. III $(a^m)^n\cdot a^m=(a^m)^{n'}$, and by \R{156}, \R{147}. III $a^{mn}\cdot a^m=a^{mn+m}=a^{mn'}$; so $(a^m)^{n'}=a^{mn'}$, that is, the theorem also holds for the following number $n'$, which was to be proved.

\Gap
\Art{158}{Theorem.} $(ab)^n=a^n\cdot b^n$.

Proof by complete induction (\R{80}). For

$\varrho$. by \R{155}. II the theorem holds for $n=1$.

$\sigma$. If the theorem holds for a number $n$, it also follows by \R{150}, \R{153}, \R{155}. III that $(ab)^n\cdot a=a(a^n\cdot b^n)=(a\cdot a^n)b^n=a^{n'}\cdot b^n$, and from this $((ab)^n\cdot a)b=(a^{n'}\cdot b^n)b$; but by \R{153}, \R{155}. III $((ab)^n\cdot a)b=(ab)^n\cdot(ab)=(ab)^{n'}$, and likewise
\[
(a^{n'}\cdot b^n)b=a^{n'}\cdot(b^n\cdot b)=a^{n'}\cdot b^{n'};
\]
so $(ab)^{n'}=a^{n'}\cdot b^{n'}$, that is, the theorem also holds for the following number $n'$, which was to be proved.

\PaperStart{27}{2}{§ 14. Number of the elements of a finite system}{0}
\NFolio{W}{51}\ParTitle{14}{Number of the elements of a finite system.}

\Art{159}{Theorem.} If $\Sigma$ is an infinite system, then each of the systems of numbers $Z_n$ defined in \R{98} can be similarly mapped into $\Sigma$ (that is, it is similar to a part of $\Sigma$), and conversely.

Proof. If $\Sigma$ is infinite, then by \R{72} there is certainly a part $T$ of $\Sigma$ that is simply infinite, and so by \R{132} similar to the number sequence $N$, and therefore by \R{35} every system $Z_n$, as part of $N$, is also similar to a part of $T$, and so also to a part of $\Sigma$, which was to be proved.

The proof of the converse~--- obvious as the converse may seem~--- is more involved. If every system $Z_n$ can be similarly mapped into $\Sigma$, then to every number $n$ there corresponds a similar mapping $\alpha_n$ of $Z_n$ such that $\alpha_n(Z_n)\partof \Sigma$. From the existence of such a sequence of mappings $\alpha_n$, which is to be regarded as given, but about which nothing further is assumed, we first derive, with the help of theorem \R{126}, the existence of a new sequence of mappings $\psi_n$ of just the same kind, which has the special property that whenever $m\leqq n$, and so (by \R{100}) $Z_m\partof Z_n$, the mapping $\psi_m$ of the part $Z_m$ is contained in the mapping $\psi_n$ of $Z_n$ (\R{21}), that is, that the mappings $\psi_m$ and $\psi_n$ agree with each other throughout for all numbers contained in $Z_m$, so that also always
\[
\psi_m(m)=\psi_n(m).
\]
To put the theorem just named to this use, we understand by $\Omega$ the system whose elements are all possible similar mappings whatsoever, of all the systems $Z_n$ into $\Sigma$, and with the help of the given elements $\alpha_n$, which are also contained in $\Omega$, we define a mapping $\theta$ of $\Omega$ into itself in the following way. If $\beta$ is any element of $\Omega$, e.g., then, a \NFolio{W}{52}similar mapping of the determinate system $Z_n$ into $\Sigma$, the system $\alpha_{n'}(Z_{n'})$ cannot be part of $\beta(Z_n)$, because otherwise by \R{35} $Z_{n'}$ would be similar to a part of $Z_n$, and so by \R{107} to a proper part of itself, and would therefore be infinite, which would contradict theorem \R{119}; so there is certainly in $Z_{n'}$ a number $p$, or there are several, such that $\alpha_{n'}(p)$ is not contained in $\beta(Z_n)$; of these numbers $p$ we always choose~--- only to settle on something definite~--- the least, $k$ (\R{96}), and, since by \R{108} $Z_{n'}$ is compounded out of $Z_n$ and $n'$, we define a mapping $\gamma$ of $Z_{n'}$ by requiring that for all numbers $m$ contained in $Z_n$ the image is $\gamma(m)=\beta(m)$, and that besides $\gamma(n')=\alpha_{n'}(k)$; this mapping $\gamma$ of $Z_{n'}$ into $\Sigma$, which is obviously similar, we now regard as an image $\theta(\beta)$ of the mapping $\beta$, and this completely defines a mapping $\theta$ of the system $\Omega$ into itself. Now that the things $\Omega$ and $\theta$ named in \R{126} have been determined, we finally choose, for the element of $\Omega$ denoted by $\omega$, the given mapping $\alpha_1$; by \R{126} this determines a mapping $\psi$ of the number sequence $N$ into $\Omega$ which, if we denote the image belonging to an arbitrary number $n$ not by $\psi(n)$ but by $\psi_n$, satisfies the conditions
\begin{align*}
\text{II.}\quad& \psi_1=\alpha_1\\
\text{III.}\quad& \psi_{n'}=\theta(\psi_n).
\end{align*}
By complete induction (\R{80}) we find first of all that $\psi_n$ is a similar mapping of $Z_n$ into $\Sigma$; for

$\varrho$. by II this is true for $n=1$, and

$\sigma$. if this claim is correct for a number $n$, it follows from III and from the nature of the step $\theta$ from $\beta$ to $\gamma$ described above that the claim also holds for the following number $n'$, which was to be proved. Next we prove, again by complete induction (\R{80}), that, if $m$ is any number, the property announced above
\[
\psi_n(m)=\psi_m(m)
\]
\NFolio{W}{53}really does belong to all numbers $n$ that are $\geqq m$, and so by \R{93}, \R{74} belong to the chain $m_0$; in fact,

$\varrho$. this is immediately clear for $n=m$, and

$\sigma$. if this property belongs to a number $n$, it follows again from III and the nature of $\theta$ that it also belongs to the number $n'$, which was to be proved. Now that this special property of our new sequence of mappings $\psi_n$ has been established too, we can easily prove our theorem. We define a mapping $\chi$ of the number sequence $N$ by letting the image $\chi(n)=\psi_n(n)$ correspond to every number $n$; obviously (by \R{21}) all the mappings $\psi_n$ are contained in this one mapping $\chi$. Since $\psi_n$ was a mapping of $Z_n$ into $\Sigma$, it follows first of all that the number sequence $N$ is also mapped into $\Sigma$ by $\chi$, so that $\chi(N)\partof \Sigma$. If moreover $m,n$ are different numbers, because of the symmetry we may by \R{90} assume that $m<n$; then by the above $\chi(m)=\psi_m(m)=\psi_n(m)$, and $\chi(n)=\psi_n(n)$; but since $\psi_n$ was a similar mapping of $Z_n$ into $\Sigma$, and $m,n$ are different elements of $Z_n$, it follows that $\psi_n(m)$ is different from $\psi_n(n)$, and so $\chi(m)$ is also different from $\chi(n)$, that is, $\chi$ is a similar mapping of $N$. Since moreover $N$ is an infinite system (\R{71}), by \R{67} the same holds of the system $\chi(N)$ similar to it, and by \R{68}, because $\chi(N)$ is part of $\Sigma$, also of $\Sigma$, which was to be proved.

\Gap
\Art{160}{Theorem.} A system $\Sigma$ is finite or infinite, depending on whether or not there is a system $Z_n$ similar to it.

Proof. If $\Sigma$ is finite, then by \R{159} there are systems $Z_n$ that cannot be similarly mapped into $\Sigma$; since by \R{102} the system $Z_1$ consists of the single number $1$ and can therefore be similarly mapped into every system, the least number $k$ (\R{96}) to which there corresponds a system $Z_k$ that cannot be similarly mapped into $\Sigma$ must be different from $1$, and so (by \R{78}) $=n'$, and since $n<n'$ (\R{91}), there is a similar mapping $\psi$ of $Z_n$ into $\Sigma$; now if \NFolio{W}{54}$\psi(Z_n)$ were only a proper part of $\Sigma$, so that there were an element $\alpha$ in $\Sigma$ that is not contained in $\psi(Z_n)$, then, since $Z_{n'}=\Mf(Z_n,n')$ (\R{108}), we could extend this mapping $\psi$ to a similar mapping $\psi$ of $Z_{n'}$ into $\Sigma$ by putting $\psi(n')=\alpha$, whereas by our assumption, after all, $Z_{n'}$ cannot be similarly mapped into $\Sigma$. So $\psi(Z_n)=\Sigma$, that is, $Z_n$ and $\Sigma$ are similar systems. Conversely, if a system $\Sigma$ is similar to a system $Z_n$, then by \R{119}, \R{67} $\Sigma$ is finite, which was to be proved.

\Gap
\Art{161}{Definition.} If $\Sigma$ is a finite system, then by \R{160} there is one, and by \R{120}, \R{33} also only one, number $n$ to which there corresponds a system $Z_n$ similar to the system $\Sigma$; this number $n$ is called the \Example{7}\emph{number} of the elements contained in $\Sigma$ (or also \Example{40}the \emph{degree} of the system $\Sigma$), and we say that $\Sigma$ consists of, or is a system of, $n$ elements, or that the number $n$ tells us \emph{how many} elements are contained in $\Sigma$.\Fn{For the sake of clarity and simplicity we restrict the concept of the number of elements in what follows to finite systems throughout; so when we speak of a number of certain things, this is always meant to say as well that the system whose elements are these things is a finite one.} When the numbers are used to express this determinate property of finite systems exactly, they are called \Example{12}\emph{cardinal numbers}. As soon as we have chosen a determinate similar mapping $\psi$ of the system $Z_n$ for which $\psi(Z_n)=\Sigma$, to every number $m$ contained in $Z_n$ (that is, to every number $m$ that is $\leqq n$) there corresponds a determinate element $\psi(m)$ of the system $\Sigma$, and in the other direction, by \R{26}, to every element of $\Sigma$ there corresponds, by the inverse mapping $\overline{\psi}$, a determinate number $m$ in $Z_n$. Very often we denote all the elements of $\Sigma$ by a single letter, e.g. $\alpha$, to which we attach the distinguishing numbers $m$ as indices, so that $\psi(m)$ is denoted by $\alpha_m$. We also say that these elements are \Example{98}\emph{counted}, and \emph{ordered} by $\psi$ in a determinate way, and call $\alpha_m$ the $m$th element of $\Sigma$; if $m<n$, then $\alpha_{m'}$ is called the element \emph{following} $\alpha_m$, and $\alpha_n$ is called the \NFolio{W}{55}\emph{last} element. So in this counting of the elements the numbers $m$ appear again as ordinal numbers (\R{73}).

\Gap
\Art{162}{Theorem.} All systems similar to a finite system have the same number of elements.

The proof follows immediately from \R{33}, \R{161}.

\Gap
\Art{163}{Theorem.} The number of the numbers contained in $Z_n$, that is, of those that are $\leqq n$, is $n$.

Proof. For by \R{32} $Z_n$ is similar to itself.

\Gap
\Art{164}{Theorem.} If a system consists of a single element, then the number of its elements is $=1$, and conversely.

The proof follows immediately from \R{2}, \R{26}, \R{32}, \R{102}, \R{161}.

\Gap
\Art{165}{Theorem.} If $T$ is a proper part of a finite system $\Sigma$, then the number of the elements of $T$ is less than that of the elements of $\Sigma$.

Proof. By \R{68} $T$ is a finite system, and so similar to a system $Z_m$, where $m$ is the number of the elements of $T$; if moreover $n$ is the number of the elements of $\Sigma$, so that $\Sigma$ is similar to $Z_n$, then by \R{35} $T$ is similar to a proper part $E$ of $Z_n$, and by \R{33} $Z_m$ and $E$ are also similar to each other; now if $n\leqq m$, that is, $Z_n\partof Z_m$, then by \R{7} $E$ would also be a proper part of $Z_m$, and therefore $Z_m$ an infinite system, which contradicts theorem \R{119}; so (by \R{90}) $m<n$, which was to be proved.

\Gap
\Art{166}{Theorem.} If $\Gamma=\Mf(B,\gamma)$, where $B$ is a system of $n$ elements, and $\gamma$ an element of $\Gamma$ not contained in $B$, then $\Gamma$ consists of $n'$ elements.

Proof. For if $B=\psi(Z_n)$, where $\psi$ is a similar mapping of $Z_n$, then by \R{105}, \R{108} this mapping can be extended to a similar mapping $\psi$ of $Z_{n'}$ by putting $\psi(n')=\gamma$, and then $\psi(Z_{n'})=\Gamma$, which was to be proved.

\Gap
\Art{167}{Theorem.} If $\gamma$ is an element of a system $\Gamma$ consisting of $n'$ elements, then $n$ is the number of all the other elements of $\Gamma$.

\NFolio{W}{56}Proof. For if $B$ is the collection of all the elements in $\Gamma$ different from $\gamma$, then $\Gamma=\Mf(B,\gamma)$; now if $b$ is the number of the elements of the finite system $B$, then by the preceding theorem $b'$ is the number of the elements of $\Gamma$, and so $=n'$, from which by \R{26} it also follows that $b=n$, which was to be proved.

\Gap
\Art{168}{Theorem.} If $A$ consists of $m$ elements, and $B$ of $n$, and if $A$ and $B$ have no common element, then $\Mf(A,B)$ consists of $m+n$ elements.

Proof by complete induction (\R{80}). For

$\varrho$. by \R{166}, \R{164}, \R{135}. II the theorem is true for $n=1$.

$\sigma$. If the theorem holds for a number $n$, then it also holds for the following number $n'$. In fact, if $\Gamma$ is a system of $n'$ elements, then (by \R{167}) we can put $\Gamma=\Mf(B,\gamma)$, where $\gamma$ is one element and $B$ the system of the $n$ other elements of $\Gamma$. Now if $A$ is a system of $m$ elements, none of which is contained in $\Gamma$, and so none in $B$ either, and if we put $\Mf(A,B)=\Sigma$, then by our assumption $m+n$ is the number of the elements of $\Sigma$, and since $\gamma$ is not contained in $\Sigma$, it follows by \R{166} that the number of the elements contained in $\Mf(\Sigma,\gamma)$ is $=(m+n)'$, and so (by \R{135}. III) $=m+n'$; but since by \R{15} obviously $\Mf(\Sigma,\gamma)=\Mf(A,B,\gamma)=\Mf(A,\Gamma)$, it follows that $m+n'$ is the number of the elements of $\Mf(A,\Gamma)$, which was to be proved.

\Gap
\Art{169}{Theorem.} If $A,B$ are finite systems of $m,n$ elements respectively, then $\Mf(A,B)$ is a finite system, and the number of its elements is $\leqq m+n$.

Proof. If $B\partof A$, then $\Mf(A,B)=A$, and the number $m$ of the elements of this system is (by \R{142}) $<m+n$, as was claimed. But if $B$ is not part of $A$, and $T$ is the system of all those elements of $B$ that are not contained in $A$, then by \R{165} their number is $p\leqq n$, and since obviously
\[
\Mf(A,B)=\Mf(A,T),
\]
\NFolio{W}{57}by \R{143} the number $m+p$ of the elements of this system is $\leqq m+n$, which was to be proved.

\Gap
\Art{170}{Theorem.} Every system compounded out of a number $n$ of finite systems is finite.

Proof by complete induction (\R{80}). For

$\varrho$. by \R{8} the theorem goes without saying for $n=1$.

$\sigma$. If the theorem holds for a number $n$, and if $\Sigma$ is compounded out of $n'$ finite systems, let $A$ be one of these systems, and $B$ the system compounded out of all the others; since their number (by \R{167}) is $=n$, it follows from our assumption that $B$ is a finite system. Now since obviously $\Sigma=\Mf(A,B)$, it follows from this and from \R{169} that $\Sigma$ is a finite system too, which was to be proved.

\Gap
\Art{171}{Theorem.} If $\psi$ is a dissimilar mapping of a finite system $\Sigma$ of $n$ elements, then the number of the elements of the image $\psi(\Sigma)$ is less than $n$.

Proof. If, of all those elements of $\Sigma$ that have one and the same image, we always pick out just one, as we please, then the system $T$ of all these selected elements is obviously a proper part of $\Sigma$, because $\psi$ is a dissimilar mapping of $\Sigma$ (\R{26}). But at the same time it is clear that the mapping of this part $T$ contained (by \R{21}) in $\psi$ is a similar one, and that $\psi(T)=\psi(\Sigma)$; so the system $\psi(\Sigma)$ is similar to the proper part $T$ of $\Sigma$, and from this our theorem follows by \R{162}, \R{165}.

\Gap
\Art{172}{Closing remark.} Although it has just been proved that the number $m$ of the elements of $\psi(\Sigma)$ is less than the number $n$ of the elements of $\Sigma$, in some cases people still like to say that the number of the elements of $\psi(\Sigma)$ is $=n$. Of course the word number is then used in a different sense from the one we have used so far (\R{161}); for if $\alpha$ is an element of $\Sigma$, and $a$ the number of all those elements of $\Sigma$ that have one and the same image $\psi(\alpha)$, then this image, as an element of $\psi(\Sigma)$, is often \NFolio{W}{58}still taken to stand for $a$ elements which, at least by their origin, can be regarded as different from one another, and is accordingly counted as an $a$-fold element of $\psi(\Sigma)$. In this way we arrive at the concept, very useful in many cases, of systems in which every element is given a certain \Example{46}frequency number, which says how often it is to be counted as an element of the system. In the case above, for example, we would say that $n$ is the number of the elements of $\psi(\Sigma)$ counted in this sense, while the number $m$ of the elements of this system that really are different agrees with the number of the elements of $T$. Similar departures from the original meaning of a technical term, which are nothing but extensions of the original concepts, occur very often in mathematics; but it is not the purpose of this essay to go into this any further.

\clearpage\bookmark[dest=Dedekind-Zahlen-en-31,level=1]{Lecture, posthumous pieces and letters}\setcounter{footnote}{0}
\PaperStart{31}{2}{On the introduction of new functions in mathematics. Habilitation lecture (1854)}{1}
\NFolio{N}{428}\WTitle{LX.}{At the house of Prof.\ Hoeck, in the presence of Hoeck, Gauss, Weber, Waitz.}{On the Introduction of New Functions in Mathematics.}{(Delivered on 30 June 1854.)}

First of all I have to say a few words about what this title means.

The subject of this lecture is not, as one might perhaps gather from the title, the introduction of some particular class of new functions \emph{into} mathematics. It is, quite generally, the way in which, as this science develops, new functions, or, as we can just as well say, new \emph{operations}, are added to the chain of those we already have. It is easy to see that my theme, taken in this way, concerns a peculiarity in the systematic building up of mathematics, a peculiarity that will probably turn up again, more or less alike, in every science. May I therefore be allowed to begin with a few general remarks, and then to come back to mathematics and finally to some very special parts of it.

If we see the main task of every science in striving to get to the bottom of the \emph{truth}, and I mean the truth that either lies entirely outside us or, where it concerns ourselves, is not our arbitrary creation but a necessity that does not depend on anything we do, then we are saying that the final results, the final goal, which admittedly we can mostly only approach, are immutable, unchangeable. Science itself, on the other hand, which represents the path of human knowledge up to these results, is capable of infinite variety, of being presented in infinitely many different ways, because, being the work of human beings, it is subject to their arbitrary choices and touched by all the imperfec\NFolio{N}{429}tions of their mental powers. For a person gifted with unlimited understanding, to whom the last consequences that we reach through a long chain of inferences would be immediately evident truths, there would really be no science any more, even if they stood before its objects exactly as we do. These different ways of looking at the object of a science find their expression in the different forms, the different systems, into which people try to fit it. We see this everywhere. In the descriptive natural sciences, for example, in the grouping, the classification of the material. Depending on how much or how little importance naturalists attach to a characteristic, as a concept suited to distinguishing and classifying, they raise it to a main ground of division, or use it only to mark inessential differences. In mineralogy, for instance, systems are at war with each other, the one resting on the chemical constitution of the minerals, the other on their crystallographic, morphological structure, and so far nobody has managed to bring the two into complete harmony. Each of these systems has a great deal of right on its side, because the science itself teaches, further on, that this is how similar bodies most naturally group together. But it will not occur to any mineralogist to single out, say, the \emph{differences of color} as the most characteristic features, and to put a classification based on them ahead of all others. A priori, of course, no reason could be given against it; but \emph{experience} teaches, as research goes on, that color does not mean as much for the true nature of the bodies as the characteristics I mentioned before, or, if I may put it this way, it teaches that we cannot operate with this characteristic as surely, as effectively, as with the others. Introducing such a concept, as a motive for shaping the system, is in a way a hypothesis that we put to the inner nature of the science; only later on does the science answer it; the greater or lesser \emph{effectiveness} of such a concept determines its worth or its worthlessness.

Something similar happens in the science of law. In trying to systematize the legal relations and also the rights them\NFolio{N}{430}selves, that is, to present some of them as logical consequences of others, the systematizer forms certain concepts, for example those of the legal institutions, which enter the science as definitions and make it possible to state the general truths that can be recognized in the infinite variety of the particular. But these truths in their turn act back on the forming of the definitions. It may well turn out that the concepts, introduced from some motive or other, were at first framed too narrowly or too widely and have to be changed, if their effectiveness, their range, is to extend over a larger domain. This turning and twisting of the definitions, for the sake of the laws or truths that have been found and in which they play a part, is the greatest art of the systematizer.

I hardly need to point out the same thing in yet other sciences. That the further development of every science acts back, again and again, on the system through which we try to grasp its organism, and forms it anew, is not only a historical fact; it also rests on an inner necessity.

Mathematics too, which people say is of all the sciences the one with the greatest self-evidence, is no exception to this general law, even if the law shows itself there quite differently than in the others. \emph{Its} definitions too necessarily appear in a restricted form at first, and only further development brings their generalization. But, and this is where mathematics differs here from the other sciences, these extensions of the definitions leave no more room for arbitrariness. They follow with compelling necessity from the earlier, restricted ones, if we apply the principle that laws which arise from the original definitions, and are characteristic of the concepts that these definitions stand for, are to be regarded as \emph{valid in general}; then, conversely, these laws become the source of the generalized definitions, if we ask: How must the general definition be framed so that the characteristic law we have found is always satisfied?~--- To carry this principle of induction through in a few examples is what I now intend to do.

Elementary arithmetic starts from the formation of the ordinal and cardinal numbers; the step from one member of the \NFolio{N}{431}sequence of the absolute whole numbers to the next, taken again and again, is the first and simplest operation of arithmetic; all the others stand on it. If we carry out this elementary operation several times in a row and gather that into one single act, we arrive at the concept of addition. From this, in a similar way, comes the concept of multiplication, and from that the concept of exponentiation. But the definitions of these basic operations given in this way are no longer enough for the further development of arithmetic, and the reason is that arithmetic here takes the numbers with which it teaches us to operate to be confined to a very small domain. For arithmetic demands that each of these operations should each time generate the whole existing domain of numbers anew, or in other words, it demands that the indirect, inverse operations, subtraction, division, etc., can be carried out unconditionally; and this leads to the necessity of creating new classes of numbers, since the original sequence of the absolute whole numbers cannot satisfy this demand. This is how we get the negative, the fractional, the irrational and finally also the so-called imaginary numbers. Now that the domain of numbers has been extended in this way, the operations, whose effect had until then been determined only for the sequence of the absolute whole numbers, have to be defined anew, so that we can apply them to the newly created numbers as well. And these extensions of the definitions are not arbitrary, as soon as we follow the general principle stated above, that is, as soon as we declare the laws that the operations obeyed in their restricted sense to be valid in general, and conversely derive from them what the operations mean for the new domains of numbers.

Multiplication already gives us a definite example. It first arises from the demand to gather into one single act the same operation of the next lower order, carried out several times, namely the addition of a definite positive or negative addend, the so-called multiplicand. The multiplier, that is, the number that says how often we are to think of the addition of the multiplicand as repeated, is therefore at first necessarily an absolute whole number; by this first definition of multiplication a negative multiplier would make no sense at all. So a special definition is needed to admit \NFolio{N}{432}negative multipliers too, and in this way to free the operation from its original restriction; but such a definition involves, a priori, complete arbitrariness, and only later would it turn out whether the definition we had chosen so freely was of any real use to arithmetic; and even if it succeeded, we could still never call it anything but an accidental guess, a lucky hit, and of those a scientific method should keep itself free. Instead we apply a general principle. We have to investigate what laws the product obeys when the multiplier goes, one after another, through the very changes by which the sequence of the negative numbers was generated out of that of the absolute whole numbers in the first place. For this it is already enough to determine how the product changes when we carry out on the multiplier the simplest operation on numbers, that is, let it pass over into the next number; by repeating this operation again and again we get the well-known addition theorem for the multiplier: to multiply a number by a sum, we have to multiply it by each summand and then add these partial products; and from this follows immediately a subtraction theorem, for the case that the minuend is greater than the subtrahend. If we now declare these laws to be valid in general, and so also for the case where the difference that represents the multiplier becomes negative, they give us the definition of multiplication by negative multipliers; and then, of course, it is no longer an accident that the general law that multiplication obeys is exactly the same in both cases.

In a similar way I also want to show how the definition of exponentiation is completed along this path. Repeating the same multiplication again and again, that is, forming a product out of a definite number of equal factors, now rational ones, gives, when we take it as one single operation, the concept of exponentiation; but again it turns out that the determining number, which says how many such factors are to be put down and is called the exponent of the power, can only be an absolute whole number if the operation we demand is to make sense. Powers with exponents other than absolute whole numbers need a new definition once more; but instead of choosing one arbitrarily, we must \NFolio{N}{433}investigate how it has to be determined if the laws that follow from the original definition are to be made valid in general. So we must apply the same method, and ask how the power changes when we subject the exponent to the operations of addition, subtraction, multiplication, division, as long as the exponent changed in this way still remains an absolute whole number. Once we have recognized the laws that rule here, they give us, conversely, the generalized definitions, if we demand that these laws shall decide the character of exponentiation altogether. All this is achieved by one single theorem, immediately clear from the definition: when the same factor is added once more, the exponent of the resulting power passes over into the next number. With this we have found what the simplest operation on the exponent, which is at the same time the source of all those that follow, means for the power. Repeating this change again and again gives an addition theorem for the exponent, which, if we take it to be valid in general, yields one after another the definitions of the powers with any rational exponent whatever. From the theorem that a power whose exponent is the sum of two absolute whole numbers is equal to the product of two powers of the same base whose exponents are these two numbers, we can derive a subtraction theorem, which reduces a power whose exponent appears as a difference to the quotient of the two powers whose exponents are the minuend and the subtrahend of that difference, provided the former is greater than the latter. But if we hold on to this theorem as one that is valid in general, it gives us immediately the definition of the powers with exponent zero and with negative exponents. With this the first extension is found. To get to powers with fractional exponents as well, we must first derive from the addition theorem just mentioned, which is easily done, the law that multiplying the exponent corresponds to raising the power to an equally high power; and from this it is clear at once that every division of an exponent first requires us to carry out one of the inversions of the original operation of exponentiation, namely to split a given number into a number of equal factors that is likewise given. This task once more \NFolio{N}{434}leads us to new domains of numbers, since the one we have had so far no longer satisfies the demand that the arithmetical operations can be carried out in general; we are forced to create the irrational numbers, with which the concept of the limit also makes its appearance, and finally the imaginary numbers as well. These advances are so immense that it is hard to decide which of the many different paths that open up here we should take first. But this much is clear: if we want to apply the operations of arithmetic, as they have been developed up to this point, to these new classes of numbers, the earlier definitions have to be extended once again, and here, at least when the imaginary numbers appear, the main difficulties of systematic arithmetic begin. Still, we may well hope that by holding steadily to the principle of allowing ourselves no arbitrariness here either, but always letting the laws we have found lead us on, we will arrive at an edifice of arithmetic that really stands firm. Up to now, as everyone knows, a theory of the imaginary numbers that is beyond reproach, let alone of the numbers recently devised by \Name{Hamilton}, either does not exist, or at least has not been published yet.

An example of exactly the same kind as this last one, from the theory of powers, is offered by the geometric theory of the trigonometric functions; I mean here how the definitions of the concepts that go by the names cosine and sine are developed. Whether they are defined as ratios of the legs to the hypotenuse of a right triangle whose angles are their arguments, or, what after all comes to the same thing, as lines in a circle whose radius is equal to one: these definitions too are always restricted at first, namely to acute angles, or at least the way in which they are sometimes framed more generally from the start seems completely arbitrary. In some textbooks we find the following procedure for generalizing these functions. A circle with the radius = 1 is drawn, and a radius to a fixed point of the circumference. If we now imagine a moving radius, then, starting from the fixed one, it describes positive angles to the one side and negative angles in the other direction, and let us at least assume that the right to introduce \NFolio{N}{435}negative angles in this way has been established. Then the perpendicular dropped from the end of the moving radius onto the fixed one is the \emph{sine}, and the piece of the fixed radius between the foot of this perpendicular and the center of the circle is the \emph{cosine} of the angle described. From the different positions that these two lines take it is then \emph{inferred} that sine and cosine become \emph{negative} for certain intervals. This way of \emph{inferring} must of course be rejected, as long as nobody has proved in general that opposite directions always correspond to opposite signs, and in this generality that cannot be proved in any case, because it is not true. Besides, this whole derivation depends on the perpendicular being dropped from the end of the \emph{moving} radius onto the \emph{fixed} one, and it loses at once even the last of its force as soon as we drop the perpendicular instead from the end of the fixed side onto the moving one, to which nobody can object, since the one is just as natural as the other.

Next, a geometrical construction is used to prove a fundamental theorem that reduces the sine and cosine of a sum of two angles to the sines and cosines of these angles themselves; but this construction is mostly carried out only for the case that all 3 angles involved are acute, and either people think it goes without saying, and is not worth the trouble of proving, that this theorem is valid in all cases, whatever values we give the angles, or, if they feel that something is missing here, the proof turns out extraordinarily cumbersome. To be sure, it is always interesting to see that with the definitions once adopted the theorem happens by accident to fit \emph{all} cases. I say \emph{by accident}, for there is no other name for it, while with little trouble we can discover a consistent and natural path to the same results. We really need only the definitions of the sine and cosine of acute angles; and once the addition theorem has been proved for these, then, raised to a general law, it gives us the extended definitions in the simplest way and with compelling necessity. For if we let one of the two angles become equal to a right angle while the other remains an arbitrary acute angle, we get the definitions of the trigonometric functions of obtuse angles; if in the same \NFolio{N}{436}theorem we then give the one angle the value of 2 right angles and let the other run through the domain of the concave angles [those smaller than two right angles], we get the meaning of the sine and cosine of angles up to 4 right angles, and going on like this we rise easily to the general definition for positive angles and also, in the same way, by subtraction, to the one for negative angles. Here too it is the \emph{law} that teaches us how to frame the \emph{concept}, so that it may become most effective.

These examples will be enough to show the peculiar way in which mathematics moves on from concepts that concern only a restricted domain to more general ones. In all these cases, however, the original definition was left standing, untouched, for the restricted domain. But in some parts of mathematics it also happens that these original definitions have to be given up completely, to make room for others. Such a case occurs in higher mathematics. The operation of differentiating teaches us how to form from given functions, in a definite way, the so-called derived functions, and integration is at first defined as the inversion of differentiation, as the operation that takes us from the derived functions back to the original ones. But here we cannot demand from the start, with the same right as earlier the inversion of the operations of elementary arithmetic, that integration can be carried out in general. For here it is not directly a matter of numerical results, of calculation proper; what we have to find is a \emph{form} that gives back the given form when it is put through the mechanical operation of differentiating. On this purely formal view of differentiating and integrating it would be altogether doubtful whether integration can be carried out in general. But when we really investigate how differential and integral are related, a connection comes to light that is completely free of this formal expression, and that is reciprocal, in such a way that it always shows the passage from the integral to the differential to be possible, and the opposite one as well. The concept of the limit, which is needed here, should give no offense, nor lead anyone to think that these operations must be rejected as impossible to carry out, all the less since this concept, as I remarked above, forces its way of necessity even into elementary arithmetic. \NFolio{N}{437}But then, once we take this meaning, namely to form the limiting value of a sum of ever more and ever smaller parts, as its general definition, the operation of integrating stands completely on its own, independent of the differential calculus, and yet without losing its earlier connection with it. How important and how fruitful this view of the integral calculus as an operation in its own right has been, and will go on being, the history of recent mathematics teaches. I need only recall the theory of the \Name{Eulerian} integrals and of the elliptic functions, both of which did, after all, find their first seed in the integral calculus. But it is interesting to see that these newly introduced functions too have gone through a development much like that in the examples from elementary arithmetic given above. The former, the so-called $\Gamma$-functions, were defined as definite integrals, and from this definition people developed the laws they obeyed; but this definition was confined to the real positive domain of numbers, or at any rate this function ceases to be effective for every negative value of the argument, since it then always becomes infinitely large. But since it has been found that this function $\Gamma$ is, for all positive values of its argument, identical with a function $\Pi$ that is defined as an infinite product and that remains a variable function for all other values as well, even if it becomes infinite at certain places, people will naturally leave the earlier definition behind and turn it into a theorem, and will define instead the function $\Pi$ as the principal function.

Something similar has happened with the elliptic functions. The integral calculus used to be seen as the true source of the theory of these functions~--- and so indeed it was, until very recently~---, but now there is an effort under way to give them a more independent position, by starting either from infinite series or from infinite products. It is impossible, however, to go any further here into the successive transformations of this theory, which is still developing; it takes a good deal of study just to make these new ideas one's own; much less do I feel equal to the \NFolio{N}{438}task of subjecting them to criticism from a secure standpoint. And so I break off my lecture here, and will only add that, by a remarkable coincidence, a few hours ago there came to me a book by Prof.\ \Name{Apelt} that has just been published and that, to judge from a quick glance, tries to give not only a general theory of induction, but also special applications of it to mathematics.

\EdStart \Ours{Dedekind mentions this lecture in 1888, in the preface to the first edition of “Was sind und was sollen die Zahlen?” (p.~\Pg{W}{XI}).}\EdEnd

\setcounter{footnote}{0}
\PaperStart{32}{2}{Similar (distinct) mapping and similar systems (1887)}{0}
\NFolio{N}{447}\WTitle{LXII.}{}{Similar (distinct) mapping and similar systems.}{11 July 1887.}

\Lead{Theorem.} If $S$ is mapped into itself similarly, so that the image $\varphi(S)=S'\partof S$, and if moreover $S'\partof T\partof S$, then $T$ too is similar to $S$.

Proof. Clear in the case $T=S$. In the opposite case let $U$ be the system of all the elements of $S$ that are \emph{not} contained in $T$, and let $U_0$ be the \emph{image-chain} (\Sec{17}{\S~4}) of $U$ that corresponds to this mapping $\varphi$ of $S$. Now if $s$ is any element of $S$, put
\[
\psi(s)=\varphi(s)\quad\text{or}\quad =s,
\]
depending on whether $s$ is contained in $U_0$ or not. Then $\psi$ is a similar mapping of $S$, and in fact $\psi(S)=T$. For this we have to show

1. Similarity of the mapping $\psi$.~--- $\alpha)$ If $a$ and $b$ are different and contained in $U_0$, then $\psi(a)=\varphi(a)$ and $\psi(b)=\varphi(b)$ are different, because $\varphi$ is a similar mapping. $\beta)$ If $a$ is contained in $U_0$ and $b$ \emph{not} in $U_0$, then $\psi(a)=\varphi(a)$ and $\psi(b)=b$ are different, because $U_0$ is a chain, $\varphi(U_0)\partof U_0$, and so $\psi(a)$ is contained in $U_0$, $\psi(b)$ \emph{not} in $U_0$. $\gamma)$ If $a$ and $b$ are \emph{not} contained in $U_0$ and are different, then $\psi(a)=a$, $\psi(b)=b$ are different.

2. $\psi(S)\partof T$.~--- If we denote by $V$ the system of all the elements of $S$ that are \emph{not} contained in $U_0$, then
\[
S=\Mf(U_0,V),\qquad \psi(S)=\Mf(\varphi(U_0),V).
\]
Now because $U_0\partof S$, also $\varphi(U_0)\partof \varphi(S)$, and since $\varphi(S)\partof T$, also $\varphi(U_0)\partof T$; since moreover $V\partof T$ \{for if an element $v$ of $V$ were \emph{not} contained in $T$, it would be in $U$, and so (\Sec{17}{\S~4}) also in $U_0$, against the definition of $V$; \emph{better to put this first}\}, it follows (\Sec{14}{\S~1}) that $\psi(S)\partof T$.

\NFolio{N}{448}3. $T\partof \psi(S)$. $t$ any element of $T$.~--- If $t$ is contained in $V$, then $t$ \{by $\psi(S)=\Mf(\varphi(U_0),V)$\} is also contained in $\psi(S)$. But if $t$ is not in $V$, and so contained in $U_0$, then, because (\Sec{17}{\S~4}) $U_0=\Mf(U,\varphi(U_0))$, by the definition of $U$ $t$ must be contained in $\varphi(U_0)$, and so also in $\psi(S)$. Which was to be proved.

Or \emph{clear at once}: $T=\Mf(\varphi(U_0),V)=\psi(S)$.

\ShortRule\Lead{Theorem:} If $A$ is similar to a part of $B$, and $B$ is similar to a part of $A$, then $A,B$ are also similar.

Proof. Distinct mappings $\varphi,\psi$; and
\[
\varphi(A)\partof B,
\qquad
\psi(B)\partof A,
\]
and so
\[
\psi\varphi(A)\partof\psi(B)\partof A;
\]
now since the mapping $\psi\varphi$ is likewise similar, $\psi\varphi(A)$ is similar to $A$, and so (by the previous theorem) $\psi(B)$ is similar to $A$ too, and since $\psi(B)$ is similar to $B$, it follows (simplest theorem on similarity) that $A$ is similar to $B$ too. Which was to be proved.

\par\addvspace{14pt plus 3pt}\EdStart \Ours{J.~Cavaillès found this proof among the papers Dedekind left. The sections to which the proof refers are those of the second work. There no.~\R{63} states without proof that \(T=\Mf(\varphi(U_0),V)\). On 29~August 1899 Dedekind wrote to Georg Cantor about the theorem:}

“When young Mr. \Name{Felix Bernstein} visited me in Harzburg at Whitsun 1897, he spoke of Theorem B on p. 7 of \Name{Marotte's} translation, and was a little taken aback when I said I was convinced that it could \emph{easily} be proved with my means (Was sind und was sollen die Zahlen?); but we never got to talk further about his proof or mine. After he had left I sat down to it and constructed the enclosed proof of Theorem C, which is obviously equivalent to B.”\EdEnd

\setcounter{footnote}{0}
\PaperStart{33}{2}{Second definition of the finite and the infinite (1889)}{0}
\NFolio{N}{450}\WTitle{LXIII.}{}{Second definition (9 March 1889) of the finite and the infinite.}{}

\Ours{Dedekind first published this definition in 1893, in the preface to the second edition of “Was sind und was sollen die Zahlen?” (p.~\Pg{W}{XVII}). There it runs:}

A system $S$ is called finite if it can be mapped into itself in such a way that no proper part of $S$ is mapped into itself; in the opposite case $S$ is called an infinite system.

Following up this definition of a finite system $S$ \emph{without using the natural numbers}. Let $\varphi$ be a mapping of $S$ into itself by which no proper part of $S$ is mapped into itself.~--- Small Latin letters $a,b\ldots z$ always stand for elements of $S$, capital Latin letters $A,B\ldots Z$ stand for parts of $S$; the images of $a,A$ produced by $\varphi$ are denoted by $a',A'$ respectively. That $A$ is part of $B$ is expressed by $A\partof B$. The system consisting of the elements $a,b,c\ldots$ is denoted by $[a,b,c\ldots]$. So we have
\[S'\partof S\tag{1}\]
and
\[\text{from } A'\partof A \text{ follows } A=S.\tag{2}\]

\Gap
\NArt{1}{Theorem:} $S'=S$.~--- Every element of $S$ is the image of (at least) one element $r$ of $S$. For from (1) it follows that $(S')'\partof S'$, and so by (2) our theorem.

Every system $[s]$ consisting of a single element $s$ is finite, because it has no proper part and is mapped into itself by the identical mapping. This case is \emph{excluded} in what follows; $S$ stands for a finite system that does \emph{not} consist of a single element.

\Gap
\NArt{2}{Theorem:} Every element $s$ is different from its image $s'$, in signs: $s\ne s'$.~--- For if $s=s'$, then we would have $[s]'=[s']=[s]\partof [s]$, and so by (2) also $[s]=S$, which contradicts our assumption about $S$.

\Gap
\NFolio{N}{451}\NArt{3}{Definition.} If $s$ is a determinate element of $S$, then $H_s$ shall denote every part of $S$ that satisfies the two following conditions: \It{I.}{$s$ is an element of $H_s$, so $[s]\partof H_s$, and so also
\[
[s]+H_s=H_s.
\]
}

\It{II.}{If $h$ is an element of $H_s$ different from $s$, then $h'$ is also an element of $H_s$; \emph{so if $H\partof H_s$, but $s$ is not contained in $H$, then $H'\partof H_s$.}}

\Gap
\NArt{4}{Theorem.} $S$ and $[s]$ are special systems $H_s$, and $[s]$ is \Example{19}the intersection (the community) of all the systems $H_s$ that correspond to the element $s$.~--- Obvious.

\Gap
\NArt{5}{Theorem.} $H_s$ is $=S$ or a \emph{proper} part of $S$, depending on whether $s'$ lies in $H_s$ or not.~--- For if $s'$ lies in $H_s$, it follows from II in \NR{3} that $H_s'\partof H_s$, and so by (2) that $H_s=S$; and conversely, if $H_s=S$, then $s'$ also lies in $H_s$.

\Gap
\NArt{6}{Theorem.} If $H_s$ is a \emph{proper} part of $S$, then $s'$ is the only element of $H_s'$ that lies outside $H_s$.~--- For every element $k$ of $H_s'$ is the image $h'$ of at least one element $h$ in $H_s$; now if $k=h'$ is different from $s'$, then $h$ is also different from $s$, and therefore (by II in \NR{3}) $k=h'$ lies in $H_s$, while the element $s'$ of $H_s'$ lies (by \NR{5}) outside $H_s$.

\Gap
\NArt{7}{Theorem.} Every system $H_s'$ is a system $H_{s'}$, that is (Definition \NR{3}): \It{I$'$.}{$s'$ is an element of $H_s'$.}

\It{II$'$.}{If $k$ is an element of $H_s'$ different from $s'$, then $k'$ also lies in $H_s'$.}\noindent The first follows because $s$ lies in $H_s$, the second (Theorem \NR{6}) because $k$ lies in $H_s$.

\Gap
\NArt{8}{Theorem.} If $A,B,C\ldots$ are special systems $H_s$ that correspond to the same $s$, then their intersection $H$ is also a system $H_s$.

For by \NR{3}, I, $s$ is a common element of $A$, of $B$, of $C,\ldots$, and so also an element of $H$. If moreover $h$ is an element of $H$ different from $s$, then (by \NR{3}, II) the image $h'$ is an element of $A$, of $B$, of $C,\ldots$, and so also of $H$. Therefore $H$ satisfies the two conditions I, II in \NR{3} that are characteristic of every $H_s$.

\Gap
\NArt{9}{Definition.} If $a,b$ are determinate elements of $S$, then the symbol $ab$ shall stand for the intersection of all those systems $H_b$ (\Example{81}\emph{segment $ab$}) that (like $S$, for example) contain the element $a$.

\Gap
\NFolio{N}{452}\NArt{10}{Theorem.} $a$ is an element of $ab$, that is, $[a]\partof ab$.~--- For $ab$ is the intersection of nothing but systems $H_b$ in which $a$ lies.~--- ($a$ is the \Example{5}\emph{beginning} of $ab$.)

\Gap
\NArt{11}{Theorem.} $ab$ is a system $H_b$, that is, $[b]\partof ab$, and if $s$ is an element of $ab$ different from $b$, then $[s']\partof ab$.~--- This follows from \NR{8}.~--- So $b$ is an element (the \emph{end}) of $ab$. If $H\partof ab$, but $b$ is not contained in $H$, then $H'\partof ab$.

\Gap
\NArt{12}{Theorem.} From $[a]\partof H_b$ it follows that $ab\partof H_b$.~--- Immediate consequence of \NR{9}.

\Gap
\NArt{13}{Theorem.} $aa=[a]$.~--- This follows from \NR{4}, because $aa$ is the intersection of all $H_a$, and these do, after all, all contain the element $a$ (by \NR{3}, I).

\Gap
\NArt{14}{Theorem.} If $b'$ is an element of $ab$, then $ab=S$.~--- This follows from \NR{11} and \NR{5}.

\Gap
\NArt{15}{Theorem.} $b'b=S$.~--- This follows from \NR{14} and \NR{10}.

\Gap
\NArt{16}{Theorem.} If $c$ is an element of $ab$, then $cb\partof ab$.~--- This follows from \NR{12}, for $ab$ is an $H_b$ (by \NR{11}) that contains the element $c$.

\Gap
\NArt{17}{Theorem.} If $A+B$ stands for the system \emph{compounded} out of $A,B$, then
\[
a'b+b'a=S.
\]

For if $s$ is an element of $a'b$, then $s'$ is contained in $b'a$ or $a'b$, depending on whether $s=b$ or is different from $b$ (by \NR{10}, or by \NR{11} and \NR{3}, II), and likewise, if $s$ is an element of $b'a$, then $s'$ is contained in $a'b$ or $b'a$; so $(a'b+b'a)'\partof a'b+b'a$; from this the theorem follows by (2).

\Gap
\NArt{18}{Theorem.} If $a$ is different from $b$, then $ab=[a]+a'b$.~--- For since $a$ is an element of $ab$ different from $b$, $a'$ is an element of $ab$ (\NR{10}, \NR{11}), and therefore (\NR{16}) $a'b\partof ab$; since moreover (\NR{10}) also $[a]\partof ab$, it follows that
\[
[a]+a'b\partof ab.
\]
Moreover: every element $s$ of $[a]+a'b$ different from $b$ is either $=a$ or an element of $a'b$ different from $b$; in both cases $s'$ is (by \NR{10}, \NR{11}) an element of $a'b$, and so also of $[a]+a'b$, and since (\NR{11}) also $[b]\partof [a]+a'b$, it follows that $[a]+a'b$ is a system $H_b$; since finally also $[a]\partof [a]+a'b$, we also have (\NR{12})
\[
ab\partof [a]+a'b.
\]
The theorem follows when we compare the two results.

\Gap
\NFolio{N}{453}\NArt{19}{Theorem.} If $a,b$ are different elements of $S$, then $a$ lies outside $a'b$, and $b$ lies outside $b'a$.

Proof. For if we assume the opposite, that there is an element $a$, different from $b$, that lies in $a'b$, and denote by $A$ the system of all such elements $a$, then we get the following. If we put $a'=s$, then $a$ lies in $sb$, and since $a$ is different from $b$, and so (by \NR{13}) does not lie in $bb$, it follows that $s$ is \emph{different from $b$}, and from this (by \NR{18}) that $sb=[s]+s'b$. Since moreover $a$ (by \NR{2}) is different from $s$ and lies in $sb$, $a$ must lie in $s'b$, and from this it follows again (by \NR{11}) that $s$ too (as the image $a'$) \emph{lies in $s'b$}. Therefore the image $a'$ of every element $a$ of $A$ is likewise contained in $A$, and so $A'\partof A$. But since from this it would follow that $A=S$, while $A$ does not contain the element $b$, our assumption is not admissible, and so the theorem is true, which was to be proved. The second part follows if we interchange $a$ with $b$.

\Gap
\NArt{20}{Theorem.} If $a,b$ are different, then the segments $a'b$, $b'a$ have no common element.

Proof. For if we assume the opposite, that there is a common element $m$ of $a'b$, $b'a$, it follows from the previous Theorem \NR{19} that $m$ is different from $b$ and from $a$; therefore (by \NR{11}) the image $m'$ must likewise be a common element of $a'b$ and $b'a$; so if we denote by $M$ the system of all such elements $m$, then $M'\partof M$, and so $M=S$. But this is \emph{impossible}, because $a,b$ are elements of $S$, but not elements of $M$. So our theorem is true.

\Gap
\NArt{21}{Theorem.} If $a,b$ are different, then the images $a',b'$ are also different.

Proof. For otherwise the segments $a'b$, $b'a$ would have a common element $a'=b'$, because $a'$ (by \NR{10}) is an element of $a'b$ and $b'$ an element of $b'a$.

\Gap
\NArt{22}{Theorem.} From $cb=S$ it follows that $c=b'$.

Proof. There is (by \NR{1} and \NR{21}) in $S$ one and only one element $a$ that satisfies the condition $a'=c$, and so $a'b=S$, therefore $[a]\partof a'b$; so (\NR{19}) we must have $a=b$, and so $c=b'$, which was to be proved.

\Gap
\NArt{23}{Theorem.} If $a,b$ are different, then every element of $S$ is contained in one and only one of the segments $a'b$, $b'a$.~--- This follows from \NR{17} and \NR{20}.

\Gap
\NFolio{N}{454}\NArt{24}{Theorem.} If $a,b,c$ are different, then the segments $b'c$, $c'a$, $a'b$ have no common element, and the same holds for the segments $a'c$, $b'a$, $c'b$.

Proof. For the opposite assumption, that there is an element $m$ common to the segments $b'c$, $c'a$, $a'b$, leads to a contradiction. Let $M$ be the system of all such elements. Since (by \NR{19}) $a$ does not lie in $a'b$, $b$ not in $b'c$, $c$ not in $c'a$, it follows that $m$ is different from $c,a,b$, and therefore (\NR{11}) $m'$ is likewise a common element of $b'c$, $c'a$, $a'b$, and so an element of $M$; therefore $M'\partof M$, and so $M=S$. But this is \emph{impossible}, because $M$ contains none of the elements $a,b,c$. So our theorem is true.~--- The second part results from the first if we interchange $a$ with $b$, which does not change the assumption.~---

\Example{105}Corollary. If we put (as also in the following \NR{25}):
\[
A=c'b,
\quad B=a'c,
\quad C=b'a;
\quad A_1=b'c,
\quad B_1=c'a,
\quad C_1=a'b,
\]
then $A-B-C=0$\Fn{\Ours{The sign \(-\) stands here for the intersection.}} (empty) and $A_1-B_1-C_1=0$ (empty) and (by \NR{17}, \NR{20})
\[
S=A+A_1=B+B_1=C+C_1;
\]
\[
0=A-A_1=B-B_1=C-C_1.
\]
This also holds (by \NR{20}) when of the elements $a,b,c$ \emph{at least two are different}.

\Gap
\NArt{25}{Theorem.} If $a,b,c$ are different, then one and only one of the two following cases occurs: \emph{Either}
\[
b'c=b'a+a'c,\qquad c'a=c'b+b'a,\qquad a'b=a'c+c'b,
\]
\[
c'b=c'a-a'b,\qquad a'c=a'b-b'c,\qquad b'a=b'c-c'a
\]
and every element of $S$ lies in one, but only one, of the segments $c'b$, $a'c$, $b'a$; \emph{or}
\[
c'b=c'a+a'b,\qquad a'c=a'b+b'c,\qquad b'a=b'c+c'a,
\]
\[
b'c=b'a-a'c,\qquad c'a=c'b-b'a,\qquad a'b=a'c-c'b
\]
and every element of $S$ lies in one, but only one, of the segments $b'c$, $c'a$, $a'b$.

Proof. By \NR{23}, $c$ lies either in $a'b$ or in $b'a$. We consider only the first case, because the second comes out of it if we interchange $a$ with $b$. Since $c$ lies in $a'b$ and \NFolio{N}{455}is different from $b$, it follows (by \NR{11}) that $c'$ also lies in $a'b$, and therefore (\NR{16}) $c'b\partof a'b$; from this it follows (\NR{20}) that $c'b$ has no common element with $b'a$; now (\NR{17}) $a'b+b'a=b'c+c'b$, therefore $b'a\partof b'c$, and so (\NR{11}) $a$ lies in $b'c$. From the assumption that $c$ lies in $a'b$ we have thus got: $c'b\partof a'b$, $b'a\partof b'c$, $a$ lies in $b'c$. In the same way this last conclusion, if we replace $c,a,b$ in the assumption by $a,b,c$ respectively, gives again the conclusions $a'c\partof b'c$, $c'b\partof c'a$, $b$ lies in $c'a$; and from this it follows once more that $b'a\partof c'a$, $a'c\partof a'b$ (and the first assumption: $c$ lies in $a'b$).
\TwoCircles
\noindent So we have: $c'b\partof a'b$, $b'a\partof b'c$, $a'c\partof b'c$, $c'b\partof c'a$, $b'a\partof c'a$, $a'c\partof a'b$, and so also $b'a+a'c\partof b'c$, $c'b+b'a\partof c'a$, $a'c+c'b\partof a'b$. Now if, for example, an element of $b'c$ lay neither in $b'a$ nor in $a'c$, it would be (by \NR{23}) a common element of $b'c$, $a'b$, $c'a$, which (by \NR{24}) is impossible; therefore $b'c\partof b'a+a'c$, and so also $b'c=b'a+a'c$, and likewise it follows that $c'a=c'b+b'a$, $a'b=a'c+c'b$. Now if, for example, $b'a$, $a'c$ had a common element, it would also be a common element of $b'c$, $c'a$, $a'b$, which (by \NR{24}) is not the case. From $S=b'c+c'b$ it follows finally that $S=b'a+a'c+c'b$, and with this our theorem is completely proved.

Corollary. It can \emph{never} be that $[a]\partof cb$ and $[b]\partof ca$ at the same time; because (by \NR{18}) then we would also have to have $[a]\partof c'b$ and $[b]\partof c'a$ at the same time, which is \emph{impossible}.

\Gap
\NArt{26}{Theorem.} From $ab=cb$ it follows that $a=c$, and if $ab=cd$ is a proper part of $S$, then $a=c$, $b=d$.

This follows already from \emph{earlier} theorems. Since (\NR{10}) $c$ lies in $cb$, and so also in $ab$, it follows, if $a=b$ and so $ab=[a]$, that also $c=a$. But if $a$ is different from $b$, then (\NR{18}) $ab=[a]$\NFolio{N}{456}${}+a'b$, and (\NR{19}) $a'b$ is a proper part of $ab$; if we assume that $c$ is different from $a$, then $c$ must lie in $a'b$, and so (\NR{16}) $cb\partof a'b$, so that $cb$ is a proper part of $ab$; but since $cb=ab$, this assumption is not admissible, and therefore always $c=a$, which was to be proved. If moreover $ab=cd$ is a proper part of $S$, then we must have $b=d$; for if $b$ is different from $d$, then (\NR{11}) $b'$ must also lie in $cd$, and so also in $ab$; but then (\NR{14}) we would have $ab=S$, against the hypothesis; so $b=d$, therefore $ab=cb$, and so also $a=c$, which was to be proved.

\Gap
\NArt{27}{Theorem.} Every system $H_s$ (defined in \NR{3}) is a segment $a's$ with the end $s$, and its beginning $a'$ is completely determined.

Proof. If $H_s=S$, then $H_s=s's$ (by \NR{15}). But if $H_s$ is a \emph{proper} part of $S$, let $A$ be the system of all the elements of $S$ that lie outside $H_s$, so that $S=A+H_s$. Since $A$ is a proper part of $S$, we cannot have $A'\partof A$; so there is certainly an element $a$ in $A$ whose image $a'$ lies outside $A$, and so in $H_s$; since therefore (by \NR{12}) $a's\partof H_s$, it follows that $a's$, $A$ have no common element. Since $a$ lies in $A$, $s$ in $H_s$ (even in $a's$), $a,s$ are different, and so (by \NR{20}) the segments $a's$, $s'a$ have no common element, and (by \NR{17}) $a's+s'a=S=H_s+A$, therefore $A\partof s'a$. If we now assume that $a's$ is a \emph{proper} part of $H_s$, and denote by $H$ the system of all those elements of $H_s$ that lie outside $a's$, and so in $s'a$, then $H_s=H+a's$, and $s'a=H+A$, and so $H=H_s-s'a$ is the intersection of the systems $H_s$, $s'a$. Now since neither $s$ nor $a$ lies in $H$, it follows from $H\partof H_s$ and $H\partof s'a$ (by \NR{3} and \NR{11}) that also $H'\partof H_s$ and $H'\partof s'a$, and so also $H'\partof H$, therefore $H=S$. But this is impossible, because $s$ (and likewise $a$) lies outside $H$. Therefore certainly $H_s=a's$, and $A=s'a$, which was to be proved.

\Gap
\NArt{28}{Theorem.} The intersection of segments $as$, $bs\ldots$ that have the same end $s$ is itself such a segment $hs$, and its beginning $h$ is completely determined.

For every such segment is (by \NR{11}) a system $H_s$, and (by \NR{8}) the same holds for their intersection, from which the theorem follows (by \NR{27}).

Corollary to \NR{28}. The intersection of the segments $as$, $bs$, $cs\ldots$ is itself one of these segments.~--- For the proof we first need the

\Example{48}Lemma. If $hs$ is a \emph{proper} part of $as$, and $k$ the element whose image is $k'=h$, then $hs$ is also a proper part of $ks$, and at the same time $ks\partof as$.

\NFolio{N}{457}Proof. If $k=s$, then we would have $hs=s's=S$, while $hs$ is after all a proper part of $as$, and so also of $S$. So since $k$ is different from $s$, we have (\NR{18}) $ks=[k]+hs$, and (by \NR{19}) $k$ is \emph{not} contained in $hs$, and so $hs$ is a proper part of $ks$. Since $hs$ is a proper part of $as$, let $as=M+hs$, where $M$ is the system of all the elements $m$ of $as$ that lie outside $hs$ and so are also different from $s$; from this it follows that $M'\partof as$, and since obviously $M'$ cannot be part of $M$ (because $M$ is not $=S$), there must be in $M$ an element $m$ whose image $m'$ lies outside $M$, and so in $hs$, from which it follows that $m's\partof hs$\Fn{\Ours{This proof is not complete. J.~Cavaillès noticed that the lemma follows from \NR{25} with \(a,k,s\) in place of \(a,b,c\). The corollary then follows from \NR{28}.}}.

\Gap
\NArt{29}{Theorem.} If $T$ is a part of $S$, and $s$ an element of $S$, then there is always in $S$ one and only one corresponding element $s_1$ that has the two following properties: \It{1.}{If $a$ satisfies the condition $T\partof as$, then $s_1s\partof as$} \It{2.}{$T\partof s_1s$}\noindent and from this follow the two properties \It{3.}{$s_1$ lies in $T$} \It{4.}{The segment $ss_1$ contains no element of $T$ different from $s$ and $s_1$.}

Proof. Since $s's=S$, and so $T\partof s's$ (\NR{15}), there is at least one element $a$ that satisfies the condition $T\partof as$. If $A$ is the system of all these elements $a$, then (by \NR{28}) the intersection of all the segments that correspond to them is a segment $s_1s$, where $s_1$ is a completely determined element of $S$. By the concept of an intersection $s_1$ has property 1, but also property 2, because $T$ is a common part of all the $as$, and therefore also part of their intersection $s_1s$. If $s_1=s$, and so $s_1s=ss=[s]$, it follows from 2 that $T$ consists of the single element $s$; and conversely, if $s$ lies in $T$ and is the only element of $T$, then $T=[s]=ss$, and so by 1 also $s_1s\partof ss$, therefore $s_1=s$; so in this case $s_1$ has property 3 and obviously also property 4. But if $s_1$ is different from $s$, then (by \NR{18}) $s_1s=[s_1]+(s_1)'s$. If we now assume that $s_1$ lies outside $T$, that is, that every element of $T$ is different from $s_1$, it follows from 2 that also $T\partof (s_1)'s$, and from this by 1 that also $s_1s\partof (s_1)'s$, but this is impossible, because the element $s_1$, which (by \NR{10}) lies in $s_1s$, lies (by \NR{19}) outside $(s_1)'s$; therefore \NFolio{N}{458}our assumption is not admissible, that is, $s_1$ has property 3. We now look at the segment $ss_1$; if it has an element $u$ different from $s$ and $s_1$, then $s$ is also different from $s_1$ (because otherwise we would have $ss_1=[s]$, and so also $u=s$), and (by \NR{18}) $ss_1=[s]+s's_1$; therefore $u$ lies in $s's_1$, and so (by \NR{20}) outside $(s_1)'s$, and since (as above) $s_1s=[s_1]+(s_1)'s$, and $u$ is also different from $s_1$, it follows that $u$ also lies outside $s_1s$, and so by 2 also outside $T$, that is, $s_1$ also has property 4.

\Gap
\NArt{30}{\emph{Mapping of $S$ into $T$.}} By (\NR{29}) we have a mapping $\psi$ of $S$ into $T$, which is defined as follows: by $\psi$ every element $s$ of $S$ passes over into the element $s_1$ explained there, which (by 3) lies in $T$. If $A$ is then any part of $S$, $A_1$ shall stand for the corresponding image of $A$ (that is, the system of the images $a_1$ of all the elements $a$ of $A$). So we have $S_1\partof T$, and so also $T_1\partof T$, that is, $T$ is mapped into itself by $\psi$.

\Gap
\NArt{31}{Theorem.} This mapping $\psi$ of $T$ into itself is a \emph{similar} one, that is: if $a,b$ are different elements of $T$, then their images $a_1,b_1$ are also different.

Proof. By \NR{29}, $T\partof a_1a$ and $T\partof b_1b$. Now since $a,b$ are elements of $T$, we also have $[a]\partof b_1b$, $[b]\partof a_1a$. Now if, although $a,b$ are different, we still had $a_1=b_1=c$, then we would have $[a]\partof cb$, $[b]\partof ca$; but since $c$ is different from $a$ and $b$ (because otherwise we would also have $a=b$), this is (by the corollary to \NR{25}) impossible. Therefore $a_1,b_1$ are different, which was to be proved.

\par\addvspace{14pt plus 3pt}\EdStart \Ours{In a letter to Heinrich Weber he showed how this definition is related to the usual one, which makes use of counting:}

\NFolio{N}{459}“The shortest characterization of the finite and the infinite is, I believe, the one that I found on 9 March 1889 and gave in the preface (p. XVII) to the second edition (1893) of ‘Was sind und was sollen die Zahlen?’. I put it like this: ‘A system $S$ is \emph{called} finite if there is a mapping of $S$ into itself by which no proper part of $S$ is mapped into itself; in the opposite case $S$ is \emph{called} an infinite system.’

But if we assume that we already know the sequence of the natural numbers and its laws completely, and if we replace the words ‘is \emph{called}’ in what I have just said by the word ‘is’, then this \emph{definition} turns into a \emph{theorem}, which can be \emph{proved} like this:

Let $\varphi$ be a mapping of a system $S$ into itself by which no proper part of $S$ is mapped into itself. The image of an element $a$ or of a part $A$ of $S$ I denote by $a\varphi$ or $A\varphi$ (much more natural than $\varphi(a)$ or $\varphi(A)$). If $a$ is any element of $S$, then all the images
\[
a\varphi,
\quad a\varphi^2=(a\varphi)\varphi\ldots,
\quad a\varphi^{n+1}=(a\varphi^n)\varphi\ldots
\]
are also elements of $S$, and so the system $A$ of all these images is also a part of $S$, and since $A\varphi$, the system of all the images
\[
(a\varphi)\varphi=a\varphi^2,
\qquad
(a\varphi^2)\varphi=a\varphi^3,
\]
is therefore a part of $A$, it follows that $A$ is mapped into itself by $\varphi$; and so $A=S$. Therefore $a$ is also an element of $A$, and so there is a \emph{least} natural number $n$ that satisfies the condition
\[
a\varphi^n=a
\]
Then $S$ is the system of the $n$ elements
\[
a\varphi,
\quad a\varphi^2\ldots a\varphi^n
\]
and these are different from one another. For by the definition of $n$ the last element is different from all the ones before it; and if we had $1\leqslant r<s<n$ and
\[
a\varphi^r=a\varphi^s,
\]
then we would have
\[
(a\varphi^r)\varphi^{n-s}=(a\varphi^s)\varphi^{n-s},
\]
and so
\[
a\varphi^{r+n-s}=a\varphi^n=a;
\]
\emph{although} $1<r+n-s<n$. Finally, that $S$ contains no elements other than these $n$ follows from $a\varphi^{m+n}=a\varphi^m$. So $S$ really is a \emph{finite} system (in the usual sense), and at the same time it turns out that $\varphi$ is a cyclic permutation \NFolio{N}{460}of the $n$ elements of $S$, and so also a \emph{similar} (that is, uniquely invertible) mapping.

\emph{Conversely}, if a system $S$ that is finite (in the usual sense) consists of $n$ different elements
\[
a_1,a_2\ldots a_{n-1},a_n
\]
and if we define a mapping $\varphi$ of $S$ by
\[
a_n\varphi=a_1,
\qquad
a_r\varphi=a_{r+1}
\]
for $1\leqslant r<n$, then $S'=S$, and so $\varphi$ is a mapping of $S$ into itself, and it is easy to show that no \emph{proper} part of $S$ is mapped into itself. For if a part $A$ of $S$ is mapped into itself by $\varphi$ and contains an element $a$, then $A$ must also contain all the elements $a\varphi,a\varphi^2,a\varphi^3,\ldots$, and so all the elements of $S$, and so be $=S$. Which was to be proved.”\EdEnd

\setcounter{footnote}{0}
\PaperStart{34}{2}{From letters to R. Lipschitz (1876)}{1}
\NFolio{N}{464}\WTitle{LXV.}{}{From letters to R. Lipschitz.}{}

\LDate{Braunschweig, 29 April 1876.}

Your letter has given me a very great joy, and one I had not hoped for at all, because for some years I had pretty much given up hope that my presentation and conception of a general \Example{50}theory of ideals would interest anyone but me at the present time. Apart from Prof. H. \Name{Weber} in Königsberg, who as editor of the collected works of \Name{Riemann}, which are to appear soon, has come into close contact with me, and who recently, probably for that reason, let me know that he intends to work on this theory, you are the first who not only expresses an interest in the subject but also acts on it, and in so practical a way that it gives me hope I have not worked entirely in vain. I had believed that putting this investigation into \Name{Dirichlet's} Zahlentheorie would be the surest way to win a larger circle of mathematicians for work in this field, but little by little I have become convinced that the presentation itself is probably to blame for the failure of this plan. I have to suppose that the presentation scared readers off by being far too short and compressed, and so since the autumn I have used my free time, which I gained by laying down the directorship of the Polytechnic here after three years, to work out a more detailed presentation of the theory of ideals, and I have in fact got far enough with it to have the real foundation (the content of \S~163) in a somewhat improved form. The change is not an \emph{essential} one, though, and I also believe that an essential change, at least on the path I have taken, is not possible at all; the difficulties I had to overcome six years ago in set\NFolio{N}{465}ting up this general theory without exceptions have, I am convinced, their inner reason in this: alongside this theory, which takes in \emph{all} the integers of any field, there always run infinitely many theories burdened with exceptions, which only ever concern a \emph{part} of all the integers (orders, derived forms). And this difficulty, which makes the proof much longer, I consider quite unavoidable. Unfortunately! For halfway along, every reader will already believe they are quite near the end of the proof, and will then notice again and again, to their annoyance, that still more tools have to be brought in. The end does come at last, of course, but the way is long.

Now I must beg your pardon for not having thanked you long ago for your sympathetic interest, which is such a joy to me and so valuable; my hesitation, which I fear will strike you as odd and hardly explicable, is due partly to the great amount of business and work I had to deal with just at this time, and partly, above all, to my indecision about how the idea you expressed might be carried out; and so it has happened that I have begun to write to you several times already, but was then moved by new doubts about whether my proposals were workable to hold them back again. After thinking it over carefully once more, I now take the liberty of telling you my view, in the hope that my slackness has not cost me entirely the interest you take in the matter.

The work mentioned above, which I began this winter but have not yet finished, and which I had meant either for \Name{Borchardt's} Journal or for the Göttingen Abhandlungen, would be far too detailed for the present purpose; on the other hand, I would hardly manage a presentation in extracts like the one you worked out for the Bulletin of your most interesting investigations on homogeneous differential expressions; you have very happily succeeded in giving the reader a clear picture of your research, and in so intelligible a way that one could, if need be, reconstruct the original papers from it. But with my sub\NFolio{N}{466}ject, with the nature of deduction in number theory, which you know so well, a real foundation by complete proofs seems to me indispensable; without them it would hardly be possible to communicate the main results alone in an intelligible way, and in any case they would arouse no interest. Nor is it possible just to hint at the proofs; whether the proof succeeds or not mostly hangs by a hair. Although the goal was always clearly before me at the time, it was only after truly unspeakable efforts that I managed to get ahead step by step and at last to fill every gap; I constantly had the feeling that I was hanging on a ladder, afraid that I would no longer manage to reach the next rung, and if I did not have my presentation of these proofs from that time before me, printed or written, it would now cost me great trouble all over again to fit all the little tools of proof together, each in its right place, in such a way that the goal was really reached. For this reason I firmly believe that only a presentation with complete proofs can have any chance of interesting the reader in the matter. If the editors of the Bulletin agree to this, and will even allow me to go somewhat further into certain points, while leaving out everything superfluous, then the content would take roughly this shape.

From \S~159, Part I would be kept, II and III cut entirely; \S~160 kept, perhaps leaving out nos. 5 and 7; \S~161 kept, and even made somewhat more complete; \S~162 kept in essentials; \S~163 kept in a changed, more detailed presentation; \S~164 kept.

With this we would reach a certain conclusion that we could well be content with, since the real foundation of the theory is then in place. It would make some 50 printed pages, perhaps even more. In truth I have carried my investigations, of which only a part was published at the time, further, both in general and in their application to special classes of fields, as far as my time, which was very limited in recent years, allowed; there is really no end in sight to this field of work. If more were wanted, I could supply a continuation, but for the time being the limits above seem to me the right ones, and the intended presentation could \NFolio{N}{467}rightly be given the title Éléments de la théorie des idéaux, if this plural of idéal is correct. I would, by the way, no longer be able to work out this presentation in French myself, since I have lacked the necessary practice ever since I left Zurich.

I now ask you, highly esteemed colleague, to look at my proposal and, if it meets with your approval, to pass it on to the editors of the Bulletin; but if you are convinced from the start that the kind of presentation I propose does not suit the real purposes of the Bulletin, then please tell me so straight out; I would then have to give up a presentation in the Bulletin, sorry as I would be. But whatever your judgment on this may be, please be assured that I am grateful to you from my heart for the great joy your kind interest has given me; for I am by no means insensitive to recognition that comes from so competent a quarter.~\ldots{}

\LDate{Braunschweig, 30 May 1876.}

I have read your letter of the 4th of this month with great interest, and I thank you very much for the interest you continue to take in my work on ideals; but I am firmly convinced that you would see the relations between its various parts, and also its place among the investigations of other mathematicians, in a somewhat different light if I could have the pleasure of talking it over with you in person at length. It is impossible for me to follow the plan you have proposed in its main points, either in the arrangement or in the content. To leave no doubt about this, and so as not to have to give up entirely just yet the publication you suggested, I finally decided to write the enclosed \emph{Introduction}, in which I try to make clear the real subject, and the central point of the theory of ideals to which I absolutely must confine my presentation, if it is not to grow to an unsuitable and certainly unwelcome length; even with this restriction \NFolio{N}{468}I am already afraid of being too long. The enclosed Introduction would be followed by three sections:

\It{I.}{Lemmas from the \Example{63}theory of modules (a somewhat more precise version of \S~161 of the Zahlentheorie of \Name{Dirichlet}, with the proof of the theorem given in the last note there).}

\It{II.}{The germ of the theory of ideals (reminder of the theory of divisibility and its methods of proof for the rational and the \Name{Gaussian} complex numbers. Different behavior in the domain of the numbers of the form $x+y\sqrt{-5}$, the simplest example, on which the main concepts that occur in the theory to follow are discussed in detail).}

\It{III.}{Theory of the \Example{30}algebraic integers (in the order indicated in the Introduction; a \emph{long} chain of theorems!).}

I hope I have written the Introduction in such a way that it justifies the above plan well enough, and I would be very glad if I succeeded in winning your agreement to it too, since I could not accept a change and would then have to give up carrying it out altogether.~\ldots{}

\LDate{10 June 1876.}

\ldots\ I am far from taking offense at your remarks on my “Introduction” [XLVIII]; on the contrary, I am very glad that you tell me your reservations so frankly, and glad of the interest in the subject that speaks so clearly from them. But I also hope that you will not put it down to stubborn self-will if, after twenty years of continued work with these thoughts, I do not share your reservations, and also cannot bring myself to make still more concessions by changing this Introduction, in which I wrote down every word only after the most careful thought; for there really are several concessions in it already. What I strive for in number theory is to base research not on accidental forms of representation or expressions but on simple fundamental concepts, and in this way~--- even if the comparison may sound presumptuous~--- to achieve something in this field like what \NFolio{N}{469}\Name{Riemann} achieved in the field of function theory, and here I cannot suppress the passing remark that in my view \Name{Riemann's} principles are not applied consistently by most writers, for example even in the newest works on elliptic functions; almost always the simple theory is disfigured by needlessly mixing in the forms of representation, which really ought to be only a result of the theory, not a tool for it. In a similar way I disfigure the concept of \Example{27}a finite field $\Omega$ [a field of finite degree over the rational numbers] in the Introduction by giving a form of representation that contains all the numbers of the field and that could just as well be replaced by infinitely many other forms of representation, if instead of the number $\theta$ there we took other numbers of the same field as our means of expression; obviously it already takes some thought, or even a proof, though an easy one, to see that when we do this the whole stock of numbers in the field stays completely unchanged. In principle, therefore, the definition given in the Zahlentheorie, \S~159 [XLVII], is far preferable: “a finite field is one that has only a finite number of divisors”, or also the definition that is again equivalent to it: “a finite field is a field that contains only a finite number of numbers independent of one another”. But I made this concession so as to borrow as little as possible from the general theory of fields and to start from things that are generally known.~\ldots{}

\DotRow

\ldots\ 3$^\circ$. About my note on the irrational numbers you write: \ldots\ “I must now confess that I do not deny that your definition is justified, but that in my opinion it differs only in the form of the expression, and not in substance, from what the ancients established. I can only say that I consider the definition laid down in Euclid V, 5, which I quote in Latin \Quoted{rationem habere inter se magnitudines dicuntur, quae possunt multiplicatae sese mutuo \emph{superare,}\upshape\ [magnitudes are said to have a ratio to one another if they can, when multiplied, exceed one another,]} and what follows, to be exactly as satisfactory as your definition. For this reason I would wish that in particular the asser\NFolio{N}{470}tion were dropped that theorems such as $\sqrt{2}\cdot\sqrt{3}=\sqrt{6}$ have not really been proved up to now. For I believe that French readers especially will share my conviction that the book of \Name{Euclid} I have quoted contains the principles that are necessary and sufficient for the proof of these theorems. I cannot close this remark, by the way, without saying how hard it is for me to write it to you. These questions touch, to use an expression of \Name{Jacobi's}, an analytic heart most deeply, and I can only hope that you will not be angry with me.”

Here I was unfortunately interrupted by a visit yesterday (Friday) evening, and that is why my answer is late.~--- First of all, please be assured once more that I am not in the least touchy on this occasion; I have never imagined that my conception of the irrational numbers had any particular value, otherwise I would not have kept it to myself for almost fourteen years; on the contrary, I have always been convinced that any well-trained mathematician of our time who just once seriously sets themselves the task of settling this subject in a rigorous way will quite certainly reach the goal too; at the same time I am far from reproaching, say, the mathematicians who never ask themselves this question at all; every one of them will rightly have the unerring feeling that they could do the thing if only they wanted to, and if it were worth the trouble of spending the time on it. So although I am by no means insensitive to praise and blame, in this case I will really not be hurt at all if I am denied even the small merit that I believe I have in the matter. Still, because the subject does happen to interest me very much, I will take the liberty of laying before you the reasons why I cannot agree with your view at all. As a basis, on which we must of course have come to an understanding, I take the arithmetic of the rational numbers as firmly established, and nothing more; in my essay I show, without mixing in anything foreign, that in the domain of the rational numbers itself we can point to a phenomenon (the cut) that can be used to complete this domain by a single creation of new, irrational numbers, and I prove that the domain of all real numbers that has come about in this way has the property in which \NFolio{N}{471}I see the essence of continuity (\Sec{5}{\S~3}) (if you do not want to introduce new numbers, I have nothing against it; the theorem I proved (\Sec{7}{\S~5}, IV) then reads: the system of all cuts in the domain of the rational numbers, which in itself is discontinuous, forms a continuous manifold); I also show (\Sec{8}{\S~6}) that the addition of any two real numbers can be defined with complete precision, and I claim that the same holds for the other operations of arithmetic, and that on this basis we can also prove with complete rigor the theorems that make up the edifice of arithmetic. Of course these last claims put me under an obligation: if anyone should still doubt that some theorem can be proved from my principles, \emph{I} must actually supply this proof. At the same time I claim that for the most part these theorems of arithmetic (really almost all of them) have not been \emph{proved} up to now, and to provoke contradiction to the utmost, if I can, I say that the theorem $\sqrt{2}\cdot\sqrt{3}=\sqrt{6}$ has never been proved before. If anyone wants to refute me on this, that is, to claim that the theorem has already been proved, then the burden of proof now lies with them, and they must name me a proof of this theorem, or of one that includes it, that has really been published. Now do you really believe that such a proof can be found in any book? Of course I have checked a whole lot of works from the various nations on this point, and what do we find there? Nothing but the crudest circular arguments, something like this: $\sqrt{a}\sqrt{b}$ is $=\sqrt{ab}$, because $(\sqrt{a}\cdot\sqrt{b})^2=(\sqrt{a})^2\cdot(\sqrt{b})^2=ab$; not the slightest explanation of the product of two irrational numbers comes first, and without any scruple the theorem $(mn)^2=m^2n^2$, proved for rational numbers $m,n$, is claimed for irrational numbers too. Now is it not really outrageous that the teaching of mathematics in schools counts as an especially excellent means of training the mind, when in no other discipline (grammar, for example) would such gross offenses against logic be tolerated even for a moment? If we do not want to proceed scientifically, or cannot for lack of time, then let us at least be honest and openly admit this to the pupils too, who are in any case very inclined to \emph{believe} a theorem on their teacher's word; that is better than to kill off the pure, noble sense for true proofs with sham ones.

\NFolio{N}{472}Now I really think that I have already justified myself well enough by what I have said; but I do not want to get off so cheaply at all, and will very gladly go into the quite different turn you have given the question; you do not claim at all that a rigorous proof of the above theorem can be found anywhere, but you express the view that the famous and rightly admired \Name{Euclidean} definition \Example{90}of the ratio (ratio, λογος) of magnitudes of the same kind, together with the rest of the fifth book of the Elements, contains the principles that are necessary and sufficient for the proof of the theorem. Apart from the fact that, as I remarked above, I do not like bringing \emph{magnitudes} into the pure science of numbers, I must firmly declare myself against this view; the basis you name is in my opinion \emph{not} sufficient unless we also add to the \Name{Euclidean} principles the central point of my essay, which is by no means contained in them, the essence of continuity (\Sec{5}{\S~3}). The definition of \Name{Euclid}, put in our way, runs: the magnitudes $A,B$ of the same kind have the same ratio as the magnitudes $A_1,B_1$ of the same kind if for every pair of rational integers $m,n$ either at the same time $nA<mB$ and $nA_1<mB_1$, or at the same time $nA=mB$ and $nA_1=mB_1$, or at the same time $nA>mB$ and $nA_1>mB_1$. If this definition is to make any sense at all, two things are assumed about the things that are called \emph{magnitudes}, and \emph{nothing more}:

\It{1$^\circ$.}{Of any two different magnitudes of the same kind, one is always recognized as the greater, the other as the smaller.}

\It{2$^\circ$.}{If $A$ is a magnitude, and $n$ an integer, then \emph{there is} always a magnitude $nA$ of the same kind as $A$, the \Example{91}multiple of $A$ that corresponds to the number $n$.}

Beyond this, apart from these assumptions, which are made tacitly, and those contained in your Latin words (please write and tell me why you underline the word superare so meaningfully?\Fn{\Ours{Lipschitz answered:} “I underlined the word superare because with it \Name{Euclid} opens up for himself the possibility of considering the ratios of magnitudes that do not have the ratio of two integers.” \Ours{Then come the words that Dedekind quotes in the next letter (p.~\Pg{N}{476}).}}), we learn \emph{nothing} about the extent or \NFolio{N}{473}variety of a domain of magnitudes of the same kind, and the definition says \emph{only} when two individuals \emph{present} in a domain of magnitudes have the same ratio as two others. But I will also gladly grant that the \emph{ratio} shall count as the general definition of a \emph{number}, although \Name{Euclid} never uses λογος and ἀριθμος as synonyms. Now if $A$ is a definite magnitude, then the collection of all the multiples $nA$, for example, forms a domain of magnitudes that already satisfies the above assumptions all by itself, and in this book of \Name{Euclid's} there is not the slightest hint that still more complete domains of magnitudes can exist; such a domain of magnitudes would obviously lead, through the ratios between any two of these magnitudes, to the definition of all \emph{rational} numbers; and this domain of numbers would not be extended any further if we passed over to the domains of magnitudes that are one step more complete, which consist of all the exact parts (Definition 1) of a definite magnitude and their multiples, and so of all the magnitudes commensurable with one magnitude. Such a domain already has a very respectable variety of gradations of magnitude, and it would not easily occur to anyone to ask for still more complete domains. The concept of number as the ratio of magnitudes of the same kind would then never get beyond the rational. Now everyone will say: if \Name{Euclid} had wanted nothing more than to consider such domains of magnitudes, he would not have needed to make his definition of ratio so cumbersome; he could simply have said: the ratio of $A$ to $B$ is equal to that of $A_1$ to $B_1$ if there are two integers $m,n$ such that at the same time $nA=mB$ and $nA_1=mB_1$. So it goes without saying that \Name{Euclid} had \emph{more complete} domains of magnitudes in mind; and in fact Book X also deals with \emph{incommensurable} magnitudes, to which, therefore, new ratios correspond, new, irrational numbers. But nowhere in \Name{Euclid} or in a later writer do we find the \emph{final step} of such a completion, the concept of the \emph{continuous}, that is, the most complete conceivable, domain of magnitudes, whose essence lies in this property: “if all the magnitudes of a continuously graded domain of magnitudes fall into two classes such that every magnitude of the first class is smaller than every magnitude of the second class, then there \emph{exists} either a greatest magnitude in the first class or a smallest magnitude in the \NFolio{N}{474}second class”. If this property is not \emph{expressly} made part of the concept of the domain of magnitudes, then the domain of numbers that belongs to it also remains incomplete, and for this reason alone definitions of the arithmetic operations that hold in general are downright \emph{impossible}, because in such domains of numbers, full of gaps, the sum, the difference, and so on, of two numbers that really exist in them perhaps does \emph{not} exist in the same domain of numbers. Of course, if we do without \emph{general} definitions of addition, subtraction, multiplication, division, then we need only say: By the product $\sqrt{2}\cdot\sqrt{3}$ I \emph{understand} the number $\sqrt{6}$, and so it \emph{is} true that $\sqrt{2}\cdot\sqrt{3}=\sqrt{6}$, which was to be proved! This would only be the utmost extreme of a way of proceeding that is quite conceivable in itself but certainly not to be recommended, in which an operation, multiplication for example, would be defined all over again each time new numbers are to be subjected to it. After all this I stand by my claim that the \Name{Euclidean} principles alone, without the help of the principle of continuity, which is \emph{not} contained in them, are \emph{incapable} of founding a complete theory of the real numbers as the ratios of magnitudes; and I consider the provocative remark that the theorem $\sqrt{2}\cdot\sqrt{3}=\sqrt{6}$ has not been proved to be not only true, but also useful. Conversely, my theory of the irrational numbers creates the perfect model of a \emph{continuous} domain, which for that very reason is able to characterize every ratio of magnitudes by a definite number-individual contained in it.~--- And now please forgive my analytic heart a frank question too: is it not so that the view you express under 3$^\circ$ about the relation of my principles to \Name{Euclid's} Elements is so far only a conjecture, whose soundness you yourself have not tested to the very bottom? In the opposite case I would be most grateful to you if you would tell me your reasons for it.~\ldots{}

\LDate{27 July 1876.}

\ldots\ Although, as I have already said, I have little hope that we will come to an agreement, because we can hardly have anything new to offer each other, and although it would perhaps make more sense \NFolio{N}{475}to put off the discussion until your work is finished, if there should then still be any occasion at all to continue our debate, I nevertheless ask you to let me have the floor a second time too, in answer to your second letter, since I would like to set out my standpoint against yours once more as clearly as I can. First I would like to defend myself against a remark of yours which seems to me to show that you still ascribe to me a wrong opinion about the \emph{value} of my essay on continuity, although in my last letter to you I spoke about it in such a way that I thought I had dispelled every doubt. After discussing the example of $\sqrt{2}$, you add the words: “This too the ancients have taught us, and does the definition of your cut have a content different from this? I think not. As for the completeness of the domain, which you mention and which is derived from your principles, it coincides in substance with the fundamental property of a line, without which no human being can imagine a line.” Now the first half of this passage, the only part I am speaking of for the moment, sounds exactly as if you ascribed to me the opinion that I had been the first to observe and point out the phenomenon to which I gave a special name~--- cut~--- purely for the sake of \emph{brevity}, because it is mentioned so often in my essay. Please drop this assumption entirely; I have never believed that in my essay I had brought to light even a single new phenomenon or any new object of mathematical investigation. The phenomenon of the cut is, after all, mentioned in almost every textbook of arithmetic when it is a matter of representing irrational numbers by rational numbers to any degree of approximation we like (where, to be sure, a capital error in logic is always made). Nor did I think that by my definition of the irrational numbers I had created any number that had not already been grasped more or less clearly in the mind of every mathematician; this is plain from my express statement (pp. \Pg{S}{10} and \Pg{S}{30}) that the \Example{93}completeness or continuity (A) of the domain of real numbers that is reached by my definition of the irrational numbers is essentially equivalent to the theorem (B), recognized and used by all mathematicians: \NFolio{N}{476}“If a magnitude grows continually, but not beyond all limits, it approaches a limiting value”. Likewise I expressly remarked (p. \Pg{S}{18}) that I do not believe I am telling anyone anything new with the proposition (C): “If all points \ldots\ into two pieces”. Nor, finally, do I consider new the proposition (D) that I quoted in my last letter to you: “If all the magnitudes \LongDots{} in the second class”. The whole point of my essay, which I believe I made clear in the introduction and in \Sec{5}{\S~3}, is rather simply this: to show (which to my knowledge had not been done anywhere before), using the generally known phenomenon of the cut, that on the foundation of the arithmetic of the rational numbers alone, and so without bringing in the rather obscure and complicated concept of magnitude at all, the irrational numbers can be defined at one stroke, and, what is most important, with that completeness (continuity) which is sufficient, and at the same time indispensable, for an absolutely rigorous, scientific construction of the arithmetic of the real numbers. That this has really succeeded you do not, I believe, deny (the same holds for the presentation of Messrs. \Name{Heine} and \Name{Cantor} in Halle, which differs from mine only outwardly); our difference of opinion concerns \emph{only} the view you have expressed that these principles, even if in other dress, are nevertheless completely contained in \Name{Euclid's} Elements, and in your last letter you repeat this claim, partly expressly, partly implicitly by declaring, in the second part of the passage quoted above, that precisely the completeness or continuity~--- the one thing around which my whole essay turns, and had to turn if it was to reach the success I intended~--- is something self-evident, and partly, finally, by writing: “The \ldots\ definition of the equality of two ratios \ldots\ decides everything at one single stroke. If you do not acknowledge this, I can explain it to myself only by your not having considered that \Name{Euclid} in that definition assumes \emph{the existence of ratios that are not equal to the ratio of two integers.} You intend \emph{to assume from the outset only rational numbers, and magnitudes that are measured by rational numbers.} \Name{Euclid} \NFolio{N}{477}proceeds differently here, and that is also the core of your difference with \Name{Euclid.} \Name{Euclid} thinks of a magnitude as determined by the measure of a sharply defined line, and from this point of view he can point to lines that stand to a certain line in a ratio that cannot be expressed by two integers”. Then follows the discussion of the \emph{example} of the ratio of the diagonal to the side of the square, whose irrationality (in the modern sense) I too mentioned in my essay (p. \Pg{S}{16}) as something known to the ancient Greeks. I have known \Name{Euclid} and admired him since I was thirteen or fourteen, and even now I do not see in what way I differ with him; in my last letter, too, I spoke at length about his treatment of the incommensurable magnitudes without any objection to his procedure, so that I may, I think, rightly deny the intention you ascribe to me above. \Name{Euclid} can apply his definition of equal ratios to all the magnitudes that \emph{occur} in his system, that is, whose \emph{existence} is evident for good reasons, and for \Name{Euclid} this is completely sufficient. But for the purpose of building arithmetic on the concept of the ratio of magnitudes (which was not \Name{Euclid's} intention), it is not sufficient at all; on the contrary, since with this way of founding arithmetic the completeness of the concept of number depends solely on the completeness of the concept of magnitude, and since the continuous completeness of the real numbers is indispensable for the scientific construction of arithmetic, it is absolutely necessary to \emph{know} exactly from the outset how complete the domain of magnitudes is, because nothing in mathematics is more dangerous than to \emph{assume} existences without sufficient proof, and to do so only at the moment when necessity, the need of the instant, demands it. How are we to recognize the permitted assumptions of existence and tell them apart from the countless ones that are not permitted, for example from the assumption that there exists a magnitude $A$ that is twice $B$ and at the same time three times the half of $B$? Is this to depend only on how things turn out, on our happening to notice an inner contradiction? Now if \Name{Euclid} had intended more far-reaching investigations than was really the case, namely investigations in which \emph{continuity} plays an essential part, and if \NFolio{N}{478}the content of the above passage (D) were to be found in the manuscripts among the definitions or axioms of the fifth book, then in my opinion no one would declare it to be superfluous or self-evident; rather, I believe that among those who want to build arithmetic on the concept of number as a ratio of magnitudes there would then certainly have been someone by now who had recognized and said: “With \emph{this} precisely defined completeness of the concept of magnitude we also have the completeness of the concept of number that is sufficient and indispensable for the rigorous construction of the arithmetic of the real numbers.” And I believe that in this case we would have better textbooks of arithmetic than the ones we really have. But \Name{Euclid} is completely silent about this point, the most important one for arithmetic, and therefore I cannot agree with your view that the complete foundations for the theory of the irrational numbers are to be found in \Name{Euclid}. If \Name{Euclid} does not consider it superfluous, in the definition from the fifth book that you quoted in Latin in your letter before last, to name so simple a property of magnitudes, then he would quite certainly have defined, in his own way, the much more complicated character (D) of continuity as well, if he had \emph{needed} it in his system. You say, on the other hand, that this completeness or continuity is self-evident and so does not need to be stated, that no human being can think of a \emph{line} without it, and so without the above property (C). Although drawing on \emph{geometry} like this to found pure arithmetic goes, as you guessed in advance, entirely against my inclination, I will now take up this standpoint myself all the same; but even then I cannot agree with you; I \emph{can} imagine the whole of space, and every line in it, as discontinuous throughout, as I have already said quite plainly at the end of \Sec{5}{\S~3} of my essay, after (C); a second human being of this kind is probably Prof. \Name{Cantor} in Halle, at least this seems to follow from the paper of his that I cited; and I should think that every human being can do the same. People will perhaps reply that I am deceiving myself about my power to imagine space, namely that everyone who is able to think of continuous space must for that very reason be unable to imagine space as discontinuous, because the con\NFolio{N}{479}cept of space contains from the outset the idea of the greatest completeness conceivable. But this I must dispute absolutely; for me, rather, the concept of space is entirely independent of, entirely separable from, the idea of continuity, and the property (C) serves only to single out, from the \emph{general} concept of space, the \emph{special} one of continuous space. And how do things stand in this respect with \Name{Euclid?} Analyze all the assumptions, both those made expressly and those made tacitly, on which the whole edifice of the geometry of \Name{Euclid} rests, grant that all his theorems are true and that all his constructions can be carried out (for me an infallible method for such an analysis is to replace all the technical terms by any newly invented words you like (which so far have no meaning); if the edifice is rightly constructed, it must not collapse because of this, and I claim, for example, that my theory of the real numbers passes this test): \emph{never}, as far as I have searched, do we arrive in this way at the \emph{continuity} of space as a condition inseparably bound up with \Name{Euclid's} geometry; his whole system stays standing even without continuity~--- a result that is certainly surprising for many, and that therefore seemed to me well worth mentioning.

With these remarks, which only spell out further the thoughts expressed in my essay, I believe I have described my standpoint so exactly that I need add nothing more. Rather, I must very much beg your pardon for the length of my explanations; but you know how deeply these questions touch my analytic heart, and so I hope you will be indulgent.~\ldots{}

\LDate{28 September 1876.}

\ldots\ This answer, too, can only be a very superficial one, since the subject in question has become somewhat strange to me. For my investigations on it\Fn{\Ours{See Werke~II, p.~353.}} date from the years 1866 and 1867 and are put together~--- at least in the main~--- in three papers that I handed over to my colleague \Name{Weber,} to use as he liked, when at my urgent wish he had taken the edition of the works of \Name{Riemann} \NFolio{N}{480}entirely into his own hands; the extract in the first note to the Paris prize essay comes from him, and I had nothing against its being printed, since it probably makes the text easier to understand for most readers. I originally intended to publish these investigations, but before I could bring them to the conclusion I wished for I was drawn away from them by other work, and when soon afterwards your investigations and those of \Name{Christoffel} appeared, it was no longer worth the trouble to publish mine; since then I have hardly worked on the subject at all, and have been content to follow, in broad outline, the progress of your work. This morning I looked through my papers again, which H. \Name{Weber} gave back to me as long as a year ago, to compare them with the content of your letter. The goal pursued in them (following \Name{Riemann's} directions) is to establish the covariant character of the expressions directly through their definition, and to avoid ever actually calculating a transformation by introducing new variables. If the square of the \Example{61}line element that corresponds to the displacement $\partial$ (differential, variation) is denoted by $(\partial,\partial)$, without naming the variables of position, and if we put
\[
2(\partial,\partial')=(\partial+\partial',\partial+\partial')-(\partial,\partial)-(\partial',\partial')
\]
then the changes $d$ along the \Example{60}shortest lines are determined by the law
\[
(d,d)\delta(d,d)+(d,\delta)d(d,d)=2(d,d)d(d,\delta)+2(d,d)(d,\delta')
\]
where $\delta$ stands for an arbitrary change, and $\delta'=\delta d-d\delta$ again for an operation that obeys the laws of total differentiation of the first order. The expression for the deviation from flatness, or for the more general quadrilinear form, is then reduced without difficulty to the following one
\[
\partial'\partial'''(\partial,\partial'')+\partial\partial''(\partial',\partial''')-\partial'\partial''(\partial,\partial''')-\partial\partial'''(\partial',\partial''),
\]
from which the differentials of the second order $\partial\partial'$ etc. are removed by the equations $\partial(\partial',\partial'')=0$ etc. The covariants that consist of the terms which drop out because of these last conditions I have not investigated, and it is very interesting to me to learn from your letter that they too have so important a \NFolio{N}{481}meaning. In the note to the Paris prize essay, the presentation with the central or normal variables, which is also found in my papers, was surely preferred by H. \Name{Weber} because it directly carries out \Name{Riemann's} directions (Hypoth. d. Geom. II. 2), while the derivation indicated above, outwardly free of variables, would probably have made some general explanations necessary. The proof of the agreement with the \Name{Gaussian} \Example{59}measure of curvature does not seem superfluous to me in this explanatory note either, since even for the case $n=2$ it could not simply be assumed. Your proof, which I have just looked up in the paper (in \Name{Crelle} \textbf{72}), does make it superfluous, once the agreement for $n=2$ is already certain; I also grant that most of the content of the note is contained in your papers, although it was written quite independently of them, purely according to the directions of \Name{Riemann}, and I regret that we failed to say so, which must in any case be made good in a new edition; I hope one will soon be needed. Now that I am beginning to think my way back into these investigations, I look forward with great interest to the new publication you intend on this subject, and especially on the meaning of the covariants mentioned above, and I beg you on no account to suppress anything out of regard for me or others.~\ldots{}

\par\addvspace{14pt plus 3pt}\EdStart \NFolio{N}{482}\Ours{On 23~May 1892 Dedekind wrote to H.~Seeger, headmaster of the Gymnasium in Güstrow, about his time in Göttingen and about Dirichlet:}

“It gave me great pleasure \ldots\ to be carried back by it once more~--- as has very often happened at other times too~--- to the beautiful time of the year 1852, when you appeared in Göttingen, and when I received so much scientific stimulus of every kind from our lively, friendly companionship. \ldots\ When you came at that time, I had already done a little number theory, but the real impulse to go more deeply into it came to me through you, and through two notebooks of \Name{Dirichlet's} lectures that you had worked out, from which I then made more or less complete extracts for myself. One is entitled: ‘Einige Anwendungen der Infinitesimalrechnung auf die Zahlentheorie’; the other was a longer course of lectures on number theory, from the elements up to the determination of the class number of the binary quadratic forms. The close acquaintance with the works of \Name{Dirichlet} that I gained in this way and through further study later became for me, when this incomparable investigator, teacher and human being was called to Göttingen as successor to \Name{Gauss}, the foundation of a very close personal friendship with him, which unfortunately I was able to enjoy for only a few more years.”\EdEnd

\setcounter{footnote}{0}
\PaperStart{35}{2}{From letters to H. Weber (1876–1888)}{1}
\NFolio{N}{483}\WTitle{LXVI.}{}{From letters to H. Weber\Fn{\Ours{P.~Epstein made the letters available for the collected works.}}.}{}

\LDate{1876.}

\ldots\ But first let me tell you that I accept with my warmest thanks your friendly invitation to appear beside you after all, with my name on the title page of the work, in spite of the agreement we made earlier. You really need not have had any pangs of conscience about coming forward as the sole editor, for you have not only done the main work on it, but through your complete mastery of \Name{Riemann's} creations you have also guided the whole in such a way that the world will say: it has turned out \emph{well}. For me that would have been quite impossible; I have told myself so countless times this winter, and only as your work really went forward did I properly see all that goes into it, and how far my knowledge would have fallen short. I have followed your work, from which I have learned a great deal, with the greatest interest, and the joy of having come into such close contact with you would alone be ample reward for my share of the work. But now I have thought over your renewed proposal, and I find it so tempting and such an honor to appear in your company in particular that I cannot resist; only it must be done in a form that leaves the public in no doubt that you are the real editor; I have thought about this and have hit, for example, on the following form of the title: “\Name{Riemann's} gesammelte mathematische Werke. In Verbindung mit R. \Name{Dedekind} herausgegeben von H. \Name{Weber}” [edited by H. Weber in association with R. Dedekind], or: “R. g. m. W. Herausgegeben von H. \Name{Weber} unter Mitwirkung von R. \Name{Dedekind.}” [with the cooperation of R. Dedekind]. Perhaps you will manage to find a form that fits the real state of affairs still better. It will also be right \NFolio{N}{484}that you alone sign the preface. But if on closer thought you find that my appearing with you does bring some formal difficulties (what will Teubner say to it, for example?), then let us go back to our old arrangement, and please be assured that the friendly feeling from which your proposal came has warmly delighted me and has fully satisfied any claims of mine.

Since I have mentioned the preface, I would like to ask you whether you intend to say a few words about the history of this edition as well? In that case \Name{Clebsch} above all would have to be named, who really took up the matter with great zeal, although I believe that he would not have searched through the papers Riemann left with such great care as you have.

This brings me first to your question about the title of the biography; I think it should simply read: “\Name{Bernhard Riemann's} Lebenslauf” [life], without any addition, and I would like you to say in your preface, quite briefly, something like this: “The biographical sketch was written at my request by R. \Name{Dedekind}, mainly from what the \Name{Riemann} family told him.” My reason is this: I have brought myself in a few times in the third person, because I had, and still have, a vague feeling that the “I” or “me” or “in my company” would have something about it that disturbs the otherwise calm tone for the reader, which I wanted to avoid. When \Name{Henle} had read my manuscript in Göttingen, he asked at once: “Do you want to name yourself as the author in the heading? That won't do, if you speak of yourself in the third person.” That was exactly my opinion too, and I only asked him which he would rather choose: the third person, with the author named in a place quite far away, namely in the preface~--- or the first person, with the author named in the heading itself~--- whereupon he at once declared for the first way; and to me, too, it seems better like that. To leave myself out of the story altogether would be downright unnatural; but if I were to appear in the first person, the reader would notice, in turn, that for example, I do not mention at all how I came to know \Name{Riemann}, and other things; and I would like to avoid everything disturbing.~\ldots{}

\NFolio{N}{485}\LDate{Braunschweig, 8 November 1878.}

\ldots\ I am delighted by your apostleship for continuity and irrationality; I too recommended the connection with the presentation of \Name{Heine} (or rather \Name{Cantor}) at the end of \Sec{8}{\S~6}; but it does not shorten things very much, and I now even believe that for pupils who know nothing yet of limiting values of variable magnitudes my definition of the sum, the difference, etc. is easier to grasp and, if it is properly presented, offers no difficulty at all. I really am optimistic enough to believe that arithmetic can be taught rigorously in the Gymnasien too; for so far the teaching of it really only gives an excellent example of how easily you can cheat the pupils, as soon as you have the courage to do without logic. A splendid means of education for developing the mental powers of the young, this arithmetic, the way it is taught! \Name{Fick} recently broke a lance for the Realschulen, but about the value of the mathematics teaching in the Gymnasien I think differently from him, and perhaps I will write something about it one of these days.~\ldots{}

\LDate{Braunschweig, 19 November 1878.}

\ldots\ I am very glad that the subject of teaching arithmetic in the Gymnasien interests you so much, and I believe that we will come to an agreement about it when we talk. I know \Name{Schröder's} book well; it is meant not for the pupils but for the teacher; it is not supposed to be a textbook. It contains a great deal that is good, but also much that is superfluous. I certainly do not want to ask more of the pupils' heads, but less. There need be no mention of continuity at all; but the pupils must get a clear view of the domain of numbers, of the rational numbers first; telling greater from smaller (by subtraction) must become second nature to them. Then they are perfectly prepared for the irrational. And here, if I understand your letter correctly, we are perhaps of different opinions. You write: “Then I also cannot see anything wrong in saying, for example, that to look for $\sqrt 2$ means \NFolio{N}{486}to look for a number whose square differs from 2 by as little as is prescribed, and that $\sqrt 2\cdot\sqrt 3=\sqrt 6$ is then proved too”. First of all, I do not quite like it that here the operation is defined rather than the result of the operation; I would rather have the sum, for example, defined as a number completely determined by the summands than have adding explained; and this already with the rational numbers. But now picture exactly to yourself a pupil who has understood rational arithmetic well, and to whom the teacher has just proved with complete rigor: $\sqrt 2$, $\sqrt 3$, $\sqrt 6$ do not exist; are they not bound to get confused when there is talk of $\sqrt 2$ after all, not of $\sqrt 2$ itself, to be sure, but only of looking for $\sqrt 2$? They have also learned in rational arithmetic to connect a quite definite idea with the word product; can they now understand the sign $\sqrt 2\cdot\sqrt 3$? It seems to me that they will grasp much more easily the phenomenon of a “cut”, in which all the rational numbers, which they know well, are examined in so decided a way as to whether they fall into the one class or the other; a few examples will make the essence of this phenomenon completely clear to them; the sharpness of this concept does their thinking good, and they will not put up much resistance, either, when this phenomenon is used to introduce new \emph{numbers}: so many cuts, so many numbers. The definitions of the sums, differences, etc. of the new numbers are also very simple to set up. After all, you too want the pupils to learn to handle $\sqrt 2$, $\sqrt 3$, etc.; now do you want them always to see in these only symbols for approximate calculations? Or do you not also think it better that they see in them symbols for new \emph{numbers}, with exactly the same rights as the old ones? Which of the two ideas will do more for exact, sharp thinking, and exercise the mind better? But it is too hard to come to an agreement about this in writing.

You also ask about my investigation of the very beginnings of arithmetic: “Was sind und was sollen die Zahlen?” It is resting, and I doubt whether I will ever publish it; it is also only written down in a rough draft, with the motto: “What can be proved shall not, in science, be believed without proof.” The main thing is the distinction between \Example{97}what can be counted and what cannot, and the concept of the number of things, and the foundation of so-called complete induction.~\ldots{}

\NFolio{N}{487}\LDate{19 January 1880.}

\ldots\ But the theory of the \emph{integral} functions $\omega$, the definition of $\Delta(\Omega)$ and much else become very long-winded, I believe, and even if this were not so, such a shadowy treatment of the field of beings $\Omega$\Fn{If an irreducible \emph{function} $f(t)=t^n+a_1t^{n-1}+\cdots+a_n$ is given with coefficients $a$ that are rational functions of $z$, then we can create a system $\Omega$ of beings (functions) $\omega$, each of which is completely determined by $n$ rational functions $x_0,x_1,\ldots x_{n-1}$. \ldots\ For simplicity we can agree that $\omega$ shall mean the function $x_0$ itself when all the following ones $x_1,x_2\ldots$ vanish identically; if we then mean by $\vartheta$ the being that corresponds to $x_1=1$, $x_0=x_2=\cdot\cdot=x_{n-1}=0$, then by these definitions it is already true with complete rigor that $\omega=x_0+x_1\vartheta+x_2\vartheta^2+\cdot\cdot x_{n-1}\vartheta^{n-1}$.} would frighten off anyone but me (and you?) in the highest degree, and anyone so frightened could no longer be won back, even if these shadow beings $\omega$ were given a soul afterwards; but I for my part have nothing at all against this conception in itself except that it is so long-winded, and I must even confess to you that the terrible seclusion in which the field $\Omega$ appears in this way, and the complete, rigid determinateness of every single being-individual $\omega$ contained in it, please me very much; and it is beautiful, after all, when this world is suddenly awakened to the life of numbers by a stroke of magic! But I have nothing at all against it if you have a good laugh at me for my enthusiasm.

So if you do not want to go down into this Hades with us, but to stay always in the bright sunlight of the life of numbers (--- we have already become so \emph{accustomed} to the \emph{complex} numbers that we feel as bright sunlight what seemed to our forefathers the darkness of night ---), then, to be allowed to enjoy the conjugates as well, you can proceed like this: at first you look only at a piece of the $z$-plane, as small as you like, over which the sheets of the \Name{Riemann} surface all run separate from one another, and you investigate the functions $\omega$ \emph{for this piece} alone; if you take for $\vartheta$ any one of these $n$ sheets, but a definite one, you get a \emph{definite} field of functions $\Omega$ that belongs to it, in which every function $\omega$ is \emph{single-valued}; every relation between the functions $\omega$ contained in it that can be expressed by rational equations \NFolio{N}{488}already shows itself in this piece, and later it will turn out that all the phenomena that occur in the farthest distance are already completely “determined and decided” by the phenomena inside this small piece.~\ldots{}

\LDate{30 October 1880.}

\ldots\ I take this opportunity to give you once more my most heartfelt thanks for the whole work of almost two years, with which you have had such endless trouble, and in which it has been the greatest joy for me to take part, and a great enrichment of my knowledge; it is a very special, beautiful feeling to meet like this in the search for truth, a feeling that \Name{Pascal} puts so well in his first letter to \Name{Fermat}: Car je voudrais désormais vous ouvrir mon cœur, s'il se pouvait, tant j'ai de joie de voir notre rencontre. Je vois bien que la vérité est la même à Toulouse et à Paris. [For from now on I would like to open my heart to you, if that were possible, so great is my joy at seeing us meet. I see clearly that the truth is the same in Toulouse and in Paris.] I have often had to think of this passage as our work progressed, which after all sorts of oscillations has taken on more and more the character of inner necessity. Now I will also be very glad if the thing meets with some approval, but for the time being I am not counting on it too much, because the boring modules will certainly scare many people off.~\ldots{}

\LDate{Braunschweig, 24 January 1888.}

\ldots\ I am very glad that you take such an interest in my essay on numbers; there will be very few who do. \Name{Cantor} has pointed out to me that he had already brought out the difference between the finite and the infinite in 1877 (\Name{Crelle} vol. 84, p. 242), but that he does not intend to claim priority. A lot could be said about this; in a certain sense he is right, of course, and yet in 1882 he doubted that a simple definition was possible and was very surprised when, prompted by his doubt and at his request, I told him mine; sometimes we possess something without properly appreciating its value and meaning. But I do not have the slightest wish for a quarrel over priority either.~--- I have read and thought through your remarks and suggestions several times; but whether they would make things essentially simpler and shorter is \NFolio{N}{489}hard to judge until we see the new version fully worked out in front of us. Besides, I must confess to you that up to now I still regard the ordinal number, not the cardinal number (number of things), as the original concept of number. Perhaps I would have done better not to mention these names (ordinal, cardinal) in my essay at all, since in ordinary grammar they are used in a different sense. My ordinal numbers, the abstract elements of the ordered simply infinite system, have of course nothing at all to do with the adjectival form of the \emph{so-called} ordinal numbers in grammar, a form from which one might perhaps take a reason for the conceptual priority of the cardinal numbers (numbers of things); this adjectival form is also used where there is no question at all of an arrangement (that is, of \emph{my} ordinal numbers), for example when we speak of the \emph{fifth} part of a segment. I consider the cardinal number (number of things) only an \emph{application} of the ordinal number, and in our ἀριθμητίζειν [doing arithmetic], too, we get to the concept five only through the concept four. But if we want to take your way~--- and I would very much recommend carrying it through completely for once~---, then I would still advise that by number (number of things, cardinal number) we should rather not understand the \emph{class} itself (the system of all finite systems that are similar to one another), but something \emph{new} (corresponding to this class) that the mind \emph{creates}. We are of divine descent and without any doubt possess creative power, not only in material things (railroads, telegraphs), but quite especially in things of the mind. This is exactly the same question that you speak of at the end of your letter about my theory of irrationals, where you say that the irrational number is nothing other than the cut itself, while I prefer to create something \emph{new} (different from the cut) that corresponds to the cut, and of which I say that \emph{it} brings forth, produces, \emph{the} cut. We have the right to ascribe such a creative power to ourselves, and besides, because all numbers are of the same kind, it is much more suitable to proceed in this way. After all, the rational numbers also produce cuts, but I will certainly not pass off the rational number as identical with the cut that it produces; and after the introduction of the irrational numbers, too, we will often speak of the phenomena of cuts in expressions, and give them attributes, that would sound very \NFolio{N}{490}strange if they were applied to the corresponding numbers themselves. Something very similar also holds for the definition of the cardinal number (number of things) as a \emph{class}; we will say many things of the class (for example, that it is a system of \emph{infinitely many} elements, namely of \emph{all} similar systems) that we would certainly be most unwilling to hang on the number itself (as a dead weight); does anyone think of it, or will they not be glad to forget it soon, that the number four \emph{is} a system of infinitely many elements? (But that the number 4 is the child of the number 3 and the mother of the number 5 will always stay in everyone's mind.) For the same reason I have also always considered \Name{Kummer's} \emph{creation} of the ideal numbers to be entirely justified, as long as it is carried out rigorously. And whether our language of signs is enough to denote one by one all the individuals that are to be newly created carries no weight; it is always enough to denote the individuals that occur in any (limited) investigation.~\ldots{}

\EdStart \Ours{Dedekind also explained the foundations to a student and to a schoolteacher. At eighty-two he showed Lachmann how pairs of numbers lead from the natural numbers to the integers. To Keferstein, a senior teacher in Hamburg, he wrote why the theory of chains was necessary:} “to cleanse the system $S$ of foreign intruders, which disturb all order, and to restrict it to $N$”. “This was one of the most difficult points of my analysis, and overcoming it took long reflection.”\EdEnd

\clearpage\bookmark[dest=Dedekind-Zahlen-en-41,level=1]{Elliptic modular functions}\setcounter{footnote}{0}
\PaperStart{41}{2}{Letter to Borchardt on the theory of the elliptic modular functions (1877)}{1}
\NFolio{M}{265}\WTitle{}{}{Letter to Mr.\ Borchardt on the Theory of the Elliptic Modular Functions.}{(By Mr.\ R.~Dedekind in Braunschweig.)}

You have asked me to work out a somewhat fuller account of the investigations of which I recently took the liberty of sending you a short survey, prompted by the appearance of the paper of \Name{Fuchs}\Fn{In the first number of this volume, p.~13.}. In accepting your invitation, I confine myself in the main to the part of these investigations that is connected with that paper, and I also ask you to excuse me for passing over some side issues, since at the moment I do not have the time to carry out all the details. I undertook these investigations a number of years ago, when I recognized that the determination of the number of ideal classes in cubic fields (that is, in domains of numbers formed from the roots of equations of the third degree) is intimately connected with the theory of the \Example{79}singular moduli of the elliptic functions, those for which \Example{16}complex multiplication takes place. When I tried to go deeper into this theory, which I could not do without, and to clear a simple path for myself to the exceptionally beautiful results of \Name{Kronecker}, which are unfortunately still so hard to get at, I recognized at once the fundamental importance of the point to which \Name{Hermite} too has recently drawn attention in a note to the paper of \Name{Fuchs} (page 29), and which has in fact become the foundation of my theory. The matter is this. If
\[
\omega=\frac{K'i}{K}
\]
stands for the \Example{69}ratio of the periods of the elliptic functions ($=Hi$ in the notation of \Name{Fuchs}), then the square $k=\varkappa^2$ of the modulus $\varkappa$ of the integral is a \Example{24}single-valued function of $\omega$, which \Name{Hermite} denotes by $\varphi(\omega)^8$, and from \NFolio{M}{266}the transformation of the first order it follows easily that $k$ remains unchanged when $\omega$ is replaced by
\[
\omega_1=\frac{\gamma+\delta\omega}{\alpha+\beta\omega},
\]
where $\alpha$, $\beta$, $\gamma$, $\delta$ stand for four rational integers that satisfy the condition
\[
\alpha\delta-\beta\gamma=1
\]
and of which $\beta$, $\gamma$ are even. The theorem to be proved is that, apart from these numbers $\omega_1$, there is no other that produces the same value $k=\varphi(\omega)^8=\varphi(\omega_1)^8$. Before I go on to present my theory, I will first show that this theorem can also be derived without difficulty from the ordinary theory of the elliptic functions.

Let $\omega$ be a complex quantity with positive imaginary part, and $z$ an arbitrary variable; if we use the following notations
\begin{align*}
1^z&=e^{2\pi iz},\\
\vartheta(z,\omega)&=\sum 1^{s^2\frac{\omega}{2}+s(z-\frac12)},\\
\vartheta_1(z,\omega)&=\sum 1^{(s+\frac12)^2\frac{\omega}{2}+(s+\frac12)(z-\frac12)},\\
\vartheta_2(z,\omega)&=\sum 1^{(s+\frac12)^2\frac{\omega}{2}+(s+\frac12)z},\\
\vartheta_3(z,\omega)&=\sum 1^{s^2\frac{\omega}{2}+sz},
\end{align*}
where $s$ runs through all integers from $-\infty$ to $+\infty$, and also
\[
\sqrt{\varkappa}=\frac{\vartheta_2(0,\omega)}{\vartheta_3(0,\omega)}=\varphi(\omega)^2;\quad
\sqrt{\varkappa'}=\frac{\vartheta(0,\omega)}{\vartheta_3(0,\omega)}=\psi(\omega)^2,
\]
then
\[
\varkappa^2+\varkappa'^2=1,
\]
and we can put
\begin{align*}
\sqrt{x}&=\frac{1}{\sqrt{\varkappa}}\,\frac{\vartheta_1(z,\omega)}{\vartheta(z,\omega)}=\operatorname{sin\,am}(2Kz,\varkappa),\\
\sqrt{1-x}&=\frac{\sqrt{\varkappa'}}{\sqrt{\varkappa}}\,\frac{\vartheta_2(z,\omega)}{\vartheta(z,\omega)}=\operatorname{cos\,am}(2Kz,\varkappa),\\
\sqrt{1-\varkappa^2x}&=\sqrt{\varkappa'}\,\frac{\vartheta_3(z,\omega)}{\vartheta(z,\omega)}=\varDelta\operatorname{am}(2Kz,\varkappa),\\
\frac{d\sqrt{x}}{dz}&=2K\sqrt{1-x}\,\sqrt{1-\varkappa^2x},
\end{align*}
\NFolio{M}{267}where
\[
2K=\frac{\vartheta_3(0,\omega)\,\vartheta_1'(0,\omega)}{\vartheta(0,\omega)\,\vartheta_2(0,\omega)}=\pi\vartheta_3(0,\omega)^2.
\]
Now if the quantity $\omega_1$ also has a positive imaginary part and produces the same value
\[
\frac{\vartheta_2(0,\omega_1)^4}{\vartheta_3(0,\omega_1)^4}=\varkappa_1^2=\varkappa^2=k
\]
as $\omega$, we put
\[
2K_1=\pi\vartheta_3(0,\omega_1)^2
\]
and introduce a new variable $z_1$ by the equation
\[
K_1z_1=Kz;
\]
if, further, $\sqrt{x_1}$, $\sqrt{1-x_1}$, $\sqrt{1-kx_1}$ stand for the quantities that depend on $z_1$, $\omega_1$ in the same way as $\sqrt{x}$, $\sqrt{1-x}$, $\sqrt{1-kx}$ depend on $z$, $\omega$, then we get
\[
\frac{d\sqrt{x}}{\sqrt{1-x}\,\sqrt{1-kx}}=\frac{d\sqrt{x_1}}{\sqrt{1-x_1}\,\sqrt{1-kx_1}},
\]
and from this by integration
\[
\sqrt{x}\,\sqrt{1-x_1}\,\sqrt{1-kx_1}-\sqrt{x_1}\,\sqrt{1-x}\,\sqrt{1-kx}=C(1-kxx_1);
\]
but the constant $C$ must be equal to zero, because for $z=0$ we also have $z_1=0$, so that $\sqrt{x}$ and $\sqrt{x_1}$ vanish at the same time. From this it follows that $x=x_1$ identically (and even $\sqrt{x}=\sqrt{x_1}$, $\sqrt{1-x}=\sqrt{1-x_1}$, $\sqrt{1-kx}=\sqrt{1-kx_1}$); so each of the four functions
\[
\vartheta(z,\omega),\quad\vartheta_1(z,\omega),\quad\vartheta_2(z,\omega),\quad\vartheta_3(z,\omega)
\]
will vanish always and only when the corresponding one of the four functions
\[
\vartheta(z_1,\omega_1),\quad\vartheta_1(z_1,\omega_1),\quad\vartheta_2(z_1,\omega_1),\quad\vartheta_3(z_1,\omega_1)
\]
vanishes. But the function $\vartheta_1(z,\omega)$ vanishes for all values $z=r+s\omega$, and only\Fn{This follows from the representation of $\vartheta_1(z,\omega)$ as an infinite product, or also from the theorem $\displaystyle\int d\log\vartheta_1(z,\omega)=2\pi i$, where the integration is taken over the boundary of an elementary parallelogram.} for these, where $r$, $s$ stand for arbitrary integers; so if we put
\[
\begin{array}{@{}l@{\quad}l@{\quad}l@{}}
z_1=1,&\text{then}&z=\dfrac{K_1}{K}\phantom{\omega_1}=\alpha+\beta\omega,\\[2.5ex]
z_1=\omega_1,&\text{then}&z=\dfrac{K_1}{K}\omega_1=\gamma+\delta\omega,
\end{array}
\]
\NFolio{M}{268}where $\alpha$, $\beta$, $\gamma$, $\delta$ stand for rational integers; and therefore
\[
\tag*{(1.)}\omega_1=\frac{\gamma+\delta\omega}{\alpha+\beta\omega},\quad(\alpha+\beta\omega)z_1=z.
\]
Conversely, if we put
\[
\begin{array}{@{}l@{\quad}l@{\quad}l@{}}
z=1,&\text{then}&z_1=\alpha_1+\beta_1\omega_1,\\[.6ex]
z=\omega,&\text{then}&z_1=\gamma_1+\delta_1\omega_1,
\end{array}
\]
where $\alpha_1$, $\beta_1$, $\gamma_1$, $\delta_1$ also stand for integers; and so we have
\begin{align*}
(\alpha+\beta\omega)\alpha_1+(\gamma+\delta\omega)\beta_1&=1,\\
(\alpha+\beta\omega)\gamma_1+(\gamma+\delta\omega)\delta_1&=\omega,
\end{align*}
from which, because $\omega$ is not real, we get
\begin{align*}
\alpha\alpha_1+\gamma\beta_1&=1,&\beta\alpha_1+\delta\beta_1&=0,\\
\alpha\gamma_1+\gamma\delta_1&=0,&\beta\gamma_1+\delta\delta_1&=1,
\end{align*}
so that
\[
(\alpha\delta-\beta\gamma)(\alpha_1\delta_1-\beta_1\gamma_1)=1,
\]
and therefore\Fn{This is only a special case of a general theorem from the theory of those systems of numbers that I have called \emph{finite modules}.}
\[
\alpha\delta-\beta\gamma=\alpha_1\delta_1-\beta_1\gamma_1=\pm1.
\]
But here, by (1.), only the upper sign may be taken, because the coefficient of $i$ has the same (positive) sign in both quantities $\omega$ and $\omega_1$; and so
\[
\tag*{(2.)}\alpha\delta-\beta\gamma=+1.
\]
Since, further, the values of $z_1$ for which $\vartheta(z_1,\omega_1)$ vanishes coincide with the values $r+(s+\frac12)\omega_1$, we have at the same time
\[
z=\frac{\omega}{2},\quad z_1=r+(s+\tfrac12)\omega_1;
\]
and so, by (1.),
\begin{gather*}
(\alpha+\beta\omega)r+(\gamma+\delta\omega)(s+\tfrac12)=\frac{\omega}{2},\\
\alpha r+\gamma(s+\tfrac12)=0,
\end{gather*}
that is,
\[
\tag*{(3.)}\gamma\equiv0\Mod{2}.
\]
In the same way it follows from the simultaneous vanishing of the functions $\vartheta_2(z,\omega)$, $\vartheta_2(z_1,\omega_1)$ for $z=\frac12$ that also
\[
\tag*{(4.)}\beta\equiv0\Mod{2},
\]
which completes the proof of the theorem in question.

\NFolio{M}{269}This proof obviously rests on the fact that the elliptic functions $\operatorname{sin\,am}(u,\varkappa)$, $\operatorname{cos\,am}(u,\varkappa)$, $\varDelta\operatorname{am}(u,\varkappa)$ are single-valued functions of $k=\varkappa^2$ as well. But the theorem itself soon tempted me to look into the connection between the quantities $\omega$, $k$, $K$ quite independently of the theory of the elliptic functions, and I was encouraged in this by a remark of \Name{Hermite}, who stresses at one place in his short survey of the theory of the elliptic functions that so far no other way leads to \Example{65}these modular functions than the one taken by the founders of the theory of the elliptic functions. I now take the liberty of setting out for you the main features of the theory I arrived at then; the application to the theory of the singular moduli, for the sake of which the whole investigation was undertaken, I may perhaps lay before you another time.

\ParTitle{1}{\OwnSec{1}Equivalent numbers.}

In what follows two numbers $\omega$, $\omega_1$ shall be called \Example{8}\emph{equivalent} if there are four (rational) integers $\alpha$, $\beta$, $\gamma$, $\delta$ that satisfy the two conditions
\[
\omega_1=\frac{\gamma+\delta\omega}{\alpha+\beta\omega},\quad\alpha\delta-\beta\gamma=1;
\]
the relation between $\omega$, $\omega_1$ expressed by this is obviously a mutual one, since at the same time the four numbers $\delta$, $-\beta$, $-\gamma$, $\alpha$ satisfy the conditions
\[
\omega=\frac{(-\gamma)+\alpha\omega_1}{\delta+(-\beta)\omega_1},\quad\delta\alpha-(-\beta)(-\gamma)=1.
\]
Now if $\omega_2$ is also equivalent to $\omega$, so that there are four integers $\alpha_1$, $\beta_1$, $\gamma_1$, $\delta_1$ that satisfy the conditions
\[
\omega=\frac{\gamma_1+\delta_1\omega_2}{\alpha_1+\beta_1\omega_2},\quad\alpha_1\delta_1-\beta_1\gamma_1=1,
\]
we put in the usual way
\[
\begin{pmatrix}\alpha,\,\beta\\\gamma,\,\delta\end{pmatrix}
\begin{pmatrix}\alpha_1,\,\beta_1\\\gamma_1,\,\delta_1\end{pmatrix}
=\begin{pmatrix}\alpha',\,\beta'\\\gamma',\,\delta'\end{pmatrix},
\]
that is,
\begin{align*}
\alpha'&=\alpha\alpha_1+\beta\gamma_1,&\beta'&=\alpha\beta_1+\beta\delta_1,\\
\gamma'&=\gamma\alpha_1+\delta\gamma_1,&\delta'&=\gamma\beta_1+\delta\delta_1;
\end{align*}
since these numbers $\alpha'$, $\beta'$, $\gamma'$, $\delta'$ satisfy the two conditions
\[
\omega_1=\frac{\gamma'+\delta'\omega_2}{\alpha'+\beta'\omega_2},\quad\alpha'\delta'-\beta'\gamma'=1,
\]
\NFolio{M}{270}it follows that any two numbers $\omega_1$, $\omega_2$ that are equivalent to one and the same number $\omega$ are also equivalent to each other. For this reason we can divide the whole domain of numbers into \emph{classes}, by putting any two numbers into the same class or into two different classes depending on whether they are equivalent or not. Every number $\omega$ can be regarded as the \emph{representative} of the class that consists of all the numbers equivalent to $\omega$.

If we call the real numbers $x$, $y$ the coordinates of the complex number $\omega=x+yi$ formed from them, $x$ the abscissa and $y$ the ordinate, then we easily find that the ordinates of any two equivalent numbers $\omega$, $\omega_1$ have the same sign, or both vanish. In what follows we shall consider the domain $S$ of those numbers $\omega$ whose ordinates are \emph{positive}, and besides these only the \emph{rational} real numbers; the latter obviously form a single class $R$, because they are all equivalent to the number $0$; it will turn out that this class $R$, which also contains the number $\infty$, is to be regarded as the complete \Example{10}\emph{boundary} of the domain $S$.

\ParTitle{2}{\OwnSec{2}Complete system of representatives.}

What we have to do now is to set up a \Example{76}complete system of representatives $\omega_0$ of all the classes of which the domain $S$ consists, in such a way that every number $\omega$ of this domain is equivalent to one, and in general to only one, of these representatives $\omega_0$. This is done by the following theorem, in which the sign $N(x+yi)$ stands for the norm $(x^2+y^2)$ of the complex number $x+yi$:

\emph{In every class of the domain $S$, $R$ included, there is one, and in general only one, representative $\omega_0$ that satisfies the three conditions}
\begin{gather*}
\tag*{(1.)}N(\omega_0-1)\geqq N(\omega_0),\\
\tag*{(2.)}N(\omega_0+1)\geqq N(\omega_0),\\
\tag*{(3.)}N(\omega_0)\geqq1.
\end{gather*}

The proof can be carried out by the same means by which it is proved in the theory of the binary quadratic forms of negative determinant that every such form is equivalent to one, and in general to only one, \emph{reduced} form. I will content myself here with settling the first part of the theorem by the following consideration. If \NFolio{M}{271}$\omega$ is a definite number of the domain $S$, then, because $\omega$ is not real, among all pairs of relatively prime numbers $\alpha$, $\beta$ there is at least one for which $N(\alpha+\beta\omega)$ becomes as small as possible; once $\alpha$, $\beta$ have been chosen in this way, we get all the solutions of the equation $\alpha\delta-\beta\gamma=1$ in integers $\gamma$, $\delta$ from a single solution $\gamma'$, $\delta'$ by putting $\gamma=\gamma'-m\alpha$, $\delta=\delta'-m\beta$ and letting $m$ run through all integers from $-\infty$ to $+\infty$; if we choose $m$ so that
\[
N\Bigl(\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\Bigr)=N\Bigl(\frac{\gamma'+\delta'\omega}{\alpha+\beta\omega}-m\Bigr)
\]
becomes as small as possible, then the number equivalent to $\omega$,
\[
\omega_0=\frac{\gamma+\delta\omega}{\alpha+\beta\omega},
\]
has the properties expressed in (1.), (2.), (3.). For from the definition of $\alpha$, $\beta$ it follows that $\omega_0$ satisfies the condition (3.), and likewise from the definition of $m$ that $\omega_0$ satisfies the conditions (1.)\ and (2.).

Geometrically, all these numbers $\omega_0$ together are represented by a piece of the half-plane $S$, which shall be called \Example{47}the principal region and denoted by $(\omega_0)$. It is bounded by three lines, which correspond to the signs of equality in the conditions (1.), (2.), (3.); if we put $\omega_0=x_0+y_0i$, these conditions take the following form:
\begin{gather*}
\tag*{(1.)}x_0\leqq\tfrac12,\\
\tag*{(2.)}x_0\geqq-\tfrac12,\\
\tag*{(3.)}x_0^2+y_0^2\geqq1;
\end{gather*}
so \Example{28}the region $(\omega_0)$ lies between the two straight lines that run parallel to the axis of ordinates at the distances $\pm\frac12$, and at the same time outside the semicircle described about the origin with the radius one. This region is obviously divided by the axis of ordinates into two symmetrical halves. The two parallels (2.)\ and (1.)\ intersect in the point $\infty$, the representative of the class $R$ of the rational numbers, and they cut the circle in the points
\[
\varrho=\frac{-1+i\sqrt3}{2}\quad\text{and}\quad-\varrho^2=1+\varrho=\frac{-1}{\varrho},
\]
while the axis of symmetry cuts the circle in the point
\[
i=\frac{-1}{i}.
\]

\NFolio{M}{272}Now if $\omega_0$ belongs to the boundary line (2.), that is, if $x_0=-\frac12$, then it is clear that the equivalent number $1+\omega_0$ belongs to the boundary line (1.), and these two points $\omega_0$, $1+\omega_0$ lie symmetrically on the two sides of the axis of ordinates. If, further, $\omega_0$ belongs to the circle (3.), then the same holds of the equivalent number $\dfrac{-1}{\omega_0}=-x_0+y_0i$, and these two points $\omega_0$, $\dfrac{-1}{\omega_0}$ also lie symmetrically on the two sides of the axis of ordinates. So any two symmetrical points of the boundary of $(\omega_0)$ are representatives of one and the same class. It could now also easily be shown that, apart from these cases, two different points or numbers of the region $(\omega_0)$ can never belong to the same class, whether they lie in the interior or on the boundary of $(\omega_0)$. For the sake of brevity I leave out this proof, which, as already remarked above, runs exactly like the proof of the theorem that two different reduced binary quadratic forms of negative determinant can be equivalent only in certain exceptional cases (cf.\ \Name{Dirichlet's} Theory of Numbers, second edition, \S~65); it will be enough to remark that, if $x$, $y$ stand for arbitrary variables, the binary quadratic form
\[
N(x+y\omega_0)=(1,x_0,x_0^2+y_0^2),
\]
whose determinant is $=-y_0^2$, is always a \emph{reduced} one, if this concept is carried over to forms with fractional or irrational real coefficients.

Now if $\alpha$, $\beta$, $\gamma$, $\delta$ are four definite integers that satisfy the condition $\alpha\delta-\beta\gamma=1$, and if we put
\[
\omega_0=\frac{\gamma+\delta\omega}{\alpha+\beta\omega},\quad\omega=\frac{-\gamma+\alpha\omega_0}{\delta-\beta\omega_0},
\]
then, as is easily seen, to the principal region $(\omega_0)$ there corresponds a region $(\omega)$ that is bounded by three arcs of circles, whose centers always lie on the axis of abscissas, and which can degenerate into straight lines; the vertices of the region $(\omega)$ that correspond to the vertices
\[
\varrho,\quad-\varrho^2,\quad\infty
\]
of the principal region are
\[
\frac{-\gamma+\alpha\varrho}{\delta-\beta\varrho},\quad\frac{-\gamma-\alpha\varrho^2}{\delta+\beta\varrho^2},\quad\frac{-\alpha}{\beta},
\]
the last of which belongs to the class $R$. Obviously the same region $(\omega)$ corresponds to the four numbers \NFolio{M}{273}$-\alpha$, $-\beta$, $-\gamma$, $-\delta$; but otherwise, as closer investigation shows, to two different systems of four numbers $\alpha$, $\beta$, $\gamma$, $\delta$ there always correspond two different regions $(\omega)$, which lie entirely outside each other and can have at most one boundary line, or even only one vertex, in common. The whole half-plane $S$ including $R$ consists of infinitely many such triangles $(\omega)$ bounded by arcs of circles, corresponding to the different systems or \Example{82}substitutions $\pm\alpha$, $\pm\beta$, $\pm\gamma$, $\pm\delta$, which crowd up to the axis of abscissas in infinite number and ever smaller.

But such a region $(\omega)$ never contains an \emph{irrational} real value, and in this sense I say that in our investigation the class $R$ of the \emph{rational} numbers forms the complete boundary of the domain $S$. If $r$ is a definite rational number, then there are infinitely many regions $(\omega)$ that have this value $r$ in common (cf.\ \Sec{m-4}{\S~4}, III.); the domain $G(r)$ consisting of all these regions is bounded by infinitely many of those arcs of circles that correspond to the line (3.). Now if $x$ is a constant real, but irrational value, and $y$ decreases from $+\infty$ to $0$, then $\omega=x+yi$ runs through infinitely many such domains $G(r)$, and the numbers $r$, whose denominators become larger and larger, come infinitely near to the value $x$. As long as $\omega$ belongs to one and the same domain $G(r)$, the equivalent number $\omega_0$ describes in the principal region arcs of circles that always lead to a definite one of the two lines (1.), (2.), jump from there to the symmetrical point, and can, by being shifted, be put together into a single circle; but in the end a last arc of this kind must lead to the line (3.); then $\omega$ enters the next domain $G(r')$, and now $\omega_0$ begins, from the symmetrical point of the line (3.), a new motion along arcs of circles in $(\omega_0)$, which corresponds to the passage of the variable $\omega$ through a finite number of regions of the domain $G(r')$ (cf.\ the end of \Sec{m-6}{\S~6}). The way the numbers $r$, $r'\,\ldots$ approach the value $x$ is not without interest, and I expect (perhaps wrongly) that a closer investigation of it will yet bring a useful result, at least for the case that $x$ is the root of a quadratic equation with rational coefficients.

\ParTitle{3}{\OwnSec{3}The valence.}

After these preparations I come to the fundamental theorem of my investigation, which reads as follows:

\NFolio{M}{274}\emph{There is a function $v$ of the variable $\omega$ in the domain $S$ and on its boundary $R$ that has one definite value for all equivalent values $\omega$, and in such a way that, conversely, to every value of the unrestricted complex variable $v$ there corresponds one definite class of equivalent values $\omega$.}

The proof follows from the principles of \Name{Riemann} (Art.~21 of the inaugural dissertation). Map one of the two symmetrical halves of the principal region $(\omega_0)$ onto one of the two halves into which the $v$-plane is divided by the axis of the \emph{real} $v$; three real constants remain arbitrary here, since for one interior point and one boundary point of the original the corresponding image points may be chosen as we like. Then continue the mapping through the axis of symmetry of the region $(\omega_0)$ into the other half, in such a way that to any two points $\omega_0$ that are symmetrical with respect to the axis there correspond two conjugate complex values $v$; in this way the whole region $(\omega_0)$ is mapped onto the whole $v$-plane so that to any two equivalent values $\omega_0$, that is, to any two symmetrical points of the boundary of $(\omega_0)$, there corresponds one and the same (real) value $v$; to any two non-equivalent values $\omega_0$ there correspond two different values $v$, and conversely to every value $v$ there corresponds a single value $\omega_0$, or else there correspond to it two equivalent values $\omega_0$, which belong to the boundary of $(\omega_0)$. So we can extend the mapping of $(\omega_0)$ to all the regions $(\omega)$ of the whole half-plane $S$ and its boundary $R$ in such a way that to any two equivalent values $\omega$ there corresponds one and the same value $v$, and it is clear that the function $v$ changes continuously when we pass from a region $(\omega)$ through its boundary to a neighboring region.

Now if $A$, $B$, $C$, $D$ are any real constants, then the function
\[
\frac{C+Dv}{A+Bv}
\]
has the same properties as $v$, and it too takes every real value once when $\omega_0$ runs through the whole boundary of one symmetrical half of the region $(\omega_0)$; the three constants at our disposal shall now be chosen so that
\[
\begin{array}{@{}c@{\quad}c@{\quad}l@{\quad}c@{\quad}c@{\quad}l@{}}
\text{to the}&\text{value}&\omega_0=\varrho&\text{the}&\text{value}&v=0,\\[.6ex]
\text{-}&\text{-}&\omega_0=i&\text{-}&\text{-}&v=1,\\[.6ex]
\text{-}&\text{-}&\omega_0=\infty&\text{-}&\text{-}&v=\infty
\end{array}
\]
\NFolio{M}{275}corresponds. The function $v$, which is completely determined by this, I will call the \Example{88}\emph{valence} of $\omega$ and denote by $\operatorname{val}(\omega)$. Accordingly, equivalent numbers $\omega$ are numbers of equal valence.

\ParTitle{4}{\OwnSec{4}Branch points.}

To get from this definition of the function $v$ to its analytic determination, let us first look at the inverse function; if $\omega$ is a branch of it, then every other branch is of the form
\[
\omega_1=\frac{\gamma+\delta\omega}{\alpha+\beta\omega},
\]
where $\alpha$, $\beta$, $\gamma$, $\delta$ stand for four integers that satisfy the condition $\alpha\delta-\beta\gamma=1$, and the question is whether two such branches, which are in general different, can be connected at \Example{94}a branch point $v$ for which $\omega=\omega_1=\tau$. For this it is necessary that $\tau$ be a root of the equation
\[
\beta\tau^2+(\alpha-\delta)\tau-\gamma=0,
\]
so that
\[
(2\beta\tau+\alpha-\delta)^2=(\alpha+\delta)^2-4,
\]
and since $\tau$ is either rational or has a positive ordinate, only the following three cases are possible.

\CaseHead{(I.)}{\alpha+\delta=0.}

Since $\alpha^2+1=(\alpha+i)(\alpha-i)=-\beta\gamma$, and since $\beta$ may be assumed positive, it follows easily from \Name{Gauss's} theory of the complex integers that we can put
\begin{align*}
-\alpha+i&=(\alpha'-\beta'i)(\gamma'+\delta'i);&\gamma&=-(\gamma'+\delta'i)(\gamma'-\delta'i),\\
\beta&=(\alpha'+\beta'i)(\alpha'-\beta'i);&\alpha+i&=-(\alpha'+\beta'i)(\gamma'-\delta'i),
\end{align*}
where $\alpha'$, $\beta'$, $\gamma'$, $\delta'$ stand for four rational integers, which must obviously satisfy the condition $\alpha'\delta'-\beta'\gamma'=1$; the complex integers $\alpha'+\beta'i$, $\gamma'+\delta'i$ are relatively prime, and we get
\[
\tau=\frac{-\alpha+i}{\beta}=\frac{\gamma}{\alpha+i}=\frac{\gamma'+\delta'i}{\alpha'+\beta'i},
\]
that is, $\tau$ is equivalent to $i$, and so $v=1$. Now if we take for example $\tau=i$, then
\[
\alpha=0,\quad\beta=1,\quad\gamma=-1,\quad\delta=0,
\]
and the two branches in question are
\[
\omega_0\quad\text{and}\quad\frac{-1}{\omega_0}.
\]

\NFolio{M}{276}These are in fact connected at the place $v=1$, $\omega=i$; for if $v$, starting from values with positive ordinate, makes a \Example{87}positive circuit about $v=1$, and so crosses the axis of the real $v$ first between $0$ and $1$, and afterwards between $1$ and $+\infty$, then $\omega_0$ passes from the half of the principal region $(\omega_0)$ in which the abscissas are negative, through the arc (3.)\ between $\varrho$ and $i$, first into the half of the region $\Bigl(\dfrac{-1}{\omega_0}\Bigr)$ in which the abscissas are negative, and then through the axis of ordinates into the other half of the same region $\Bigl(\dfrac{-1}{\omega_0}\Bigr)$, in which the abscissas are positive. From this it follows that $(1-v)$ becomes infinitely small like $(\omega-i)^2$, and so in this branch point the product
\[
(1-v)^{-\frac12}\frac{dv}{d\omega}
\]
remains finite and different from $0$. The same holds for any two branches
\[
\omega=\frac{\gamma'+\delta'\omega_0}{\alpha'+\beta'\omega_0}\quad\text{and}\quad\omega_1=\frac{-\delta'+\gamma'\omega_0}{-\beta'+\alpha'\omega_0},
\]
that for $v=1$ come together in any value
\[
\tau=\frac{\gamma'+\delta'i}{\alpha'+\beta'i}
\]
equivalent to $i$, and between which there is the relation
\[
\omega_1=\frac{\gamma-\alpha\omega}{\alpha+\beta\omega}=\frac{-(\gamma'^2+\delta'^2)+(\alpha'\gamma'+\beta'\delta')\omega}{-(\alpha'\gamma'+\beta'\delta')+(\alpha'^2+\beta'^2)\omega}.
\]

\CaseHead{(II.)}{\alpha+\delta=\pm1.}

If for brevity we put
\[
\varepsilon=\frac{1-\alpha+\delta}{2},
\]
then, depending on whether the upper or the lower sign holds,
\[
\varepsilon=1-\alpha=\delta\quad\text{or}\quad\varepsilon=-\alpha=1+\delta,
\]
so that in both cases
\[
(\varepsilon+\alpha-1)(\varepsilon+\alpha)=0,
\]
therefore
\[
\alpha\delta=\alpha(2\varepsilon+\alpha-1)=\varepsilon-\varepsilon^2;
\]
and so
\[
-\beta\gamma=\varepsilon^2-\varepsilon+1=(\varepsilon+\varrho)(\varepsilon+\varrho^2),
\]
\NFolio{M}{277}and since $\beta$ may be assumed positive, it follows from this, by the theory of the complex integers formed from $\varrho$, that we can put
\begin{align*}
\varepsilon+\varrho&=(\alpha'+\beta'\varrho^2)(\gamma'+\delta'\varrho);&\gamma&=-(\gamma'+\delta'\varrho)(\gamma'+\delta'\varrho^2),\\
\beta&=(\alpha'+\beta'\varrho)(\alpha'+\beta'\varrho^2);&\varepsilon+\varrho^2&=\phantom{-}(\alpha'+\beta'\varrho)(\gamma'+\delta'\varrho^2),
\end{align*}
where $\alpha'$, $\beta'$, $\gamma'$, $\delta'$ stand for four rational integers, which must obviously satisfy the condition $\alpha'\delta'-\beta'\gamma'=1$; the complex integers $\alpha'+\beta'\varrho$, $\gamma'+\delta'\varrho$ are relatively prime, and we get
\[
\tau=\frac{\varepsilon+\varrho}{\beta}=\frac{-\gamma}{\varepsilon+\varrho^2}=\frac{\gamma'+\delta'\varrho}{\alpha'+\beta'\varrho},
\]
that is, $\tau$ is equivalent to $\varrho$, and so $v=0$. Now if we take for example $\tau=\varrho$, then $\varepsilon=0$, $\beta=1$, and so either
\[
\alpha=1,\quad\beta=1,\quad\gamma=-1,\quad\delta=0,
\]
or
\[
\alpha=0,\quad\beta=1,\quad\gamma=-1,\quad\delta=-1,
\]
and in fact, when $v$, starting from a value with positive ordinate, makes a positive circuit about $v=0$, then of the three branches
\[
\omega_0,\quad\frac{-1-\omega_0}{\omega_0},\quad\frac{-1}{1+\omega_0}
\]
the first passes into the second, the second into the third, and the third back into the first. (If $v$ makes the same circuit starting from a value with negative ordinate, then the three branches
\[
\frac{-1}{\omega_0},\quad-1+\omega_0,\quad\frac{-\omega_0}{-1+\omega_0},
\]
which also have the vertex $\varrho$ in common, pass cyclically into one another.) From this it follows that in this branch point the product
\[
v^{-\frac23}\frac{dv}{d\omega}
\]
remains finite and different from zero. It is similar for all the other values $\tau$ equivalent to $\varrho$.

\CaseHead{(III.)}{(\alpha+\delta)^2=4.}

In this case, and only in this case, $\tau$ becomes rational, that is, a representative of the boundary $R$, and so $v=\infty$. If we put (as we may) $\alpha+\delta=+2$, and
\[
\tau=\frac{1-\alpha}{\beta}=\frac{-\gamma}{1-\alpha}=\frac{m}{n},
\]
\NFolio{M}{278}where $m$, $n$ are relatively prime, then we get
\[
\alpha=1+gmn,\quad\beta=-gn^2,\quad\gamma=+gm^2,\quad\delta=1-gmn,
\]
where $g$ stands for an \emph{arbitrary} integer. If we take for example $m=1$, $n=0$, so that $\tau=\infty$, then we easily see that each of the infinitely many branches $(g+\omega_0)$ passes, by a positive circuit of $v$ about $v=\infty$, into the next branch $(g+1+\omega_0)$. So for infinitely large values of $\omega$ the infinitely small quantity
\[
q^2=1^\omega
\]
is an \Example{21}unbranched function of $v$, and since conversely $v$ is everywhere a single-valued function of $1^\omega$, it follows that for $\omega=\infty$ the product
\[
v1^\omega
\]
remains finite and different from zero, and at the same time
\[
v^{-1}\frac{dv}{d\omega}=\frac{d\log v}{d\omega}=-2\pi i.
\]
From this we can easily derive the behavior of $v$ for all the other rational values $\omega=\dfrac{m}{n}$.

\ParTitle{5}{\OwnSec{5}Differential equations.}

If $u$, $v$ stand for any two variables that depend on each other, we will for brevity put the differential expression of the third order
\[
\tag*{(1.)}\frac{-4}{\sqrt{\dfrac{dv}{du}}}\,\frac{d}{dv}\,\frac{d}{dv}\sqrt{\frac{dv}{du}}=[v,u];
\]
we easily find that it has the two properties
\begin{gather*}
\tag*{(2.)}[u,v]=-[v,u]\Bigl(\frac{dv}{du}\Bigr)^2,\\
\tag*{(3.)}[v,u]\,dv^2+[w,v]\,dw^2+[u,w]\,du^2=0,
\end{gather*}
where $w$ also stands for any function of $u$, and so also of $v$. If, further, $u$, $w$ are \Example{14}\emph{collinear} variables, by which we mean that
\[
\tag*{(4.)}w=\frac{C+Du}{A+Bu},
\]
where $A$, $B$, $C$, $D$ stand for constants, then
\[
\tag*{(5.)}[u,w]=[w,u]=0,
\]
\NFolio{M}{279}and so, whatever $v$ may be,
\[
\tag*{(6.)}[v,u]=[v,w];
\]
and conversely, if $[u,w]=0$, then $u$, $w$ are collinear, that is, the equation (4.)\ is the general integral of the differential equation (5.).

We apply these general theorems to the following example. Let again $v=\operatorname{val}(\omega)$; then
\[
[v,\omega]=f(\omega)
\]
is obviously a single-valued function of $\omega$, since it is formed in a rational way from the derivatives of the first, second and third order of $v$ with respect to $\omega$; we will now prove that it is also a single-valued function of $v$. For if we put $v_1=\operatorname{val}(\omega_1)$, where $\omega_1$ stands for a new variable, then $f(\omega_1)=[v_1,\omega_1]$; and if $\omega_1$ is connected with $\omega$ by the equation
\[
\omega_1=\frac{\gamma+\delta\omega}{\alpha+\beta\omega},
\]
where $\alpha$, $\beta$, $\gamma$, $\delta$ stand for integers that satisfy the condition $\alpha\delta-\beta\gamma=1$, then $v_1=v$, and so $f(\omega_1)=[v,\omega_1]$; since moreover $\omega$, $\omega_1$ are collinear, it follows from (6.)\ that $[v,\omega]=[v,\omega_1]$, and so $f(\omega)=f(\omega_1)$; therefore only a single value $f(\omega)$ corresponds to every value $v$. So we can put
\[
\tag*{(7.)}[v,\omega]=F(v),
\]
where $F(v)$ stands for a single-valued function of $v$. From the way it is formed it is clear that it remains finite for all values $v$ except $1$, $0$, $\infty$; and since for these values of $v$, to which we may let the values $i$, $\varrho$, $\infty$ of $\omega$ correspond, the product
\[
(1-v)^{-\frac12}\frac{dv}{d\omega},\quad v^{-\frac23}\frac{dv}{d\omega},\quad v^{-1}\frac{dv}{d\omega}
\]
respectively remains finite and different from zero, it follows that correspondingly
\[
(1-v)^2F(v)=\tfrac34,\quad v^2F(v)=\tfrac89,\quad v^2F(v)=1;
\]
so the single-valued function $v^2(1-v)^2F(v)$ remains finite for all finite values of $v$ and becomes infinitely large of the second order for $v=\infty$, and it is therefore \Example{31}a polynomial of the second degree, whose coefficients come directly from the three preceding equations; in this way we find \NFolio{M}{280}
\[
\tag*{(8.)}\left\{\begin{aligned}
F(v)&=\frac{36v^2-41v+32}{36v^2(1-v)^2}\\
&=\frac{8}{9v^2}+\frac{23}{36v}+\frac{3}{4(1-v)^2}+\frac{23}{36(1-v)}.
\end{aligned}\right.
\]

So the function $v=\operatorname{val}(\omega)$ is a solution $v'$ of the differential equation of the third order
\[
\tag*{(9.)}[v',\omega]=F(v');
\]
to find its general integral $v'$, we put $v'=\operatorname{val}(\omega')$, where $\omega'$ stands for a new variable; then $[v',\omega']=F(v')$, and so $[v',\omega']=[v',\omega]$, from which, taking (2.)\ and (3.)\ into account, it follows that $[\omega,\omega']=0$, and so
\[
\tag*{(10.)}\omega'=\frac{C+D\omega}{A+B\omega},\quad v'=\operatorname{val}\Bigl(\frac{C+D\omega}{A+B\omega}\Bigr),
\]
where $A$, $B$, $C$, $D$ stand for arbitrary constants. At the same time it follows from (3.)\ that the system of the two equations
\[
\tag*{(11.)}v=\operatorname{val}(\omega),\quad v'=\operatorname{val}\Bigl(\frac{C+D\omega}{A+B\omega}\Bigr)
\]
forms the general integral of the differential equation of the third order
\[
\tag*{(12.)}[v,v']\,dv^2=F(v)\,dv^2-F(v')\,dv'^2
\]
(cf.\ Fund.\ nova \S\S~32, 33).

\ParTitle{6}{\OwnSec{6}The elliptic modular functions.}

From the way the expression $[v,\omega]$ is formed it is clear that $\sqrt{\dfrac{dv}{d\omega}}$ satisfies a linear differential equation of the second order with respect to $v$; but it is obviously more useful to introduce the quantity
\[
\tag*{(1.)}w=\text{const.}\,v^{-\frac13}(1-v)^{-\frac14}\Bigl(\frac{dv}{d\omega}\Bigr)^{\frac12},
\]
which for all values of $\omega$ within $S$ remains finite and different from zero, while on the boundary $R$ it always becomes infinitely small; so $\log w$ and every power of $w$, as soon as its value is given at one place of the simply connected domain $S$, is a completely determined function of $\omega$, single-valued throughout. From the above differential equation of the third order (7.)\ in \Sec{m-5}{\S~5} it now follows that $w$ satisfies the \Example{49}hypergeometric differential equation
\[
\tag*{(2.)}v(1-v)\frac{d^2w}{dv^2}+(\tfrac23-\tfrac76v)\frac{dw}{dv}-\tfrac{1}{144}w=0,
\]
\NFolio{M}{281}whose general integral $(\text{const.}+\text{const.}\,\omega)w$ is contained in the form
\[
\text{const.}\,F(\tfrac1{12},\tfrac1{12},\tfrac23,v)+\text{const.}\,F(\tfrac1{12},\tfrac1{12},\tfrac12,1-v),
\]
where $F$ stands for the series of \Name{Gauss}. We could also have got the same thing by investigating the quantity $w$ directly as a $P$-function of \Name{Riemann}, and, as my friend \Name{Heinrich Weber} in Königsberg told me a year ago, we could reach the goal more simply still by the considerations that form the subject of the paper XXV in \Name{Riemann's} works. Finally, I remark that the mapping problem treated in \Sec{m-3}{\S~3} can also be settled by the investigations of \Name{Weierstrass} and \Name{Schwarz}.

Now the square root of the quantity $w$ is of special interest, and I will denote it by
\[
\tag*{(3.)}\eta(\omega)=\text{const.}\,v^{-\frac16}(1-v)^{-\frac18}\Bigl(\frac{dv}{d\omega}\Bigr)^{\frac14};
\]
it is, as already remarked, a single-valued function of $\omega$, which remains finite and different from zero for all values of $\omega$ within $S$; for $\omega=\infty$ it becomes infinitely small like $v^{-\frac1{24}}$, and so like $1^{\frac{\omega}{24}}$; I choose the constant so that for $\omega=\infty$ we have
\[
\tag*{(4.)}1^{-\frac{\omega}{24}}\eta(\omega)=1,
\]
and by this $\eta(\omega)$ is completely determined for the whole domain $S$. If $\alpha$, $\beta$, $\gamma$, $\delta$ again stand for four integers that satisfy the condition $\alpha\delta-\beta\gamma=1$, then from
\[
\operatorname{val}\Bigl(\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\Bigr)=\operatorname{val}(\omega)
\]
there follows the property
\[
\tag*{(5.)}\eta\Bigl(\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\Bigr)=c(\alpha+\beta\omega)^{\frac12}\eta(\omega),
\]
where $c^{24}=1$; in particular we easily get
\[
\tag*{(6.)}\eta(1+\omega)=1^{\frac1{24}}\eta(\omega);\quad\eta\Bigl(\frac{-1}{\omega}\Bigr)=1^{-\frac18}\omega^{\frac12}\eta(\omega),
\]
where $\omega^{\frac12}=1^{\frac18}$ when $\omega=1^{\frac14}=i$. The function is completely determined by these properties; for if $f(\omega)$ has the same properties, then by (6.)\ the quotient $f(\omega):\eta(\omega)$ is a single-valued function of $v=\operatorname{val}(\omega)$, which remains finite for all finite values of $v$ \NFolio{M}{282}and by (4.)\ takes the value one for $v=\infty$, and is therefore constant, $=1$.

Now to establish the connection between this function $\eta(\omega)$ and the modulus of the elliptic integrals, or its square $k$, I consider the functions that correspond to the transformation of the second order,
\[
\tag*{(7.)}\eta_1(\omega)=\eta(2\omega);\quad\eta_2(\omega)=\eta\Bigl(\frac{\omega}{2}\Bigr);\quad\eta_3(\omega)=\eta\Bigl(\frac{1+\omega}{2}\Bigr),
\]
which have the following properties. From (6.)\ it follows that
\begin{align*}
\eta_1(1+\omega)&=1^{\frac1{12}}\eta_1(\omega);&\eta_1\Bigl(\frac{-1}{\omega}\Bigr)&=1^{-\frac18}\Bigl(\frac{\omega}{2}\Bigr)^{\frac12}\eta_2(\omega),\\
\eta_2(1+\omega)&=\eta_3(\omega);&\eta_2\Bigl(\frac{-1}{\omega}\Bigr)&=1^{-\frac18}(2\omega)^{\frac12}\eta_1(\omega),\\
\eta_3(1+\omega)&=1^{\frac1{24}}\eta_2(\omega);&\eta_3\Bigl(\frac{-1}{\omega}\Bigr)&=1^{-\frac18}\omega^{\frac12}\eta_3(\omega),
\end{align*}
and for $\omega=\infty$ it follows from (4.)\ that
\[
1^{-\frac{\omega}{12}}\eta_1(\omega)=1;\quad1^{-\frac{\omega}{48}}\eta_2(\omega)=1;\quad1^{-\frac{\omega}{48}}\eta_3(\omega)=1^{\frac1{48}}.
\]
From this it follows that the function
\[
f(\omega)=\frac{\eta_1(\omega)\eta_2(\omega)\eta_3(\omega)}{\eta(\omega)^3}
\]
has the properties
\[
f(1+\omega)=f(\omega),\quad f\Bigl(\frac{-1}{\omega}\Bigr)=f(\omega)
\]
and is therefore a single-valued function of $v=\operatorname{val}(\omega)$, because all the substitutions $\Bigl(\begin{smallmatrix}\alpha,\,\beta\\\gamma,\,\delta\end{smallmatrix}\Bigr)$ can be composed from the two substitutions $\Bigl(\begin{smallmatrix}1,\,0\\1,\,1\end{smallmatrix}\Bigr)$ and $\Bigl(\begin{smallmatrix}\phantom{-}0,\,1\\-1,\,0\end{smallmatrix}\Bigr)$; by its definition it remains finite for all finite values $v$ and becomes $=1^{\frac1{48}}$ for $\omega=\infty$, $v=\infty$; so it is a constant. Therefore
\[
\tag*{(8.)}\eta_1(\omega)\eta_2(\omega)\eta_3(\omega)=1^{\frac1{48}}\eta(\omega)^3,
\]
and a similar theorem holds for transformations of any order. In the same way we find that the function
\[
f_1(\omega)=\frac{2^4\eta_1(\omega)^8+\eta_2(\omega)^8+1^{\frac13}\eta_3(\omega)^8}{\eta(\omega)^8}
\]
has the properties
\[
f_1(1+\omega)=1^{\frac13}f_1(\omega),\quad f_1\Bigl(\frac{-1}{\omega}\Bigr)=f_1(\omega),
\]
\NFolio{M}{283}from which it follows that $f_1(\omega)^3$ is a single-valued function of $v=\operatorname{val}(\omega)$ that is finite for every finite value of $v$; for $\omega=\infty$, $v=\infty$, further, we have $f_1(\omega)1^{\frac{\omega}{6}}=0$, and so also $f_1(\omega)^3v^{-\frac12}=0$; so $f_1(\omega)^3$ cannot even become infinitely large of the order $v^{\frac12}$, and therefore $f_1(\omega)^3$, and so also $f_1(\omega)$, is a constant, and this constant is $=0$, as follows from $f_1(1+\omega)=1^{\frac13}f_1(\omega)$. Therefore
\[
\tag*{(9.)}2^4\eta_1(\omega)^8+\eta_2(\omega)^8+1^{\frac13}\eta_3(\omega)^8=0.
\]

If we now introduce the following notations (which agree with those of \Name{Hermite})
\[
\tag*{(10.)}\left\{\begin{aligned}
\varphi(\omega)&=1^{\frac1{48}}\sqrt2\cdot\frac{\eta_1(\omega)}{\eta_3(\omega)}=\sqrt[4]{\varkappa}=\sqrt[8]{k},\\
\psi(\omega)&=1^{\frac1{48}}\frac{\eta_2(\omega)}{\eta_3(\omega)}=\sqrt[4]{\varkappa'}=\varphi\Bigl(\frac{-1}{\omega}\Bigr),\\
\chi(\omega)&=1^{\frac1{48}}\sqrt[6]2\cdot\frac{\eta(\omega)}{\eta_3(\omega)},
\end{aligned}\right.
\]
then it follows from (9.)\ that
\[
\tag*{(11.)}\varphi(\omega)^8+\psi(\omega)^8=1,\quad\varkappa^2+\varkappa'^2=1
\]
and from (8.)\ that
\[
\tag*{(12.)}\varphi(\omega)\psi(\omega)=\chi(\omega)^3;
\]
besides, we can define the quantities $K$, $K'$ by the equations
\[
\tag*{(13.)}\sqrt{\frac{2K}{\pi}}=1^{-\frac1{24}}\frac{\eta_3(\omega)^2}{\eta(\omega)},\quad K'i=K\omega.
\]

For the function $k=\varkappa^2=\varphi(\omega)^8$ we now get from the above the properties
\begin{gather*}
\tag*{(14.)}\varphi(1+\omega)^8=-2^4\frac{\eta_1(\omega)^8}{\eta_2(\omega)^8}=\frac{k}{k-1},\\
\tag*{(15.)}\varphi\Bigl(\frac{-1}{\omega}\Bigr)^8=1^{\frac16}\frac{\eta_2(\omega)^8}{\eta_3(\omega)^8}=\varkappa'^2=1-k,
\end{gather*}
and moreover
\[
\tag*{(16.)}k1^{-\frac{\omega}{2}}=2^4\quad\text{for}\quad\omega=\infty.
\]
From this it follows that the function
\[
f_2(\omega)=\frac{(k+\varrho)^3(k+\varrho^2)^3}{k^2(1-k)^2}
\]
\NFolio{M}{284}has the properties
\[
f_2(1+\omega)=f_2(\omega),\quad f_2\Bigl(\frac{-1}{\omega}\Bigr)=f_2(\omega),
\]
and is therefore a single-valued function of $v=\operatorname{val}(\omega)$; it can become infinite only when $k=0$, $1$, $\infty$; but since $k$ and $(1-k)$ are quotients of $\eta$-functions, this can happen only when $v=\infty$, and so for example for $\omega=\infty$; but in this case, by (16.), $k$ becomes infinitely small like $1^{\frac{\omega}{2}}$, and so like $v^{-\frac12}$, and therefore $f_2(\omega)$ becomes infinitely large like $v$; so $f_2(\omega)$ is a polynomial of the first degree in $v$, that is,
\[
\frac{(k+\varrho)^3(k+\varrho^2)^3}{k^2(1-k)^2}=av+b.
\]
To determine the constant $b$, we put $\omega=\varrho$, so that $v=0$; since now
\[
\eta_3(\varrho)=\eta\Bigl(\frac{1+\varrho}{2}\Bigr)=\eta\Bigl(\frac{-1}{2\varrho}\Bigr),
\]
and therefore
\[
\eta_3(\varrho)^8=\eta\Bigl(\frac{-1}{2\varrho}\Bigr)^8=(2\varrho)^4\eta(2\varrho)^8=(2\varrho)^4\eta_1(\varrho)^8,
\]
we get for $k$ the value
\[
\tag*{(17.)}\varphi(\varrho)^8=1^{\frac16}2^4\frac{\eta_1(\varrho)^8}{\eta_3(\varrho)^8}=-\varrho,
\]
and so $b=0$. To determine $a$, we put $\omega=i$, so that $v=1$; then we get for $k$ the value
\[
\tag*{(18.)}\varphi(i)^8=\varphi\Bigl(\frac{-1}{i}\Bigr)^8=1-\varphi(i)^8=\tfrac12,
\]
from which it follows that $a=\frac{27}{4}$. In this way we obtain the result
\[
\tag*{(19.)}v=\operatorname{val}(\omega)=\tfrac{4}{27}\frac{(k+\varrho)^3(k+\varrho^2)^3}{k^2(1-k)^2}.
\]
In this form the function $v$ appears in several places of \Name{Hermite's} celebrated paper on the theory of the \Example{64}modular equations; I remark at the same time that \Name{Gauss} too (Werke III, p.~386) intended to introduce such a function.

In a similar way to what was done above for $\eta(\omega)$ we can prove that the function $k=\varphi(\omega)^8$ is completely determined by the properties stated; the principles on which the proof that the function $v$ exists was based lead just as easily \NFolio{M}{285}to the \emph{direct} determination of the function $k$ as well; to be fully spread out in the domain $S$, this function requires, as we see by combining (14.)\ and (15.), six whole or twelve half regions $(\omega)$, and the latter can be chosen so that they lie symmetrically on the two sides of the purely imaginary $\omega$. In this way we get the differential equation of the third order
\[
\tag*{(20.)}[k,\omega]=\frac{(k+\varrho)(k+\varrho^2)}{k^2(1-k)^2},
\]
and just as we arrived above at a linear differential equation of the second order for $w=\text{const.}\,\eta(\omega)^2$, so here, if we put
\[
\tag*{(21.)}\frac{dk}{d\omega}=\frac{-4}{\pi i}k(1-k)K^2,
\]
we get the well-known linear differential equation
\[
\tag*{(22.)}\frac{d}{dk}\Bigl(k(1-k)\frac{dK}{dk}\Bigr)=\tfrac14K,
\]
which forms the starting point of the paper of \Name{Fuchs}. Of course we would also find the same results from the connection between $k$ and $v$ that is expressed in (19.).

Since $k$ is completely determined as a function of $\omega$ by the above properties, and since the function that occurs in the theory of the elliptic functions or $\vartheta$-functions,
\[
\frac{\vartheta_2(0,\omega)^4}{\vartheta_3(0,\omega)^4}
\]
really has the same properties, it follows easily from this identity of the two functions that
\[
\tag*{(23.)}\left\{\begin{aligned}
\vartheta(0,\omega)&=\frac{\eta_2(\omega)^2}{\eta(\omega)};&\vartheta_1'(0,\omega)&=2\pi\eta(\omega)^3,\\
\vartheta_2(0,\omega)&=2\frac{\eta_1(\omega)^2}{\eta(\omega)};&\vartheta_3(0,\omega)&=1^{-\frac1{24}}\frac{\eta_3(\omega)^2}{\eta(\omega)},
\end{aligned}\right.
\]
and therefore
\[
\tag*{(24.)}\eta(\omega)=1^{\frac{\omega}{24}}\prod(1-1^{\omega\nu})=q^{\frac1{12}}\prod(1-q^{2\nu}),
\]
where $\nu$ runs through all positive integers, and where we have put
\[
\tag*{(25.)}q=1^{\frac{\omega}{2}}.
\]
But so far I have not succeeded in deriving this \emph{representation} of \NFolio{M}{286}$\eta(\omega)$ as an explicit function of $\omega$ from its above definition alone, that is, without the help of the theory of the $\vartheta$-functions.

My close study of this function $\eta(\omega)$, to which I had first been led by the investigation of the number of ideal classes in cubic fields, was later of great use to me when I was preparing the second fragment XXVII from the papers \Name{Riemann} left behind. The numbers $(m,n)$, to which I was led by studying it, have in fact very interesting properties; for example, if $n$ is a positive odd number, and $m$ relatively prime to $n$, then
\[
\Bigl(\frac{m}{n}\Bigr)\equiv\frac{n+1}{2}-(m,n)\Mod{4},
\]
where $\Bigl(\dfrac{m}{n}\Bigr)$ stands for the symbol of \Name{Legendre} and \Name{Jacobi} from the theory of quadratic residues; if $m$ too is positive and odd, then with the help of the theorem
\[
2m(m,n)+2n(n,m)=1+m^2+n^2-3mn,
\]
we get from this at once the generalized \Example{73}law of reciprocity in the form
\[
\Bigl(\frac{m}{n}\Bigr)+\Bigl(\frac{n}{m}\Bigr)\equiv2\Bigl(1+\frac{m-1}{2}\cdot\frac{n-1}{2}\Bigr)\Mod{4}.
\]

I take the liberty here of drawing attention to a place in the paper of \Name{Fuchs} where, it seems to me, an error has crept in. If $m$, $n$ are relatively prime, and if $\omega=x+yi$ approaches the rational value $\dfrac mn$ in such a way that $x$ remains constant $=\dfrac mn$, and $y$ becomes infinitely small through positive values, then $k$, as follows from the fragment of \Name{Riemann} or also from the above theory, approaches the value
\[
\begin{array}{@{}l@{\quad}c@{\quad}l@{\quad}l@{\quad}c@{}}
k=\infty,&\text{if}&m\equiv1,&n\equiv1&(\text{mod }2),\\[.6ex]
k=1,&\text{-}&m\equiv0,&n\equiv1&\text{-}\\[.6ex]
k=0,&\text{-}&m\equiv1,&n\equiv0&\text{-}
\end{array}
\]
But if $\omega=x+yi$ approaches an \emph{irrational} real value $x$ in the same way, then it follows from the above theory (cf.\ the end of \Sec{m-2}{\S~2}) that $k$ approaches \emph{no} definite value, but goes on fluctuating without end. This contradicts Theorem II on page 27 of that paper, where it is asserted that the quantity $u$ ($=k^{-1}$ in my notation) must always approach one of the two values zero or one, and it seems to me that \NFolio{M}{287}the proof of this assertion is open to justified doubts, especially in the part that follows the words “ou n'y parvînt pas” [or did not reach it] (p.~26). But this difference is of no essential importance for the main subject of the very interesting paper.

\ParTitle{7}{\OwnSec{7}Transformation.}

In conclusion I will also establish the theory of the algebraic equations between valences that correspond to the modular equations in the theory of the transformation of the elliptic functions or $\vartheta$-functions. Let again $v=\operatorname{val}(\omega)$, and
\[
v_n=\operatorname{val}\Bigl(\frac{C+D\omega}{A+B\omega}\Bigr),
\]
where $A$, $B$, $C$, $D$ stand for any four \emph{integers} without common divisor and of positive determinant
\[
AD-BC=n.
\]
The number of all possible functions $v_n$ of this kind that correspond to a given positive integer $n$ is finite and easy to determine. For when $A$, $B$, $C$, $D$ are given, let $\partial$ be the greatest positive common divisor of the two numbers
\[
B=\partial\beta,\quad D=\partial\delta;
\]
then
\[
n=a\partial,\quad\text{where}\quad a=A\delta-C\beta;
\]
now, since $\beta$, $\delta$ are relatively prime, we can always determine the two integers $\alpha$, $\gamma$, and in only one way, so that $\alpha\delta-\beta\gamma=1$, and so that at the same time the number
\[
c=C\alpha-A\gamma
\]
satisfies the condition
\[
0\leqq c<a;
\]
then
\[
\begin{pmatrix}A,\,B\\C,\,D\end{pmatrix}
=\begin{pmatrix}\alpha,\,\beta\\\gamma,\,\delta\end{pmatrix}
\begin{pmatrix}a,\,0\\c,\,\partial\end{pmatrix},
\]
and so
\[
v_n=\operatorname{val}\Bigl(\frac{C+D\omega}{A+B\omega}\Bigr)=\operatorname{val}\Bigl(\frac{c+\partial\omega}{a}\Bigr),
\]
and since $A$, $B$, $C$, $D$ have no common divisor, the same holds of the three numbers $a$, $c$, $\partial$. So to get all possible functions $v_n$ for a given \NFolio{M}{288}number $n$, we need only let $a$ run through all positive divisors of $n$; for each such divisor $a$, $\partial$ is determined by the equation $a\partial=n$; now if $e$ is the greatest common divisor of $a$ and $\partial$, and if $\varphi(e)$ stands for how many of the numbers $0$, $1$, $2$, $\ldots$ $(e-1)$ are relatively prime to $e$, then the number $c$ may run through all those $\dfrac ae\varphi(e)$ numbers that are relatively prime to $e$ and at the same time satisfy the condition $0\leqq c<a$. It can also easily be shown that to any two different systems of three such numbers $a$, $c$, $\partial$ there also correspond two non-identical functions
\[
v_n=\operatorname{val}\Bigl(\frac{c+\partial\omega}{a}\Bigr),
\]
and so the number of all really different functions $v_n$ is equal to
\[
\sum\frac ae\varphi(e)=\psi(n),
\]
where $a$ runs through all divisors of $n$, and $e$ has each time the meaning stated above. From this form there follows at once, when $n$, $n'$ are relatively prime, the theorem
\[
\psi(nn')=\psi(n)\psi(n');
\]
the case of a power of a prime number is easily settled, and from this we get in general
\[
\psi(n)=n\prod\Bigl(1+\frac1p\Bigr),
\]
where $p$ runs through all the different prime numbers that divide $n$.

If for brevity we put $\psi(n)=\nu$, and denote by
\[
f_1(\omega),\quad f_2(\omega),\quad\ldots\quad f_\nu(\omega)
\]
all the different functions $v_n$ contained in the form
\[
\operatorname{val}\Bigl(\frac{C+D\omega}{A+B\omega}\Bigr),
\]
then, if $\alpha$, $\beta$, $\gamma$, $\delta$ stand for four definite integers that satisfy the condition $\alpha\delta-\beta\gamma=1$, the $\nu$ functions
\[
f_1\Bigl(\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\Bigr),\quad f_2\Bigl(\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\Bigr),\quad\ldots\quad f_\nu\Bigl(\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\Bigr)
\]
\NFolio{M}{289}are also different from one another; since, further, every system of four integers $A$, $B$, $C$, $D$ without common divisor that satisfies the condition $AD-BC=n$ gives, by the composition
\[
\begin{pmatrix}A,\,B\\C,\,D\end{pmatrix}
\begin{pmatrix}\alpha,\,\beta\\\gamma,\,\delta\end{pmatrix}
=\begin{pmatrix}A',\,B'\\C',\,D'\end{pmatrix},
\]
again a system of four integers $A'$, $B'$, $C'$, $D'$ that have no common divisor and satisfy the condition $A'D'-B'C'=n$, each of these functions is identical with one of the $\nu$ functions $v_n$, and so all of them together are the same as all the functions $v_n$ together. So if $\sigma$ stands for an arbitrary quantity independent of $\omega$, then the product
\[
\prod(\sigma-v_n)
\]
extended over all the $\nu$ functions $v_n$ is a single-valued function of $\omega$, which remains unchanged when $\omega$ is replaced by any equivalent quantity
\[
\frac{\gamma+\delta\omega}{\alpha+\beta\omega},
\]
and so we can put
\[
\prod(\sigma-v_n)=F_n(\sigma,v),
\]
where $F_n(\sigma,v)$ stands for a polynomial of the $\nu^{\text{th}}$ degree in $\sigma$, whose coefficients are single-valued functions of $v=\operatorname{val}(\omega)$. If $v$ is finite, then $\omega$ belongs to the interior of the domain $S$, and so each of the $\nu$ values $v_n$, and therefore also $F_n(\sigma,v)$, is finite. But if $v=\infty$, we may assume that also $\omega=\infty$; since now in this case
\[
1^\omega\operatorname{val}(\omega)=m,
\]
and so
\[
1^{\frac{\partial}{a}\omega}\operatorname{val}\Bigl(\frac{c+\partial\omega}{a}\Bigr)=m1^{-\frac ca},
\]
where $m$ is finite and different from zero (it is $=2^{-6}3^{-3}$, as follows from (16.)\ and (19.)\ in \Sec{m-6}{\S~6}), it follows that $F_n(\sigma,v)$ becomes infinitely large at the same time as $v$, and of the order
\[
\sum\frac{\partial}{a}\cdot\frac ae\varphi(e)=\sum\frac{\partial}{e}\varphi(e)=\sum\frac ae\varphi(e)=\nu;
\]
therefore
\[
F_n(\sigma,v)=\sigma^\nu+V_1\sigma^{\nu-1}+V_2\sigma^{\nu-2}+\cdots+V_\nu
\]
\NFolio{M}{290}is also a polynomial of the $\nu^{\text{th}}$ degree in $v$, and for example
\[
-V_1=\sum v_n=\frac{1}{m^{n-1}}v^n+\cdots
\]
is a polynomial of the $n^{\text{th}}$ degree in $v$. So the $\nu$ functions $v_n$ are algebraic functions of $v$, namely the roots of the equation
\[
F_n(v_n,v)=0.
\]

This \Example{89}valence equation is irreducible. For if the function $v_n'=\operatorname{val}(n\omega)$ satisfies an equation of the form
\[
G(v_n',v)=0,
\]
where $G(\sigma,v)$ stands for a polynomial in the two quantities $\sigma$, $v$, then identically
\[
G(\operatorname{val}(n\omega),\,\operatorname{val}(\omega))=0,
\]
and so also, if the four integers $\alpha$, $\beta$, $\gamma$, $\delta$ satisfy the condition $\alpha\delta-\beta\gamma=1$,
\[
G\Bigl(\operatorname{val}\Bigl(\frac{n\gamma+n\delta\omega}{\alpha+\beta\omega}\Bigr),\,\operatorname{val}(\omega)\Bigr)=0;
\]
if we can now show, as we shall do in a moment, that by a suitable choice of the four numbers $\alpha$, $\beta$, $\gamma$, $\delta$ the function
\[
\operatorname{val}\Bigl(\frac{n\gamma+n\delta\omega}{\alpha+\beta\omega}\Bigr)
\]
can be made to agree with each of the $\nu$ functions
\[
v_n=\operatorname{val}\Bigl(\frac{c+\partial\omega}{a}\Bigr),
\]
then each function $v_n$ satisfies the equation $G(v_n,v)=0$, so that $G(\sigma,v)$ is divisible by $F_n(\sigma,v)$, from which it follows that this last function is irreducible. So it only remains to prove that, when three numbers $a$, $c$, $\partial$ without common divisor are given that satisfy the condition $a\partial=n$, we can always choose eight integers $\alpha$, $\beta$, $\gamma$, $\delta$, $\alpha'$, $\beta'$, $\gamma'$, $\delta'$ so that $\alpha\delta-\beta\gamma=\alpha'\delta'-\beta'\gamma'=1$ and
\[
\begin{pmatrix}1,\,0\\0,\,n\end{pmatrix}
\begin{pmatrix}\alpha,\,\beta\\\gamma,\,\delta\end{pmatrix}
=\begin{pmatrix}\alpha',\,\beta'\\\gamma',\,\delta'\end{pmatrix}
\begin{pmatrix}a,\,0\\c,\,\partial\end{pmatrix}.
\]
The most general way of finding such numbers is the following (cf.\ the reduction carried out at the beginning of this section). Choose for $\delta$ any number that is relatively prime to $\partial$, and put
\[
\delta'=a\delta;
\]
\NFolio{M}{291}then we can choose $\gamma$ so that the number
\[
\gamma'=\partial\gamma-c\delta
\]
becomes relatively prime to $\delta'$; for however we may choose $\gamma$, $\gamma'$ is in any case not divisible by any of those prime numbers that divide both $a$ and $\partial$, and so $e$, because $a$, $c$, $\partial$ have no common divisor, and because $\delta$ is relatively prime to $\partial$; if, further, we denote by $p$ the product of all the other prime numbers that divide $a$ (or unity, if there are none), then $\partial$ is relatively prime to $p$, and so also to $p\delta$, and therefore $\gamma'$ runs through a \Example{77}complete system of residues (mod~$p\delta$) at the same time as $\gamma$; so there are infinitely many values of $\gamma$ for which $\gamma'$ becomes relatively prime to $p\delta$ and therefore also to $\delta'=a\delta$. Once $\delta$, $\gamma$ have been chosen so that $\delta'$, $\gamma'$ become relatively prime, we choose any solution $\alpha'$, $\beta'$ of the equation
\[
\alpha'\delta'-\beta'\gamma'=1,
\]
and put
\[
\alpha=a\alpha'+c\beta',\quad\beta=\partial\beta';
\]
then
\[
\alpha\delta-\beta\gamma=(a\alpha'+c\beta')\delta-\partial\beta'\gamma=\alpha'\delta'-\beta'\gamma'=1,
\]
and the eight numbers found fulfill the above requirements, because
\[
n\gamma=a\gamma'+c\delta',\quad n\delta=\partial\delta'.
\]

The function $F_n(\sigma,v)$ is symmetric with respect to $\sigma$ and $v$ when $n>1$. For from the identity
\[
F_n(\operatorname{val}(n\omega),\,\operatorname{val}(\omega))=0
\]
there follows, if we replace $\omega$ by $\dfrac{\omega}{n}$, the equation
\[
F_n\Bigl(v,\,\operatorname{val}\Bigl(\frac{\omega}{n}\Bigr)\Bigr)=0,
\]
and since $\operatorname{val}\Bigl(\dfrac{\omega}{n}\Bigr)$ is one of the $\nu$ functions $v_n$, it follows from the irreducibility just proved that $F_n(v,\sigma)$ must be divisible by $F_n(\sigma,v)$ and so must be $=\pm F_n(\sigma,v)$; but since with the lower sign the irreducible function $F_n(\sigma,v)$ would contain the factor $(\sigma-v)$, the upper sign must hold when $n>1$.

Since all the functions $v_n$ are only special cases of the function denoted by $v'$ in the equation (11.)\ of \Sec{m-5}{\S~5}, the differential equation (12.)\ in the same place has \NFolio{M}{292}infinitely many particular solutions $v'=v_n$ that are algebraic functions of $v$. It can also be shown that it can have no other algebraic solutions, and from this, I believe, we can derive the theorem that all the coefficients of the function $F_n(\sigma,v)$ are \emph{rational} numbers. I remark in conclusion that by investigating the polynomial $F_n(v,v)$, or also the discriminant of the function $F_n(\sigma,v)$, we are led to the theory of the singular moduli, those for which the complex multiplication of the elliptic functions takes place; but a fuller account of this investigation, in which the composition of the quadratic forms plays an essential part, I must save for another occasion.

\Dated{Braunschweig, 12~June 1877.}

\setcounter{footnote}{0}
\PaperStart{40}{2}{Explanations of two fragments of Riemann (1892)}{1}
\NFolio{R}{466}\WTitle{}{}{Explanations of the Fragments XXVIII.}{By R.~\Name{Dedekind}.}

The time when the first of the two fragments was written (September 1852) makes it probable that \Name{Riemann} was looking, for his paper on trigonometric series (XII), for examples of functions that become discontinuous infinitely often in every interval, and perhaps the second investigation, which is found on a scarcely legible sheet, was meant to serve the same purpose. But the method that \Name{Riemann} uses here to determine how the modular functions that occur in the theory of elliptic functions behave when the complex ratio of the periods
\[
\omega = \frac{K'i}{K} = \frac{\log q}{\pi i}
\tag*{(1)}
\]
approaches a rational value also has a very interesting application to the so-called theory of the infinitely many forms of the $\vartheta$-functions, namely to the determination of the constants that occur in the transformation of the first order, which, as is well known, \Name{Jacobi} and \Name{Hermite} have reduced to \Name{Gauss} sums, and so to the theory of quadratic residues. To present this connection is the object of the following explanations.

The theory of these modular functions can also be set up quite independently of the theory of the elliptic functions, and since the first edition of \Name{Riemann's} works appeared it has become the subject of numerous investigations. At its center, in a certain sense, stands the function
\[
\eta(\omega) = 1^{\frac{\omega}{24}}\,\prod(1-1^{\omega\nu}) = q^{\frac{1}{12}}\,\prod(1-q^{2\nu}),
\tag*{(2)}
\]
where for brevity we have put
\[
e^{2\pi iz} = 1^{z}, \quad \text{hence}\ \ q = 1^{\frac{\omega}{2}}
\tag*{(3)}
\]
and where the product sign extends over all natural numbers $\nu$. Since this function of the complex variable $\omega = x + yi$, whose ordinate $y$ is always positive, nowhere becomes zero or infinitely large in the interior of the \NFolio{R}{467}simply connected domain bounded in this way, all the powers of $\eta(\omega)$ with any exponents, and likewise $\log\eta(\omega)$, are single-valued functions of $\omega$ throughout, as soon as their value at a definite place has been fixed. We define the function $\log\eta(\omega)$ by requiring that, when $y$ grows beyond all bounds, so that $q$ vanishes,
\[
\log\eta(\omega) - \frac{\omega\pi i}{12} = 0;
\tag*{(4)}
\]
then $\log\eta(\omega)$ is conjugate to $\log\eta(-\omega')$, where $\omega'$, as always in what follows, stands for the quantity conjugate to $\omega$. Now, as is well known (Fundam. nova \S~36),
\begin{align*}
&\eta(2\omega)\,\eta\Bigl(\frac{\omega}{2}\Bigr)\eta\Bigl(\frac{1+\omega}{2}\Bigr) = 1^{\frac{1}{48}}\,\eta(\omega)^3,\\
&\sqrt[4]{k} = 1^{\frac{1}{48}}\sqrt{2}\,\frac{\eta(2\omega)}{\eta\Bigl(\frac{1+\omega}{2}\Bigr)},\\
&\sqrt[4]{k'} = 1^{\frac{1}{48}}\,\frac{\eta\Bigl(\frac{\omega}{2}\Bigr)}{\eta\Bigl(\frac{1+\omega}{2}\Bigr)},\\
&\sqrt{\frac{2K}{\pi}} = 1^{-\frac{1}{24}}\,\frac{\eta\Bigl(\frac{1+\omega}{2}\Bigr)^2}{\eta(\omega)},
\end{align*}
and so, by the above convention,
\[
\begin{aligned}
&\log\eta(2\omega) + \log\eta\Bigl(\frac{\omega}{2}\Bigr) + \log\eta\Bigl(\frac{1+\omega}{2}\Bigr) = \frac{\pi i}{24} + 3\log\eta(\omega)\\
&\log k = \log 4 + \frac{\pi i}{6} + 4\log\eta(2\omega) - 4\log\eta\Bigl(\frac{1+\omega}{2}\Bigr)\\
&\log k' = \frac{\pi i}{6} + 4\log\eta\Bigl(\frac{\omega}{2}\Bigr) - 4\log\eta\Bigl(\frac{1+\omega}{2}\Bigr)\\
&\log\frac{2K}{\pi} = -\frac{\pi i}{6} + 4\log\eta\Bigl(\frac{1+\omega}{2}\Bigr) - 2\log\eta(\omega),
\end{aligned}
\tag*{(5)}
\]
where the logarithms on the left-hand side (as in the Fund. nova \S~40) are defined as single-valued functions of $\omega$ in such a way that the three quantities
\begin{gather*}
\log k - \log 4 - \frac{\omega\pi i}{2} = \log k - \log 4\sqrt{q},\\
\log k' \quad\text{and}\quad \log\frac{2K}{\pi}
\end{gather*}
become infinitely small together with $q$.

From this behavior of the functions we now get, with the help of the transformation of the first order of the $\vartheta$-functions, the behavior investigated by \Name{Riemann} when $\omega$ approaches a real \NFolio{R}{468}rational value, where $q$ at the same time approaches a definite \Example{23}root of unity $q_0$. If we put
\begin{align*}
\vartheta_1(z,\omega) &= \sum 1^{(s+\frac12)^2\frac{\omega}{2}+(s+\frac12)(z-\frac12)}\\
&= 2\eta(\omega)\,1^{\frac{\omega}{12}}\sin z\pi\,\prod(1-1^{\omega\nu+z})(1-1^{\omega\nu-z}),
\end{align*}
where the summation extends over all integers $s$, then, if we denote the derivative with respect to $z$ by an accent,
\[
\vartheta'_1(0,\omega) = 2\pi\eta(\omega)^3.
\]

Now if $\alpha, \beta, \gamma, \delta$ are four integers that satisfy the condition
\[
\alpha\delta - \beta\gamma = 1,
\tag*{(6)}
\]
then, as is well known,
\[
\vartheta_1\Bigl(z,\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\Bigr) = c\sqrt{\alpha+\beta\omega}\;1^{\frac12\beta(\alpha+\beta\omega)z^2}\,\vartheta_1\bigl((\alpha+\beta\omega)z,\omega\bigr),
\]
where $c$ stands for an eighth root of unity that depends on $\alpha, \beta, \gamma, \delta$ and on the choice of the square root, and whose determination \Name{Hermite} has reduced to \Name{Gauss} sums (\Name{Liouville's} Journal, series II, vol.~III, 1858). For $z = 0$ this gives
\[
\vartheta'_1\Bigl(0,\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\Bigr) = c(\alpha+\beta\omega)^{\frac{3}{2}}\,\vartheta'_1(0,\omega),
\]
and so
\[
\eta\Bigl(\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\Bigr) = c^{\frac13}(\alpha+\beta\omega)^{\frac12}\,\eta(\omega),
\tag*{(7)}
\]
and from this transformation of $\eta(\omega)$ we have to derive that of $\log\eta(\omega)$.

The case $\beta = 0$ is settled at once by the definitions (2) and (4) of $\eta(\omega)$, $\log\eta(\omega)$ and gives
\[
\log\eta(1+\omega) = \log\eta(\omega) + \frac{\pi i}{12},
\tag*{(8)}
\]
or more generally, if $n$ is any integer,
\[
\log\eta(n+\omega) = \log\eta(\omega) + \frac{n\pi i}{12}.
\tag*{(9)}
\]

But if $\beta$ is different from zero, then the quantity $\mu = -(\alpha+\beta\omega)^2$ nowhere becomes negative, and so we can define $\log\mu$ uniquely in such a way that the imaginary part always stays between $\pm\pi i$, and that therefore conjugate values of $\log\mu$ also correspond to conjugate values of $\mu$; then by (7)
\[
\log\eta\Bigl(\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\Bigr) = \log\eta(\omega) + \frac14\log\Bigl\{-(\alpha+\beta\omega)^2\Bigr\} + (\alpha, \beta, \gamma, \delta)\,\frac{\pi i}{12},
\tag*{(10)}
\]
\NFolio{R}{469}where $(\alpha, \beta, \gamma, \delta)$ stands for an \emph{integer} that is completely determined by $\alpha, \beta, \gamma, \delta$ and that stays the same when these four numbers are multiplied by $(-1)$. The complete determination of this number obviously achieves a great deal more than that of the above root of unity $c$, and is the real object of the following investigation.

First of all, $(\alpha, \beta, \gamma, \delta)$ can be reduced to a number that depends only on $\alpha, \beta$. For if the numbers $\gamma', \delta'$ also satisfy the condition $\alpha\delta' - \beta\gamma' = 1$, then, as is well known, $\gamma' = \gamma + n\alpha$, $\delta' = \delta + n\beta$, where $n$ stands for any integer; and so by (9)
\[
\log\eta\Bigl(\frac{\gamma'+\delta'\omega}{\alpha+\beta\omega}\Bigr) = \log\eta\Bigl(n+\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\Bigr) = \log\eta\Bigl(\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\Bigr) + \frac{n\pi i}{12},
\]
and from this it follows by (10) that
\[
(\alpha, \beta, \gamma', \delta') - \frac{\delta'}{\beta} = (\alpha, \beta, \gamma, \delta) - \frac{\delta}{\beta}
\]
depends only on the two numbers $\alpha, \beta$; so we can put
\[
\beta(\alpha, \beta, \gamma, \delta) = \alpha + \delta - 2(\alpha, \beta),
\tag*{(11)}
\]
and therefore
\[
\log\eta\Bigl(\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\Bigr) = \log\eta(\omega) + \frac14\log\Bigl\{-(\alpha+\beta\omega)^2\Bigr\} + \frac{\alpha+\delta-2(\alpha,\beta)}{12\beta}\,\pi i,
\tag*{(12)}
\]
where $2(\alpha, \beta)$ and, as will turn out later, also $(\alpha, \beta)$ itself stands for an \emph{integer} that depends only on the two relatively prime numbers $\alpha, \beta$; at the same time we get
\[
(-\alpha, -\beta) = -(\alpha, \beta).
\tag*{(13)}
\]
If we also replace all the terms of the equation (12) by their conjugate quantities, then by the above remarks we get
\[
\log\eta\Bigl(-\frac{\gamma+\delta\omega'}{\alpha+\beta\omega'}\Bigr) = \log\eta(-\omega') + \frac14\log\Bigl\{-(\alpha+\beta\omega')^2\Bigr\} - \frac{\alpha+\delta-2(\alpha,\beta)}{12\beta}\,\pi i,
\]
and since by (12) the left-hand side can also be written in the form
\[
\log\eta\Bigl(\frac{-\gamma+\delta(-\omega')}{\alpha-\beta(-\omega')}\Bigr) = \log\eta(-\omega') + \frac14\log\Bigl\{-(\alpha+\beta\omega')^2\Bigr\} + \frac{\alpha+\delta-2(\alpha,-\beta)}{12(-\beta)}\,\pi i,
\]
it follows that
\[
(\alpha, -\beta) = (\alpha, \beta)
\tag*{(14)}
\]
and by (13) also
\[
(-\alpha, \beta) = -(\alpha, \beta).
\tag*{(15)}
\]

\NFolio{R}{470}If the theorem (12) is also to hold for the case $\beta = 0$, $\alpha = \delta = \pm 1$, then we have to complete the definition of the symbol $(\alpha, \beta)$ by the convention
\[
(\pm 1, 0) = \pm 1,
\tag*{(16)}
\]
which also agrees with (13), (14), (15).

From (15) it follows that $(0, \pm 1) = 0$; so if we put $\alpha = 0$, $\beta = 1$, $\gamma = -1$, $\delta = 0$, then the theorem (12) passes over into the special case of the \Example{15}complementary transformation
\[
\log\eta\Bigl(\frac{-1}{\omega}\Bigr) = \log\eta(\omega) + \frac14\log(-\omega^2).
\tag*{(17)}
\]
If we now replace the quantity $\omega$ in the theorem (12) by $1 + \omega$ and by $\frac{-1}{\omega}$, and express the quantities
\[
\log\eta\Bigl(\frac{\gamma+\delta+\delta\omega}{\alpha+\beta+\beta\omega}\Bigr) \quad\text{and}\quad \log\eta\Bigl(\frac{\delta-\gamma\omega}{\beta-\alpha\omega}\Bigr)
\]
again, by the theorem (12), in terms of $\log\eta(\omega)$, then, taking (8) and (17) into account, we easily get the two following theorems, which hold for \emph{every} pair of relatively prime numbers $\alpha, \beta$,
\begin{gather*}
(\alpha+\beta, \beta) = (\alpha, \beta) \tag*{(18)}\\
2\alpha(\alpha, \beta) + 2\beta(\beta, \alpha) = 1 + \alpha^2 + \beta^2 - 3(\alpha\beta), \tag*{(19)}
\end{gather*}
where $(\alpha\beta)$ stands for the absolute value of $\alpha\beta$. With the help of the latter theorem, which is closely related to the reciprocity theorem in the theory of quadratic residues, we can also give the equation (11) the form
\[
(\alpha, \beta, \gamma, \delta) = 2\gamma(\alpha, \beta) + 2\delta(\beta, \alpha) - (\alpha\gamma + \beta\delta) \pm 3\alpha\delta,
\tag*{(20)}
\]
where the sign $\pm$ is to be chosen so that $\pm\alpha\beta$ becomes the absolute value of $\alpha\beta$; in this way the number $(\alpha, \beta, \gamma, \delta)$, which first occurred in (10), appears again in the form of an integer.

Now it is clear that the two theorems (18) and (19) not only include the earlier properties (13) to (16), but are also sufficient to determine the value of the symbol $(\alpha, \beta)$ completely in every case, by a continued fraction expansion, and to determine it as an \emph{integer}. This is already shown by the theorem
\[
(\alpha, \alpha+\beta) = (\alpha, \beta) - (\beta, \alpha) + \beta - \alpha, \quad \text{if}\ \alpha\beta \geqq 0,
\tag*{(21)}
\]
which is easily derived from (18) and (19); and conversely it is clear that this theorem (21) in combination with (18), that is, with the theorem
\[
(\alpha', \beta) = (\alpha, \beta), \quad \text{if}\ \alpha' \equiv \alpha\Mod{\beta},
\tag*{(22)}
\]
likewise contains the complete determination of the symbol $(\alpha, \beta)$ and \NFolio{R}{471}makes it very convenient to compute a table. Finally, it is very useful to give the symbol $(\alpha, \beta)$ a definite meaning also when the integers $\alpha, \beta$ are not relatively prime but have any (positive) greatest common divisor $p$; in this case we put
\[
(\alpha, \beta) = p\Bigl(\frac{\alpha}{p},\ \frac{\beta}{p}\Bigr),
\tag*{(23)}
\]
because then the two theorems (21), (22) obviously remain unchanged, while the first term 1 on the right-hand side of the theorem (19), it is true, has to be replaced by $p^2$; but the two theorems (21), (22) now contain the complete determination of $(\alpha, \beta)$ even without the help of (23), and they hold even for the case $\alpha = \beta = 0$, if we put
\[
(0, 0) = 0.
\tag*{(24)}
\]
With this extension of the symbol $(\alpha, \beta)$ we often succeed in putting together in a single statement theorems that would otherwise fall into different cases (cf. the theorems contained in (28), (34)).

Now although the symbol $(\alpha, \beta)$ is completely determined by the properties (21), (22) for every pair of rational integers $\alpha, \beta$, it would still be hard to derive a general expression for it from them. But with the help of the method that \Name{Riemann} applied in the second fragment we do succeed in setting up such an expression in the form of a finite sum. This method consists in investigating how the modular functions behave when $\omega = x + yi$ approaches a rational fraction $\dfrac{-\alpha}{\beta}$ expressed in lowest terms. If this approach takes place in such a way that $\alpha + \beta x$ becomes infinitely small of higher order than $\sqrt{y}$, then the ordinate of the quantity that occurs in the theorem (12)
\[
\omega_1 = \frac{\gamma + \delta\omega}{\alpha + \beta\omega} = \frac{\delta}{\beta} - \frac{1}{\beta(\alpha + \beta\omega)}
\]
becomes positively infinitely large, and so by (4)
\[
\log\eta(\omega_1) - \frac{\omega_1\pi i}{12} = 0,
\]
and therefore
\[
\log\eta(\omega) + \frac{\pi i}{12\beta(\alpha + \beta\omega)} + \frac14\log\Bigl\{-(\alpha + \beta\omega)^2\Bigr\} = \frac{2(\alpha, \beta) - \alpha}{12\beta}\pi i;
\]
if, to come closer to \Name{Riemann's} notation, we replace $\alpha, \beta$ by $-m, n$, then we can state this theorem as follows: if \NFolio{R}{472}the variable $\omega = x + yi$ approaches the \emph{irreducible} fraction $m:n$ in such a way that $nx - m$ becomes infinitely small of higher order than $\sqrt{y}$, then in the end
\[
\log\eta(\omega) + \frac{\pi i}{12n(n\omega - m)} + \frac14\log\Bigl\{-(n\omega - m)^2\Bigr\} = \frac{m - 2(m, n)}{12n}\pi i.
\tag*{(25)}
\]
But if we subject the approach to the sharper condition that $nx - m$ becomes infinitely small of higher order than $y^2$, then at the same time the imaginary parts of the second and third terms on the left vanish, and so, by subtracting the conjugate quantities, we get \Example{6}the approximation theorem
\[
\log\eta(\omega) - \log\eta(-\omega') = \frac{m - 2(m, n)}{6n}\pi i,
\tag*{(26)}
\]
which, because of the above extension of the symbol $(m, n)$, also holds when the integers $m, n$ have any \emph{common divisor}.

Before we use it to solve our problem, let us note the following. If $a, \partial$ are positive integers and $c$ any integer, and if the approach of $\omega$ to its rational limiting value satisfies the last, sharper condition, then the same obviously holds for the approach of the quantity
\[
\frac{c + \partial\omega}{a} \text{ to the value } \frac{cn + \partial m}{an},
\]
and so, together with (26), the approximation
\[
\log\eta\Bigl(\frac{c + \partial\omega}{a}\Bigr) - \log\eta\Bigl(-\frac{c + \partial\omega'}{a}\Bigr) = \frac{cn + \partial m - 2(cn + \partial m, an)}{6an}\pi i
\]
also takes place. Now if $p$ is a \emph{prime number}, we have the theorem, easily derived from the transformation of the $p$th order or from (2), that
\[
\log\eta(p\omega) + \sum\log\eta\Bigl(\frac{s + \omega}{p}\Bigr) = \frac{(p - 1)\pi i}{24} + (p + 1)\log\eta(\omega),
\tag*{(27)}
\]
where in the sum $s$ has to run through the $p$ numbers $0, 1, 2 \ldots (p - 1)$; if we subtract from this the equation that arises when we pass to the conjugate quantities, then the approach to the limit gives the theorem
\[
p(pm, n) + \sum(m + ns, np) = p(p + 1)(m, n),
\tag*{(28)}
\]
where $s$ must run through any complete system of residues (mod~$p$). From the theorem (27) we can derive in various ways more general theorems, which hold for any composite numbers $p$, and from each of these theorems there springs again a similar theorem on \NFolio{R}{473}the symbol $(m, n)$; but we cannot go into these properties of the function $\log\eta(\omega)$ and of the symbol $(m, n)$ here, very interesting though they are in themselves.

Turning now to our problem, we use the representation that follows from (2) and (4),
\[
\log\eta(\omega) = \frac{\omega\pi i}{12} + \sum\log(1 - 1^{\omega\nu}),
\tag*{(29)}
\]
where $\nu$ runs through all natural numbers, and the logarithms on the right vanish together with $1^{\omega}$; therefore
\[
\log(1 - 1^{\omega\nu}) = -\sum\frac{1^{\omega\nu\mu}}{\mu},
\]
where $\mu$ also runs through all natural numbers, and if we carry out the summation with respect to $\nu$, we get the transformation of Jacobi (Fund. nova \S~39)
\[
\log\eta(\omega) = \frac{\omega\pi i}{12} - \sum\frac{1}{\mu}\cdot\frac{1^{\omega\mu}}{1 - 1^{\omega\mu}},
\tag*{(30)}
\]
and so
\[
\log\eta(\omega) - \log\eta(-\omega') = \frac{(\omega + \omega')\pi i}{12} - \sum\frac{a_\mu}{\mu},
\]
where for brevity we have put
\[
a_\mu = \frac{1}{1 - 1^{\omega\mu}} - \frac{1}{1 - 1^{-\omega'\mu}}.
\]

We now let the positive ordinate $y$ of the quantity $\omega = x + yi$ become infinitely small, while the abscissa $x$ is to have the \emph{constant rational} value $m:n$ from the outset, so that the above, sharper condition is obviously satisfied. In what follows the integers $m, n$ may have any common divisor, but we take the denominator $n$ to be \emph{positive}. If for brevity we put
\[
1^x = 1^{\frac{m}{n}} = e^{\frac{2m\pi i}{n}} = \theta;\quad 1^{yi} = e^{-2\pi y} = r,
\]
then the constant $\theta$ satisfies the condition $\theta^n = 1$, and $r$ stands for a variable positive proper fraction that approaches the value 1 as it grows; at the same time
\[
a_\mu = \frac{1}{1 - \theta^\mu r^\mu} - \frac{1}{1 - \theta^{-\mu} r^\mu},
\]
and what we have to determine is the limiting value of
\[
\log\eta(\omega) - \log\eta(-\omega') = \frac{m\pi i}{6n} - \sum\frac{a_\mu}{\mu}.
\]

\NFolio{R}{474}If we now put together in pairs the numerators $a_\mu$ that correspond to the numbers $\mu = sn + \nu$ and $\mu = (s + 1)n - \nu$, where $0 < \nu < \frac12n$, we easily find that the absolute value of the sum
\[
A_\mu = a_1 + a_2 + \cdots + a_\mu
\]
stays, for all values of $r$ including $r = 1$, below a finite constant that is independent of $r$ and $\mu$, and from this it follows by a general theorem\Fn{Dirichlet, Vorlesungen über Zahlentheorie, 2nd ed., \S~143.} that the series
\[
\sum\frac{a_\mu}{\mu} = \sum A_\mu\Bigl(\frac{1}{\mu} - \frac{1}{\mu + 1}\Bigr),
\]
\emph{if its terms are arranged by increasing} $\mu$, still converges for $r = 1$ and is continuous at this place; taking the theorem (26) into account, we therefore get
\[
\frac{(m, n)\pi i}{3n} = \sum\frac{b_\mu}{\mu},
\]
where
\[
b_\mu = \lim a_\mu = 0 \text{ or } = \frac{1}{1 - \theta^\mu} - \frac{1}{1 - \theta^{-\mu}},
\]
depending on whether $\theta^\mu = 1$ or not; but if we apply the transformation
\[
\frac{1}{1 - \theta^\mu} = -\frac{1}{n}\sum\sigma\theta^{\mu\sigma},
\]
where $\sigma$ runs through the values $1, 2 \ldots (n - 1)$, we get the representation, which holds for \emph{all} $\mu$,
\[
b_\mu = \frac{1}{n}\sum\sigma(\theta^{-\mu\sigma} - \theta^{\mu\sigma}),
\]
from which the sum of our infinite series comes out very easily, even without using definite integrals.

If $z$ is any real value, then the value that differs from $z$ by an integer and lies between $\pm\frac12$ will be denoted here, for the sake of clearness, not by $(z)$ but by $\Saw{z}$; but for those values of $z$ that lie halfway between two integers, where this periodic function is discontinuous, we shall, following \Name{Riemann} (pp.~242 and 457), put $\Saw{z} = 0$, that is, equal to the arithmetic mean of the two infinitely near neighboring values $\Saw{z + 0} = -\frac12$ and $\Saw{z - 0} = +\frac12$. By a very well-known \NFolio{R}{475}theorem from the theory of trigonometric series, which also comes directly from the logarithmic series, we then always have the representation
\[
2\pi i\Saw{z}=\sum\frac{(-1)^{\mu}(1^{-z\mu}-1^{z\mu})}{\mu},
\]
where $\mu$ runs through the natural numbers in increasing order, and so also
\[
2\pi i\SAW{z-\frac12}=\sum\frac{1^{-z\mu}-1^{z\mu}}{\mu}.
\tag*{(31)}
\]
From this it follows that
\[
\sum\frac{\theta^{-\mu\sigma}-\theta^{\mu\sigma}}{\mu}=2\pi i\SAW{\frac{\sigma m}{n}-\frac12},
\]
and so
\[
\frac{(m,n)}{6n}=\sum\frac{\sigma}{n}\SAW{\frac{\sigma m}{n}-\frac12};
\]
but since, as we see by changing $\sigma$ into $n-\sigma$,
\[
\frac12\sum\SAW{\frac{\sigma m}{n}-\frac12}=0,
\]
we easily get from this, by subtraction, the following expression
\[
(m,n)=6n\sum\SAW{\frac{s}{n}-\frac12}\SAW{\frac{ms}{n}-\frac12},
\tag*{(32)}
\]
where $n$ is assumed to be positive, and $s$ runs through any complete system of residues (mod~$n$). This expression for the symbol $(m,n)$ in the form of a finite sum can be transformed and simplified in many more ways, which we will go into more closely below. That it also holds when the numbers $m$, $n$ have any (positive) common divisor $p$ can be confirmed afterwards without difficulty, taking (23) into account, with the help of the theorem, which is important elsewhere too,
\[
\sum\SAW{\frac{x+p'}{p}-\frac12}=\SAW{x-\frac12},
\tag*{(33)}
\]
in which $x$ stands for any real number and $p'$ runs through a complete system of residues (mod~$p$).

If we now assume that $m$, $n$ are \emph{relatively prime numbers}, and if for brevity we put
\[
\begin{aligned}
&B=\frac{\pi i}{24n(n\omega-m)},\quad C=\frac14\log\Bigl\{-(n\omega-m)^2\Bigr\},\\
&\mu=\frac{1-(-1)^{m}}{2},\quad \nu=\frac{1-(-1)^{n}}{2},
\end{aligned}
\]
then $(1-\mu)(1-\nu)=0$, $m\equiv\mu$, $n\equiv\nu\Mod{2}$, and from the approximation theorem (25)
\[
\log\eta(\omega)=\frac{m-2(m,n)}{12n}\,\pi i-2B-C
\]
\NFolio{R}{476}it follows at the same time that
\[
\begin{aligned}
&\log\eta(2\omega)=\frac{m-(2m,n)}{6n}\,\pi i-(4-3\nu)\,B-C-\frac{\nu}{2}\log 2\\
&\log\eta\Bigl(\frac{\omega}{2}\Bigr)=\frac{m-2(m,2n)}{24n}\,\pi i-(4-3\mu)\,B-C+\frac{1-\mu}{2}\log 2\\
&\log\eta\Bigl(\frac{1+\omega}{2}\Bigr)=\frac{m+n-2(m+n,2n)}{24n}\pi i+(2-3\mu-3\nu)B-C+\frac{\mu+\nu-1}{2}\log 2;
\end{aligned}
\]
the symbols that occur here are connected with one another, by (28), through the relation, which always holds,
\[
2(2m,n)+(m,2n)+(m+n,2n)=6(m,n).
\tag*{(34)}
\]
At the same time we get from this, by (5), the approximations
\[
\begin{aligned}
\log k\;\; &=\frac{3m+2(m+n,2n)-4(2m,n)}{6n}\pi i+(\mu+2\nu-2)(12B-2\log 2)\\
\log k'\;\; &=\frac{(m+n,2n)-(m,2n)}{3n}\,\pi i+(2\mu+\nu-2)(12B-2\log 2)\\
\log\frac{2K}{\pi} &=\frac{(m,n)-(m+n,2n)}{3n}\,\pi i+(1-\mu-\nu)(12B-2\log 2)-2C.
\end{aligned}
\tag*{(35)}
\]

If we compare these theorems with the eight formulas of the second fragment, we see that \Name{Riemann} attached less value to determining the infinitely large \emph{real} parts, which are contained in the terms with $B$, $C$; some of them are given inaccurately, some left out altogether. In the \emph{imaginary} parts too there were a few small slips (in the third, fourth and fifth formulas), but these could already be corrected in the first edition without any forcing, while the real parts are printed unchanged now as well. That \Name{Riemann's} formulas agree in the imaginary parts with the above theorems (35) cannot everywhere be seen at first glance, and it would take us too far to prove this agreement completely here; but because the subject is important enough, we will add the following remarks to make it easier.

By the denominator of a rational number $x$ we always understand the smallest positive integer $n$ for which the product $nx$ also becomes an integer $m$, and this we call the numerator of $x$. There are then always infinitely many numbers $x'$ that have the same denominator $n$ and whose numerators $m'$ satisfy the congruence $mm'\equiv 1\Mod{n}$, and every such number $x'$ shall be called \Example{34}an associate (socius) of $x$ (cf. Art.~77 of the Disqu. Arithm.). If we call two numbers $x$, $y$ simply congruent when their difference is an integer, \NFolio{R}{477}and denote this by $x\equiv y$, then to every class of congruent numbers $x$ there corresponds one and only one class of numbers $x'$, and if $p$ stands for an integer that is relatively prime to $n$, then $p(px')'\equiv x$. If we now put for brevity
\[
D(x)=\frac{(m,n)}{n}=6\sum\SAW{\frac{s}{n}-\frac12}\SAW{\frac{ms}{n}-\frac12},
\tag*{(36)}
\]
then, as we easily see from the above expression, or also from (18), (15), (12), (34), this function has the properties
\[
\begin{aligned}
&D(x)=D(x+1)=-D(-x)=D(x'),\\
&D(2x)+D\Bigl(\frac{x}{2}\Bigr)+D\Bigl(\frac{x+1}{2}\Bigr)=3D(x).
\end{aligned}
\tag*{(37)}
\]

If we replace the function $E(x)$, sometimes used in \Name{Riemann's} formulas, which stands for the greatest integer contained in $x$, by the expression
\[
E(x)=x-\frac12-\SAW{x-\frac12},
\tag*{(38)}
\]
in which, only when $x$ itself is an integer, we have to take again, instead of $E(x)$, the arithmetic mean $x-\frac12$ of $E(x+0)$ and $E(x-0)$, then in the end only functions of the form
\[
R(x)=\sum\Saw{\nu x},\quad S(x)=\sum\SAW{\nu x-\frac12}
\tag*{(39)}
\]
still occur in most of these formulas, where the summations extend over all those non-negative integers $\nu$ that are smaller than half the denominator of $x$; these functions have the properties
\[
\begin{aligned}
&R(x)=R(x+1)=-R(-x)\\
&S(x)=S(x+1)=-S(-x)\\
&R(x)-S(x)=R(x')-S(x')=\frac12h,
\end{aligned}
\tag*{(40)}
\]
where $h$ stands for the excess of the number of positive terms $\Saw{\nu x}$ over that of the negative ones, and are related to the function $D(x)$ in the following ways. In general, by (36),
\[
6\,S(x')=D(2x)-2\,D(x).
\tag*{(41)}
\]

If the number $x$ has an \emph{even} denominator $n$, then
\[
\begin{aligned}
&R(x)=-S(x)=\frac14\,h=\frac13\,D(x)-\frac16\,D(2x),\\
&R\Bigl(\frac{x}{2}\Bigr)+R\Bigl(\frac{x+1}{2}\Bigr)=2\,R(x).
\end{aligned}
\tag*{(42)}
\]

\NFolio{R}{478}But if the number $x$ has an \emph{odd} denominator $n$, then the numbers $y$ that satisfy the condition $2y\equiv x$, and so are $\equiv\frac12x$ or $\equiv\frac12(x+1)$, fall into two classes of numbers; those that have the same denominator $n$ shall be denoted by $x_1$, the others by $x_2$; the latter have the denominator $2n$. Then
\[
R(x_2)=R(x)-S(x)=2R(x)-S(2x)
\tag*{(43)}
\]
and
\[
\begin{aligned}
D(x)\;\; &=6R(x_2)-4R(x)-4R(x')\\
D(2x) &=6R(x_2)-8R(x)-2R(x')\\
D(x_1)\; &=6R(x_2)-2R(x)-8R(x')\\
D(x_2) &=6R(x_2)-2R(x)-2R(x'),
\end{aligned}
\tag*{(44)}
\]
so that the above condition
\[
D(2x)+D(x_1)+D(x_2)=3D(x)
\tag*{(45)}
\]
is satisfied again. That the first three representations in (44) agree follows from the earlier properties of $R(x)$, if we take into account the relations
\[
x_1\equiv x_2+\frac12\equiv(2x')';\quad \Bigl(x+\frac12\Bigr)'\equiv(4x)'+\frac12;\quad (x_2)'\equiv(x')_2;
\]
and conversely
\[
\begin{aligned}
6R(x) &=3D(x)-2D(2x)-D(x_1) &&=\;\;D(x_2)-D(2x)\\
6R(x') &=3D(x)-D(2x)\;\,-2D(x_1) &&=\;\;D(x_2)-D(x_1)\\
6R(x_2) &=5D(x)-2D(2x)-2D(x_1) &&=2D(x_2)-D(x).
\end{aligned}
\tag*{(46)}
\]
But the derivation of these and numerous other relations, which are all closely related to the theory of quadratic residues, we must save for another occasion.

\clearpage\endgroup
\pagestyle{guide}
\frenchspacing
\Drop{glossary}{0}{German–English glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 1}{German–English glossary}
\noindent Each entry links to an example in both texts, on the page of the print that is given below the term. The two numbers on the right are pages of this reader. The reference leads to a \Go{sources}{work in English} that uses the term or explains the concept. Where that work has another word, the word stands in parentheses. The Open Logic Text gives the words of today.\par\smallskip
\noindent The translation keeps Dedekind's own words, \emph{system}, \emph{mapping} and \emph{chain} among them, and does not replace them by the later words of set theory.\par
\medskip
\newcommand{\TermHeading}{\noindent{\small\sffamily\bfseries\color{Ochre}%
\makebox[.066\linewidth][l]{No.}\makebox[.368\linewidth][l]{German term}English equivalent\hfill
\makebox[.082\linewidth][r]{German}\makebox[.091\linewidth][r]{English}}\par\smallskip\Rule}
\TermHeading
\newcommand{\TermRow}[5]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}
\vspace*{4.4pt}%
\noindent\AtKey{g-#1}\makebox[.066\linewidth][l]{\textcolor{Ochre}{\sffamily\small #1}}%
\parbox[t]{.352\linewidth}{\raggedright\foreignlanguage{german}{\Go{de-example-#1}{\bfseries\strut#2}}}%
\hspace{.016\linewidth}\parbox[t]{.374\linewidth}{\raggedright\Go{en-example-#1}{\itshape\strut#3}}%
\hfill\makebox[.082\linewidth][r]{\sffamily\Go{de-example-#1}{\PageFor{de-example-#1}}}%
\makebox[.091\linewidth][r]{\sffamily\Go{en-example-#1}{\PageFor{en-example-#1}}}\par
\vskip 1pt
\begingroup\raggedright\leftskip=.066\linewidth\small\color{Ink}\noindent\strut #4\enspace\textcolor{Hairline}{/}\enspace #5\strut\par\endgroup
\vskip 4.4pt\Rule\end{minipage}\par\penalty0}

\TermRow{1}{Abbildung (eines Systems)}{mapping (of a system)}{1888, p.~6}{\Go{ref-1}{[1] Beman}, p.~50 (\emph{transformation}); \Go{ref-2}{[2] Russell 1903}, p.~245 (\emph{representation}); \Go{ref-5}{[5] Open Logic Text}, p.~48. Today also: function, map}
\TermRow{2}{Abbildung in sich selbst}{mapping into itself}{1888, p.~11}{\Go{ref-1}{[1] Beman}, p.~56 (\emph{transformation in itself})}
\TermRow{3}{ähnliche (deutliche) Abbildung}{similar (distinct) mapping}{1888, p.~8}{\Go{ref-1}{[1] Beman}, p.~53 (\emph{similar or distinct transformation}); \Go{ref-5}{[5] Open Logic Text}, p.~51 (\emph{injective function})}
\TermRow{4}{ähnliche Systeme}{similar systems}{1888, p.~10}{\Go{ref-1}{[1] Beman}, p.~55; \Go{ref-3}{[3] Russell 1919}, p.~16 (\emph{similar classes}); \Go{ref-5}{[5] Open Logic Text}, p.~70 (\emph{equinumerous sets})}
\TermRow{5}{Anfang, Ende (einer Strecke)}{beginning, end (of a segment)}{Werke III, p.~452}{our own rendering, since no established term was found}
\TermRow{6}{Annäherungssatz}{approximation theorem}{1892, p.~472}{our own rendering, since no established term was found}
\TermRow{7}{Anzahl (der Elemente)}{number (of the elements)}{1888, p.~54}{\Go{ref-1}{[1] Beman}, p.~109}
\TermRow{8}{äquivalente Zahlen}{equivalent numbers}{1877, p.~269}{\Go{ref-11}{[11] Milne, \emph{Modular Functions}}, p.~31. Numbers that a substitution with whole coefficients and determinant 1 carries into one another}
\TermRow{9}{Basis, Exponent}{base, exponent}{1888, p.~49}{\Go{ref-1}{[1] Beman}, p.~104}
\TermRow{10}{Begrenzung}{boundary}{1877, p.~270}{\Go{ref-10}{[10] Gray}, p.~171. The boundary of the half-plane consists of the rational numbers and \(\infty\), today the cusps}
\TermRow{11}{Bild}{image}{1888, p.~6}{\Go{ref-1}{[1] Beman}, p.~50 (\emph{transform}); \Go{ref-2}{[2] Russell 1903}, p.~246; \Go{ref-5}{[5] Open Logic Text}, p.~53}
\TermRow{12}{Cardinalzahl}{cardinal number}{1888, p.~54}{\Go{ref-1}{[1] Beman}, p.~110; \Go{ref-4}{[4] Jourdain}, p.~86}
\TermRow{13}{Classe}{class}{1872, p.~14}{\Go{ref-1}{[1] Beman}, p.~6}
\TermRow{14}{collinear}{collinear}{1877, p.~278}{Of two variables, each of which is a linear fractional function of the other}
\TermRow{15}{complementäre Transformation}{complementary transformation}{1892, p.~470}{\Go{ref-13}{[13] Whittaker and Watson}, p.~479 (\emph{complementary modulus}). It leads from \(\omega\) to \(-1/\omega\) and exchanges the modulus and the complementary modulus}
\TermRow{16}{complexe Multiplication}{complex multiplication}{1877, p.~265}{\Go{ref-11}{[11] Milne, \emph{Modular Functions}}, p.~124}
\TermRow{17}{Definition durch Induction}{definition by induction}{1888, p.~35}{\Go{ref-1}{[1] Beman}, p.~85; \Go{ref-5}{[5] Open Logic Text}, p.~101 (\emph{recursive definition})}
\TermRow{18}{Ding}{thing}{1888, p.~1}{\Go{ref-1}{[1] Beman}, p.~44}
\TermRow{19}{Durchschnitt}{intersection}{Werke III, p.~451}{\Go{ref-5}{[5] Open Logic Text}, p.~31. In 1888 Dedekind says \emph{Gemeinheit}}
\TermRow{20}{echter Theil}{proper part}{1888, p.~3}{\Go{ref-1}{[1] Beman}, p.~46; \Go{ref-3}{[3] Russell 1919}, p.~80; \Go{ref-5}{[5] Open Logic Text}, p.~28 (\emph{proper subset})}
\TermRow{21}{einändrig}{unbranched}{1877, p.~278}{Riemann's word for a function that has only one value near a point}
\TermRow{22}{einfach unendlich}{simply infinite}{1888, p.~20}{\Go{ref-1}{[1] Beman}, p.~67; \Go{ref-2}{[2] Russell 1903}, p.~247 (\emph{singly infinite}); \Go{ref-5}{[5] Open Logic Text}, p.~100 (\emph{Dedekind algebra}). The Dedekind algebra is the system together with its mapping and base element}
\TermRow{23}{Einheitswurzel}{root of unity}{1892, p.~468}{\Go{ref-12}{[12] Beck and Robins}, p.~8}
\TermRow{24}{einwerthig}{single-valued}{1877, p.~265}{\Go{ref-10}{[10] Gray}, p.~173; \Go{ref-13}{[13] Whittaker and Watson}, p.~102 (\emph{one-valued})}
\TermRow{25}{Element}{element}{1888, p.~2}{\Go{ref-1}{[1] Beman}, p.~45; \Go{ref-5}{[5] Open Logic Text}, p.~27}
\TermRow{26}{endlich, unendlich}{finite, infinite}{1888, p.~17}{\Go{ref-1}{[1] Beman}, p.~63; \Go{ref-3}{[3] Russell 1919}, p.~80 (\emph{reflexive}); \Go{ref-5}{[5] Open Logic Text}, p.~99 (\emph{Dedekind infinite})}
\TermRow{27}{endlicher Körper}{finite field}{Werke III, p.~469}{\Go{ref-6}{[6] Milne}, p.~7 (\emph{number field}). A field of finite degree over the rational numbers. Today a finite field has finitely many elements}
\TermRow{28}{Feld}{region}{1877, p.~271}{A piece of the half-plane. The word has nothing to do with a field (\emph{Körper})}
\TermRow{29}{Function}{function}{1872, p.~29}{\Go{ref-1}{[1] Beman}, p.~24; \Go{ref-5}{[5] Open Logic Text}, p.~48}
\TermRow{30}{ganze algebraische Zahl}{algebraic integer}{Werke III, p.~468}{\Go{ref-6}{[6] Milne}, p.~7}
\TermRow{31}{ganze Function}{polynomial}{1877, p.~279}{\Go{ref-13}{[13] Whittaker and Watson}, p.~120. Not an entire function in today's sense}
\TermRow{32}{Ganzes}{whole}{1888, p.~3}{\Go{ref-1}{[1] Beman}, p.~46. Today: superset}
\TermRow{33}{Gebiet}{domain}{1872, p.~13}{\Go{ref-1}{[1] Beman}, p.~9}
\TermRow{34}{Gefährte}{associate}{1892, p.~476}{Gauss's \emph{socius}, \emph{Disquisitiones arithmeticae}, art.~77. Today: a number whose numerator is the inverse modulo \(n\)}
\TermRow{35}{Gemeinheit}{community}{1888, p.~5}{\Go{ref-1}{[1] Beman}, p.~48; \Go{ref-5}{[5] Open Logic Text}, p.~31 (\emph{intersection})}
\TermRow{36}{Gemeintheil}{common part}{1888, p.~5}{\Go{ref-1}{[1] Beman}, p.~49}
\TermRow{37}{geordnet (durch eine Abbildung)}{ordered (by a mapping)}{1888, p.~20}{\Go{ref-1}{[1] Beman}, p.~67 (\emph{set in order})}
\TermRow{38}{Gesammtheit}{totality}{1888, p.~2}{\Go{ref-1}{[1] Beman}, p.~45}
\TermRow{39}{gleichartige Größen}{magnitudes of the same kind}{1872, p.~17}{\Go{ref-7}{[7] Heath}, p.~114}
\TermRow{40}{Grad (eines Systems)}{degree (of a system)}{1888, p.~54}{\Go{ref-1}{[1] Beman}, p.~110. The number of its elements}
\TermRow{41}{Grenze (eines Intervalls)}{limit (of an interval)}{1872, p.~28}{\Go{ref-1}{[1] Beman}, p.~23. Today: endpoint, greatest lower or least upper bound}
\TermRow{42}{Grenzwerth}{limiting value}{1872, p.~9}{\Go{ref-1}{[1] Beman}, p.~1}
\TermRow{43}{Größe}{magnitude}{1872, p.~9}{\Go{ref-1}{[1] Beman}, p.~1}
\TermRow{44}{Grundelement}{base element}{1888, p.~20}{\Go{ref-1}{[1] Beman}, p.~67}
\TermRow{45}{Grundzahl}{base number}{1888, p.~21}{\Go{ref-1}{[1] Beman}, p.~68}
\TermRow{46}{Häufigkeitszahl}{frequency number}{1888, p.~58}{\Go{ref-1}{[1] Beman}, p.~114. Today: multiplicity of an element in a multiset}
\TermRow{47}{Hauptfeld}{principal region}{1877, p.~271}{\Go{ref-10}{[10] Gray}, p.~171 (\emph{principal field}); \Go{ref-11}{[11] Milne, \emph{Modular Functions}}, p.~32 (\emph{fundamental domain})}
\TermRow{48}{Hülfssatz}{lemma}{Werke III, p.~456}{\Go{ref-5}{[5] Open Logic Text}, p.~104}
\TermRow{49}{hypergeometrische Differentialgleichung}{hypergeometric differential equation}{1877, p.~280}{\Go{ref-10}{[10] Gray}, p.~173 (\emph{hypergeometric equation})}
\TermRow{50}{Ideal}{ideal}{Werke III, p.~464}{\Go{ref-6}{[6] Milne}, p.~9}
\TermRow{51}{identische Abbildung}{identical mapping}{1888, p.~6}{\Go{ref-1}{[1] Beman}, p.~50 (\emph{identical transformation})}
\TermRow{52}{Inbegriff}{collection}{1888, p.~2}{\Go{ref-1}{[1] Beman}, p.~45 (\emph{aggregate}); \Go{ref-5}{[5] Open Logic Text}, p.~27}
\TermRow{53}{Infinitesimal-Analysis}{infinitesimal analysis}{1872, p.~10}{\Go{ref-1}{[1] Beman}, p.~24}
\TermRow{54}{Intervall}{interval}{1872, p.~27}{\Go{ref-1}{[1] Beman}, p.~22}
\TermRow{55}{irrationale Zahl}{irrational number}{1872, p.~21}{\Go{ref-1}{[1] Beman}, p.~15}
\TermRow{56}{Kette}{chain}{1888, p.~11}{\Go{ref-1}{[1] Beman}, p.~56; \Go{ref-2}{[2] Russell 1903}, p.~246; \Go{ref-5}{[5] Open Logic Text}, p.~99 (\emph{closed set})}
\TermRow{57}{Kette des Systems \(A\)}{chain of the system \(A\)}{1888, p.~12}{\Go{ref-1}{[1] Beman}, p.~58; \Go{ref-5}{[5] Open Logic Text}, p.~99 (\emph{smallest closed set})}
\TermRow{58}{Kettenbild, Bildkette}{chain-image, image-chain}{1888, p.~14}{\Go{ref-1}{[1] Beman}, p.~59 (\emph{chain-transform, transform-chain}). In the paper of 1887 (Werke III, p.~447) \emph{Bildkette} means the chain itself}
\TermRow{59}{Krümmungsmaß}{measure of curvature}{Werke III, p.~481}{\Go{ref-9}{[9] Morehead and Hiltebeitel}, p.~10}
\TermRow{60}{kürzeste Linie}{shortest line}{Werke III, p.~480}{\Go{ref-9}{[9] Morehead and Hiltebeitel}, p.~22. Today: geodesic}
\TermRow{61}{Längenelement}{line element}{Werke III, p.~480}{\Go{ref-9}{[9] Morehead and Hiltebeitel}, p.~20 (\emph{linear element})}
\TermRow{62}{Mannigfaltigkeit}{manifold}{1888, p.~2}{\Go{ref-1}{[1] Beman}, p.~45}
\TermRow{63}{Modul}{module}{Werke III, p.~468}{\Go{ref-6}{[6] Milne}, p.~16. For Dedekind a system of numbers that contains the sums and differences of its numbers}
\TermRow{64}{Modulargleichung}{modular equation}{1877, p.~284}{\Go{ref-11}{[11] Milne, \emph{Modular Functions}}, p.~87}
\TermRow{65}{Modulfunction, Modul-Function}{modular function}{1877, p.~269}{\Go{ref-11}{[11] Milne, \emph{Modular Functions}}, p.~48}
\TermRow{66}{nächst größere Zahl, nächst kleinere Zahl}{next greater number, next less number}{1888, p.~30}{\Go{ref-1}{[1] Beman}, p.~80}
\TermRow{67}{natürliche Zahl}{natural number}{1888, p.~21}{\Go{ref-1}{[1] Beman}, p.~68; \Go{ref-5}{[5] Open Logic Text}, p.~30}
\TermRow{68}{Ordinalzahl}{ordinal number}{1888, p.~21}{\Go{ref-1}{[1] Beman}, p.~68. The natural numbers themselves, taken in their order; Cantor's word has a wider sense}
\TermRow{69}{Periodenverhältniss}{ratio of the periods}{1877, p.~265}{our own rendering, since no established term was found}
\TermRow{70}{Potenz, Potenzirung}{power, exponentiation}{1888, p.~49}{\Go{ref-1}{[1] Beman}, p.~104 (\emph{power, involution}); \Go{ref-4}{[4] Jourdain}, p.~188 (\emph{exponentiation})}
\TermRow{71}{Product, Multiplication}{product, multiplication}{1888, p.~47}{\Go{ref-1}{[1] Beman}, p.~101}
\TermRow{72}{Punct}{point}{1872, p.~14}{\Go{ref-1}{[1] Beman}, p.~6}
\TermRow{73}{Reciprocitätssatz}{law of reciprocity, reciprocity theorem}{1877, p.~286}{\Go{ref-12}{[12] Beck and Robins}, p.~153 (\emph{reciprocity law}). For quadratic residues in the letter. The corresponding law of the sums \((m,n)\) is (19) of 1892}
\TermRow{74}{reelle Zahl}{real number}{1872, p.~22}{\Go{ref-1}{[1] Beman}, p.~15; \Go{ref-5}{[5] Open Logic Text}, p.~30}
\TermRow{75}{Repräsentant}{representative}{1888, p.~10}{\Go{ref-1}{[1] Beman}, p.~55}
\TermRow{76}{Repräsentanten-System, vollständiges}{complete system of representatives}{1877, p.~270}{\Go{ref-10}{[10] Gray}, p.~171}
\TermRow{77}{Restsystem, vollständiges}{complete system of residues}{1877, p.~291}{our own rendering, since no established term was found}
\TermRow{78}{Schnitt}{cut}{1872, p.~19}{\Go{ref-1}{[1] Beman}, p.~13; \Go{ref-3}{[3] Russell 1919}, p.~69 (\emph{Dedekind cut}); \Go{ref-5}{[5] Open Logic Text}, p.~86}
\TermRow{79}{singulärer Modul}{singular modulus}{1877, p.~265}{\Go{ref-10}{[10] Gray}, p.~170}
\TermRow{80}{Stetigkeit}{continuity}{1872, p.~16}{\Go{ref-1}{[1] Beman}, p.~9; \Go{ref-5}{[5] Open Logic Text}, p.~86 (\emph{Completeness Property}). Today: completeness of the ordered field of the real numbers}
\TermRow{81}{Strecke}{segment}{Werke III, p.~451}{\Go{ref-8}{[8] Townsend}, p.~6. In 1889 the elements that one passes from \(a\) to \(b\) when the mapping is repeated}
\TermRow{82}{Substitution}{substitution}{1877, p.~273}{our own rendering, since no established term was found}
\TermRow{83}{Summe, Addition}{sum, addition}{1888, p.~44}{\Go{ref-1}{[1] Beman}, p.~97}
\TermRow{84}{System}{system}{1888, p.~2}{\Go{ref-1}{[1] Beman}, p.~45; \Go{ref-5}{[5] Open Logic Text}, p.~27 (\emph{set})}
\TermRow{85}{Theil}{part}{1888, p.~2}{\Go{ref-1}{[1] Beman}, p.~46; \Go{ref-5}{[5] Open Logic Text}, p.~28 (\emph{subset})}
\TermRow{86}{umgekehrte Abbildung}{inverse mapping}{1888, p.~8}{\Go{ref-1}{[1] Beman}, p.~53; \Go{ref-5}{[5] Open Logic Text}, p.~53 (\emph{inverse})}
\TermRow{87}{Umlauf}{circuit}{1877, p.~276}{our own rendering, since no established term was found}
\TermRow{88}{Valenz}{valence}{1877, p.~275}{\Go{ref-10}{[10] Gray}, p.~172 (\emph{valency}). Klein's invariant \(J\), in today's notation \(j/1728\)}
\TermRow{89}{Valenzgleichung}{valence equation}{1877, p.~290}{\Go{ref-11}{[11] Milne, \emph{Modular Functions}}, p.~87 (\emph{modular equation})}
\TermRow{90}{Verhältniß (zweier Größen)}{ratio (of two magnitudes)}{Werke III, p.~472}{\Go{ref-7}{[7] Heath}, p.~114}
\TermRow{91}{Vielfaches}{multiple}{Werke III, p.~472}{\Go{ref-7}{[7] Heath}, p.~113}
\TermRow{92}{vollständige Induction}{complete induction}{1888, p.~14}{\Go{ref-1}{[1] Beman}, p.~60; \Go{ref-3}{[3] Russell 1919}, p.~21 (\emph{mathematical induction})}
\TermRow{93}{Vollständigkeit}{completeness}{Werke III, p.~475}{\Go{ref-5}{[5] Open Logic Text}, p.~86 (\emph{Completeness Property})}
\TermRow{94}{Windungspunkt}{branch point}{1877, p.~275}{\Go{ref-10}{[10] Gray}, p.~172; \Go{ref-13}{[13] Whittaker and Watson}, p.~106}
\TermRow{95}{Wissenschaft von den Zahlen}{science of numbers}{1888, p.~21}{\Go{ref-1}{[1] Beman}, p.~68}
\TermRow{96}{wohlgeordnet}{well-arranged}{1872, p.~13}{\Go{ref-1}{[1] Beman}, p.~5. In general: linearly ordered. Not Cantor's ``well-ordered''}
\TermRow{97}{zählbar, unzählbar}{what can be counted, what cannot}{Werke III, p.~486}{Here the finite and the infinite: the preface of 1888 has these two words at the same point (p.~VIII). Today a \emph{countable} system can be infinite}
\TermRow{98}{zählen}{to count}{1888, p.~54}{\Go{ref-1}{[1] Beman}, p.~110}
\TermRow{99}{Zahlenkette}{number chain}{1888, p.~22}{\Go{ref-1}{[1] Beman}, p.~69. A chain among the parts of the number sequence}
\TermRow{100}{Zahlenreihe}{number sequence}{1888, p.~21}{\Go{ref-1}{[1] Beman}, p.~68 (\emph{number-series})}
\TermRow{101}{Zahlkörper}{number field}{1872, p.~13}{\Go{ref-1}{[1] Beman}, p.~5 (\emph{body of numbers}); \Go{ref-6}{[6] Milne}, p.~2. For Dedekind any system of numbers closed under the four operations; today a finite extension of the rational numbers}
\TermRow{102}{Zerlegung}{partition}{1872, p.~14}{\Go{ref-1}{[1] Beman}, p.~6 (\emph{separation}); \Go{ref-5}{[5] Open Logic Text}, p.~86}
\TermRow{103}{zusammengesetzte Abbildung}{compounded mapping}{1888, p.~7}{\Go{ref-1}{[1] Beman}, p.~52; \Go{ref-5}{[5] Open Logic Text}, p.~55 (\emph{composition})}
\TermRow{104}{zusammengesetztes System}{compounded system}{1888, p.~3}{\Go{ref-1}{[1] Beman}, p.~46; \Go{ref-5}{[5] Open Logic Text}, p.~31 (\emph{union})}
\TermRow{105}{Zusatz}{corollary}{Werke III, p.~454}{\Go{ref-5}{[5] Open Logic Text}, p.~101}
\clearpage\Drop{symbols}{0}{Notation}
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Notation}
\noindent Both languages have the notation of the prints. The entries below explain the signs that recur and give the form in use today. The links on the right open the printed page on which the sign stands.\par
\Subhead{Conventions of this edition}
\noindent The first printings are set in Fraktur, with the formulas in roman type. This edition sets the text in roman type. Words that are spaced in the print stand in italics here, and so do the Latin words, which the print sets in roman type. Names that are spaced stand in small capitals. The spelling and the punctuation are those of the first printings, with one \emph{s} for the long and the round form.\par\smallskip
\noindent In the second work every article has a number, and the text refers to it by the number in parentheses. The numbers of the articles are bold here, in the print they have the weight of the text. The notes are numbered through each text, in the print they have stars. ``W.~z.~b.~w.'' at the end of a proof stands for ``was zu beweisen war'', in the translation ``which was to be proved''. A small circle marks a \Go{misprints}{misprint of the original}.\par
\Subhead{Continuity and irrational numbers}
\KSym{S}{13}{\(R\)}{The system of all rational numbers, today \(\mathbb Q\).}
\KSym{S}{24}{\(\mathfrak R\)}{The system of all real numbers, today \(\mathbb R\). The classes of a cut in this system also have Fraktur letters, \(\mathfrak A_1\) and \(\mathfrak A_2\) (p.~25).}
\KSym{S}{19}{\((A_1,A_2)\)}{A cut: a division of all rational numbers into two classes, in which every number \(a_1\) of the class \(A_1\) is less than every number \(a_2\) of the class \(A_2\). A cut that a rational number \(a\) produces has \(a\) as the greatest number of \(A_1\) or as the least number of \(A_2\). The two cuts that belong to one rational number count as only inessentially different.}
\KSym{S}{24}{\(\leqq,\quad\geqq\)}{At most equal and at least equal, today \(\le\) and \(\ge\). The second work defines the signs on p.~25.}
\Subhead{Systems and mappings}
\KSym{W}{2}{\(A\partof S\)}{\(A\) is part of \(S\), today \(A\subseteq S\). The sign includes the case \(A=S\). The print has a small sign in the form of an open~3. When the text is copied from this file, the sign becomes \(\subseteq\).}
\KSym{W}{3}{\(s\partof S\)}{\(s\) is an element of \(S\), today \(s\in S\). Dedekind has one sign for both relations, since an element \(s\) can itself be taken as the system that consists of \(s\) alone. A small letter on the left shows that an element is meant.}
\KSym{W}{3}{\(S\wholeof A\)}{\(S\) is a whole of \(A\), today \(S\supseteq A\). Dedekind gives the sign and does not use it.}
\KSym{W}{3}{\(\Mf(A,B,C\ldots)\)}{The system compounded out of \(A,B,C\ldots\), today the union \(A\cup B\cup C\cup\ldots\) The letters \(\Mf\) and \(\Gf\) are bold Fraktur in the print.}
\KSym{W}{5}{\(\Gf(A,B,C\ldots)\)}{The community of the systems \(A,B,C\ldots\), today the intersection \(A\cap B\cap C\cap\ldots\) It has no meaning when the systems have no common element, since Dedekind excludes the empty system (p.~2).}
\KSym{W}{6}{\(\varphi(s)=s',\quad\varphi(T)=T'\)}{The image of the element \(s\) and of the part \(T\) under the mapping \(\varphi\). The accent is used while only one mapping is considered.}
\KSym{W}{8}{\(\psi\varphi,\quad\psi\cdot\varphi\)}{The mapping compounded out of \(\varphi\) and \(\psi\): first \(\varphi\), then \(\psi\), so that \(\psi\varphi(s)=\psi(\varphi(s))\). Today \(\psi\circ\varphi\).}
\KSym{W}{8}{\(\overline\varphi\)}{The inverse mapping of a similar mapping \(\varphi\), today \(\varphi^{-1}\).}
\KSym{W}{12}{\(A_0,\quad\varphi_0(A)\)}{The chain of the system \(A\): the community of all chains of which \(A\) is part. It is the smallest system that contains \(A\) and with every element also its image.}
\KSym{W}{13}{\(A'_0\)}{The chain-image \((A_0)'\), which is equal to the image-chain \((A')_0\) (no.~\Go{en-art-57}{57}).}
\KSym{W}{14}{\(\varrho.,\quad\sigma.\)}{The two things that are shown in a proof by complete induction. By \(\varrho\) the theorem holds for the elements of the initial system, by \(\sigma\) it holds for the image \(n'\) whenever it holds for \(n\).}
\KSym{W}{15}{\(\mathbffrak E,\quad\mathbffrak S\)}{A property (Eigenschaft) and a theorem (Satz) that are to be proved for all elements of a chain.}
\Subhead{Numbers}
\KSym{W}{20}{\(N,\quad 1\)}{A simply infinite system and its base element. After the definition of the numbers, \(N\) is the number sequence and 1 the base number. The sequence begins with~1.}
\KSym{W}{21}{\(n'\)}{The number that follows \(n\), today \(n+1\).}
\KSym{W}{22}{\(n_0\)}{The chain of the number \(n\). It consists of \(n\) and all greater numbers.}
\KSym{W}{27}{\(Z_n\)}{The system of all numbers that are not greater than \(n\), today \(\{1,2,\ldots,n\}\).}
\KSym{W}{33}{\(\Omega,\quad\theta,\quad\omega\)}{In a definition by induction: an arbitrary system, a mapping of this system into itself, and an element of the system. They determine the mapping \(\psi\) of the number sequence with \(\psi(1)=\omega\) and \(\psi(n')=\theta\psi(n)\).}
\KSym{W}{39}{\(\omega^n\)}{In no.~\Go{en-art-131}{131} the \(n\)-th power of an element with respect to an arbitrary combination of elements. For a mapping \(\omega\) it is the mapping repeated \(n\) times.}
\KSym{W}{47}{\(m\times n,\quad m\cdot n,\quad mn\)}{The product. For the sum and the product the first number stays the same in the definition and the induction runs over the second.}
\Subhead{Lecture, posthumous pieces and letters}
\noindent These pieces follow the collected works of 1932, which are set in roman type. The lecture has the spelling of 1932 there, the letters have an older one. A Roman number in square brackets is the number of a piece in the collected works. The sections 159 to 164 in the letters of 1876 are those of the \emph{Zahlentheorie}, the second edition (1871) of Dirichlet's lectures on the theory of numbers, in which Dedekind first published his theory of ideals.\par
\KSym{N}{450}{\([a,b,c\ldots]\)}{In the piece of 1889: the system that consists of the elements \(a,b,c\ldots\), today \(\{a,b,c,\ldots\}\).}
\KSym{N}{451}{\(H_s\)}{A part of the finite system \(S\) that contains \(s\), and with every other element also its image.}
\KSym{N}{451}{\(ab\)}{The segment from \(a\) to \(b\): the elements \(a,a',a''\ldots\) that one passes until \(b\) is reached. Dedekind defines it as an intersection, without counting.}
\KSym{N}{452}{\(A+B\)}{The system compounded out of \(A\) and \(B\), in the work of 1888 \(\Mf(A,B)\), today \(A\cup B\).}
\KSym{N}{454}{\(A-B,\quad 0\)}{The intersection of \(A\) and \(B\), in the work of 1888 \(\Gf(A,B)\), today \(A\cap B\), and the empty system, today \(\emptyset\). The sign does not mean the difference of the two systems.}
\KSym{N}{459}{\(a\varphi,\quad a\varphi^n\)}{In the letter to Weber: the image of \(a\), and the image after \(n\) steps.}
\KSym{N}{480}{\((\partial,\partial),\quad(\partial,\partial')\)}{In the letter of 28~September 1876: the square of the line element that belongs to the displacement \(\partial\), and the symmetric bilinear form that belongs to it. The variables are not written.}
\KSym{N}{487}{\(\Omega,\quad\omega\)}{In the letter of 1880: a field of algebraic functions of one variable \(z\), and one of its functions. In the letters of 1876 \(\Omega\) is a number field.}
\Subhead{Elliptic modular functions}
\noindent The letter of 1877 follows Crelle's Journal, the explanations of 1892 the second edition of Riemann's works. Both have the spelling of these prints. \emph{Fund. nova} is Jacobi's \emph{Fundamenta nova theoriae functionum ellipticarum} (1829). The fragments of Riemann that Dedekind explains bear the number XXVII in the first edition of the works (1876), which the letter cites, and XXVIII in the second.\par
\KSym{M}{266}{\(1^z\)}{Short for \(e^{2\pi iz}\). So \(1^{\frac1{24}}\) is a 24th root of unity, and \(q=1^{\frac{\omega}{2}}\).}
\KSym{M}{265}{\(\omega,\quad\varkappa,\quad k\)}{The ratio \(K'i/K\) of the periods, today \(\tau\); the modulus of the elliptic integrals; and its square, \(k=\varkappa^2\), today \(\lambda\). In 1892 \(k\) is the modulus itself, as with Jacobi.}
\KSym{M}{270}{\(S,\quad R,\quad N(\omega)\)}{The upper half-plane; its boundary, the rational numbers with \(\infty\); and the norm \(x^2+y^2\) of \(\omega=x+yi\).}
\KSym{M}{271}{\((\omega_0),\quad\varrho\)}{The principal region \(-\frac12\leqq x\leqq\frac12\), \(x^2+y^2\geqq1\), today the standard fundamental domain of the modular group, and its corner \(\frac12(-1+i\sqrt3)\).}
\KSym{M}{275}{\(\operatorname{val}(\omega)\)}{The valence: the modular function with the values \(0,1,\infty\) at \(\varrho,i,\infty\). It is Klein's invariant \(J(\omega)\), in today's notation \(j(\omega)/1728\).}
\KSym{M}{278}{\([v,u]\)}{A differential expression of the third order. It is twice the Schwarzian derivative of \(u\) with respect to \(v\).}
\KSym{M}{281}{\(\eta(\omega)\)}{Introduced here: Dedekind's eta function.}
\KSym{M}{282}{\(\eta_1,\quad\eta_2,\quad\eta_3\)}{The functions \(\eta(2\omega)\), \(\eta(\frac{\omega}{2})\), \(\eta(\frac{1+\omega}{2})\). Divided by \(\eta(\omega)\) they are, up to constant factors, Weber's functions \(\mathfrak f_2,\mathfrak f_1,\mathfrak f\).}
\KSym{M}{283}{\(\varphi,\quad\psi,\quad\chi\)}{Hermite's functions: \(\varphi(\omega)^8=\varkappa^2\), \(\psi(\omega)^8=\varkappa'^2\), \(\chi(\omega)^3=\varphi(\omega)\psi(\omega)\).}
\KSym{M}{287}{\(v_n,\quad\partial\)}{A function \(\operatorname{val}\frac{C+D\omega}{A+B\omega}\) with whole coefficients without common divisor and determinant \(n\). In \(n=a\partial\) the letter \(\partial\) is a divisor of \(n\), not a sign of differentiation.}
\KSym{M}{288}{\(\varphi(e),\quad\psi(n)\)}{Euler's function, and the number \(n\prod(1+\frac1p)\) of the functions \(v_n\), today Dedekind's psi function.}
\KSym{M}{289}{\(F_n(\sigma,v)\)}{The polynomial whose roots are the functions \(v_n\): the modular polynomial of order \(n\), here for \(J\).}
\KSym{R}{467}{\(\log\eta(\omega),\quad\omega'\)}{The branch for which \(\log\eta(\omega)-\frac{\omega\pi i}{12}\) vanishes at \(\infty\), and the conjugate of \(\omega\), today \(\bar\omega\).}
\KSym{R}{468}{\((\alpha,\beta,\gamma,\delta)\)}{The integer in formula (10). It is Rademacher's function \(\Phi\) of the substitution \(\bigl(\begin{smallmatrix}\delta&\gamma\\\beta&\alpha\end{smallmatrix}\bigr)\).}
\KSym{R}{469}{\((\alpha,\beta),\quad(m,n)\)}{An integer that depends on two numbers. For \(n>0\) and \(m\) prime to \(n\) it is \(6n\,s(m,n)\), where \(s(m,n)\) is what is called a Dedekind sum today. Formula (32) gives it as a finite sum.}
\KSym{R}{470}{\((\alpha\beta)\)}{Without a comma: the absolute value of the product \(\alpha\beta\).}
\KSym{R}{474}{\((\mkern-4mu(z)\mkern-4mu)\)}{The number between \(-\frac12\) and \(\frac12\) that differs from \(z\) by an integer, and \(0\) in the middle between two integers. Today the sign usually stands for what is \((\mkern-4mu(z-\frac12)\mkern-4mu)\) here.}
\KSym{R}{476}{\(x'\)}{An associate (\emph{socius}) of the rational number \(x=\frac mn\): a number \(\frac{m'}{n}\) with \(mm'\equiv1\) modulo \(n\).}
\KSym{R}{477}{\(D(x),\quad E(x)\)}{The quotient \(\frac{(m,n)}{n}=6\,s(m,n)\) for \(x=\frac mn\), and the greatest integer in \(x\), today \(\lfloor x\rfloor\).}
\KSym{R}{477}{\(R(x),\quad S(x)\)}{The sums in formula (39), extended over the \(\nu\) from \(0\) to half the denominator of \(x\).}
\KSym{R}{478}{\(x_1,\quad x_2\)}{For \(x\) with the odd denominator \(n\): the halves of \(x\) modulo \(1\), with the denominators \(n\) and \(2n\).}

\clearpage\Drop{misprints}{0}{Misprints of the prints}
\Banner{EDITORIAL APPENDIX \quad / \quad 3}{Misprints of the prints}
\noindent The German text follows the prints, misprints included: the first printings of the two works and of the letter to Borchardt, the second edition of Riemann's works for the explanations of his fragments, and the collected works of 1932 for the lecture, the posthumous pieces and the other letters. A small circle in the text marks a misprint or slip and leads to this list. The translation gives the corrected reading. The first column gives the year of the print; III is volume~III of the collected works.\par\medskip
\noindent{\small\sffamily\bfseries\color{Ochre}\makebox[.13\linewidth][l]{Page}\makebox[.27\linewidth][l]{Print}\makebox[.26\linewidth][l]{Read}\hfill\makebox[.31\linewidth][l]{Note}}\par\smallskip\Rule

\Mis{inhalt}{S}{7}{page numbers 1, 4, 6, 8, 11, 16, 18, 21}{9, 12, 14, 16, 19, 24, 26, 29}{The contents count from the preface. In this edition its numbers lead to the right pages.}
\Mis{indid}{S}{15}{Indiduum}{Individuum}{Also in the second edition, 1892.}
\Mis{an}{S}{26}{kommt es nur darauf, aus den}{kommt es nur darauf an, aus den}{Also in the second edition, 1892.}
\Mis{satz}{W}{16}{der zu beweisende \(M_0=K\) folgt}{der zu beweisende Satz \(M_0=K\) folgt}{No.~61. Also in the second edition, 1893.}
\Mis{v0}{N}{448}{\(\psi(S)=\Mf(\varphi(V_0),V)\)}{\(\psi(S)=\Mf(\varphi(U_0),V)\)}{As on p.~447.}
\Mis{nach11}{N}{453}{(nach 1)}{(nach 11)}{By no.~11 the image of an element of the segment lies in the segment too.}
\Mis{nach20a}{N}{455}{(19)}{(20)}{No.~20 says that the two segments have no common element.}
\Mis{liegen}{N}{456}{also in \(s'a\), so ist}{also in \(s'a\) liegen, so ist}{The verb is missing.}
\Mis{nach20b}{N}{458}{(nach 19)}{(nach 20)}{As on p.~455.}
\Mis{s11}{N}{459}{(S.~XI)}{(S.~XVII)}{The definition stands on p.~XVII of the edition of 1893, as p.~450 says.}
\Mis{unterr}{N}{471}{Untericht}{Unterricht}{}
\Mis{inin}{M}{276}{in in welcher}{in welcher}{The word stands at the end of a line and again at the beginning of the next.}
\Mis{ordn}{M}{279}{Ordnnng}{Ordnung}{A turned letter.}
\Mis{nu2}{R}{476}{\(+\frac{\nu}{2}\log 2\)}{\(-\frac{\nu}{2}\log 2\)}{First of the three formulas, for \(\log\eta(2\omega)\). By (5) the terms with \(\log 2\) in the three formulas cancel; (35) is right. The collected works of 1930 keep the plus sign.}
\Mis{u36}{R}{477}{\(\frac{(m,n)}{u}\)}{\(\frac{(m,n)}{n}\)}{In (36). A turned letter; right in the collected works.}
\clearpage\Drop{sources}{0}{References for the glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 4}{References for the glossary}
\noindent The numbers after each reference lead back to the glossary entries that cite it.\par\medskip
\newcommand{\GRef}[3]{\par\addvspace{8pt}\noindent\begin{minipage}{\linewidth}
\raggedright\small\AtKey{ref-#1}\makebox[.067\linewidth][l]{\sffamily\bfseries\color{Ochre}[#1]}%
\parbox[t]{.926\linewidth}{\raggedright\strut#2\par\vskip 2pt{\sffamily\footnotesize\raggedright Entries\enspace #3\strut\par}}\par\vskip 7pt\Rule\end{minipage}\par}

\GRef{1}{Richard Dedekind, \emph{Essays on the Theory of Numbers}, authorized translation by Wooster Woodruff Beman. Chicago: Open Court, 1901. The first translation of both works into English. The second is called there \emph{The Nature and Meaning of Numbers}.\enspace\href{https://archive.org/details/essaysintheoryof00dedeuoft}{\sffamily\footnotesize [Online]}}{\Go{g-1}{1}, \Go{g-2}{2}, \Go{g-3}{3}, \Go{g-4}{4}, \Go{g-7}{7}, \Go{g-9}{9}, \Go{g-11}{11}, \Go{g-12}{12}, \Go{g-13}{13}, \Go{g-17}{17}, \Go{g-18}{18}, \Go{g-20}{20}, \Go{g-22}{22}, \Go{g-25}{25}, \Go{g-26}{26}, \Go{g-29}{29}, \Go{g-32}{32}, \Go{g-33}{33}, \Go{g-35}{35}, \Go{g-36}{36}, \Go{g-37}{37}, \Go{g-38}{38}, \Go{g-40}{40}, \Go{g-41}{41}, \Go{g-42}{42}, \Go{g-43}{43}, \Go{g-44}{44}, \Go{g-45}{45}, \Go{g-46}{46}, \Go{g-51}{51}, \Go{g-52}{52}, \Go{g-53}{53}, \Go{g-54}{54}, \Go{g-55}{55}, \Go{g-56}{56}, \Go{g-57}{57}, \Go{g-58}{58}, \Go{g-62}{62}, \Go{g-66}{66}, \Go{g-67}{67}, \Go{g-68}{68}, \Go{g-70}{70}, \Go{g-71}{71}, \Go{g-72}{72}, \Go{g-74}{74}, \Go{g-75}{75}, \Go{g-78}{78}, \Go{g-80}{80}, \Go{g-83}{83}, \Go{g-84}{84}, \Go{g-85}{85}, \Go{g-86}{86}, \Go{g-92}{92}, \Go{g-95}{95}, \Go{g-96}{96}, \Go{g-98}{98}, \Go{g-99}{99}, \Go{g-100}{100}, \Go{g-101}{101}, \Go{g-102}{102}, \Go{g-103}{103}, \Go{g-104}{104}}
\GRef{2}{Bertrand Russell, \emph{The Principles of Mathematics}, vol.~I. Cambridge: at the University Press, 1903. Chapter XXX is on Dedekind's theory of number.}{\Go{g-1}{1}, \Go{g-11}{11}, \Go{g-22}{22}, \Go{g-56}{56}}
\GRef{3}{Bertrand Russell, \emph{Introduction to Mathematical Philosophy}. London: George Allen and Unwin, 1919.}{\Go{g-4}{4}, \Go{g-20}{20}, \Go{g-26}{26}, \Go{g-78}{78}, \Go{g-92}{92}}
\GRef{4}{Georg Cantor, \emph{Contributions to the Founding of the Theory of Transfinite Numbers}, translated by Philip E.~B. Jourdain. Chicago and London: Open Court, 1915.\enspace\href{https://archive.org/details/contributionstof00cant}{\sffamily\footnotesize [Online]}}{\Go{g-12}{12}, \Go{g-70}{70}}
\GRef{5}{Open Logic Project, \emph{The Open Logic Text}, complete build, revision 26.12, 22~December 2026. Licence CC~BY~4.0. Chapters 1, 3 and 4 are on sets and functions, section~5.4 on Dedekind's cuts, chapter~6 on Dedekind algebras.\enspace\href{https://openlogicproject.org/}{\sffamily\footnotesize [Online]}}{\Go{g-1}{1}, \Go{g-3}{3}, \Go{g-4}{4}, \Go{g-11}{11}, \Go{g-17}{17}, \Go{g-19}{19}, \Go{g-20}{20}, \Go{g-22}{22}, \Go{g-25}{25}, \Go{g-26}{26}, \Go{g-29}{29}, \Go{g-35}{35}, \Go{g-48}{48}, \Go{g-52}{52}, \Go{g-56}{56}, \Go{g-57}{57}, \Go{g-67}{67}, \Go{g-74}{74}, \Go{g-78}{78}, \Go{g-80}{80}, \Go{g-84}{84}, \Go{g-85}{85}, \Go{g-86}{86}, \Go{g-93}{93}, \Go{g-102}{102}, \Go{g-103}{103}, \Go{g-104}{104}, \Go{g-105}{105}}
\GRef{6}{James S.~Milne, \emph{Algebraic Number Theory}, version 3.08, July 2020. Course notes.\enspace\href{https://www.jmilne.org/math/CourseNotes/ANT.pdf}{\sffamily\footnotesize [Online]}}{\Go{g-27}{27}, \Go{g-30}{30}, \Go{g-50}{50}, \Go{g-63}{63}, \Go{g-101}{101}}
\GRef{7}{\emph{The Thirteen Books of Euclid's Elements}, translated from the text of Heiberg with introduction and commentary by T.~L. Heath, vol.~II. Cambridge: at the University Press, 1908. Book~V is on ratios.\enspace\href{https://archive.org/details/euclid-the-thirteen-books-of-the-elements-vol.-2}{\sffamily\footnotesize [Online]}}{\Go{g-39}{39}, \Go{g-90}{90}, \Go{g-91}{91}}
\GRef{8}{David Hilbert, \emph{The Foundations of Geometry}, authorized translation by E.~J. Townsend. Chicago: Open Court, 1902.\enspace\href{https://archive.org/details/foundationsgeom02hilbgoog}{\sffamily\footnotesize [Online]}}{\Go{g-81}{81}}
\GRef{9}{Carl Friedrich Gauss, \emph{General Investigations of Curved Surfaces of 1827 and 1825}, translated with notes and a bibliography by James Caddall Morehead and Adam Miller Hiltebeitel. Princeton: The Princeton University Library, 1902.}{\Go{g-59}{59}, \Go{g-60}{60}, \Go{g-61}{61}}
\GRef{10}{Jeremy John Gray, \emph{Linear Differential Equations and Group Theory from Riemann to Poincaré}, thesis, University of Warwick, 1981. Section~5.2 is on Dedekind's letter to Borchardt.\enspace\href{https://wrap.warwick.ac.uk/id/eprint/35578/}{\sffamily\footnotesize [Online]}}{\Go{g-10}{10}, \Go{g-24}{24}, \Go{g-47}{47}, \Go{g-49}{49}, \Go{g-76}{76}, \Go{g-79}{79}, \Go{g-88}{88}, \Go{g-94}{94}}
\GRef{11}{James S.~Milne, \emph{Modular Functions and Modular Forms (Elliptic Modular Curves)}, version 1.31, 22~March 2017. Course notes.\enspace\href{https://www.jmilne.org/math/CourseNotes/MF.pdf}{\sffamily\footnotesize [Online]}}{\Go{g-8}{8}, \Go{g-16}{16}, \Go{g-47}{47}, \Go{g-64}{64}, \Go{g-65}{65}, \Go{g-89}{89}}
\GRef{12}{Matthias Beck and Sinai Robins, \emph{Computing the Continuous Discretely: Integer-Point Enumeration in Polyhedra}, second edition. New York: Springer, 2015, in the authors' free version of 19~June 2020. Dedekind sums are defined on p.~138, and chapter~8 is on them.\enspace\href{https://matthbeck.github.io/papers/ccd.pdf}{\sffamily\footnotesize [Online]}}{\Go{g-23}{23}, \Go{g-73}{73}}
\GRef{13}{E.~T. Whittaker and G.~N. Watson, \emph{A Course of Modern Analysis}, third edition. Cambridge: at the University Press, 1920.}{\Go{g-15}{15}, \Go{g-24}{24}, \Go{g-31}{31}, \Go{g-94}{94}}
\clearpage\Drop{edition}{0}{Text, sources and credits}
\Banner{EDITORIAL APPENDIX \quad / \quad 5}{Text, sources and credits}
\noindent This edition contains Richard Dedekind's two works on the foundations of arithmetic, whole, five pieces of his that belong to them, and two papers on elliptic modular functions, in German and in English. \emph{Stetigkeit und irrationale Zahlen} was published by Friedrich Vieweg und Sohn in Braunschweig in 1872, \emph{Was sind und was sollen die Zahlen?} by the same publisher in 1888. The title pages, the dedications and the tables of contents are included, and so are the prefaces that Dedekind wrote for the second edition (1893) and the third edition (1911) of the second work.\par\smallskip
\noindent The pieces that belong to them are from volume~III of his \emph{Gesammelte mathematische Werke}, edited by Robert Fricke, Emmy Noether and Øystein Ore (Braunschweig: Friedrich Vieweg und Sohn, 1932): the \Go{en-31}{habilitation lecture} of 1854 (no.~LX), a \Go{en-32}{proof of 1887} (LXII), the \Go{en-33}{second definition of the finite} of 1889 (LXIII), and letters to \Go{en-34}{Rudolf Lipschitz} (LXV) and \Go{en-35}{Heinrich Weber} (LXVI).\par\smallskip
\noindent The two papers on elliptic modular functions are the \Go{en-41}{letter to Carl Wilhelm Borchardt} (\emph{Journal für die reine und angewandte Mathematik}~83, 1877, pp.~265--292) and the \Go{en-40}{explanations of two fragments of Riemann} (\emph{Bernhard Riemann's gesammelte mathematische Werke und wissenschaftlicher Nachlass}, 2nd ed., edited by Heinrich Weber with the cooperation of Dedekind, Leipzig: B.~G. Teubner, 1892, pp.~466--478). In volume~I of the collected works (1930) they are no.~XIV (pp.~174--201) and no.~XIII (pp.~159--173).\par

\Subhead{What is left out}
\noindent The notes of the editors of the collected works are left out. Passages from three other letters of Dedekind's that are printed there are kept: to \Go{en-32}{Georg Cantor}, to \Go{en-33}{Heinrich Weber} and to H.~Seeger. Remarks of this edition stand in square brackets, in small blue type.\par

\Subhead{Reading the text}
\noindent The \Go{list-1}{contents} give the page of each part in both languages. The letters at the head of a page open the same part in the other language. The numbers in the right margin are the page numbers of the prints, and each opens the same page in the other language. In the translation a page number stands beside the line in which the page begins, to within a few words. In the second work and in the second definition of the finite the references to numbered articles are links, and so are the references to sections. The tables of contents of the first printings, in \Go{de-1}{German} (\Go{de-10}{second work}) and \Go{en-1}{English} (\Go{en-10}{second work}), lead to the sections and to the pages of the print.\par

\Subhead{The printed text}
\noindent The German text is an AI transcription. For the two works it follows the first printings of 1872 and 1888, with their spelling and punctuation. It was read whole against them, page by page, and compared by program with the printings of 1892, 1893 and 1918. The preface to the second edition follows the printing of 1893. The preface to the third edition follows the fourth, unaltered edition of 1918, since no scan of the third was at hand. The letter to Borchardt was transcribed from its first printing, and the explanations of 1892 were read against the second edition of Riemann's works, line by line; the formulas of the explanations were recalculated. Both were compared by program with a machine reading of volume~I of the collected works. The other pieces follow the collected works. They were read whole against the scans, page by page, and compared by program with a machine reading of the scans. Misprints are kept and \Go{misprints}{listed}.\par\smallskip
\noindent The English text is a new AI translation, made from the German text of this edition. It was read whole against the German, sentence by sentence, and its formulas, article numbers, notes and emphasized words were compared with those of the German by program. It keeps Dedekind's terms and, as far as English allows, his way of speaking. Titles of works stay in German in the letters, and renderings of Latin, French and German phrases stand in square brackets. The \Go{glossary}{glossary} names works in English for the terms, among them the first English translation of the two works, by Wooster Woodruff Beman (1901).\par

\Subhead{Transcription, translation and editing}
\begingroup\small
\noindent OpenAI GPT-5.5 Pro in ChatGPT, at reasoning effort ultra, transcribed the German text from the collected works in June 2026. In December 2026 OpenAI Codex with GPT-6.3 Astra at reasoning effort max corrected 17 formulas in the first work and the letters to Weber. Claude Opus 5.5 at effort xhigh (Message Batches API) transcribed the explanations of the fragments on 19~December 2026, for our \href{https://github.com/KokunoYumeto/riemann-collected-works}{edition of Riemann's works}. On 22 and 23~December 2026 Claude Opus 5.6 at effort max transcribed the letter to Borchardt, compared the whole text with the prints, corrected it and restored their spelling, punctuation and emphasis, translated it into English, compiled the glossary, the notation guide and the list of misprints, and set the reader. Two second readers, Claude Opus 5.6 at effort high, compared the whole translation with the German.\par\smallskip
\noindent The scans are those of the Institute of Mathematics of the Polish Academy of Sciences in Warsaw, from the \href{https://rcin.org.pl}{Digital Repository of Scientific Institutes} (RCIN), for \href{https://archive.org/details/rcin.org.pl.WA35_13029_4795_Stetigkeit_2281}{1872}, \href{https://archive.org/details/rcin.org.pl.WA35_13030_4797_Was-sind_5138}{1888} and the collected works (\href{https://archive.org/details/rcin.org.pl.WA35_176312_15883-3_Art6_142188}{second work}, \href{https://archive.org/details/rcin.org.pl.WA35_176321_15883-3_Art15_142310}{lecture}, the proof of 1887, \href{https://archive.org/details/rcin.org.pl.WA35_176324_15883-3_Art18_142327}{1889}, the letters to Lipschitz and to \href{https://archive.org/details/rcin.org.pl.WA35_176329_15883-3_Art21_142334}{Weber}), those of copies digitized by Google for \href{https://archive.org/details/stetigkeitundir00dedegoog}{1892} and \href{https://archive.org/details/wassindundwasso00dedegoog}{1893}, and that of the University Library in Bonn for \href{https://archive.org/details/WasSindUndWasSollenDieZahlen}{1918}, all in the Internet Archive, that of the G\"ottingen State and University Library for \href{https://gdz.sub.uni-goettingen.de/id/PPN243919689_0083}{Crelle's Journal}, and in the Internet Archive that of the University of Toronto for \href{https://archive.org/details/gesammeltemathem00riemuoft}{Riemann's works}. The editable source and the record of the corrections are \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/tree/main/editions/dedekind}{on GitHub}.\par\smallskip
\noindent Richard Dedekind died in 1916, and Rudolf Lipschitz, whose letters he quotes, in 1903. Their texts are in the public domain in the European Union and in the United States. For the pieces first published in 1932 this rests on two facts. Their protection in Germany ended with the year 1986, so that the United States did not restore it in 1996, and the American Catalog of Copyright Entries shows no registration and no renewal. The project dedicates its rights in the transcription, translation, editing and typesetting to \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}. The works cited in the glossary keep their own terms.\par\endgroup

\end{document}